\documentclass[11pt]{article}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{longtable,booktabs}
\usepackage[margin=2.4cm]{geometry}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Kst}{K^{*}}
\newcommand{\Gp}{\Gamma'}
\newcommand{\hc}{\mathrm{hc}}
\ifdefined\annotated\newcommand{\steps}[1]{\hspace*{\fill}{\footnotesize[\,S: \texttt{#1}\,]}}\else\newcommand{\steps}[1]{\ignorespaces}\fi
\usepackage{graphicx}
\newcommand{\st}[1]{\texttt{#1}}
\ifdefined\annotated\newcommand{\annot}[1]{#1}\else\newcommand{\annot}[1]{}\fi
\newcommand{\stp}[1]{\texttt{#1'}}

\title{\Large An explicit intermediate massless phase of the $q$-state cosine clock model on $\Z^2$ for every $q\ge 17$}
\author{Leon Hostetler\\[2pt]{\normalsize Department of Physics, Indiana University Bloomington}}
\date{17 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that the nearest-neighbour $q$-state cosine clock model on $\Z^2$ has an intermediate massless phase for every
$q\ge17$, at explicit couplings. For every $q\ge 17$ an explicit
coupling $\Kst(q)$ is given, with $\Kst(q)>b_1=3.2175354$ and $\Kst(q)=4.2$ for every $q\ge 26$, such that:
for $0<K\le \Kst(q)$ every Gibbs state has $\mu(e^{il\theta_x})=0$ for every site $x$ and every integer $l\notin q\Z$ (in particular
no magnetisation); and for every $K\ge b_1$ and every $q\ge2$ the $0$-boundary and free two-point functions satisfy
$\langle\cos(\theta_0-\theta_x)\rangle^0\ge\langle\cos(\theta_0-\theta_x)\rangle^{\mathrm{free}}\ge 1/(8|x|_\infty)$ for $x\neq0$
with $x_1+x_2$ even. Hence, for $K\in[b_1,\Kst(q)]$, there is no magnetisation, no exponential decay, and a power-law lower bound.
Not claimed: any upper bound on correlations, any statement on magnetisation or on an intermediate phase for $q\le16$, and that $\Kst(q)$ or $b_1$ are transition points.
The existence of a massless intermediate phase of the cosine $\Z_n$ model for $n\ge n_0(\beta,\eta)$, with $n_0$ not computed, is a
theorem of Fr\"ohlich and Spencer (1981). To our knowledge the statement here is the first proof of such a phase for an explicit
value of $q$ and an explicit coupling interval; the searches behind this sentence are described in Appendix~\ref{sec:searches}. For
the plane rotator the same argument gives the power-law lower bound from $\beta=b_1$ on, improving the value $4.1165$ implicit in
a condition of van Engelenburg and Lis (2023). The proof is written out in full, given the printed results that it quotes and a list of numerical inequalities certified in interval arithmetic. A more detailed structured version in 282 numbered steps with explicit dependency lists, from
which the paper was written, is provided as a supplement; it is archived with the certificate programs at \url{https://doi.org/10.5281/zenodo.25335964}. The proof was produced with extensive use of AI systems; Appendix~\ref{sec:howchecked}
describes how it was produced and checked.
\end{abstract}

\tableofcontents
\section{Introduction}\label{sec:intro}

\subsection{The question}
The plane rotator (XY) model on $\Z^2$ has no magnetisation at any temperature, yet it has a phase transition: at high
temperature its correlations decay exponentially, and at low temperature they decay as a power of the distance. This is the
Berezinskii--Kosterlitz--Thouless transition~\cite{Ber71,KT73,Kos74}. The $q$-state clock model restricts the angles of the
rotator to the $q$-th roots of unity. It keeps the nearest-neighbour interaction $K\cos(\theta_x-\theta_y)$ and replaces the
continuous symmetry by the discrete symmetry $\Z_q$, which, unlike a continuous symmetry, can be broken in two dimensions. For
$q=2$ it is the Ising model, for $q=3$ the three-state Potts model, and for $q=4$ it is a pair of independent Ising models; in
these cases there is one transition, between an ordered and a disordered phase.

For larger $q$ the expected picture is different. Jos\'e, Kadanoff, Kirkpatrick and Nelson~\cite{JKKN77} studied the rotator
with a $q$-fold symmetry-breaking field, and Elitzur, Pearson and Shigemitsu~\cite{EPS79} and Cardy~\cite{Car80} studied
$\Z_q$ models of Villain type (after Villain~\cite{Vil75}). They concluded that for $q\ge5$ there are three phases: an ordered phase at low temperature, a
disordered phase at high temperature, and between them a massless phase in which there is no magnetisation and correlations
decay as a power law, as in the low-temperature phase of the rotator. These arguments are for models close to the cosine clock
model and not for the cosine model itself, for which~\cite{EPS79} states the same structure as an expectation.

Numerical work on the cosine model supports this picture~\cite{TO02,Bor11,Bor12,Kum13,Cha14,HK20,LYXTL20,LPG20}. The upper
transition is found close to the transition of the rotator, at $K\approx1.12$ in our convention~\cite{Has05,KO12}, already for
moderate $q$, and the lower transition moves to low temperature like $1/q^2$. For $q=17$, Borisenko et al.~\cite{Bor12} report
the two transitions at $K=1.11375(250)$ and $K=10.13(12)$. The Berezinskii--Kosterlitz--Thouless nature of the transitions has been disputed for $q=5$~\cite{BM10} and for
$q\le6$~\cite{LPW06}, and defended~\cite{Kum13,Cha14,LYXTL20}; the published transition temperatures of different
studies differ in the third digit.

In summary, the accepted picture for every $q\ge5$ is this: an ordered phase at low temperature, a disordered phase with
exponentially decaying correlations at high temperature, and between them a Berezinskii--Kosterlitz--Thouless phase, that is, a
whole interval of temperatures on which there is no magnetisation and the two-point function decays as a power of the distance,
with an exponent that varies continuously with the temperature; both transitions are expected to be of infinite order. This
picture is believed, and supported by renormalisation-group arguments and by simulations, but it is not proved. As we recall
in the next subsection, the two outer phases are classical, while for the phase between them the only rigorous result has been
an existence statement for all sufficiently large, unspecified $q$. To our knowledge, before the present work an intermediate phase had been
proved to exist for no explicit $q$, and the full description (a power law from above and from below, a single exponent, two
sharp transitions) is proved for no $q$.

\subsection{What is proved}
The mathematical theory begins with Fr\"ohlich and Spencer~\cite{FS81}. They proved the power-law lower bound for the rotator at
low temperature, which with the upper bound of McBryan and Spencer~\cite{MS77} and exponential decay at high
temperature~\cite{AS80} establishes the transition of the rotator. In the same paper they proved that the $\Z_n$ clock model
has a massless intermediate phase when $n$ is large enough: for each inverse temperature $\beta$ above the critical point of the
rotator and each $\eta\in(0,1)$ there is an $n_0(\beta,\eta)$ such that for $n\ge n_0(\beta,\eta)$ the model has no mass gap, with a power-law upper bound for
the harmonics $\xi$ with $\min(\xi/n,1-\xi/n)\ge\eta$ (a detailed exposition of the method, for the Villain rotator and the integer-valued Gaussian field,
is~\cite{KP17}). The threshold $n_0$ is not computed, and neither
is the critical point of the rotator where the interval begins. The proof does not allow them to be computed by bookkeeping:
$n_0$ is fixed by requiring $n$ to be so large that certain inequalities hold between constants that are introduced as ``some
positive constants'', and the temperature below which the lower bound for the rotator holds is ``some finite'' $\beta_0$
(Section~\ref{sec:printed}). The theorem is for the square lattice and for the states obtained from free boundary conditions.
Order at low temperature is obtained in~\cite{FS81} by a Peierls argument; for even $q$ an explicit bound is printed by
Patrascioiu, Richard and Seiler~\cite{PRS90}, who compare the clock model with the Ising model by Griffiths' inequality and
find long-range order for $K>K_c^{\mathrm{Ising}}/\sin^2(\pi/q)$, which is $14.61\ldots$ for $q=18$.

This has been noted in the physics literature: ``the rigorous proof of the massless phase existence in 2D $Z(N)$ models
utilizes methods which do not allow to establish the exact value of $N$ above which the BKT phase transition
exists''~\cite{Bor11}. Ortiz, Cobanera and Nussinov~\cite{OCN} give an argument for criticality of the intermediate phase for
$q\ge5$ which, as we read it, is conditional on properties of the two transitions (Section~\ref{sec:printed}).

In recent years the transition of the rotator has been proved again by short arguments that pass through the dual integer-valued
height function: one shows that the height function delocalises, and deduces that correlations of the spin model are not
summable. This is the work of van Engelenburg and Lis~\cite{vEL} and of Aizenman, Harel, Peled and Shapiro~\cite{AHPS}; the
delocalisation of height functions with ``excited'' convex potentials is a theorem of Lammers~\cite{Lam20}, and the
absolute-value FKG property of Lammers and Ott~\cite{LO21} is a main tool of~\cite{vEL}. In particular
\cite{vEL} proves $\langle\sigma_v\bar\sigma_{v'}\rangle\ge1/(8|v-v'|)$ for the rotator on $\Z^2$ above its critical point
$\beta_c$. No value of $\beta_c$ is printed, but the argument of~\cite{vEL} applies when
$\bigl(I_1(\beta/2)/I_0(\beta/2)\bigr)^2\ge\tfrac12$, a condition which they state and which holds for $\beta\ge4.1165$ (our
evaluation). In the parts that we read, these papers do not treat the clock model for $q>4$; where it is mentioned at all (in~\cite{Lam20} and~\cite{KP17}) it is by
citation of~\cite{FS81}.
A related printed statement concerns zero temperature and a different interaction: Peled and Spinka~\cite{PS20} remark that a power-law lower bound
of Aizenman~\cite{Aiz94}, for a continuous version of a zero-temperature clock model whose energy takes two values, ``appears to
extend'' to that zero-temperature clock model itself for even $q$. This is not the cosine model at positive temperature.

\subsection{The contribution of this text}
For forty-five years the rigorous knowledge of the intermediate phase of the clock model has been an existence statement: there
is a massless phase for all sufficiently large $q$, with no value of $q$ and no temperature attached. To our knowledge,
Theorem~\ref{thm:Q17} is the first proof of an intermediate massless phase of the cosine clock model on $\Z^2$ for an explicit
value of $q$ and an explicit interval of couplings (the searches behind ``to our knowledge'', and what they could not reach, are
described in Appendix~\ref{sec:searches}). For every $q\ge17$ and every coupling $K\in[b_1,\Kst(q)]$, with $b_1=3.2175354$ and
$\Kst(q)$ as in Table~\ref{tab:rows} ($\Kst(17)=3.235$, or $3.2375$ by a second row, and $\Kst(q)=4.2$ for every $q\ge26$), no
Gibbs state has a magnetisation, and the two-point functions with free and with $0$ boundary condition are at least $1/(8|x|_\infty)$ at the sites $x\ne0$ of the even sublattice. We say ``massless phase'' and
not ``Berezinskii--Kosterlitz--Thouless phase'' because we prove no upper bound on correlations.
A proof that the intermediate phase is of Berezinskii--Kosterlitz--Thouless type would need, beyond what is shown here, a
power-law upper bound on the two-point function, the existence of a single exponent, and the sharpness of the two transitions.
The theorem supplies the first ingredient of such a proof at explicit parameters: at each coupling of the certified interval the
model has no magnetisation in any Gibbs state and these two-point functions are at least $1/(8|x|_\infty)$ on the even sublattice, so that they do not decay exponentially. With the ordered and the disordered phase at large and
small coupling, it shows that the clock model has at least three distinct regimes for every $q\ge17$.
Four features of the statement
seem to us worth pointing out.

\emph{It is explicit.} One can name a model and a temperature, for instance $q=17$ and $K=3.23$, and assert that this model at
this temperature is neither ordered nor exponentially clustering. The threshold $q=17$ lies in the range where the model is
simulated: it is one of the values of $q$ studied numerically in~\cite{Bor12}, so that for this $q$ a proved interval and a
numerical estimate of the phase can be compared.

\emph{It is uniform in $q$, and it improves the explicit coupling for the rotator.} The interval $3.2175354\le K\le4.2$
serves every $q\ge26$ at once, and the lower bound on the two-point function holds from $b_1$ on for every $q\ge2$ and for the
rotator itself. For the rotator this improves the coupling $4.1165$ implicit in the condition of~\cite{vEL} to $3.2175354$; the
gain comes from splitting the coupling unevenly in their construction. Uneven decompositions of the coupling were used by
Aizenman, Harel, Peled and Shapiro~\cite{AHPS} for the integer-valued Gaussian field, and they remark that their condition for
the height functions dual to spin models could be improved in the same way; we carry this out for the rotator. The improvement matters for the theorem: with $4.1165$
in place of $b_1$, and with the couplings $\Kst(q)$ of Table~\ref{tab:rows}, the two halves would meet only for $q=20,21,25$ and $q\ge26$.

\emph{It concerns every Gibbs state and every harmonic.} In the certified interval the expectation of $e^{il\theta_x}$ vanishes
for every integer $l\notin q\Z$, every site and every Gibbs state, with a quantitative bound in finite volume: the $\Z_q$
symmetry is unbroken in the strongest single-site sense. As we read it, the theorem of Fr\"ohlich and Spencer is stated for
the states obtained from free boundary conditions.

\emph{It rests on finitely many checkable facts.} The proof combines printed theorems, quoted with their sources, with a list
of numerical inequalities certified in interval arithmetic. The half that has, to our knowledge, no printed counterpart for any $q$ is the absence
of magnetisation up to an explicit coupling. It shows that the height-function methods of the last few years,
which were developed to prove that a transition exists, can be made quantitative enough to decide a concrete case.

The qualitative statement, a massless intermediate phase of the clock model for large $q$, is that of Fr\"ohlich and Spencer, and the method is not new either. The lower bound is the argument
of van Engelenburg and Lis, carried out on a decorated lattice whose dual height function can be shown to delocalise at an
explicit coupling by a theorem of the type of Lammers'; Ginibre's inequality~\cite{Gin70} then carries the bound from the
rotator to the clock model. The absence of magnetisation is obtained by comparing the clock model, through duality, with a
height function that delocalises; the comparison holds when finitely many explicit numbers are non-negative, and these are
certified for each $q$ from 17 to 1101 and by an analytic bound beyond. The two halves use the same delocalisation theorem, and their conclusions are joined by the inequality
$\Kst(q)>b_1$ (Section~\ref{sec:overview}).

\subsection{Scope and limits}
The theorem establishes that the phase exists at explicit parameters; it does not describe its extent. For $q=17$ the certified
interval is $3.2175354\le K\le3.235$, while the numerical estimate of the massless phase is
$1.11\lesssim K\lesssim10.1$~\cite{Bor12}, so the interval is about $0.2\%$ of the expected one. For $q\ge26$ the certified
interval is $3.2175354\le K\le4.2$, while the expected phase extends to couplings of order $q^2$. Neither endpoint is shown to be a transition
point: the theorem bounds each of the two transitions from one side and does not locate them. The lower endpoint $b_1$ comes from the height-function argument, which needs
an explicit coupling at which delocalisation can be proved, and reaches $3.22$ where the transition of the rotator is near
$1.12$. The upper endpoint comes from the comparison: $\Kst(q)$ is a coupling at which we could certify its condition, and the conclusion extends to all smaller couplings by monotonicity.

The theorem is for the square lattice, like the printed power-law bounds for the rotator; another lattice would need its own
constants and certificates. The expected threshold is $q=5$. For $q\le16$ we have no result on magnetisation or on an intermediate phase (the lower bound of part (ii) holds for every $q\ge2$): in the classes of comparison weights that we searched, the
largest coupling at which a certificate was found for $q=16$ is about $2.85$, below $b_1$, so the two halves do not meet. This is
an observation about a search and not a theorem; a different comparison or a smaller $b_1$ could lower the threshold, and we
see the range $5\le q\le16$ as the natural next problem. The text also gives no upper bound on correlations, which the theorem
of Fr\"ohlich and Spencer does give, for the harmonics and the large $q$ to which it applies.

\subsection{Organisation of the paper}
The paper contains the complete proof, apart from the results quoted from the literature
(Section~\ref{sec:literature}) and the certified computations (Section~\ref{sec:cert}). It was written from a
\emph{structured proof} in numbered steps (282 in its present version), each with the list of steps and printed results it uses, which is provided as a
supplement (archived, with the annotated version and the programs of Section~\ref{cp:sec-repro}, at \url{https://doi.org/10.5281/zenodo.25335964}). An annotated version of this paper, which is part of the supplement, marks every statement and proof with the
steps of the structured proof from which it was written, so that an argument can be compared with that more detailed form. The paper was afterwards refereed by AI systems and repaired
in its own right (Appendix~\ref{sec:howchecked}); where the two differ, the paper is the authority.

Section~\ref{sec:overview} is an overview of the proof. Section~\ref{sec:lower} proves the power-law lower bound,
Section~\ref{sec:comparison} the absence of magnetisation; Section~\ref{sec:cert} describes the finite computations and
Section~\ref{sec:assembly} assembles the theorem. Section~\ref{sec:literature} lists the results taken from the literature, Section~\ref{sec:conclusion} summarises and names
open problems. Appendix~\ref{sec:howchecked} says how the work was produced and checked, including the use of AI systems. The other appendices contain the long
proofs: the tools for the lower bound (Appendix~\ref{app:lower}), the delocalisation theorem (Appendix~\ref{app:D}), the
non-coexistence theorem (Appendix~\ref{app:H}), and the correlation inequalities and auxiliary lemmas (Appendix~\ref{app:ginibre}).

\subsection{The model}
Let $q\ge2$ be an integer. A spin at $x\in\Z^2$ is $n_x\in\Z_q=\Z/q\Z$ with angle $\theta_x=2\pi n_x/q$. For a coupling $K>0$ the
$q$-state cosine clock model on a finite graph has Boltzmann weight $\prod_{xy}\exp\bigl(K\cos(\theta_x-\theta_y)\bigr)$, the product
running over the edges. For a finite $\Lambda\subset\Z^2$, $\langle\cdot\rangle^0_\Lambda$ is the measure on $\Lambda$ with every spin
outside $\Lambda$ fixed to $0$ (the edges between $\Lambda$ and its complement included), $\Lambda_n=\{-n,\dots,n\}^2$, and
$\langle f\rangle^0=\lim_n\langle f\rangle^0_{\Lambda_n}$; $m(K)=\langle\cos\theta_0\rangle^0$. For a finite subgraph $G$ of $\Z^2$,
$\langle\cdot\rangle^{\mathrm{free}}_G$ uses only the edges of $G$, and
$\langle\cos(\theta_a-\theta_b)\rangle^{\mathrm{free}}=\lim_{G\uparrow\Z^2}\langle\cos(\theta_a-\theta_b)\rangle^{\mathrm{free}}_G$.
A Gibbs state is a probability measure on $\Z_q^{\Z^2}$ satisfying the DLR equations of this nearest-neighbour specification.
\annot{(Definitions: steps \st{DEF.ZQ}, \st{DEF.BOX}, \st{DEF.STATES}, \st{DEF.GIBBS}, \st{DEF.YGEN}; existence of the limits: \st{T.CONS.c},
\st{T.CONS.d}.) }The constants are the exact decimals
\[
a=2.0582154,\qquad c=1.1593200,\qquad b_1=a+c=3.2175354,\qquad 1/b_1=0.31079689\ldots
\]
\begin{definition}[The phases]\label{def:phase}\annot{ (Step \st{DEF.YGEN}.)}
At coupling $K$ the model has (a) \emph{no magnetisation} if $\mu(e^{i\theta_0})=0$ for every Gibbs state $\mu$; (b) \emph{no
exponential decay} if $\langle\cos(\theta_0-\theta_x)\rangle^0$ is not bounded by $Ce^{-c|x|}$ for any $C,c>0$; (c) an
\emph{intermediate massless phase} if (a), (b) hold and
$\langle\cos(\theta_0-\theta_x)\rangle^0\ge\langle\cos(\theta_0-\theta_x)\rangle^{\mathrm{free}}\ge1/(8|x|_\infty)$ for all $x\ne0$
with $x_1+x_2$ even.
\end{definition}

\subsection{The theorem}
\annot{The statement is that of the root step \st{Q.THM} (with \st{Q.i}, \stp{Q.i}, \st{Q.ii}, \st{Q.iii}, \st{Q.ROW}).}

\begin{theorem}\label{thm:Q17}
Let $q\ge17$ and let $\Kst(q)$ be the $\Kst$ of any row of Table~\ref{tab:rows} for this $q$.
\begin{itemize}
\item[(i)] (No magnetisation.) For every $0<K\le\Kst(q)$: $m(K)=0$, and every Gibbs state $\mu$ at coupling $K$ satisfies
$\mu(\cos(\theta_0-\alpha))\le0$ for every real $\alpha$; hence $\mu(e^{i\theta_0})=0$.
\item[(i$'$)] (All harmonics.) For every such $K$, every Gibbs state $\mu$, every site $x$ and every integer
$l\notin q\Z$: $\mu(e^{il\theta_x})=0$. Equivalently, every single-site marginal of every Gibbs state is uniform on $\Z_q$.
Finite-volume form: $\langle\cos(l\theta_0)\rangle^0_{\Lambda_n}\le 1\big/\bigl(2\,|\sin(\pi l/q)|\,E_{\mu^R_n}|h(x_0)|\bigr)$ for
every $n\ge1$, with the height measure $\mu^R_n$ of the reference $R$ of the row\annot{ (step \st{C.HFV})}.
\item[(ii)] (Power-law lower bound; every $q\ge2$.) For every $K\ge b_1$ and every $x\ne0$ in $\Z^2$ with $x_1+x_2$ even,
\[
\langle\cos(\theta_0-\theta_x)\rangle^0\ \ge\ \langle\cos(\theta_0-\theta_x)\rangle^{\mathrm{free}}\ \ge\ \frac{1}{8|x|_\infty};
\]
in particular neither two-point function decays exponentially.
\item[(iii)] (Intermediate phase.) $\Kst(q)>b_1$, and for every $K\in[b_1,\Kst(q)]$ the model is in an intermediate massless phase in
the sense of Definition~\ref{def:phase}(c). With $K_{\mathrm{mag}}(q)=\inf\{K:m(K)>0\}$ and
$K_{\mathrm{exp}}(q)=\sup\{K:\langle\cos(\theta_0-\theta_x)\rangle^0\le Ce^{-c|x|}\text{ for some }C,c>0\text{ and all }x\in\Z^2\}$:
$K_{\mathrm{exp}}(q)\le b_1<\Kst(q)\le K_{\mathrm{mag}}(q)$.
\end{itemize}
\end{theorem}

\begin{table}[ht]
\centering\small
\caption{The certified couplings $\Kst(q)>b_1$. The temperature interval is $[1/\Kst,1/b_1]$; the decimals
are $1/\Kst$ rounded up and $1/b_1$ rounded down to 7 decimals\annot{ (step \st{F.WIN})}, so each printed interval lies inside the exact one.
These intervals are where part (iii) holds; they are not claimed to be the true phase boundaries. S17, P4 and Q18--Q21 are the names of these rows in Section~\ref{sec:cert}.}\label{tab:rows}
\begin{tabular}{lllll}
\toprule
$q$ & $\Kst(q)$ & $T\in[1/\Kst,1/b_1]$ & reference $R$ (class) & certified in\\
\midrule
17 & $647/200=3.235$ (row S17) & $[0.3091191,\,0.3107968]$ & Villain$\times$XY$\times$Poisson / Villain, harmonic $a_8$ & Lemma~\ref{cp:lem-F17}\\
17 & $3.2375$ (row P4, thin slacks) & $[0.3088804,\,0.3107968]$ & same class & Lemma~\ref{cp:lem-F17}\\
18 & $3.64$ (Q18) & $[0.2747253,\,0.3107968]$ & Villain$\times$XY$\times$Poisson / Villain$\times$XY, 7 harmonics & Lemma~\ref{cp:lem-F1821}\\
19 & $4.06$ (Q19) & $[0.2463055,\,0.3107968]$ & same class & Lemma~\ref{cp:lem-F1821}\\
20 & $4.52$ (Q20) & $[0.2212390,\,0.3107968]$ & same class & Lemma~\ref{cp:lem-F1821}\\
21 & $4.99$ (Q21) & $[0.2004009,\,0.3107968]$ & same class & Lemma~\ref{cp:lem-F1821}\\
22 & $3.35$ & $[0.2985075,\,0.3107968]$ & $e^{a\cos}e^{c\cos}$ (i.e.\ $u_{b_1}$) & Lemma~\ref{cp:lem-F22}(a)\\
23 & $3.609$ & $[0.2770851,\,0.3107968]$ & $u_{b_1}$ & Lemma~\ref{cp:lem-F22}(a)\\
24 & $3.875$ & $[0.2580646,\,0.3107968]$ & $u_{b_1}$ & Lemma~\ref{cp:lem-F22}(a)\\
25 & $4.163$ & $[0.2402114,\,0.3107968]$ & $u_{b_1}$ & Lemma~\ref{cp:lem-F22}(a)\\
$26\le q\le1101$ & $4.2$ & $[0.2380953,\,0.3107968]$ & $u_{b_1}$ & Lemma~\ref{cp:lem-F22}(b)\\
$q\ge1090$ & $4.2$ & $[0.2380953,\,0.3107968]$ & $u_{b_1}$ & Section~\ref{cp:sec-L310}\\
\bottomrule
\end{tabular}
\end{table}

What is \emph{not} claimed: (1) any upper bound on correlations; (2) any statement on magnetisation or on an intermediate phase for $q\le16$; (3) that $\Kst(q)$ or $b_1$ are
transition points, or anything about the location of the transitions; (4) the lower bound of part (ii) on the odd sublattice $x_1+x_2$ odd.
Part (ii) holds for every $q\ge2$; only its combination with (i) in (iii) needs $q\ge17$, through $\Kst(q)>b_1$.

\subsection{The nearest printed statements, in brief}\label{sec:printed-brief}
Section~\ref{sec:printed} gives the nearest printed results as we read them, with the places read. In brief: Fr\"ohlich and
Spencer~\cite{FS81} prove a massless intermediate phase of the $\Z_n$ model for $n$ large, with a power-law upper bound that
Theorem~\ref{thm:Q17} does not have, and with no value of $n$ or of the temperature; the argument of Ortiz, Cobanera and
Nussinov~\cite{OCN} for $p\ge5$ is conditional on properties of the two transitions; van Engelenburg and Lis~\cite{vEL} prove
the power-law lower bound for the rotator above a coupling that is not evaluated there and is $4.1165$ by our computation; and
for even $q$ Patrascioiu, Richard and Seiler~\cite{PRS90} give an explicit coupling above which there is long-range order.

To our knowledge Theorem~\ref{thm:Q17} is the first proof of an
intermediate massless phase of the two-dimensional cosine clock model for an explicit value of $q$ and an explicit coupling
interval. ``To our knowledge'' rests on the literature searches described in Appendix~\ref{sec:searches}.

Not claimed: that the method is new; that the phase is shown to be a Berezinskii--Kosterlitz--Thouless phase (no upper bound on
correlations is proved); and that the coupling $b_1$ for the rotator is the first explicit one (see Section~\ref{sec:printed}:
it improves an implicit $4.1165$). The qualitative statement, a massless intermediate phase for large $q$, is that of~\cite{FS81}.

\section{Overview of the proof}\label{sec:overview}

This section describes the whole proof without proving anything. A reader who stops at its end should be able to say what
was done and why; the later sections and the appendices supply the arguments.

\paragraph{How to read this paper.} The paper can be read at three depths. \emph{First}, the introduction and this section give
the result, the architecture of the proof (Figure~\ref{fig:proof}) and the reasons for its shape. \emph{Second},
Sections~\ref{sec:lower}--\ref{sec:assembly} give each argument with its idea, and state the delocalisation theorem and the
correlation inequalities that they use without proving them. \emph{Third}, the appendices prove these: Appendix~\ref{app:lower}
completes Section~\ref{sec:lower}, Appendix~\ref{app:D} proves the delocalisation theorem, Appendix~\ref{app:H} the
non-coexistence theorem that it needs, and Appendix~\ref{app:ginibre} the correlation inequalities and the lemmas on comparison
weights. Table~\ref{tab:notation} at the end of this section collects the notation that recurs.

\subsection{Two halves and one meeting point}

Theorem~\ref{thm:Q17} has two halves, proved by different means. The \emph{lower bound} (part (ii)) holds for every $K\ge b_1$
and every $q\ge2$: on the even sublattice the two-point functions with free and with $0$ boundary condition are at least $1/(8|x|_\infty)$, so they do not decay exponentially. The \emph{absence of magnetisation} (part (i)) holds for
$q\ge17$ and $0<K\le\Kst(q)$. The first is a statement that the model is not disordered, the second that it is not ordered; where both hold
the model is in the intermediate phase. The two arguments share tools, among them the delocalisation theorem, but their conclusions meet in one inequality, $\Kst(q)>b_1$,
which makes the interval $[b_1,\Kst(q)]$ non-empty. This is where the restriction $q\ge17$ enters. Figure~\ref{fig:axis}
shows the interval obtained beside the phase that is expected, and Figure~\ref{fig:proof} shows the whole proof.

\begin{figure}[ht]\centering
\includegraphics[width=0.92\textwidth]{fig_axis.pdf}
\caption{The coupling interval of Theorem~\ref{thm:Q17} (blue) for $q=17$ and for $q\ge26$, beside the massless phase that is
expected (grey). For $q=17$ the grey bar is the numerical estimate $1.11375(250)\le K\le10.13(12)$ of \cite{Bor12}; for
$q\ge26$ it is schematic: the lower end is near the transition of the plane rotator and the upper end is expected to grow like $q^2$. The
theorem bounds each end of the phase from one side and does not locate it.}\label{fig:axis}
\end{figure}

\begin{figure}[p]\centering
\includegraphics[width=0.98\textwidth]{fig_proof.pdf}
\caption{The proof of Theorem~\ref{thm:Q17}. Each box is a statement and each arrow means ``is used for''; the source of the
main tool of a link is in square brackets. Left column: Section~\ref{sec:lower} and Appendix~\ref{app:lower}. Right column:
Sections~\ref{sec:comparison} and~\ref{sec:cert} and Appendix~\ref{app:ginibre}. Top box: Appendices~\ref{app:D}
and~\ref{app:H}.}\label{fig:proof}
\end{figure}

\subsection{Why the proof goes through height functions}

The most direct ways to prove either half that we know of do not give explicit numbers, or do not apply.

For the lower bound, the classical proof of slow decay for the rotator is the multiscale analysis of Fr\"ohlich and
Spencer, whose constants are not explicit (Section~\ref{sec:printed}). The arguments of the last years replace it by one idea:
a planar model of angles with a positive-definite interaction has a dual description by integer \emph{heights} on the faces of
the graph, with potential $V(k)=-\log r(k)$ on a dual edge when $r(k)$ are the Fourier coefficients of the bond weight; and if
the heights are \emph{delocalised} (their fluctuations at a point grow without bound with the volume), the spin model has
slowly decaying correlations. Delocalisation, in turn, follows from a theorem of Lammers~\cite{Lam20}, which we prove again in the form that we need (Theorem~\ref{thm:D}), under a condition that
can be checked edge by edge: every potential is \emph{excited},
\[
V(\pm1)\le V(0)+\log2,\qquad\text{that is,}\qquad r(1)/r(0)\ge\tfrac12 .
\]
(a second hypothesis, the positive association of the absolute heights, holds for all the potentials that occur here).
This is the only source of explicit couplings that we know of, and it is the reason why the constant $b_1$ of the theorem, and the
choice of the comparison weights below, are governed by a ratio of two Fourier coefficients being at least $\tfrac12$. The constant $\log2$ is the one of Lammers' theorem; in his proof it allows
the edges across which the height does not change to be given a uniformly random state, independent of everything else, in a
percolation argument~\cite[Section~4.2]{Lam20}. His theorem requires a graph of degree at most three, and the dual of $\Z^2$ has degree
four; this is why a decorated graph appears.

For the absence of magnetisation, the argument that works for the rotator (a continuous symmetry cannot be broken in two
dimensions) is not available: the symmetry $\Z_q$ is discrete and \emph{is} broken at low temperature. Nor does a comparison
with the rotator help, because it goes the wrong way: restricting the angles to the $q$-th roots of unity makes the model more
ordered. What does work is duality, which exchanges order and disorder. The dual of the clock model at coupling $K$ is again a
$\Z_q$ model, and for large $q$ and $K$ its weight is close to that of a clock model at the coupling
\begin{equation}\label{ov:eq-dual}
\widetilde K\ \approx\ \frac{q^2}{4\pi^2K} .
\end{equation}
Heuristically, the magnetisation at $K$ is a disorder variable (a twist) of the dual model, and it should vanish when the dual model has the slow
decay of part (ii). So the same delocalisation that gives the lower bound for $K\ge b_1$ should give the absence of
magnetisation when $\widetilde K\ge b_1$, that is, for $K\lesssim q^2/(4\pi^2b_1)$. The two ranges overlap when
$b_1\lesssim q^2/(4\pi^2b_1)$, that is, for
\[
q\ \gtrsim\ 2\pi b_1\ \approx\ 20 .
\]
This is a heuristic, in which the dual weight is replaced by a Gaussian; it is not used in the proof. It explains the form of
the theorem: one delocalisation theorem, used twice, on the two sides of a duality, and a threshold in $q$ where the two uses
meet. The proof makes the heuristic exact by comparison inequalities in place of the approximation~\eqref{ov:eq-dual}, and
reaches $q=17$, where the heuristic suggests $20$, by using comparison weights other than that of the rotator and a clock weight with added higher harmonics.

\subsection{The decorated graph and the constant $b_1$}

Following van Engelenburg and Lis~\cite{vEL}, we pass from $\Z^2$ to a decorated graph whose dual, once parallel edges are merged, is a honeycomb, which has
degree three. Let $\Gp$ be $\Z^2$ with one new vertex in every unit square, joined to the upper-left and the
lower-right corner of the square (Figure~\ref{fig:gprime}). The edges of $\Z^2$ carry a coupling $c$ and the new edges a
coupling $a$. The comparison with $\Z^2$ is made square by square, in three moves, for the square with lower-left corner $z$. First, each of
the two edges $\{z,z+e_1\}$, $\{z,z+e_2\}$, of coupling $b_1=a+c$, is written as two parallel edges of couplings $c$ and $a$; this
changes nothing, because $e^{b_1\cos t}=e^{c\cos t}e^{a\cos t}$. Second, the two edges of coupling $a$ are detached from $z$ and
attached to a new vertex, which is tied to $z$ by an edge of very large coupling $J$; in the limit $J\to\infty$ the new vertex
has the angle of $z$ and nothing has changed. Third, $J$ is set to $0$: by Ginibre's inequality, correlations are non-decreasing
in every coupling, so this can only lower them. What remains is the square of $\Gp$: edges of coupling $c$, and a path of two
edges of coupling $a$ from $z+e_1$ through the new vertex to $z+e_2$. Hence the plane rotator on $\Z^2$ at $\beta=b_1$ dominates
the plane rotator on $\Gp$, for every observable of the angles on $\Z^2$ to which Ginibre's inequality applies (Lemma~\ref{lem:cmpGprime}). The faces of $\Gp$ are
triangles, two per square, and its dual, with the two parallel edges across each new path merged into one, is a honeycomb with potential $V_c(k)=-\log I_k(c)$ on the edges that cross an edge of
$\Z^2$ and $2V_a$, where $V_a(k)=-\log I_k(a)$, on the edges that cross a new path: such an edge stands for the two dual edges across the two edges of the path, which carry the same height
difference $k$ and contribute $I_k(a)^2$. The excitation condition for the two potentials reads
\[
\frac{I_1(c)}{I_0(c)}\ \ge\ \frac12,\qquad \Bigl(\frac{I_1(a)}{I_0(a)}\Bigr)^{2}\ \ge\ \frac12 ,
\]
which explains the square in the second inequality. The ratio $I_1(x)/I_0(x)$ increases with $x$, so each inequality is a threshold: the first
holds from $c=1.15931992\ldots$ on and the second from $a=2.05821539\ldots$ on. The constants $a=2.0582154$ and $c=1.1593200$ are these two
thresholds rounded up to seven decimals, and $b_1=a+c=3.2175354$. So $b_1$ is not the result of a numerical search: it is the sum of
the two thresholds, each rounded up. In \cite{vEL} the two couplings are equal, which gives the condition $(I_1(\beta/2)/I_0(\beta/2))^2\ge\tfrac12$,
that is $\beta\ge4.1165$; the uneven split is the device of~\cite{AHPS} (Section~\ref{sec:printed}).
\steps{DEF.GPRIME, DEF.YHC, G.OPS, P.21C, G.DUAL, G.HC, F.EX}

\begin{figure}[ht]\centering
\includegraphics[width=0.80\textwidth]{fig_gprime.pdf}
\caption{Left: the decorated graph $\Gp$; edges of $\Z^2$ have coupling $c$, the added edges (blue) coupling $a$. Right: its
dual with parallel edges merged, a honeycomb, with potential $2V_a$ on the edges that cross an added path (thick) and $V_c$ on the others.}\label{fig:gprime}
\end{figure}

\subsection{The lower bound (left column of Figure~\ref{fig:proof})}

The six links, with what each needs and what it costs:
\begin{enumerate}
\item \emph{From $\Z^2$ to $\Gp$.} Ginibre's inequality compares the rotator on $\Z^2$ at $b_1$ with the rotator on $\Gp$.
Cost: the coupling $b_1=a+c$ instead of the couplings $a$ and $c$ at which delocalisation is available. (Section~\ref{lb:ssec:cmp}.)
\item \emph{Delocalisation on the dual of $\Gp$.} The delocalisation theorem is needed with two different potentials on the
honeycomb and without an assumption of extremality of the measure; this is Theorem~\ref{thm:D}, proved in Appendix~\ref{app:D}
by writing out Lammers' argument for edge-dependent potentials. Its proof needs that a percolation and its complement on the dual graph cannot each have exactly one infinite cluster, which we prove in Appendix~\ref{app:H} for invariant, positively associated laws on the honeycomb and the kagome lattice, following
Duminil-Copin, Raoufi and Tassion. Cost: the excitation condition, hence the values of $a$ and $c$; the second hypothesis, positive association of the absolute heights, is proved for these potentials. (Sections~\ref{lb:ssec:hc}--\ref{lb:ssec:deloc}.)
\item \emph{From delocalisation to a divergent sum.} The chain of inequalities of \cite{vEL}, written with edge-dependent
couplings, shows that a sum of powers of the two-point function of the rotator on $\Z^2$ at $\beta=b_1$ across a line
diverges. This is the step that turns a statement about heights into a statement about spins: the height at a face has the law of the winding number around it of a family of random loops, the winding is at most the number of
pieces of loops that join the two halves of a line through the face, and the expected number of such pieces between two points is controlled by a
power of a two-point function; so heights that grow without bound force the sum to diverge. (Section~\ref{lb:ssec:chi}.)
\item \emph{No exponential decay.} By the inequality of Lieb and Rivasseau, a divergent sum excludes exponential decay, in the
quantitative form $\sum_{w\in\partial G}\langle\sigma_0\bar\sigma_w\rangle_{G}\ge1$ for every finite $G\ni0$. (Section~\ref{lb:ssec:P1}.)
\item \emph{A power law.} Reflection inequalities turn this into $\langle\sigma_0\bar\sigma_x\rangle\ge1/(8|x|_\infty)$, for
every $\beta\ge b_1$. Cost: the bound is obtained only for $x\ne0$ with $x_1+x_2$ even. (Section~\ref{lb:ssec:refl}.)
\item \emph{From the rotator to the clock model.} Ginibre's inequality transfers the bound to the clock model for every $q$:
restricting the angles to the $q$-th roots of unity can only increase these correlations. This link costs nothing, and it is
why part (ii) holds for every $q\ge2$. (Theorem~\ref{thm:lower}.)
\end{enumerate}
\steps{D.THM, H.THM, P.25, P.26, P.27, P.29, P.210, Q.ii}

\subsection{Absence of magnetisation (right column of Figure~\ref{fig:proof})}

Here the clock model itself must be shown to have no magnetisation up to $\Kst(q)$. The argument is a chain of comparisons that ends,
again, at a delocalised height function. Only the first link depends on $q$ and $K$ through a computation.
\begin{enumerate}
\item \emph{The clock model is a mixture of reference models.} One chooses a \emph{reference} weight $R$ on the circle, a
product of two pieces attached to the two kinds of edges of $\Gp$, and lets $U_R$ be the weight on $\Z_q$ whose Fourier transform is the restriction of $R$ to the $q$-th roots of unity. One asks that
the clock weight be the convolution on $\Z_q$ of $U_R$ with a non-negative function. We call this the \emph{convolution condition}
(C0$'$): finitely many inequalities $c_n\ge0$, $n\in\Z_q$, between explicit numbers. It plays, in the proof, the part of the heuristic
condition $\widetilde K\ge b_1$ above. Cost: it is verified, by computer, at one coupling $\Kst(q)$; the conclusion extends to smaller couplings by monotonicity. (Section~\ref{cp:sec-rows}; the
verification is Section~\ref{sec:cert}.)
\item \emph{Shifts lower correlations.} When the convolution condition holds, the clock model is a mixture of $\Z_q$ models with
weight $U_R$ and random shifts of the angles, and shifts can only lower correlations (this is the phase lemma, Lemma~\ref{lem:A}: in a model of Ginibre type, phases inserted
in the interaction cannot raise a correlation). So the magnetisation of the clock model is at most that of the $\Z_q$ model with weight $U_R$.
\item \emph{Duality.} Kramers--Wannier duality, applied to this $\Z_q$ model, expresses its magnetisation as a \emph{twist}:
the ratio of two partition functions of the dual $\Z_q$ model, whose weight is the Fourier transform of $U_R$, that is, $R$
restricted to the $q$-th roots of unity; in one of the two the interaction is shifted by one unit on the
dual edges that cross a path from the origin to the boundary. The twist of the $\Z_q$ model is then bounded by the same ratio for the model
with angles on the whole circle and weight $R$ (a $U(1)$ twist), again by an inequality of Ginibre type.
\item \emph{One height.} The three moves that led from $\Z^2$ to $\Gp$ in the lower bound, now with one piece of $R$ on each kind of
edge, can only raise the $U(1)$ twist. For the model with angles on the circle on $\Gp$, passing to heights as in the lower bound, the $U(1)$ twist is the characteristic function $\E\cos(2\pi h(x_0)/q)$ of the height at
one vertex $x_0$ of the honeycomb, with potentials given by the Fourier coefficients of the pieces of $R$.
\item \emph{Spread-out laws have small characteristic functions.} The law of $h(x_0)$ is symmetric and log-concave, which gives
\[
m_n\ \le\ \frac{1}{2\sin(\pi/q)\ \E|h(x_0)|}
\]
for the magnetisation $m_n$ in the box $\Lambda_n$. The reason is elementary: a symmetric log-concave law on $\Z$ is unimodal, so
by summation by parts its characteristic function at the angle $2\pi/q$ is at most its largest point mass divided by
$\sin(\pi/q)$, and its largest point mass is at most $1/(2\,\E|h(x_0)|)$. This is the link that turns delocalisation into a
bound on the magnetisation.
\item \emph{Delocalisation.} $\E|h(x_0)|\to\infty$ as the box grows (Proposition~\ref{prop:delocRef}, from Theorem~\ref{thm:D}), provided the potentials given by the pieces are excited:
this is the \emph{excitation condition} (EX$'$) on the reference. A lemma on phase-shifted measures of Ginibre type then
passes from the state with boundary condition $0$ to every Gibbs state, and the same chain with flux $l$ handles every
non-trivial harmonic $l\notin q\Z$. (Links 2 to 6: Section~\ref{cp:sec-chain}; Gibbs states and harmonics:
Sections~\ref{cp:sec-38}, \ref{cp:sec-harm}.)
\end{enumerate}
\steps{Q.ROW, C.OPP, C.P35, T.38a, C.H, Q.i}

\subsection{A worked case: $q=22$}

For $q=22$ the reference is the simplest one that we use, the product of the two edge weights of the rotator on $\Gp$:
$R(\phi)=e^{a\cos\phi}e^{c\cos\phi}$ with the constants $a$, $c$ above, so that the restriction of $R$ to the $22$nd roots of
unity is the clock weight at coupling $b_1$. The excitation condition for this reference is the pair of inequalities for $a$
and $c$ displayed above; it holds with very little room, since $a$ and $c$ were chosen nearly as small as it allows. The
convolution condition at $K=3.35$ is the statement that $22$ explicit numbers $c_n$ are non-negative; they are positive, and the
smallest is more than $4\times10^{-4}$ times the largest (Lemma~\ref{cp:lem-F22}). So $\Kst(22)=3.35$: for $q=22$ the model
has no magnetisation for $0<K\le3.35$ and the power-law lower bound for $K\ge3.2175354$, and the interval between is not
empty. For comparison, the heuristic value $q^2/(4\pi^2b_1)$ is $3.81$ for $q=22$; with this reference the certified value is
smaller (the dual weight is not Gaussian). The same reference serves every $q\ge22$. For $q=21$ it does not: at $K=b_1$
the smallest $c_n$ is negative (a floating-point evaluation, not certified and not used). The rows for $17\le q\le21$
use richer references, and a clock weight modified by higher harmonics, which Ginibre's inequality allows; with them the
certificate reaches further than the heuristic suggests, for instance $\Kst(21)=4.99$. The values $\Kst(q)$ of Table~\ref{tab:rows} are
couplings at which a certificate was found, not the largest couplings at which the method works; in particular they are not
monotone in $q$.

\subsection{The certificates, and what is taken from the literature}

What remains is finite: for each $q$, exhibit a reference $R$ and a coupling $\Kst(q)>b_1$ for which the convolution condition
and the excitation condition hold (Section~\ref{sec:cert}). For $q\ge22$ the reference is that of the worked case; for
$17\le q\le21$ the pieces contain Villain and Poisson factors. The inequalities are verified in interval or ball arithmetic for
$17\le q\le1101$, and for $q\ge1090$ an analytic bound takes over. For $q=16$, in the classes of references that we searched
numerically, the largest admissible coupling found is about $2.85<b_1$; this is an observation about a search, not a theorem.
\steps{F.17, F.1821, F.2225, F.SWEEP, F.L310, F.L310C, F.F4}

The correlation inequalities of Ginibre are proved again here in the form used, and the arguments of Lammers, of van
Engelenburg and Lis and of Duminil-Copin, Raoufi and Tassion are written out again where they are
used outside the setting in which they are printed (edge-dependent potentials or couplings, another lattice, no extremality).
The results that are used as printed are few; Section~\ref{sec:literature} lists them.

\begin{table}[ht]\centering\small
\begin{tabular}{p{0.22\textwidth}p{0.70\textwidth}}
\toprule
Symbol & Meaning\\ \midrule
$K$, $\beta$ & coupling (inverse temperature) of the clock model, of the plane rotator\\
$a$, $c$, $b_1=a+c$ & couplings on the added edges and on the edges of $\Z^2$ in $\Gp$; $b_1=3.2175354$ is the lower end of the interval\\
$\Kst(q)$ & upper end of the interval: the coupling of a row of Table~\ref{tab:rows}\\
$\Gp$ & the decorated graph ($\Z^2$ with one vertex added in every square); its dual, with parallel edges merged, is a honeycomb\\
$I_k$ & modified Bessel function; $I_k(x)$ are the Fourier coefficients of $e^{x\cos\phi}$\\
$V$, $h$ & potential of a height function on a dual edge ($V=-\log$ of the Fourier coefficients of the bond weight); a height\\
excited & $V(\pm1)\le V(0)+\log2$, a hypothesis of the delocalisation theorem\\
$R=P_AP_C$ & a reference weight on the circle, the product of two pieces\\
(EX$'$), (C0$'$) & the excitation condition on $R$; the convolution condition relating the clock weight to $R$\\
$c_n$ & the numbers whose non-negativity is the convolution condition\\
$m_n$, $m(K)$ & magnetisation at the origin in the box $\Lambda_n$ with boundary condition $0$; the magnetisation of the clock model at coupling $K$\\
\bottomrule
\end{tabular}
\caption{Notation that recurs.}\label{tab:notation}
\end{table}

\section{The power-law lower bound}\label{sec:lower}

This section proves part (ii) of Theorem~\ref{thm:Q17}: for every $q\ge2$, every $K\ge b_1$ and every $x\ne0$ with $x_1+x_2$ even,
the two-point functions of the clock model are bounded below by $1/(8|x|_\infty)$. Nothing in this section depends on $q$ until the
last step: the bound is first proved for the XY model at coupling $b_1$ and transferred to the clock model by Ginibre's
inequalities. %
The route is that of van Engelenburg and Lis~\cite{vEL}, with one change: on each unit square two edges of $\Z^2$ are
split into couplings $c$ and $a$ rather than into two equal halves, and the decorated graph so obtained has a dual height function
whose potentials are excited for $a+c=b_1=3.2175354$.

The order of the argument is as follows. The XY model on $\Z^2$ at $b_1$ dominates the XY model on a decorated planar graph $\Gp$
(Section~\ref{lb:ssec:cmp}). The dual height function of the XY model on $\Gp$ lives on the honeycomb lattice, with excited
potentials (Section~\ref{lb:ssec:hc}); the delocalisation theorem for such height functions, Theorem~\ref{thm:D}, needs one more
hypothesis, the positive association (AF) of absolute heights, which we prove (Section~\ref{lb:ssec:AF}). Delocalisation gives an
infinite susceptibility on $\Z^2$ at $b_1$, in the sense that a sum of powers of two-point functions across the horizontal axis
diverges (Lemma~\ref{lem:chi}, Section~\ref{lb:ssec:chi}); the Lieb--Rivasseau inequality turns it into the statement
that the boundary sums of two-point functions from the origin in every finite volume containing the origin (with the induced edges)
are at least $1$ (Section~\ref{lb:ssec:P1}); reflection
inequalities then give the pointwise bound (Section~\ref{lb:ssec:refl}). The long proofs are in Appendix~\ref{app:lower}.

\subsection{The XY model on a graph and its dual height function}\label{lb:ssec:xy}

This subsection sets up the two descriptions that the whole left column of Figure~\ref{fig:proof} moves between: the XY model on a
graph, whose correlations are compared by Ginibre's inequalities, and, on a planar graph, its dual integer height function with the
Bessel potentials $V_J$. It delivers the dual height representation (Proposition~\ref{prop:dual}) and the properties of $V_J$
(Lemma~\ref{lb:lem:22}) to the subsections that follow.

For a finite graph $G=(V,E)$, multiple edges allowed, with couplings $J_e\ge0$, the \emph{XY measure} is the probability measure on
$[-\pi,\pi)^V$ proportional to
\[
\prod_{e=vv'\in E}e^{J_e\cos(\theta_v-\theta_{v'})}\prod_{v\in V}\frac{d\theta_v}{2\pi},
\]
and we write $\langle\sigma_a\bar\sigma_b\rangle_G:=\langle\cos(\theta_a-\theta_b)\rangle_G$, and more generally
$\langle\sigma_a^k\bar\sigma_b^k\rangle_G:=\langle\cos(k(\theta_a-\theta_b))\rangle_G$ for $k=1,2$. XY$(\beta)$ means $J_e=\beta$ on
every edge. The Ginibre cone $C_+$ is the set of finite linear combinations with non-negative coefficients of functions $\cos(M\cdot\theta)$ with $M$ an
integer vector. The XY model with non-negative couplings is of Ginibre type, and by Proposition~\ref{prop:ginibre} (part (g)) every
$f\in C_+$ has $\langle f\rangle_G\ge0$, $\langle f\rangle_G$ is non-decreasing in every coupling, and $\langle f\rangle_G\le\langle
f\rangle_{G'}$ for $G\subset G'$. \steps{DEF.XY, DEF.GIN, T.CONS.g}

\begin{lemma}[Infinite-volume XY expectations]\label{lb:lem:inf}
Let $\Gamma$ be a locally finite graph with couplings $J_e\ge0$ and $a,b$ vertices of $\Gamma$. Then
$\langle\sigma_a\bar\sigma_b\rangle_\Gamma:=\lim_{G\uparrow\Gamma}\langle\sigma_a\bar\sigma_b\rangle_G$, the limit over the finite
subgraphs $G$ containing $a$ and $b$, directed by inclusion, exists and equals $\sup_G\langle\sigma_a\bar\sigma_b\rangle_G$; it is
also the limit along every increasing sequence of finite subgraphs exhausting $\Gamma$, whenever such a sequence exists.
If $\Gamma$ is $\Z^2$ or $\Gp$ (Definition~\ref{def:Gprime}), the same holds for
$\langle f\rangle_\Gamma$ for every $f\in C_+$ depending on finitely many angles, and if $A$ is a group of automorphisms of $\Gamma$
preserving the couplings, then $\langle f\circ\tau\rangle_\Gamma=\langle f\rangle_\Gamma$ for $\tau\in A$. For $\Z^2$ with a
homogeneous coupling, $A$ contains the translations, the rotations by $\pi/2$ and the reflections in the axes and the diagonals.
\steps{G.XYLIM, P.INF}
\end{lemma}
\begin{proof}
On the finite subgraphs containing the vertices on which $f$ depends, $G\mapsto\langle f\rangle_G$ is non-decreasing by monotonicity
in the graph and bounded by the sum of the coefficients of $f$; so it converges, along the subgraphs directed by inclusion, to its
supremum $s$. Along an increasing exhausting sequence the values increase to a limit at most $s$, and every finite subgraph lies in a
member of the sequence, so this limit is at least every value, hence equal to $s$. An automorphism $\tau$ maps the finite subgraphs
bijectively onto the finite subgraphs and relabels the angles, $\langle f\circ\tau\rangle_G=\langle f\rangle_{\tau(G)}$; so the two
suprema agree.
\steps{G.XYLIM, P.INF}
\end{proof}

The \emph{modified Bessel functions} are $I_m(x)=\sum_{i\ge0}(x/2)^{2i+|m|}/(i!\,(i+|m|)!)$, $m\in\Z$, $x\ge0$; they are the Fourier
coefficients of $e^{x\cos\phi}=\sum_mI_m(x)e^{im\phi}$. We write $\rho(x):=I_1(x)/I_0(x)$ and, for $J>0$,
\[
V_J(k):=-\log I_k(J),\qquad k\in\Z .
\]
\steps{DEF.BES, P.BES}

The key to the method is that on a planar graph the XY partition function is also the partition function of an integer-valued
height function on the faces.

\begin{proposition}[Dual height representation]\label{prop:dual}
Let $G=(V,E)$ be a finite connected plane graph (multiple edges allowed) with couplings $J_e>0$, faces $U$ and outer face $u_\infty$.
Then
\[
Z_G:=\int\prod_{e}e^{J_e\cos(\theta_v-\theta_{v'})}\prod_v\frac{d\theta_v}{2\pi}=\sum_{h}\prod_{e}I_{h(u_e)-h(u'_e)}(J_e),
\]
the sum over $h:U\to\Z$ with $h(u_\infty)=0$, where $u_e,u'_e$ are the faces on the two sides of $e$. Hence the \emph{dual height
function} $h$ has law $P_G(h)\propto\prod_e\exp\bigl(-V_{J_e}(h(u_e)-h(u'_e))\bigr)$.
\steps{G.HT}
\end{proposition}
\begin{proof}
Expand every edge factor in its Fourier series $\sum_{N_e}I_{N_e}(J_e)e^{iN_e(\theta_v-\theta_{v'})}$ (absolutely and uniformly
convergent) and integrate the angles: what survives is the sum over integer flows $N$ without sources of $\prod_eI_{N_e}(J_e)$. A height
function $h$ defines a flow by $N_e:=h(\text{left face of }e)-h(\text{right face of }e)$; the edges at a vertex alternate with the faces
around it, so the net flow out of each vertex telescopes to zero. Conversely a sourceless flow defines $h$ by summing $N$ along a dual
path from $u_\infty$; this is well defined because the cycle space of the dual of a connected plane graph is generated by the dual
cycles around the vertices of $G$, around which the sum is the net flow out of the vertex, zero. The two maps are inverse, and
$I_k=I_{-k}$ makes the orientation irrelevant.
\steps{G.HT, P.BES, P.STD}
\end{proof}
The same computation with general bond weights $R_e(\phi)=\sum_kr_e(k)e^{ik\phi}$, $r_e(k)=r_e(-k)>0$ summable, gives the dual
height law $\propto\prod_er_e(h(u_e)-h(u'_e))$; that general form (Lemma~\ref{cp:lem-N4}) is the one cited below when other weights occur.

A \emph{potential} is a function $V:\Z\to\R$ that is convex, symmetric and has $\sum_ke^{-V(k)}<\infty$; it is \emph{excited} if
$V(\pm1)\le V(0)+\log2$, and \emph{super-Gaussian} if $k\mapsto V(k+1)-2V(k)+V(k-1)$ is non-increasing on $k\ge0$. For a graph $G=(V,E)$
whose edges $e=xy$ are oriented once and carry functions $V_e:\Z\to\R$, a finite $\Lambda\subset V$ and $\psi\in\Z^V$, the height
measure $\gamma_\Lambda(\cdot,\psi)$ is the probability measure on $\Z^V$ with $\phi=\psi$ off $\Lambda$ and weight
\begin{equation}\label{lb:eq:hm}
\gamma_\Lambda(\phi,\psi)\ \propto\ \exp\Bigl(-\sum_{e=xy\in E(\Lambda)}V_e(\phi(y)-\phi(x))\Bigr),
\end{equation}
where $E(\Lambda)$ is the set of edges with at least one endpoint in $\Lambda$ (whenever $E(\Lambda)$ is finite and the normalisation
is finite and positive). We write $\mu_\Lambda:=\gamma_\Lambda(\cdot,0)$ and $\xi:=|\phi|$. \steps{DEF.POT, DEF.HM}

The potentials of the XY dual are of this kind.

\begin{lemma}[Bessel potentials]\label{lb:lem:22}
Let $J>0$ and $V=V_J$. Then (i) $V$ is finite and symmetric; (ii) $V$ is convex on $\Z$; (iii) $V$ is strictly increasing on $\Z_{\ge0}$;
(iv) $\sum_ke^{-V(k)}=e^J$ and $\sum_ke^{-2V(k)}=I_0(2J)$; (v) $2V$ has properties (i)--(iii), and $\sum_ke^{-2V(k)}=I_0(2J)<\infty$;
so $V$ and $2V$ are potentials. If moreover $J\le1$, then $V_J$ is
super-Gaussian.
\steps{G.22, G.SG}
\end{lemma}
The proof (Appendix~\ref{lb:app:bessel}) uses the Tur\'an-type inequality $I_k(J)^2\ge I_{k-1}(J)I_{k+1}(J)$ ($k\ge0$), printed as
eq.~(5) of~\cite{vEL}; the last claim is the content of the proof of Lemma~5 of~\cite{vEL}, which we reproduce (it uses the recurrence $I_{k-1}=(2k/J)I_k+I_{k+1}$). \steps{G.22, G.SG, P.VELT, P.BES}

\subsection{The decorated graph and the comparison}\label{lb:ssec:cmp}

This subsection is the first link of the lower bound in the overview (the first box of the left column of Figure~\ref{fig:proof}): it
defines the decorated graph $\Gp$ and shows that the XY model on $\Z^2$ at $b_1$ has correlations at least those of the XY model on
$\Gp$. The comparison is used in Lemma~\ref{lem:chi}, where a divergence found on $\Gp$ is carried back to $\Z^2$.

\begin{definition}[The decorated graph $\Gp$]\label{def:Gprime}
Let $a:=2.0582154$, $c:=1.1593200$ and $b_1:=a+c=3.2175354$ (exact decimals). For a unit square $Q$ of $\Z^2$ with lower-left corner
$z$ write $ll=z$, $lr=z+e_1$, $ul=z+e_2$, $ur=z+e_1+e_2$, $e_B(Q)=\{ll,lr\}$ (bottom edge), $e_L(Q)=\{ll,ul\}$ (left edge). The graph
$\Gp$ has vertex set $\Z^2$ together with one new vertex $v_Q$ per unit square $Q$, placed at the centre of $Q$; its edges are every
nearest-neighbour edge of $\Z^2$, with coupling $c$, and for every $Q$ the two edges $ul\,v_Q$ and $v_Q\,lr$ (the \emph{diagonal
path} of $Q$), with coupling $a$ each. It is drawn with straight edges. Its faces are the triangles $F_{\mathrm{lo}}(Q)$, bounded by
$ll\,lr$, $lr\,v_Q$, $v_Q\,ul$, $ul\,ll$, and $F_{\mathrm{up}}(Q)$, bounded by $ul\,v_Q$, $v_Q\,lr$, $lr\,ur$, $ur\,ul$. Face $0$ is
$F_{\mathrm{lo}}([0,1]^2)$. (See Figure~\ref{fig:gprime}, and the right panel of Figure~\ref{fig:cp-chain} for the labels in one square.)
\steps{DEF.CONST, DEF.GPRIME, DEF.YHC}
\end{definition}

Every edge of $\Z^2$ is the bottom edge of exactly one square or the left edge of exactly one square. The coupling $b_1$ of the XY
model on $\Z^2$ will be shared on these two edges of each square between a copy of coupling $c$, which stays in place, and a copy of
coupling $a$, which is moved onto the diagonal path. The following lemma is the comparison that makes this legitimate.

\begin{lemma}[XY on $\Z^2$ at $b_1$ dominates XY on $\Gp$]\label{lem:cmpGprime}
For every $f\in C_+$ that depends only on angles of vertices of $\Z^2$,
\[
\langle f\rangle_{\Z^2,b_1}\ \ge\ \langle f\rangle_{\Gp},
\]
where $\Gp$ carries the couplings $c$ on the edges of $\Z^2$ and $a$ on the edges of the diagonal paths. In particular
$\langle\sigma_x\bar\sigma_y\rangle_{\Z^2,b_1}\ge\langle\sigma_x\bar\sigma_y\rangle_{\Gp}$ and
$\langle\sigma_x^2\bar\sigma_y^2\rangle_{\Z^2,b_1}\ge\langle\sigma_x^2\bar\sigma_y^2\rangle_{\Gp}$ for all $x,y\in\Z^2$.
\steps{P.21C, G.21}
\end{lemma}

The proof treats one square at a time. A new vertex tied to a corner by a bond of infinite coupling is the same as that corner, so
moving the coupling $a$ of two edges onto a path through the new vertex leaves $\langle f\rangle$ unchanged in the limit; lowering the
coupling of the tying bond to $0$ then can only lower $\langle f\rangle$, by Ginibre's inequalities.

\begin{proof}
Let $H_N\subset\Gp$ consist of the $\Z^2$-edges of $\Lambda_N$ (coupling $c$) and the diagonal paths of the squares inside
$[-N,N]^2$. Every finite subgraph of $\Gp$ lies in some $H_N$, so $\langle f\rangle_{\Gp}=\lim_N\langle f\rangle_{H_N}$
(Lemma~\ref{lb:lem:inf}), and it suffices to show $\langle f\rangle_{H_N}\le\langle f\rangle_{\Lambda_N,b_1}$, since the right side is
at most $\langle f\rangle_{\Z^2,b_1}$ by monotonicity in the graph.

Start from XY on $\Lambda_N$ at coupling $b_1$ and treat the squares $Q$ inside $[-N,N]^2$ one at a time, with $z$ the lower-left corner
of $Q$. \emph{Operation 1}: replace the coupling $b_1$ on $e_B(Q)$ and $e_L(Q)$ by two parallel edges of couplings $c$ and $a$. This is
exact, because $e^{b_1\cos t}=e^{c\cos t}e^{a\cos t}$. \emph{Operation 2}: add the vertex $v_Q$ and an edge $\{z,v_Q\}$ of coupling $J$,
and move the two $a$-copies so that they join $v_Q$ to $z+e_1$ and to $z+e_2$. As $J\to\infty$ the normalised kernel
$e^{J\cos(\theta_z-\theta_{v_Q})}/\int e^{J\cos\psi}d\psi$ concentrates at $\theta_{v_Q}=\theta_z$, and the expectation of $f$
converges to its value before operation~2 (Lemma~\ref{lb:lem:vmk} in the appendix). \emph{Operation 3}: set $J=0$, i.e.\ delete the
edge $\{z,v_Q\}$. Since $\langle f\rangle$ is non-decreasing in $J$ (Ginibre), its value at $J=0$ is at most its limit as
$J\to\infty$, which is the value before operation~2. Operations~1--3 on one square therefore do not increase $\langle f\rangle$; the
edges $e_B(Q),e_L(Q)$ are distinct for distinct $Q$. After all squares, the edges of the top row and the right column of $\Lambda_N$,
which are not bottom or left edges of a square inside the box, still carry $b_1$; lowering them to $c$ does not increase $\langle
f\rangle$. The result is $H_N$.
\steps{P.21C, G.OPS, G.21, P.VMK, T.CONS.g, P.INF, G.XYLIM, T.WEAK}
\end{proof}
The two-point form of Lemma~\ref{lem:cmpGprime} is the special case $f=\cos(\theta_x-\theta_y)$, and the $k=2$ form the case
$f=\cos(2(\theta_x-\theta_y))$.

\subsection{The honeycomb height function and its potentials}\label{lb:ssec:hc}

This subsection begins the second link of the lower bound: the dual of $\Gp$, with the faces of $\Gp$ as vertices and parallel edges merged, is a honeycomb,
and the dual height function of the XY model on $\Gp$ has the potential $V_c$ on one kind of edge and $2V_a$ on the other. It ends
with the certified excitation condition for these two potentials, the hypothesis (EX) of the delocalisation theorem, which is recalled in the next subsection and
applied in the one after it.

Let $\mathrm{hc}$ be the graph with vertices $\mathrm{lo}(Q)$, $\mathrm{up}(Q)$, $Q\in\Z^2$, drawn at $Q+(\frac13,\frac13)$ and
$Q+(\frac23,\frac23)$, and edges $\mathrm{lo}(Q)\,\mathrm{up}(Q)$ (\emph{diagonal edges}) and $\mathrm{lo}(Q)\,\mathrm{up}(Q-e_2)$,
$\mathrm{lo}(Q)\,\mathrm{up}(Q-e_1)$ (\emph{square edges}). $\Z^2$ acts on it by translations $\tau_z$, and $0:=\mathrm{lo}(0)$.
\steps{DEF.HC}

\begin{proposition}[The collapsed dual of $\Gp$ is the honeycomb]\label{lb:prop:hc}
(i) $\Gp$ is a locally finite, $\Z^2$-periodic, planar straight-line drawing whose faces are exactly the triangles
$F_{\mathrm{lo}}(Q),F_{\mathrm{up}}(Q)$; every edge borders exactly two distinct faces. (ii) $F_{\mathrm{lo}}(Q)$ borders
$F_{\mathrm{up}}(Q-e_2)$ across $e_B(Q)$, $F_{\mathrm{up}}(Q-e_1)$ across $e_L(Q)$, and $F_{\mathrm{up}}(Q)$ across each of the two
edges of the diagonal path; $F_{\mathrm{up}}(Q)$ borders $F_{\mathrm{lo}}(Q+e_2)$ across the top edge of $Q$ and $F_{\mathrm{lo}}(Q+e_1)$
across the right edge. (iii) The collapsed dual $\Gp{}^\dagger_c$ (one vertex per face, one edge per pair of bordering faces) is
connected, bipartite, $3$-regular and planar; under $F_{\mathrm{lo}}(Q)\mapsto\mathrm{lo}(Q)$, $F_{\mathrm{up}}(Q)\mapsto\mathrm{up}(Q)$
it is $\mathrm{hc}$; every translation $\tau_z$, $z\ne0$, moves every vertex, and the group of translations has two vertex orbits and
three edge orbits. (iv) Let $H$ be a finite connected subgraph of $\Gp$ whose bounded faces are faces of $\Gp$, forming a set $F$, and
every edge of which lies on the boundary of a face in $F$ (for instance the pieces $B_n$ of Lemma~\ref{lb:lem:Bn}). In the dual height
representation of $H$ (Proposition~\ref{prop:dual}) the faces of $\Gp$ not in $F$ lie in the outer face and get height $0$; if a face
of a square $Q$ is in $F$, the two edges of its diagonal path lie in $H$, carry the same height increment $k$ and contribute
$I_k(a)^2=e^{-2V_a(k)}$, while an edge of $\Z^2$ contributes $e^{-V_c(k)}$. So the dual height function of $H$ is a height function on
the finite set $F$ of vertices of $\mathrm{hc}$, with boundary value $0$ on the other vertices, and the potentials
\begin{equation}\label{lb:eq:pot}
V_c\ \text{on square edges},\qquad 2V_a\ \text{on diagonal edges}.
\end{equation}
\steps{G.HC, G.DUAL}
\end{proposition}
The proof is a direct inspection of the drawing (Appendix~\ref{lb:app:geom}); it includes the planarity of the straight-line drawing
of $\mathrm{hc}$.
Note that the weight of a diagonal path is $I_k(a)^2$, not $I_k(2a)$: the
current through the degree-two vertex $v_Q$ is conserved, so both edges see the same increment. \steps{G.DUAL, G.HC, C.HD, DEF.YHC}

The two potentials \eqref{lb:eq:pot} are potentials in the sense above (Lemma~\ref{lb:lem:22}), and the choice of $a$ and $c$ is
dictated by excitation:
\begin{gather*}
V_c(\pm1)-V_c(0)=\log\frac{I_0(c)}{I_1(c)}\le\log2\iff\rho(c)\ge\tfrac12,\\
2V_a(\pm1)-2V_a(0)=2\log\frac{I_0(a)}{I_1(a)}\le\log2\iff\rho(a)^2\ge\tfrac12 .
\end{gather*}

\begin{lemma}[Excitation]\label{lb:lem:ex}
For the exact decimals $a=2.0582154$, $c=1.1593200$,
\begin{gather*}
9.05272446494\cdot10^{-10}\ <\ \rho(a)^2-\tfrac12\ <\ 9.05272446495\cdot10^{-10},\\
2.52579338414\cdot10^{-8}\ <\ \rho(c)-\tfrac12\ <\ 2.52579338415\cdot10^{-8},
\end{gather*}
both bounds certified in interval (ball) arithmetic (the enclosures have radius below $10^{-22}$ and lie strictly inside these
intervals); and $a+c=b_1$. In particular both quantities are positive. Hence $V_c$ and $2V_a$ are excited potentials.
\steps{C.EX, F.EX, G.EXV, G.22}
\end{lemma}

The margins are small, of order $10^{-9}$ and $10^{-8}$; no statement is made here for couplings below $b_1$.

\subsection{Delocalisation on the honeycomb, and positive association of absolute heights (AF)}\label{lb:ssec:AF}

This subsection states the delocalisation theorem (the box at the top of Figure~\ref{fig:proof}) and supplies, for the potentials of the XY
dual, its second hypothesis (AF). It also states facts on height measures with convex potentials that both halves of the proof use.

\emph{Setting (D)} is the honeycomb $\mathrm{hc}$ with its $\Z^2$-action and a $\Z^2$-invariant family of potentials $(V_e)$ (at most
three distinct ones, one per edge orbit). In this setting we consider three hypotheses: (EX) every $V_e$ is excited; (AF) for every
finite $\Lambda\subset V(\mathrm{hc})$ the law of $\xi=|\phi|$ under $\mu_\Lambda$ is positively associated for bounded increasing
functions; (H) $\sup_{\Lambda\text{ finite}}E_{\mu_\Lambda}|\phi_x|<\infty$ for every vertex $x$. Here functions on $\Z^S$ or
$\Z_{\ge0}^S$ are increasing for the coordinatewise order. \steps{DEF.SETD, DEF.ORDER}

The delocalisation theorem, proved in the appendix devoted to it, states:

\medskip\noindent\textbf{Theorem~\ref{thm:D}} (statement recalled). \emph{In Setting (D), if (EX) and (AF) hold, then (H) fails: there is
a vertex $x$ with $\sup_{\Lambda\text{ finite}}E_{\mu_\Lambda}|\phi_x|=\infty$.} \steps{D.THM}

\medskip
For the potentials \eqref{lb:eq:pot}, (EX) is Lemma~\ref{lb:lem:ex}. The hypothesis (AF) is not automatic for heights; we derive it
from the lattice condition of Lammers and Ott~\cite[Thm.~2.8]{LO21} for the absolute value of a height function with symmetric
super-Gaussian potentials. Our potentials have $J=c$ and $J=a$, which are larger than $1$, so Lemma~\ref{lb:lem:22} does not make them
super-Gaussian; the remedy, which is that of the proof of Proposition~4 of~\cite{vEL}, is to subdivide edges, which lowers the parameter of each sub-edge below $1$ without changing the marginal.

\begin{proposition}[(AF) for the potentials \eqref{lb:eq:pot}]\label{prop:AF}
For every finite $\Lambda\subset V(\mathrm{hc})$, and the honeycomb height measure $\mu_\Lambda$ with potentials \eqref{lb:eq:pot} and
zero boundary values, the law of $\xi=|\phi|$ on $\Z_{\ge0}^\Lambda$ is positively associated:
$E[F(\xi)G(\xi)]\ge E[F(\xi)]E[G(\xi)]$ for increasing $F,G:\Z_{\ge0}^\Lambda\to[0,\infty)$ with finite expectations, and for bounded
increasing $F,G$.
\steps{G.AF}
\end{proposition}
\emph{Idea of the proof} (Appendix~\ref{lb:app:AF}). Let $G_s$ be $\mathrm{hc}$ with every square edge replaced by a path of two edges
with potential $V_{c/2}$, and every diagonal edge by two internally disjoint paths of three edges each with potential $V_{a/3}$. The
convolution identity $\sum_mI_{k-m}(\beta)I_{m-l}(\beta')=I_{k-l}(\beta+\beta')$~\cite[Lemma~6]{vEL} shows that summing out the
subdivision vertices returns $I_k(c)$ on square edges and $I_k(a)^2$ on diagonal edges, so $\mu_\Lambda$ is a marginal of a height
measure on $G_s$. Since $c/2=0.5796600\le1$ and $a/3=0.6860718\le1$ (exact decimals), the sub-edge potentials are super-Gaussian
(Lemma~\ref{lb:lem:22}), Theorem~2.8 of~\cite{LO21} gives the lattice condition for $|\phi|$ on $G_s$, and the FKG inequality on finite
distributive lattices~\cite[Prop.~1]{FKG71}, applied to the law conditioned on finite boxes and followed by a limit
(Lemma~\ref{lb:lem:fkgz}), turns the lattice condition into positive association. \steps{G.AF, G.AF.1, G.AF.2, G.AF.3,
P.LO28, P.VEL6, G.FKGZ, P.FKG71, G.LAT}

\begin{remark}\label{lb:rem:R}
The printed proof of~\cite[Thm.~2.8]{LO21} reduces the lattice condition for the law of $|\phi|$ to inequalities between
configurations that differ at two sites, and for this reduction it cites a theorem of~\cite{Gri06} that is printed for strictly
positive measures on $\{0,1\}^E$ with $E$ finite. The law of $|\phi|$ is strictly positive on $\Z_{\ge0}^\Lambda$ (all potentials are
finite), and for strictly positive functions on products of integer intervals the same reduction holds by Lemma~\ref{lb:lem:R} in
the appendix; it also contains the passage from unit steps to arbitrary steps in two coordinates. With it, the argument
of~\cite[Sect.~6]{LO21} applies to integer heights as it is written.
\steps{P.LO28, G.23a}
\end{remark}

Two further facts on height measures with convex potentials, on general graphs, are used in the proof of Theorem~\ref{thm:D} and in
the comparison chain of the other half of the proof (Theorem~\ref{thm:chain}). The first says that the single-site marginal is
log-concave; it holds for every convex edge potential, symmetric or not. It is Lemma~8.2.4 of Sheffield~\cite{She05}, stated there for
finite subsets of any connected graph and convex nearest-neighbour potentials and proved by a swap of clusters between two replicas
(see also~\cite[Proposition~7.1]{CPST}); we include a proof, which uses the same two replicas, in the form in which we apply it (multiple edges, an
explicit condition of summability).

\begin{lemma}[Log-concavity of the height at one site]\label{lem:S}
Let $G=(V,E)$ be a connected graph (multiple edges allowed), $\Lambda\subset V$ finite with $\Lambda\ne V$ and $E(\Lambda)$ finite (for
instance $G$ locally finite), $V_e$ ($e\in E$) convex functions $\Z\to\R$ (symmetry not needed) with $\sum_ke^{-V_e(k)}<\infty$, and
$\phi_0\in\Z^V$. Let $\gamma:=\gamma_\Lambda(\cdot,\phi_0)$, $x_0\in\Lambda$ and $f(j):=\gamma(\phi(x_0)=j)$. Then $f>0$ and
\[
f(j)^2\ \ge\ f(j-m)\,f(j+m)\qquad\text{for all }j\in\Z,\ m\ge1;
\]
in particular $\log f$ is concave.
\steps{G.S}
\end{lemma}
\emph{Idea of the proof} (Appendix~\ref{lb:app:S}). Take two independent replicas with boundary values $\phi_0$ and $\phi_0+m$; the
inequality is equivalent to the statement that, given the unordered pair $(j,j+m)$ of values at $x_0$, the second replica is above the
first at $x_0$ with conditional probability at least $1/2$, and it suffices to prove this conditional bound given the unordered pairs of
values at all sites (then average). Given the unordered pairs, the order pattern (which replica is above, at the sites where the two values differ) is a
ferromagnetic Ising model with a
non-negative field favouring ``second replica above'' (convexity), and an Edwards--Sokal coupling with a ghost vertex shows that every
site is in the favoured state with probability at least $1/2$. \steps{G.S, G.S1, G.S2, G.S3}

\begin{corollary}[Uniform exponential tails]\label{cor:T}
Let $G$, $\Lambda$, $x_0$ be as in Lemma~\ref{lem:S}, with the $V_e$ convex and symmetric, $\sum_ke^{-V_e(k)}<\infty$, and boundary
values $0$; let $f(j):=\gamma_\Lambda(\phi(x_0)=j;0)$. Then $f$ is symmetric, log-concave and non-increasing in $|j|$, and the law of
$|\phi(x_0)|$ is log-concave on $\Z_{\ge0}$. If $E|\phi(x_0)|\le M$ with $M\ge1$, then with $a_0:=\lceil4M\rceil$:
\[
\frac{f(j+1)}{f(j)}\le\Bigl(\frac23\Bigr)^{1/(2a_0)}\quad(j\ge2a_0),\qquad
\gamma_\Lambda(|\phi(x_0)|\ge j)\le C(M)\Bigl(\frac23\Bigr)^{j/(2a_0)},
\]
with $C(M)$ depending only on $M$. Hence if $\sup_\Lambda E_{\gamma_\Lambda(\cdot,0)}|\phi(x_0)|<\infty$, the laws of $|\phi(x_0)|$
under $\gamma_\Lambda(\cdot,0)$, $\Lambda$ finite, have exponential tails uniformly in $\Lambda$, and so does every limit of these
laws along a sequence of finite sets $\Lambda$ (pointwise on $\Z_{\ge0}$, which is weak convergence for laws on $\Z_{\ge0}$).
\steps{G.T}
\end{corollary}
The proof (Appendix~\ref{lb:app:S}) combines log-concavity with Markov's inequality at $a_0$. \steps{G.T, G.S}

Two monotonicity tools for height measures with convex potentials, used in the proof of Theorem~\ref{thm:D}, are proved in
Appendix~\ref{lb:app:lattice}: the lattice condition in finite volume and its consequence, positive association, on products of
integer intervals (Lemmas~\ref{lb:lem:23} and~\ref{lb:lem:fkgz}), and stochastic monotonicity in the boundary condition by Holley's
inequality~\cite{Hol74} (Lemma~\ref{lb:lem:mon}). The positive association of the random-cluster measure with edge-dependent parameters
and cluster weight $2$ is also there (Lemma~\ref{lb:lem:23b}). \steps{G.23, G.FKGZ, G.MON, G.23b}

\subsection{Delocalisation on $\Gp$}\label{lb:ssec:deloc}

We now apply Theorem~\ref{thm:D} to the XY dual on finite pieces of $\Gp$. These pieces must be chosen so that their bounded faces form
a set of honeycomb vertices and their outer face carries height $0$; we fill holes. Let $F^0_n$ be the set of faces of $\Gp$ at
distance at most $n$ from face $0$ in $\Gp{}^\dagger_c$, $K^0_n$ the closure of their union, $O_\infty$ the unbounded component of
$\R^2\setminus K^0_n$, $F_n$ the set of faces of $\Gp$ not contained in $O_\infty$, $K_n$ the closure of their union, and $B_n$ the
subgraph of $\Gp$ formed by all edges lying on the boundary of a face in $F_n$. \steps{DEF.YBOX}

\begin{lemma}[Hole-filled pieces]\label{lb:lem:Bn}
For $n\ge1$: $F_n$ is finite and contains face $0$; every face of $\Gp$ lies in $F_n$ for $n$ large; $B_n$ is a finite connected
subgraph of $\Gp$ containing all edges of the boundary of face $0$; the bounded faces of $B_n$ are exactly the faces in $F_n$; its unbounded face is
$O:=\R^2\setminus K_n=O_\infty$, and every face of $\Gp$ not in $F_n$ lies in $O$.
\steps{P.25h.1, P.25h.2, P.25h.3}
\end{lemma}
The proof is planar topology (Appendix~\ref{lb:app:geom}). \steps{P.25h.1, P.25h.2, P.25h.3}

\begin{proposition}[Delocalisation on $\Gp$]\label{prop:delocGprime}
Let $E_{B_n}$ be the law of the dual height of the XY model on $B_n$ (couplings $c$ on $\Z^2$-edges, $a$ on diagonal-path edges), with
height $0$ on the outer face, and $h(0)$ the height of face $0$. Then
\[
\sup_nE_{B_n}|h(0)|=\infty .
\]
\steps{P.25}
\end{proposition}

The proof identifies the dual height of the XY model on $B_n$ with the honeycomb height measure on $F_n$, so that the delocalisation
theorem applies. It gives some vertex $x$ with unbounded mean absolute height; volume monotonicity, a consequence of (AF), lets the
volumes run along the sets $F_n$, and the gradient bound of Lemma~\ref{cp:lem-N7} moves the divergence from $x$ to face $0$.

\begin{proof}
\emph{Identification.} By Lemma~\ref{lb:lem:Bn} the bounded faces of $B_n$ are the faces in $F_n$ and every other face of $\Gp$ lies in
the outer face. $B_n$ is a finite connected plane graph (Lemma~\ref{lb:lem:Bn}), so by the dual height representation
(Proposition~\ref{prop:dual}) the law of $h$ is proportional to $\prod_eI_{h(u_e)-h(u'_e)}(J_e)$ over the edges of
$B_n$. Every edge of $B_n$ borders a face of $F_n$; its other side is a face of $F_n$ or the outer face. A $\Z^2$-edge gives the factor
$e^{-V_c(k)}$; if one face of a square $Q$ is in $F_n$, both edges of its diagonal path lie in $B_n$, separate the same two faces of
$B_n$ and carry the same increment, giving $e^{-2V_a(k)}$. Each honeycomb edge with an endpoint in $F_n$ arises exactly once. So the
law of $(h(u))_{u\in F_n}$ under $E_{B_n}$ is the zero-boundary honeycomb measure $\mu_{F_n}$ with the potentials \eqref{lb:eq:pot}.

\emph{Failure of (H).} The collapsed dual $\Gp{}^\dagger_c$ with the potentials \eqref{lb:eq:pot} is Setting (D) (Proposition~\ref{lb:prop:hc}); the two
potentials are finite, symmetric, convex with summable $e^{-V}$; (EX) holds by Lemma~\ref{lb:lem:ex}, and (AF) by
Proposition~\ref{prop:AF}. By Theorem~\ref{thm:D} there is a vertex $x$ with $\sup_\Lambda E_{\mu_\Lambda}|\phi_x|=\infty$.

\emph{Along $F_n$.} By Lemma~\ref{lb:lem:Bn} there is $n_x$ with $x\in F_n$ for $n\ge n_x$; for these $n$, $h(x)$ is the height of the
bounded face $x$ of $B_n$. Under (AF), $\Lambda\mapsto E_{\mu_\Lambda}|\phi_x|$ is non-decreasing along inclusion. This is the volume
monotonicity of Lemma~\ref{D:lem:S2b}, applied to the bounded increasing functions $\min(\xi_x,M)$ of $(\xi,\omega)$ (the
$\xi$-marginal of $P_\Lambda$ is the law of $|\phi|$ under $\mu_\Lambda$, Proposition~\ref{D:prop:S1}(iv)), followed by monotone
convergence in $M$. Every finite $\Lambda$ lies in $F_n$ for $n$ large, and $\phi_x=0$ under $\mu_\Lambda$ if $x\notin\Lambda$, so
$\sup_{n\ge n_x}E_{B_n}|h(x)|=\sup_{n\ge n_x}E_{\mu_{F_n}}|\phi_x|=\infty$.

\emph{Transfer to face $0$.} Fix a path of adjacent faces $x=u_0,\dots,u_m=0$. For $n$ so large that all $u_i$ lie in $F_n$, each pair
$u_i,u_{i+1}$ is separated by an edge $e_i$ of $B_n$, and $|h(u_{i+1})-h(u_i)|=|N_{e_i}|$, the absolute net flow across $e_i$. For a finite
planar graph whose bond weights $R_e$ have $\min_\phi R_e>0$, the gradient bound $P(N_e=l)\le r_e(l)/\min_\phi R_e(\phi)$
(Lemma~\ref{cp:lem-N7}) gives, with $R_e=e^{J_e\cos}$, $r_e(l)=I_l(J_e)$, $\min_\phi R_e(\phi)=e^{-J_e}$, $J_e\le a$ and $I_l$
non-decreasing in $J$,
\[
E_{B_n}|N_e|\ \le\ C_1:=e^a\sum_l|l|\,I_l(a)<\infty,
\]
independently of $n$. So $E_{B_n}|h(0)|\ge E_{B_n}|h(x)|-mC_1$ for all large $n$, and the claim follows.
\steps{P.25, P.25A, P.25B, P.25C, P.25D, P.MON, C.N4, C.N5, C.N7, G.HC, G.AF, F.EX, D.THM, D.S2b, D.S1}
\end{proof}

\subsection{From delocalisation to an infinite susceptibility}\label{lb:ssec:chi}

This subsection is the third link of the lower bound in the overview, the one that turns a statement about heights into a statement
about spins: from the delocalisation of Proposition~\ref{prop:delocGprime} it derives the divergent sum of Lemma~\ref{lem:chi}, which
the next subsection turns into the absence of exponential decay.

To return from heights to spins we use the loop representation of van Engelenburg and Lis~\cite{vEL}, written out for edge-dependent
couplings. A \emph{current} on a finite graph $G$ with couplings $J_e>0$ assigns $n(v,v')\in\Z_{\ge0}$ to each directed edge (to each of the two directions of each edge: where two vertices are joined by more than one edge, $n$, $J$ and the products and sums below are indexed by the edge and its direction); its
sources are $(\delta n)_v=\sum_{v'}(n(v,v')-n(v',v))$, its weight is
\[
w(n)=\prod_{(v,v')}\frac{(J_{vv'}/2)^{n(v,v')}}{n(v,v')!},
\]
and $Z^\varphi_G:=\sum_{\delta n=\varphi}w(n)$. Expanding $e^{J\cos(\theta_v-\theta_{v'})}$ into the product of the exponential series
of $(J/2)e^{\pm i(\theta_v-\theta_{v'})}$ and integrating gives
\begin{equation}\label{lb:eq:cur}
\langle\cos(k(\theta_a-\theta_b))\rangle_G=\frac{Z^{k(\delta_a-\delta_b)}_G}{Z^0_G}\qquad(k=1,2),
\end{equation}
for distinct vertices $a,b$. Replacing each current by the multigraph $M_n$ with $|n|_e=n(v,v')+n(v',v)$ labelled copies of $e$, of
which $n(v,v')$ are directed from $v$ to $v'$ and $n(v',v)$ from $v'$ to $v$, and pairing at each vertex incoming with outgoing
copies, turns a sourceless current into a family of directed loops; the resulting probability measure $P_G$ on these loop
configurations (Appendix~\ref{lb:app:loops}; the configurations are those counted in Lemma~\ref{lb:lem:R21}) has weights $\lambda(\omega)=\prod_v1/(\deg_M(v)/2)!\,\prod_e(J_e/2)^{M_e}/M_e!$. For vertices
$a,b$ let $m_{a,b}(\omega)$ be the number of pieces of loops that go from $a$ to $b$ without visiting $a$ or $b$ in between, and on a
planar $G$ let $W_\omega(u)$ be the total winding of the loops around a point of the face $u$.
\steps{DEF.YCUR, P.CUR}

Three facts about this loop measure are proved in Appendix~\ref{lb:app:loops}, following Appendix~A of~\cite{vEL} with edge-dependent
couplings. (R2) On a finite planar graph the law of $(W(u))_u$ under $P_G$ is the law of the dual height function $(h(u))_u$ of the XY
model. (R3) For distinct $a,b$, $\langle\sigma_a^2\bar\sigma_b^2\rangle_G=E_G[m_{a,b}/(m_{a,b}+1)]$; hence
\begin{equation}\label{lb:eq:R3}
\tfrac12P_G(m_{a,b}>0)\ \le\ \langle\sigma_a^2\bar\sigma_b^2\rangle_G\ \le\ P_G(m_{a,b}>0).
\end{equation}
(R4) Let $L:=\Z\times\{0\}$ be the set of lattice vertices on the $x$-axis, $L_+=\{(t,0):t\in\Z,\ t\ge1\}$, $L_-=\{(t,0):t\in\Z,\ t\le0\}$, so that $L=L_+\cup L_-$. For a finite subgraph $G$ of $\Gp$ containing the
boundary edges of face $0$ and every sourceless loop configuration $\omega$ on $G$,
\begin{equation}\label{lb:eq:R4}
|W_\omega(0)|\ \le\ \sum_{s\in L_+,\,t\in L_-}m_{s,t}(\omega),
\end{equation}
where the sum runs over the vertices $s$, $t$ of $G$ (put $m_{s,t}:=0$ if $s$ or $t$ is not a vertex of $G$).
The last is a winding count: cut each loop at its visits to the vertices of $L$; the winding around face $0$ is a difference of two counts
of pieces between consecutive visits, each at most the number of switches of the loop from $L_+$ to $L_-$, and each such switch is a
piece from a vertex of $L_+$ to a vertex of $L_-$.
\steps{R.2, R.3, R.4}

The remaining input is a moment bound for the number of visits of loops to an edge, and with it a bound on the expected number of
pieces between two vertices. The latter is Lemma~11 of~\cite{vEL} and the former its Lemmas~13 and~14; we write both for $\Gp$ and its two couplings.

\begin{lemma}[Moments of currents on $\Gp$]\label{lb:lem:mom}
For every $p>1$ there is $C_p<\infty$ such that for every finite subgraph $G$ of $\Gp$ and all distinct vertices $s,t$ of $G$:
\[
E_G[m_{s,t}]\ \le\ C_p\deg_G(s)\,P_G(m_{s,t}>0)^{1/p}.
\]
\steps{P.L11}
\end{lemma}
\emph{Idea of the proof} (Appendix~\ref{lb:app:loops}). Each piece counted by $m_{s,t}$ starts with a distinct copy of an edge at $s$, so
$m_{s,t}$ is at most the number of visits to the edges at $s$ on the event $\{m_{s,t}>0\}$; H\"older's inequality reduces the claim to a
uniform bound on $E|n|_e^{p^*}$. Writing $|n|_e=|N_e|+2X_e$ with $N_e$ the net flow, the net flows have the dual-height law and are
controlled by the gradient bound of Lemma~\ref{cp:lem-N7}; given the net flows, $X_e$ has an explicit law with uniformly bounded moments
because $j\mapsto I_j(J)$ is log-concave. \steps{P.L11, P.MOM, P.NX, P.L14}

\begin{lemma}[Infinite susceptibility on $\Z^2$ at $b_1$]\label{lem:chi}
With $L_\pm$ as above and every $\varepsilon\in(0,2)$,
\[
\chi^\varepsilon_{\Z^2,b_1}(L):=\sum_{s\in L_+,\,t\in L_-}\bigl(\langle\sigma_s\bar\sigma_t\rangle_{\Z^2,b_1}\bigr)^{2-\varepsilon}=\infty .
\]
\steps{P.26}
\end{lemma}

The proof bounds the mean absolute height of face $0$, the winding of the loops around it (R2), by the number of loop passages from the
positive to the non-positive half of the horizontal axis (R4), and their mean by powers of correlations of squared spins
(Lemma~\ref{lb:lem:mom} and (R3)). The left side is unbounded along the pieces $B_n$, so the sum diverges; Lemma~\ref{lem:cmpGprime}
and Lemma~12 of~\cite{vEL} pass to the spins on $\Z^2$ at $b_1$.

\begin{proof}
Let $p:=2/(2-\varepsilon)>1$, so that $1/p=1-\varepsilon/2$. Let $G$ be a finite connected subgraph of $\Gp$ containing the boundary
edges of face $0$, and $h$ the dual height of the XY model on $G$ (Proposition~\ref{prop:dual}).
By (R2) and \eqref{lb:eq:R4},
\[
E_G|h(0)|=E_G|W(0)|\le\sum_{s\in L_+,\,t\in L_-}E_G[m_{s,t}],
\]
a finite sum since $m_{s,t}=0$ unless $s,t\in G$. Every $\Z^2$-vertex of $\Gp$ has degree $6$ (four $c$-edges and two $a$-edges), so
Lemma~\ref{lb:lem:mom} (with $s\ne t$, as $L_+\cap L_-=\emptyset$), the left inequality of \eqref{lb:eq:R3} in the form
$P_G(m_{s,t}>0)\le2\langle\sigma_s^2\bar\sigma_t^2\rangle_G$, and monotonicity in the graph (the function $\cos2(\theta_s-\theta_t)$ is
in $C_+$) give
\[
E_G[m_{s,t}]\le6C_p\,\bigl(2\langle\sigma_s^2\bar\sigma_t^2\rangle_G\bigr)^{1/p}\le 12C_p\,
\bigl(\langle\sigma_s^2\bar\sigma_t^2\rangle_{\Gp}\bigr)^{1-\varepsilon/2}.
\]
With $C':=12C_p$ this is the truncated chain
\begin{equation}\label{lb:eq:chain}
E_G|h(0)|\ \le\ C'\sum_{s\in L_+,\,t\in L_-}\bigl(\langle\sigma_s^2\bar\sigma_t^2\rangle_{\Gp}\bigr)^{1-\varepsilon/2}.
\end{equation}
Apply it to $G=B_n$, which is connected and contains the boundary of face $0$ (Lemma~\ref{lb:lem:Bn}). By Proposition~\ref{prop:delocGprime} the left side
is unbounded in $n$, so the sum $\Sigma$ on the right is infinite. By Lemma~\ref{lem:cmpGprime} with $f=\cos2(\theta_s-\theta_t)$,
$\langle\sigma_s^2\bar\sigma_t^2\rangle_{\Gp}\le\langle\sigma_s^2\bar\sigma_t^2\rangle_{\Z^2,b_1}$. Lemma~12 of~\cite{vEL}, a
consequence of a Ginibre-type inequality, states that on every finite graph with homogeneous coupling
\[
\langle\sigma_s^2\bar\sigma_t^2\rangle_{G,\beta}\ \le\ 2\langle\sigma_s\bar\sigma_t\rangle_{G,\beta}^2 ;
\]
on finite subgraphs of $\Z^2$ at $\beta=b_1$, letting $G\uparrow\Z^2$, it holds for the infinite-volume values. All quantities are
non-negative and $t\mapsto t^{1-\varepsilon/2}$ is non-decreasing, so
\[
\infty=\Sigma\ \le\ \sum_{s,t}\bigl(2\langle\sigma_s\bar\sigma_t\rangle_{\Z^2,b_1}^2\bigr)^{1-\varepsilon/2}
=2^{1-\varepsilon/2}\,\chi^\varepsilon_{\Z^2,b_1}(L).
\]
\steps{P.26, P.26A, P.21C, P.L12, P.L11, R.2, R.3, R.4, P.25h.1, P.INF, T.CONS.g}
\end{proof}
The restriction $\varepsilon<2$ is needed for the exponent $p=2/(2-\varepsilon)$; only one value of $\varepsilon$ is used below.

\subsection{The Lieb--Rivasseau inequality: no exponential decay}\label{lb:ssec:P1}

For a finite set $G\subset\Z^2$ containing $0$ (with the induced edges) let $\partial G$ be the set of vertices of $G$ adjacent to a vertex outside $G$,
and
\[
\varphi_{G,\beta}:=\sum_{w\in\partial G}\langle\sigma_0\bar\sigma_w\rangle_{G,\beta}.
\]
If $\varphi_{G,\beta}<1$ for one $G$, the two-point function decays exponentially; Lemma~\ref{lem:chi} forbids this at $b_1$. The tool
is Lieb's inequality~\cite{Lie80} for plane rotators, proved by Rivasseau~\cite{Riv80}: for a plane rotator model with pair interactions
$J_{ab}\ge0$, if $B$ separates $a$ from $c$ and $A$ is the union of $B$ and the component of the complement of $B$ containing $a$,
then $\langle s_a\cdot s_c\rangle\le\sum_{b\in B}\langle s_a\cdot s_b\rangle_A\langle s_b\cdot s_c\rangle$, where
$\langle\cdot\rangle_A$ is the expectation of the system restricted to $A$ (Theorem on p.~145 of~\cite{Riv80}).
\steps{P.LR, DEF.YCUR}

\begin{lemma}[Lieb--Rivasseau inequality in the form used]\label{lb:lem:LRU}
Let $\beta>0$, $H\subset\Z^2$ finite (induced edges), $x\in H$, $y\notin H$. Then
\[
\langle\sigma_x\bar\sigma_y\rangle_{\Z^2,\beta}\ \le\ \sum_{w\in\partial H}\langle\sigma_x\bar\sigma_w\rangle_{H,\beta}\,
\langle\sigma_w\bar\sigma_y\rangle_{\Z^2,\beta}.
\]
\steps{P.LRU}
\end{lemma}
\begin{proof}
If $x\in\partial H$ the term $w=x$ already gives the right side at least the left (all terms are non-negative). Otherwise apply the
printed inequality on $\Lambda_N\supset H\cup\{y\}$ with $B=\partial H$: a path from $x$ to $y$ must leave $H$, and its last vertex in $H$
lies in $\partial H$, so $B$ separates. A vertex of $H\setminus\partial H$ has all its neighbours in $H$, so the component of $x$ in
$\Lambda_N\setminus\partial H$ lies in $H\setminus\partial H$, and $A\subset H$; by monotonicity in the graph $\langle\sigma_x\bar
\sigma_w\rangle_A\le\langle\sigma_x\bar\sigma_w\rangle_H$. Let $N\to\infty$ (Lemma~\ref{lb:lem:inf}).
\steps{P.LRU, P.LR, P.INF, T.CONS.g}
\end{proof}

\begin{proposition}[No exponential decay]\label{prop:P1}
Let $\beta\ge b_1$. For every finite $G\subset\Z^2$ containing $0$ (with the induced edges), $\varphi_{G,\beta}\ge1$.
\steps{P.27}
\end{proposition}

The proof is by contradiction. If the boundary sum were some $\vartheta<1$ for one finite $G$, the Lieb--Rivasseau inequality applied
to the translates of $G$ would show that the largest correlation at distance at least $n$ is at most $\vartheta$ times the largest
correlation at distance at least $n-R$; correlations would then decay exponentially, and the sum of Lemma~\ref{lem:chi} would be finite.

\begin{proof}
Suppose $\varphi_{G,b_1}=\vartheta<1$ for some finite $G\ni0$. Then $G\ne\{0\}$ (for $G=\{0\}$, $\partial G=\{0\}$ and $\varphi=1$). Put
$R:=\max_{x\in G}|x|_1\ge1$ and $g(n):=\sup\{\langle\sigma_x\bar\sigma_y\rangle_{\Z^2,b_1}:|x-y|_1\ge n\}\le1$. For $|x-y|_1\ge n>R$ let
$H:=G+x$; then $y\notin H$, and by translation invariance $\sum_{w\in\partial H}\langle\sigma_x\bar\sigma_w\rangle_H=\vartheta$. Every
$w\in\partial H$ has $|w-y|_1\ge n-R$, so Lemma~\ref{lb:lem:LRU} gives
\[
g(n)\ \le\ \vartheta\,g(n-R)\qquad(n>R).
\]
Iterating $k:=\lfloor(n-1)/R\rfloor$ times (each intermediate argument exceeds $R$) gives
$g(n)\le\vartheta^{\lfloor(n-1)/R\rfloor}$. Fix $\varepsilon\in(0,2)$. By translation invariance $\chi^\varepsilon_{\Z^2,b_1}(L)=\sum_{d\ge1}
d\,\langle\sigma_0\bar\sigma_{(d,0)}\rangle^{2-\varepsilon}$, since exactly $d$ pairs $(s,t)\in L_+\times L_-$ are at distance $d$. Hence
$\chi^\varepsilon\le\sum_dd\,\vartheta^{(2-\varepsilon)\lfloor(d-1)/R\rfloor}<\infty$, contradicting Lemma~\ref{lem:chi}. So
$\varphi_{G,b_1}\ge1$ for every finite $G\ni0$, and for $\beta\ge b_1$ each term of $\varphi_{G,\beta}$ is non-decreasing in the
coupling.
\steps{P.27, P.LRU, P.26, P.INF, T.CONS.g}
\end{proof}

\subsection{Reflection and the bound $1/(8|x|_\infty)$}\label{lb:ssec:refl}

The last step turns the boundary sum into a pointwise bound by reflection inequalities, as in Section~6 of~\cite{vEL}.

\begin{lemma}[Reflection inequality]\label{lb:lem:refl}
Let $\beta>0$, let $\mathcal L$ be a line $\{x-y=k\}$, $\{x+y=k\}$, $\{y=k\}$ or $\{x=k\}$ with $k\in\Z$, $R$ the reflection in $\mathcal L$,
and $a,b\in\Z^2$ strictly on the same side of $\mathcal L$. Then
\[
\langle\sigma_a\bar\sigma_b\rangle_{\Z^2,\beta}\ \ge\ \langle\sigma_a\bar\sigma_{R(b)}\rangle_{\Z^2,\beta}.
\]
\steps{P.28INF}
\end{lemma}
For horizontal and vertical lines this is Lemma~22 of~\cite{vEL} (whose proof, as its authors say, is inspired by that of~\cite{ADTW} for the Ising model) on the finite $R$-symmetric graphs induced by
$\Lambda_N\cup R(\Lambda_N)$, followed by $N\to\infty$. For the diagonal lines, which are the case used in an essential way, we write the
argument of~\cite{vEL} out in full in Appendix~\ref{lb:app:refl}: a current from $a$ to $R(b)$ is cut along
the line into two currents on one half, and the pairs of currents so obtained are represented by coloured loop configurations;
switching the path that starts at $b$ is an injective and weight-preserving map from the set of coloured loop configurations
representing $Z^{\delta_a-\delta_{R(b)}}$ into the set of those representing $Z^{\delta_a-\delta_b}$, and the total weights of the
two sets are these two current partition functions.
\steps{P.28INF, P.28, P.L22, P.INF}

\begin{theorem}[The power-law lower bound]\label{thm:lower}
(a) Let $\beta\ge b_1$. For every $v\ne0$ in $\Z^2$ with $v_1+v_2$ even, $\langle\sigma_0\bar\sigma_v\rangle_{\Z^2,\beta}\ge1/(8|v|_\infty)$.

(b) Let $q\ge2$ and $K\ge b_1$. For the $q$-state cosine clock model at coupling $K$ and every $x\ne0$ with $x_1+x_2$ even,
\[
\langle\cos(\theta_0-\theta_x)\rangle^0\ \ge\ \langle\cos(\theta_0-\theta_x)\rangle^{\mathrm{free}}\ \ge\ \frac{1}{8|x|_\infty};
\]
in particular neither the $0$-state nor the free-state two-point function is bounded by $Ce^{-c|x|}$ for any $C,c>0$.
\steps{P.29, P.210, Q.ii}
\end{theorem}

Part (a) is the fifth link of the lower bound. The boundary sum of Proposition~\ref{prop:P1} over the diamond $\{|x|_1\le2n\}$ has $8n$
terms; after passing to the infinite graph by monotonicity, none is larger than the correlation at $(n,n)$ by reflections, so this correlation is at least $1/(8n)$; after a
symmetry of $\Z^2$ fixing $0$, one more reflection carries an even point $v$ with $|v|_\infty=n$ to $(n,n)$. Part (b), the sixth link,
is Ginibre's inequalities.

\begin{proof}
(a) \emph{The diagonal value.} Let $n\ge1$, $a_n:=\langle\sigma_0\bar\sigma_{(n,n)}\rangle_{\Z^2,\beta}$ and $D_n:=\{|x|_1\le2n\}$. Its
boundary is $\partial D_n=\{|x|_1=2n\}$, which has $8n$ points. By Proposition~\ref{prop:P1} and monotonicity in the graph,
\[
1\ \le\ \sum_{|w|_1=2n}\langle\sigma_0\bar\sigma_w\rangle_{D_n,\beta}\ \le\ \sum_{|w|_1=2n}\langle\sigma_0\bar\sigma_w\rangle_{\Z^2,\beta}.
\]
For $1\le k\le n$ put $w_k:=(n+k,n-k)$, $w_0:=(n,n)$. The line $x-y=2k-1$ has $0$ and $w_{k-1}$ strictly on the side $x-y<2k-1$, and the
reflection $(x,y)\mapsto(y+2k-1,x-2k+1)$ in it maps $w_{k-1}$ to $w_k$. By Lemma~\ref{lb:lem:refl},
$\langle\sigma_0\bar\sigma_{w_k}\rangle\le\langle\sigma_0\bar\sigma_{w_{k-1}}\rangle$, and by induction
$\langle\sigma_0\bar\sigma_{w_k}\rangle\le a_n$ for $0\le k\le n$. Every $w$ with $|w|_1=2n$ is the image of some $w_k$ under a rotation by
a multiple of $\pi/2$, possibly composed with the reflection in the diagonal $x=y$; these fix $0$ and preserve the two-point function
(Lemma~\ref{lb:lem:inf}). So every term of the sum is at most $a_n$, and $8n\,a_n\ge1$.

\emph{Every even $v$.} By the symmetries fixing $0$ we may assume $v_1=n\ge v_2\ge0$, $n=|v|_\infty\ge1$. If $v_2=n$ we are done. If
$v_2<n$, then $y^*:=(n+v_2)/2$ is an integer with $0<y^*$ and $v_2<y^*$, so $0$ and $v$ lie strictly below the horizontal line $y=y^*$,
and the reflection in it maps $v$ to $(n,n)$. Lemma~\ref{lb:lem:refl} gives $\langle\sigma_0\bar\sigma_v\rangle\ge a_n\ge1/(8n)$.

(b) The function $f=\cos(\theta_0-\theta_x)$ is in $C_+$. For every finite subgraph $G$ of $\Z^2$ containing $0$ and $x$, the clock model
dominates the XY model at the same coupling, $\langle f\rangle^{\mathrm{free}}_{G}\ge\langle f\rangle_{G,\mathrm{XY}(K)}$
(Proposition~\ref{prop:ginibre}, part (f)). As $G\uparrow\Z^2$ both sides are non-decreasing (parts (c) and (g)) and converge, to
$\langle f\rangle^{\mathrm{free}}$ and to $\langle\sigma_0\bar\sigma_x\rangle_{\Z^2,K}$, which is at least $1/(8|x|_\infty)$ by (a). For
$G$ a finite subgraph of the graph induced by $\Lambda_n$, $\langle f\rangle^{\mathrm{free}}_G\le\langle f\rangle^0_{\Lambda_n}$
(Proposition~\ref{prop:ginibre}, part (e)), and the right side decreases to $\langle f\rangle^0$ as $n\to\infty$ (part (d)). Every finite
$G$ lies in $\Lambda_m$ for all large $m$, so $\langle f\rangle^{\mathrm{free}}_G\le\inf_m\langle f\rangle^0_{\Lambda_m}=\langle f\rangle^0$;
taking the supremum over $G$ gives $\langle f\rangle^{\mathrm{free}}\le\langle f\rangle^0$.

Finally, let $|x|$ be the Euclidean norm (any norm on $\R^2$ is comparable to it, which gives the same conclusion). If
$\langle f\rangle^{\mathrm{free}}\le Ce^{-c|x|}$ for all $x$, take $x=(n,n)$: then $1/(8n)\le Ce^{-c\sqrt2n}$ for all $n\ge1$,
which fails for $n$ large. The $0$-state function is larger.
\steps{P.29, P.29.1, P.29.2, P.27, P.28INF, P.INF, P.210, T.CONS, Q.ii}
\end{proof}

\section{Absence of magnetisation}\label{sec:comparison}

This section is the right column of Figure~\ref{fig:proof}, the six links of the second list in Section~\ref{sec:overview}; its
output, with the rows of Table~\ref{tab:rows}, is parts (i) and (i$'$) of the main theorem. The notation fixed at the end of the next
paragraph serves two purposes: the Fourier transform on $\Z_q$ and the weight $W_{K,\boldsymbol a}$ are the terms in which the
convolution condition is written, and the Ginibre cone $C_+$ is the class of functions to which the correlation inequalities apply.

This section proves part (i) of Theorem~\ref{thm:Q17} and its extension to all harmonics, part (i$'$). The idea is to compare the
clock model, harmonic by harmonic in Fourier space, with a \emph{reference} $\Z_q$ model: the dual of the reference is again a $\Z_q$ model, the relevant ratio in it is bounded by a ratio in a circle-valued model on a decorated graph, and that last ratio is an expectation for an integer height function. It then remains to
show that this height function delocalises. The comparison is a chain of inequalities, each of which is a Ginibre-type
correlation inequality, an exact identity, or (in the last link) an estimate for log-concave laws on $\Z$ (an Abel summation and a
concentration bound); its last link is a bound of the form $1/(2\sin(\pi/q)\,E|h|)$, where $E|h|$ is the first absolute
moment of a height at one face, and delocalisation makes this moment diverge. Throughout, $q\ge2$, $\omega:=e^{2\pi i/q}$, and the
Fourier transform on $\Z_q$ and the cyclic convolution are
\begin{equation}\label{cp:eq-dft}
\widehat f(k):=\sum_{d\in\Z_q}f(d)\,\omega^{-kd},\qquad f(d)=\frac1q\sum_{k\in\Z_q}\widehat f(k)\,\omega^{kd},\qquad
(f\ast_q g)(d):=\sum_{j\in\Z_q}f(d-j)\,g(j),
\end{equation}
so that $\widehat{f\ast_q g}=\widehat f\,\widehat g$; $\ast$ denotes convolution on $\Z$. $I_m(x)$ is the modified Bessel function,
$e^{x\cos\phi}=\sum_{m\in\Z}I_m(x)e^{im\phi}$, with $I_m(0):=\delta_{m0}$, $\rho_k(x):=I_k(x)/I_0(x)$ and $\rho:=\rho_1$. For
harmonics $\boldsymbol a=(a_j)_{2\le j\le\lfloor q/2\rfloor}$ with all $a_j\ge0$ (the vector of harmonics is written in boldface, to
distinguish it from the constant $a=2.0582154$ of Section~1) we use the nearest-neighbour weight
\begin{equation}\label{cp:eq-W}
W_{K,\boldsymbol a}(d):=\exp\Bigl(K\cos\frac{2\pi d}{q}+\sum_j a_j\cos\frac{2\pi jd}{q}\Bigr),\qquad d\in\Z_q ,
\end{equation}
and $u_b(d):=e^{b\cos(2\pi d/q)}$; $\boldsymbol a=0$ is the pure clock model. The expectation $\langle\cdot\rangle^0_\Lambda$ for the weight
$W_{K,\boldsymbol a}$ is that of Section~1 with $W_K$ replaced by $W_{K,\boldsymbol a}$. The Ginibre cone $C_+$ is the set of non-negative finite combinations
of functions $\cos(M\cdot\theta)$, $M$ an integer vector, and a model is \emph{of Ginibre type} if its Boltzmann factor is
$\exp\bigl(\sum_AJ_A\cos(M_A\cdot\theta)\bigr)$ with all $J_A\ge0$. The correlation inequalities used below are collected in
Proposition~\ref{prop:ginibre} and Lemma~\ref{lem:A} of Appendix~\ref{app:ginibre}.
\steps{DEF.YGEN, DEF.GIN}

\subsection{The data of a row}\label{cp:sec-rows}

This subsection defines what a certificate is about: the reference $R$, built from two pieces, with the convolution condition (C0$'$),
used in the first link of the chain, and the excitation condition (EX$'$), used in the last. Its lemmas show that the height measure
at the end of the chain has convex potentials.

A row of Table~\ref{tab:rows} consists of a coupling $\Kst$, harmonics $\boldsymbol a$ and a reference $R$. A reference is a product of two
\emph{pieces}; the pieces are built from three kinds of factors on the circle, each of which has positive, symmetric,
log-concave Fourier coefficients (Lemmas~\ref{cp:lem-PI}, \ref{cp:lem-N5}) and is, up to a positive constant, the limit of the
effective weights of networks of Ginibre-type bonds (Lemma~\ref{cp:lem-N2}). For $b>0$, $0<r<1$ put
\begin{equation}\label{cp:eq-factors}
\mathrm{DG}_b(m):=e^{-m^2/(2b)},\quad g_r(k):=r^{|k|},\quad v_b(\phi):=\sum_{m\in\Z}\mathrm{DG}_b(m)e^{im\phi},\quad
P_r(\phi):=\frac{1-r^2}{1-2r\cos\phi+r^2}.
\end{equation}
$v_b$ is the Villain factor, $e^{x\cos\phi}$ the Bessel factor and $P_r$ the Poisson kernel.

\begin{definition}[Pieces, references, the conditions (EX$'$) and (C0$'$)]\label{def:rows}
(a) A \emph{piece} is a function
\[
P(\phi)=v_b(\phi)^{[b]}\,e^{x\cos\phi}\prod_{i=1}^{s}P_{r_i}(\phi),
\]
where the Villain factor is either present with $b\in(0,\infty)$ or absent (we write $v_b^{[b]}$ for this), $x\ge0$ (the factor is
absent if $x=0$), $s\ge0$, $r_i\in(0,1)$, and at least one factor is present. Its \emph{coefficients} are
$p:=\mathrm{DG}_b\ast I_\cdot(x)\ast g_{r_1}\ast\dots\ast g_{r_s}$ (absent factors omitted), so that $P(\phi)=\sum_kp(k)e^{ik\phi}$.

(b) A \emph{reference} is a product $R:=P_AP_C$ of two pieces $A$ and $C$, with coefficients $r:=p_A\ast p_C$. Its composite
potentials are $V_C:=-\log p_C$ and $V_A:=-\log p_A$. The reference satisfies the \emph{excitation condition} (EX$'$) if both of the following inequalities hold:
\[
\text{(EX$'$)}\qquad \rho_C:=\frac{p_C(1)}{p_C(0)}\ \ge\ \frac12\qquad\text{and}\qquad \rho_A^2:=\Bigl(\frac{p_A(1)}{p_A(0)}\Bigr)^2\ \ge\ \frac12 .
\]
(EX$'$) is a condition on a reference, not part of the word ``reference''.

(c) For $q\ge3$, $K>0$ and harmonics $\boldsymbol a$ with $a_j\ge0$ put $u_R(k):=R(2\pi k/q)$ and
\[
c_n:=\sum_{k\in\Z_q}\widehat W_{K,\boldsymbol a}(k)\,u_R(k)^{-1}\cos\frac{2\pi nk}{q},\qquad
\text{(C0$'$)}(q,K,\boldsymbol a;R):\quad \min_{n\in\Z_q}c_n\ge0,\qquad G_R(j):=c_j/q .
\]

(d) The \emph{primal reference weight} is $U_R(d):=\sum_{m\equiv d\ (\mathrm{mod}\ q)}r(m)$, $d\in\Z_q$.

A \emph{row} of Table~\ref{tab:rows} is a datum $(q,\Kst,\boldsymbol a,R)$ with $a_j\ge0$, $R$ a reference satisfying (EX$'$), and
(C0$'$)$(q,\Kst,\boldsymbol a;R)$.
\steps{DEF.YCMP, DEF.YCERT, Q.ROW}
\end{definition}

The rows used for $q\ge22$ have $\boldsymbol a=0$ and $R(\phi)=e^{a\cos\phi}e^{c\cos\phi}$ with the constants $a,c$ of Section~1 (two Bessel
pieces, no Villain or Poisson factor); then $u_R=u_{b_1}$ (Lemma~\ref{cp:lem-xyref} below). The rows for $17\le q\le21$ use
Villain and Poisson factors as well.

The first lemma collects the elementary properties of pieces. Its proof uses the Poisson summation formula for $v_b$ and the bounds
on $P_r$ of Lemma~\ref{cp:lem-poisson}(a) in the appendix.

\begin{lemma}[Positivity and summability]\label{cp:lem-PI}
For $b>0$, $v_b(\phi)=\sqrt{2\pi b}\sum_me^{-b(\phi-2\pi m)^2/2}$; in particular $v_b>0$ and $\min v_b>0$. For every piece $P$ with
coefficients $p$: $p(k)=p(-k)>0$ for all $k$, $\sum_kp(k)=P(0)<\infty$, $\sum_k|k|^sp(k)<\infty$ for every $s\ge0$,
$P(\phi)=\sum_kp(k)e^{ik\phi}$ absolutely, and
\[
\min_\phi P(\phi)\ \ge\ \min v_b\cdot e^{-x}\cdot\prod_i\frac{1-r_i}{1+r_i}\ >0
\]
(absent factors omitted). The same holds for a reference $R=P_AP_C$ with coefficients $r=p_A\ast p_C$, with the product of the lower
bounds of the two pieces (each with its own Villain parameter) as lower bound for $\min_\phi R(\phi)$.
\steps{C.PS, C.PI}
\end{lemma}

\begin{proof}
The function $f(\phi):=\sum_me^{-b(\phi-2\pi m)^2/2}$ is $2\pi$-periodic and smooth; unfolding the sum, its $k$-th Fourier coefficient
is $(2\pi)^{-1}\int_\R e^{-b\phi^2/2}e^{-ik\phi}\,d\phi=(2\pi b)^{-1/2}e^{-k^2/(2b)}$. These are summable, so $f$ equals its Fourier
series, and multiplying by $\sqrt{2\pi b}$ gives the formula; $f$ is positive and continuous on the circle, so $\min f>0$.
The sequences $\mathrm{DG}_b$, $I_\cdot(x)$ ($x>0$) and $g_r$ are positive and symmetric with finite moments of every order
($I_k(x)\le(x/2)^{|k|}e^x/|k|!$); convolutions keep these properties because $|k+l|^s\le2^s(|k|^s+|l|^s)$, and the Fourier series of a
convolution of absolutely summable sequences is the product of the Fourier series. The lower bound multiplies the lower bounds of
the factors: $\min v_b$, $e^{x\cos\phi}\ge e^{-x}$ and $P_r\ge(1-r)/(1+r)$ (Lemma~\ref{cp:lem-poisson}(a)). For a reference apply
the same arguments to $r=p_A\ast p_C$ and to $R=P_AP_C$, and multiply the lower bounds of $P_A$ and $P_C$.
\steps{C.PS, C.PI}
\end{proof}

\begin{lemma}[The XY reference]\label{cp:lem-xyref}
$R(\phi):=e^{a\cos\phi}e^{c\cos\phi}$ is a reference with pieces $A=e^{a\cos}$, $C=e^{c\cos}$ and no Villain or Poisson factor;
$p_A=I_\cdot(a)$, $p_C=I_\cdot(c)$, $\rho_A=\rho(a)$, $\rho_C=\rho(c)$, and $u_R(k)=e^{b_1\cos(2\pi k/q)}=u_{b_1}(k)$. For $\boldsymbol a=0$ the
condition (C0$'$)$(q,K,\mathbf 0;R)$ reads $\min_nc_n(\mathbf 0)\ge0$ with
\[
c_n(\mathbf 0)=\sum_{k\in\Z_q}\widehat W_K(k)\,e^{-b_1\cos(2\pi k/q)}\cos\frac{2\pi nk}{q}.
\]
\steps{F.XYREF}
\end{lemma}

\begin{proof}
With the Villain factor absent and $s=0$ the coefficients of $e^{x\cos}$ are $I_k(x)$, which gives $p_A$, $p_C$, $\rho_A$, $\rho_C$;
and $R(2\pi k/q)=e^{(a+c)\cos(2\pi k/q)}$ with $a+c=b_1$. Insert this in Definition~\ref{def:rows}(c) with all $a_j=0$.
\steps{F.XYREF}
\end{proof}

The heights that appear at the end of the chain have the composite potentials $V_C$ and $2V_A$. They are convex because log-concavity
is preserved by convolution.

\begin{lemma}[Log-concavity]\label{cp:lem-N5}
If $f,g\ge0$ on $\Z$ are summable, log-concave ($f(k)^2\ge f(k-1)f(k+1)$) and have interval support, so has $f\ast g$. The sequence
$k\mapsto I_k(x)$ ($x>0$) is positive and log-concave on $\Z$, and $k\mapsto I_{k+1}(x)/I_k(x)$ is non-increasing on $k\ge0$. Every
piece coefficient sequence $p$ is positive and log-concave, and $V:=-\log p$ and $2V$ are finite, symmetric and convex, with
$\sum e^{-V}<\infty$ and $\sum e^{-2V}<\infty$.
\steps{C.N5, C.N5.1, C.N5.2}
\end{lemma}

The proof uses total positivity of order two: a log-concave sequence with interval support gives a kernel $(i,j)\mapsto f(i-j)$ whose
$2\times2$ minors are non-negative, and the Cauchy--Binet formula shows that this property survives the product of two such kernels,
which is convolution. The Bessel coefficients are handled by writing them, up to a factor, as the law of a difference of two
independent Poisson variables.

\begin{proof}
For $f$ as stated the kernel $(i,j)\mapsto f(i-j)$ is totally positive of order two: a $2\times2$ minor $f(u+s)f(u+t)-f(u)f(u+s+t)$
($s,t>0$) is non-negative, by concavity of $\log f$ when $f(u)f(u+s+t)>0$ (then all of $u,\dots,u+s+t$ lie in the support) and
trivially otherwise. The kernel of $f\ast g$ is the product of the kernels of $f$ and $g$:
$(f\ast g)(i-j)=\sum_{l\in\Z}f(i-l)g(l-j)$. For $L\ge1$ let $T_L(i,j):=\sum_{|l|\le L}f(i-l)g(l-j)$, the product of the finite
matrices $(f(i-l))_{i,l}$ and $(g(l-j))_{l,j}$ with $|l|\le L$. By the Cauchy--Binet formula a $2\times2$ minor of $T_L$ is a finite sum of
products of $2\times2$ minors of the two factors, hence non-negative. As $L\to\infty$, $T_L(i,j)\to(f\ast g)(i-j)$ for all $i,j$ (the
series converges, $f$ being bounded and $g$ summable), so every $2\times2$ minor of the kernel of $f\ast g$, a limit of minors of $T_L$,
is non-negative;
the minor with rows $k,k+1$ and columns $0,1$ is
$(f\ast g)(k)^2-(f\ast g)(k-1)(f\ast g)(k+1)$. The support of $f\ast g$ is a sumset of intervals.

For the Bessel coefficients let $X,Y$ be independent Poisson variables of mean $x/2$. Comparing $Ez^{X-Y}=\exp((x/2)(z+1/z-2))$ with
$e^{(x/2)(z+1/z)}=\sum_kI_k(x)z^k$ gives $I_k(x)e^{-x}=\PP(X-Y=k)$ (the Skellam law). The Poisson law is log-concave on $\Z_{\ge0}$
(its ratio $(x/2)/(k+1)$ decreases), so is the law of $-Y$, and the first part gives log-concavity of the law of $X-Y$; positivity is
clear from the series. Log-concavity with positivity is the monotonicity of the ratios.

$\mathrm{DG}_b$ is log-concave (its exponent is quadratic), $g_r$ is log-concave ($g_r(k)^2=g_r(k-1)g_r(k+1)$ for $k\ne0$ and
$g_r(0)^2=1\ge r^2$), so by induction over the factors every $p$ is log-concave. By Lemma~\ref{cp:lem-PI}, $p$ is positive,
symmetric and summable; so $V$ is finite, symmetric and convex, $\sum e^{-V}=\sum p<\infty$ and $\sum e^{-2V}=\sum p^2\le(\sum p)^2$.
\steps{C.N5, C.N5.1, C.N5.2, C.N8D}
\end{proof}

\subsection{The setting of the chain}\label{cp:sec-setting}

The chain is proved in a finite box $\Lambda_n$ and for its central spin; this subsection fixes the finite objects on which its links
act. The first lemma matches the box used here, whose outer layer is fixed to $0$, with the box of Section~\ref{sec:intro}.

Fix $n\ge1$. Let $m_n:=\langle\cos\theta_0\rangle^{0,\mathrm{in}}_{\Lambda_n,W}$ be the expectation in the box $\Lambda_n$ for the
weight $W=W_{K,\boldsymbol a}$ with the outer layer $\{|x|_\infty=n\}$ of $\Lambda_n$ fixed to $0$, and $m^{(l)}_n$ the same with $\cos(l\theta_0)$.
The superscript ``in'' records that the fixed layer lies inside $\Lambda_n$; the next lemma relates this to the quantity of
Section~1, in which all spins of the box are summed over and the spins outside it are fixed to $0$ (the bonds between the box and its complement included).

\begin{lemma}[Index shift]\label{cp:lem-shift}
For a Ginibre-type nearest-neighbour weight $W$ on $\Z_q$, $n\ge1$ and every local function $f$ of the spins in $\Lambda_{n-1}$, the
expectation in $\Lambda_n$ with the outer layer fixed to $0$ equals $\langle f\rangle^0_{\Lambda_{n-1}}$. In particular
$m_n=\langle\cos\theta_0\rangle^0_{\Lambda_{n-1},W}$ and $m^{(l)}_n=\langle\cos(l\theta_0)\rangle^0_{\Lambda_{n-1},W}$.
\steps{C.SHIFT}
\end{lemma}

\begin{proof}
In both measures the free spins are those of $\Lambda_{n-1}$ and every other spin is $0$; a free spin interacts only with its
nearest neighbours, which lie in $\Lambda_{n-1}$ or in the layer $\{|x|_\infty=n\}$. A bond with no endpoint in $\Lambda_{n-1}$ (for
instance a bond inside the layer) joins two spins equal to $0$ and contributes the constant factor $W(0)$, which cancels in the
normalisation. So the two Boltzmann weights on $\Z_q^{\Lambda_{n-1}}$ coincide up to a constant factor, and the two expectations agree.
\steps{C.SHIFT}
\end{proof}

The objects defined next are listed in the order in which they first enter the chain: the graph $G_n$, the path $P$ and the dual edges $S$
carry the duality with a twist; the twisted products $R^{(l)}_S$ and the partition functions $Z^{\Z_q}(s)$, $Z^{U(1)}(s)$ are the
quantities compared in the next two links; and the decorated graph $H_n$ with its height measure $\mu^R_n$ and the face $x_0$ are
where the chain ends.

Let $G_n$ be the planar multigraph obtained from $\Lambda_n$ by contracting the outer layer to one vertex $g$ and deleting the
resulting loops at $g$. Its faces correspond to the $(2n)^2$ unit squares of $\Lambda_n$ (a square at the outer layer loses the sides that became loops; the contraction removes the exterior face and keeps the adjacency of two squares across every edge that is not in the outer layer); its planar dual $\Lambda_n^*$ is the grid of these
squares with free boundary. Let $P$ be the path $(0,0),(1,0),\dots,(n,0)=g$ and $S$ the set of dual edges crossing $P$, oriented
consistently; for a configuration of the $\Z_q$ model on $\Lambda_n^*$, $d_{e^*}$ is the difference across the dual edge $e^*$, and
\begin{equation}\label{cp:eq-RS}
R^{(l)}_S:=\prod_{e^*\in S}\frac{u_R(d_{e^*}+l)}{u_R(d_{e^*})},\qquad R_S:=R^{(1)}_S .
\end{equation}
For a finite graph with edge weights $R_e$ on the circle and integer twists $s_e$ put $\alpha:=2\pi/q$ and
\begin{equation}\label{cp:eq-twist}
Z^{\Z_q}(s):=\sum_n\prod_eR_e\Bigl(\frac{2\pi(n_x-n_y+s_e)}{q}\Bigr),\qquad Z^{U(1)}(s):=\int\prod_eR_e(\theta_x-\theta_y+\alpha s_e)\,d\theta ,
\end{equation}
and, for real $\gamma$, write $\langle R^\gamma_S\rangle_{U(1),H}$ for the ratio $\int\prod_eR_e(\phi_e+\gamma s_e)\big/\int\prod_eR_e(\phi_e)$
on a graph $H$.

Finally, $H_n$ is the finite graph obtained from $\Lambda_n^*$ by the construction of the graph $\Gp$ of Definition~\ref{def:Gprime}:
in every square $Q$ of $\Lambda_n^*$ a new vertex $v_Q$ is joined to the upper-left corner $ul$ and the lower-right corner $lr$;
the edges of $\Lambda_n^*$ carry the weight $C$ (the piece $C$ of $R$) and both halves of each diagonal path $ul-v_Q-lr$ carry the weight
$A$. Its bounded faces inside a square $Q$ are $F_{\mathrm{lo}}(Q)$ and $F_{\mathrm{up}}(Q)$. Let
$\Lambda^H_n:=\{F_{\mathrm{lo}}(Q),F_{\mathrm{up}}(Q):Q\text{ a square of }\Lambda_n^*\}$ and let $\mu^R_n:=\gamma_{\Lambda^H_n}(\cdot,0)$ be
the height measure on the collapsed dual $\Gp{}^\dagger_c$ (the honeycomb $\hc$) with potential $V_C$ on edges crossing $\Z^2$-edges and
$2V_A$ on edges crossing diagonal paths. $Q_0$ is the square of $\Lambda_n^*$ containing the primal site $0$, and $x_0:=F_{\mathrm{up}}(Q_0)$.
\begin{figure}[ht]\centering
\includegraphics[width=0.86\textwidth]{fig_chain.pdf}
\caption{Left: the box $\Lambda_4$ with its outer layer (open circles), the path $P$ from $0$ to the outer layer, the dual edges $S$
crossing it (red), the square $Q_0$ of $\Lambda_4^*$ that contains the site $0$ (dashed) and the face $x_0=F_{\mathrm{up}}(Q_0)$ (shaded).
Right: a square $Q$ with its corners, the added vertex $v_Q$, the diagonal path $ul\,v_Q\,lr$ (blue), the sides $e_B$, $e_L$ and the two
faces $F_{\mathrm{lo}}(Q)$ (shaded) and $F_{\mathrm{up}}(Q)$.}\label{fig:cp-chain}
\end{figure}

\steps{DEF.YCMP, DEF.YHC}

\subsection{The comparison chain}\label{cp:sec-chain}

The paragraphs of this subsection follow the six links of the second list in Section~\ref{sec:overview} in order, for the state with
boundary condition $0$; the passage to every Gibbs state and to every non-trivial harmonic follows in the next two subsections.

\begin{theorem}[The comparison chain]\label{thm:chain}
Let $q\ge3$, $K>0$, $\boldsymbol a=(a_j)$ with $a_j\ge0$, and let $R=P_AP_C$ be a reference satisfying (EX$'$) and (C0$'$)$(q,K,\boldsymbol a;R)$. Then, with $W:=W_{K,\boldsymbol a}$, for every
$n\ge1$
\begin{equation}\label{cp:eq-chain}
m_n=\langle\cos\theta_0\rangle^{0,\mathrm{in}}_{\Lambda_n,W}\ \le\ E_{\mu^R_n}\Bigl[\cos\frac{2\pi h(x_0)}{q}\Bigr]
\ \le\ \frac{1}{2\sin(\pi/q)\,E_{\mu^R_n}|h(x_0)|},
\end{equation}
and $E_{\mu^R_n}|h(x_0)|\to\infty$. Hence $\lim_nm_n=0$, and the pure model has $m(K')=0$ for every $0<K'\le K$.
\steps{C.OPP}
\end{theorem}

The proof is a sequence of links, stated as lemmas in the order in which they are used. The realisation of $U_R$ and of $R$ by
networks of Ginibre-type bonds, and the passage to the limit in such networks, are in Appendix~\ref{app:ginibre}
(Lemmas~\ref{cp:lem-N2}, \ref{cp:lem-N3}).

\paragraph{Decoration.} The condition (C0$'$) is exactly what is needed to write the weight $W$ as the reference weight $U_R$ convolved with a
non-negative weight $G_R$; the clock model then becomes a mixture over random shifts of the reference model.

\begin{lemma}[Decoration]\label{cp:lem-O1}
Under (C0$'$)$(q,K,\boldsymbol a;R)$, $W_{K,\boldsymbol a}=U_R\ast_qG_R$ with $G_R\ge0$. Hence on every finite graph the $W_{K,\boldsymbol a}$-model is the marginal on $n$ of
the model with bond variables $j_e\in\Z_q$ (orientation fixed per bond) and weight $\prod_eG_R(j_e)\,U_R(n_x-n_y-j_e)$.
\steps{C.O1}
\end{lemma}

\begin{proof}
$\widehat U_R(k)=\sum_mr(m)\omega^{-km}=R(-2\pi k/q)=u_R(k)$ since $R$ is even, and $u_R>0$ (Lemma~\ref{cp:lem-PI}). $W$ is real and
symmetric, so $\widehat W$ and the quotient $\widehat W/u_R$ are real and symmetric, and
$G_R(j)=c_j/q=q^{-1}\sum_k(\widehat W/u_R)(k)\,\omega^{kj}$, i.e.\ $\widehat G_R=\widehat W/u_R$. Then $\widehat{U_R\ast_qG_R}=\widehat W$; invert. $G_R\ge0$ is (C0$'$). Summing over $j$ the product
factorises bond by bond into $\prod_e(U_R\ast_qG_R)(n_x-n_y)=\prod_eW(n_x-n_y)$.
\steps{C.O1, C.PI}
\end{proof}

\paragraph{Shifts.} A fixed shift $j_e$ on a bond is realised as a phase on an auxiliary Ginibre-type bond whose coupling is then sent
to infinity (proof of Lemma~\ref{cp:lem-O3}); Lemma~\ref{lem:A} says that phases cannot raise correlations.

\begin{lemma}[Shifts cannot raise $U_R$-correlations]\label{cp:lem-O3}
Let $q\ge3$ and $R$ a reference. For every finite graph with bond weights $U_R(n_x-n_y-j_e)$, every shift $j\in\Z_q^E$, all vertices
$x,y$ and every integer $l$:
\[
\bigl|\langle\omega^{l(n_x-n_y)}\rangle_{U_R,j}\bigr|\ \le\ \langle\cos(l(\theta_x-\theta_y))\rangle_{U_R,0}.
\]
\steps{C.O3}
\end{lemma}

\begin{proof}
Replace every bond $e=(x\to y)$ by the series network of Lemma~\ref{cp:lem-N2}(b) joined to $y$ and to a new $\Z_q$-vertex $x'$, and add
a shift bond $x-x'$ of coupling $J$ carrying the phase $2\pi j_e/q$ on its own frequency vector $e_x-e_{x'}$. Every vertex that is to become $\Z_q$-valued (old vertices, the vertices $x'$, chain vertices, cable endpoints, junctions and
endpoints of Poisson bonds) is taken circle-valued for the moment and carries the term $h\cos(q\theta_v)$, $h\ge0$, in both models;
cable-internal vertices are circle-valued and carry no such term. All terms are then $J_A\cos(M_A\cdot\theta)$ with $J_A\ge0$: cable and chain bonds,
the Poisson couplings $J^q_j>0$ of Lemma~\ref{cp:lem-poisson}(c), the shift bonds, and $h$. The shifted and the unshifted networks
differ only by the phases on the shift bonds, so Lemma~\ref{cp:lem-N3} (its first claim, with $M_0=l(e_x-e_y)$ and any $\psi_0$) gives
$\langle\cos(l(\theta_x-\theta_y))\rangle_{\mathrm{unshifted}}\ge\langle\cos(l(\theta_x-\theta_y)-\psi_0)\rangle_{\mathrm{shifted}}$.
Now take the limits one after another: $h\to\infty$ (Lemma~\ref{cp:lem-N3}(i)), which makes these vertices $\Z_q$-valued; then
$J\to\infty$ (Lemma~\ref{cp:lem-N3}(ii); both endpoints of a shift bond are now $\Z_q$-valued and its phase is a multiple of $2\pi/q$,
so the limit is the exact indicator $n_{x'}=n_x-j_e$); then $N\to\infty$ (Lemma~\ref{cp:lem-N3}(iii)). The Poisson bonds of
Lemma~\ref{cp:lem-N2}(b) are exact, so no limit in $M$ occurs. The networks become the $U_R$-models with shifts $0$ and $j$, and the
inequality holds for every $\psi_0$. Choosing
$\psi_0:=\arg\langle\omega^{l(n_x-n_y)}\rangle_{U_R,j}$ (any $\psi_0$ if this expectation is $0$) turns its right side into the modulus.
\steps{C.O3, C.N2B, C.N3, C.N8C}
\end{proof}

\begin{lemma}[$W$-correlations below $U_R$-correlations]\label{cp:lem-O4}
Under (C0$'$)$(q,K,\boldsymbol a;R)$, $q\ge3$, on every finite graph and for every integer $l$,
with $W:=W_{K,\boldsymbol a}$: $\langle\cos(l(\theta_x-\theta_y))\rangle_{W}\le\langle\cos(l(\theta_x-\theta_y))\rangle_{U_R}$. In particular
$m_n(W)\le m_n(U_R):=\langle\cos(\theta_0-\theta_g)\rangle_{G_n,U_R}$ and
$m^{(l)}_n(W)\le\mathrm{Re}\,\langle\omega^{l(n_0-n_g)}\rangle_{G_n,U_R}$.
\steps{C.O4}
\end{lemma}

\begin{proof}
On $G_n$ with free boundary the law is invariant under the global shift $n\mapsto n+c$, so $\langle\cos(l(\theta_0-\theta_g))\rangle_{G_n}$
equals its value with $n_g$ fixed to $0$, which is $m^{(l)}_n$ (contracting the outer layer, fixed to $0$, to $g$; the loops at $g$
carry the constant $W(0)$). By Lemma~\ref{cp:lem-O1} the $W$-expectation of $\omega^{l(n_x-n_y)}$ is
$\sum_j\pi(j)\langle\omega^{l(n_x-n_y)}\rangle_{U_R,j}$ with $\pi(j)\propto\prod_eG_R(j_e)Z_{R,j}\ge0$ ($Z_{R,j}>0$ since $U_R>0$) and
$\sum_j\pi(j)=1$. Taking real parts and using Lemma~\ref{cp:lem-O3},
$\langle\cos(l(\theta_x-\theta_y))\rangle_W\le\sum_j\pi(j)|\langle\omega^{l(n_x-n_y)}\rangle_{U_R,j}|\le\langle\cos(l(\theta_x-\theta_y))\rangle_{U_R,0}$.
\steps{C.O4, C.O1, C.O3, C.PI}
\end{proof}

\paragraph{Duality with a twist.} The two-point function of the $U_R$-model on $G_n$ is turned into a twisted ratio of the dual
$\Z_q$-model, whose weight is the Fourier transform $u_R$ of $U_R$. This is the duality of Kramers and Wannier~\cite{KW41} in its form for $\Z_q$
models~\cite{WW76}; see the review of Savit~\cite{Sav80}.

\begin{lemma}[Kramers--Wannier with flux $l$]\label{cp:lem-O5}
For every integer $l$, $\langle\omega^{l(n_0-n_g)}\rangle_{G_n,U_R}=\langle R^{(l)}_S\rangle^{\mathrm{free}}_{\Lambda_n^*,u_R}$, the
expectation in the free-boundary $\Z_q$-model on $\Lambda_n^*$ with weight $u_R(d)$ per dual edge; the value is real. For $l=1$:
$\langle\omega^{n_0-n_g}\rangle_{G_n,U_R}=\langle R_S\rangle^{\mathrm{free}}_{\Lambda_n^*,u_R}$.
\steps{C.O5L, C.O5}
\end{lemma}

The proof is the standard computation of duality: a character expansion turns the sum over spins into a sum over $\Z_q$-flows with
divergence $-l$ at $0$ and $l$ at $g$, each of which is $l$ times the unit flow along $P$ from $g$ to $0$ plus a coboundary of a function on the faces
(Euler's formula makes this exact); the flux $l$ through $P$ becomes the shift by $l$ on the dual edges of $S$.

\begin{proof}
Insert $U_R(d)=q^{-1}\sum_ku_R(k)\omega^{kd}$ on every edge of $G_n$. Summing each $n_v$ over $\Z_q$ forces the $\Z_q$-flow $k$ to have
divergence (outgoing minus incoming) $-l(\delta_0-\delta_g)$; $l$ times the unit flow $k_P$ along $P$ from $g$ to $0$ has this
divergence, and two such flows differ by a divergence-free flow. Orient the edges of $P$ from $g$ to $0$, put
$(\delta^*m)_e:=m(\text{face left of }e)-m(\text{face right of }e)$, and orient each dual edge $e^*$ from the face right of $e$ to the
face left of $e$, so that $(\delta^*m)_e$ is the difference $d_{e^*}$ along $e^*$; this fixes the orientation of the dual edges of $S$
in~\eqref{cp:eq-RS}. (The opposite orientation of $S$ turns $+l$ into $-l$ below; since $u_R$ is even, the substitution $m\mapsto-m$
shows that the value is the same.)
$G_n$ is connected and planar with $(2n)^2$ faces, and Euler's formula gives $|E|-|V|+1=|F|-1$. The coboundaries
$\delta^*m$ of $\Z_q$-valued functions $m$ on the faces are divergence-free, and $m\mapsto\delta^*m$ has the $q$ constants as kernel
(the dual is connected); so there are $q^{|F|-1}$ coboundaries, which is the number $q^{|E|-|V|+1}$ of divergence-free flows. Hence every
admissible $k$ is $lk_P+\delta^*m$ for exactly $q$ functions $m$, and
$\prod_eu_R(k_e)=\prod_{e^*}u_R((\delta^*m)_{e^*}+l\,\mathbf 1[e^*\in S])$. The same computation with $l=0$ gives the denominator,
and the ratio is the claim. Since $u_R>0$ the dual weights define a probability measure, and the ratio is the expectation under it of
the positive function $R^{(l)}_S$ of~\eqref{cp:eq-RS} (with $d_{e^*}=(\delta^*m)_{e^*}$); so the value is real, indeed positive.
\steps{C.O5L, C.O5, C.PI}
\end{proof}

\paragraph{The $\Z_q$ twist below the $U(1)$ twist.} The dual $\Z_q$-model has the circle function $R$ sampled at the angles
$2\pi k/q$. Pinning circle spins to the $q$-th roots of unity by a field $h\cos(q\theta)$, and letting $h$ grow from $0$ to $\infty$,
can only decrease a twisted partition-function ratio; this compares the $\Z_q$ twist with the $U(1)$ twist.

\begin{lemma}[$\Z_q$ twist below $U(1)$ twist]\label{cp:lem-O6}
For a finite graph with edge weights $R_e$, each a product of pieces, integer twists $s_e$ and $\alpha=2\pi/q$:
\[
\frac{Z^{\Z_q}(s)}{Z^{\Z_q}(0)}\ \le\ \frac{Z^{U(1)}(s)}{Z^{U(1)}(0)}.
\]
On $\Lambda_n^*$ with $R_e=R$ and $s=l\mathbf 1_S$ ($l$ an integer):
$\langle R^{(l)}_S\rangle_{\Z_q,u_R}\le\bigl\langle\prod_{e\in S}R(\phi_e+l\alpha)/R(\phi_e)\bigr\rangle_{U(1),R}$.
\steps{C.O6}
\end{lemma}

In the proof, the derivative in the pinning strength $h$ of the logarithm of the twisted ratio is a sum of differences of expectations
of $\cos(q\theta_v)$ with and without phases, each non-positive by the phase lemma (Lemma~\ref{lem:A}); so the $\Z_q$ twist ($h=\infty$)
is at most the $U(1)$ twist ($h=0$). The rest realises approximations of each weight $R_e$ by Ginibre-type bonds, to which the phase lemma applies, and passes to the limit.

\begin{proof}
Fix $(N,M)$ and realise each $R_e$ by the circle network of Lemma~\ref{cp:lem-N2}(a), with effective weight $R_{e,N,M}$. Put
$h\cos(q\theta_v)$ on every vertex of the graph (not on cable vertices). The twisted network has the same terms, with the phase
$\alpha s_e$ on the first bond of each cable of $e$ and on the XY bond of $e$, and the phase $m\alpha s_e$ on harmonic $m$ of each
truncated Poisson bond of $e$. A cable weight is a circle convolution and depends only on the total increment, so the twisted network
has effective weight $R_{e,N,M}(\phi+\alpha s_e)$ on $e$. Both networks are finite Ginibre-type circle models with the same couplings, the
twisted one with phases on some terms.

Let $f(h):=\log Z^{\mathrm{tw}}_h-\log Z_h$. It is smooth, with $f'(h)=\sum_v(\langle\cos q\theta_v\rangle^{\mathrm{tw}}_h-\langle\cos
q\theta_v\rangle_h)$, and Lemma~\ref{lem:A} applied term by term (equal couplings, $M_0=qe_v$, $\psi_0=0$) gives
$\langle\cos q\theta_v\rangle_h\ge\langle\cos q\theta_v\rangle^{\mathrm{tw}}_h$; so $f$ is non-increasing. Integrating out the cable
vertices, $Z_h=\int g(\theta_V)\exp(h\sum_v\cos q\theta_v)\,d\theta_V$ with $g=\prod_eR_{e,N,M}(\theta_x-\theta_y)$ continuous and positive,
and likewise for the twisted network. At $h=0$, $f$ is the logarithm of the $U(1)$ ratio with the weights $R_{e,N,M}$. As
$h\to\infty$ the normalised single-site measures converge weakly to the uniform measure on the points $2\pi k/q$
(Lemma~\ref{cp:lem-weak}), so $f(h)$ converges to the logarithm of the $\Z_q$ ratio with the weights $R_{e,N,M}(2\pi d/q)$. Since $f$ is
non-increasing, $f(\infty)\le f(0)$.

Up to positive constants, which cancel in both ratios, $R_{e,N,M}\to R_e$ uniformly with uniformly small logarithmic error
(Lemma~\ref{cp:lem-N2}(a)), and all these functions are bounded below by positive constants (Lemma~\ref{cp:lem-PI} for the limit, the
error bound for the approximants). Both sides are finite sums or integrals of products of such functions at shifted arguments, so they
converge (Lemma~\ref{cp:lem-N3}(iii), (iv)) and the inequality survives. For $s=l\mathbf 1_S$ on $\Lambda_n^*$ the left ratio is
$\langle\prod_{e\in S}R(2\pi(d_e+l)/q)/R(2\pi d_e/q)\rangle=\langle R^{(l)}_S\rangle$ because $u_R(k)=R(2\pi k/q)$, and the right one is the
$U(1)$ expectation of $\prod_{e\in S}R(\phi_e+l\alpha)/R(\phi_e)$.
\steps{C.O6, C.O6.1, C.O6.2, C.O6.3, C.N2A, C.N3, T.A, T.Aq, C.PI}
\end{proof}

\paragraph{Passage to the decorated graph.} In the $U(1)$ model on $\Lambda_n^*$ every edge carries $R=A\cdot C$. We split each edge
into an $A$-copy and a $C$-copy, and move the $A$-copies of the bottom and left edges of every square onto a diagonal path through a new
vertex, as in the construction of $\Gp$ (Definition~\ref{def:Gprime}); the twisted ratio does not decrease.

\begin{lemma}[The $\Gp$ operations raise the $U(1)$ twist]\label{cp:lem-O7}
For every real $\gamma$,
\[
\Bigl\langle\prod_{e\in S}\frac{R(\phi_e+\gamma)}{R(\phi_e)}\Bigr\rangle_{U(1),R,\Lambda_n^*}\ \le\ \langle R^\gamma_{S_H}\rangle_{U(1),H_n},
\]
where on $H_n$ every $C$-copy and every $A$-copy carries the twist of its parent edge ($\gamma$ on the copies of the edges of $S$).
\steps{C.O7}
\end{lemma}

The proof is the argument of Lemma~\ref{lem:cmpGprime} with twists. By the phase lemma, the twisted ratio cannot decrease when the
coupling of a bond is lowered; the attachment of the new vertex is exact in the limit of infinite coupling (the von Mises limit), and
the subsequent removal of that bond and of the $A$-parts at the edge of the box are decreases of couplings.

\begin{proof}
Realise every bond by its circle network at finite $(N,M)$ (Lemma~\ref{cp:lem-N2}(a)). For every bond $i$, with coupling $J_i$, frequency
vector $M_i$ and twist phase $\gamma_is_i$,
\[
\frac{d}{dJ_i}\log\frac{Z^{\mathrm{tw}}}{Z}=\langle\cos(M_i\cdot\theta+\gamma_is_i)\rangle^{\mathrm{tw}}-\langle\cos M_i\cdot\theta\rangle\ \le\ 0
\]
by Lemma~\ref{lem:A} (equal couplings, test vector $M_i$ with the term's own phase). So lowering any coupling does not decrease the ratio.

In every square $Q$ of $\Lambda_n^*$ we perform three operations. (1) Split $R=A\cdot C$ into a parallel $A$-edge and $C$-edge, both
carrying the parent twist; this is exact, since $R(\phi+\gamma)=A(\phi+\gamma)C(\phi+\gamma)$. (2) Attach a new vertex $v_Q$ by an
untwisted XY bond of coupling $J$ to the lower-left corner $z$ of $Q$, and move the $z$-terminals of the $A$-copies of the bottom edge
$e_B(Q)$ and the left edge $e_L(Q)$ to $v_Q$; as $J\to\infty$ the ratio tends to its value before (2) (the von Mises limit,
Lemma~\ref{cp:lem-N3}(ii)). (3) Lower $J$ to $0$; the ratio does not decrease. On the top-row and right-column edges of the box, which are
not $e_B$ or $e_L$ of a square of the box, we then remove the $A$-part: lower $x_A$ to $0$, each Poisson coupling $J_m(r_{A,i})$,
$m\le M$, to $0$, and the coupling of one bond of the $A$-cable to $0$ (the dangling rest integrates to a constant); each is a decrease of
a coupling. The result is $H_n$. Finally let $N,M\to\infty$ (Lemma~\ref{cp:lem-N3}).
\steps{C.O7, C.N2A, C.N3, T.A, P.VMK}
\end{proof}

\paragraph{The height representation.} On $H_n$ the twisted ratio is, by planar duality for general weights
(Lemma~\ref{cp:lem-N4}), the characteristic function of a single height.

\begin{lemma}[The twist on $H_n$ is a function of one height]\label{cp:lem-O8}
For every real $\gamma$, $\langle R^\gamma_{S_H}\rangle_{U(1),H_n}=E_{\mu^R_n}[\cos(\gamma h(x_0))]$.
\steps{C.O8}
\end{lemma}

The proof has two parts. The twist placed on the copies of the edges of $S$ has non-zero circulation only around the face $x_0$ and
the outer face, so by Lemma~\ref{cp:lem-N4} the twisted ratio is the characteristic function of the single height $h(x_0)$; and the
dual weights are those of $\mu^R_n$, because the two $A$-edges of a diagonal path carry the same flow and so give the square $p_A^2$.

\begin{proof}
$H_n$ is finite and planar with bond weights $C$ and $A$, whose coefficients are positive, symmetric and summable
(Lemma~\ref{cp:lem-PI}). Lemma~\ref{cp:lem-N4} gives $\langle R^\gamma_{S_H}\rangle=E[\cos(\gamma\sum_fc_fh(f))]$, where $c_f$ is the
circulation around the face $f$ of the twist cochain: $s(C\text{-copy of }e):=\mathbf 1_S(e)$, $s(v_Q\to lr):=\mathbf 1_S(e_B(Q))$,
$s(v_Q\to ul):=\mathbf 1_S(e_L(Q))$, with $e_B$, $e_L$ oriented $ll\to lr$, $ll\to ul$; here $\mathbf 1_S$ and $s$ are signed cochains (the value on the reversed edge is the negative), so the two displayed values are the signed values of the parent edges in these orientations. Inside a square $Q$ the faces of $H_n$ are
$F_{\mathrm{lo}}(Q)$ and $F_{\mathrm{up}}(Q)$. Around $F_{\mathrm{lo}}(Q)$ ($ll\to lr\to v_Q\to ul\to ll$) the circulation is
$s(e_B)-s(e_B)+s(e_L)-s(e_L)=0$; around $F_{\mathrm{up}}(Q)$ ($ul\to v_Q\to lr\to ur\to ul$) it is $-s(e_L)+s(e_B)+s(\mathrm{right})-s(\mathrm{top})$,
the circulation $c(Q)$ of $Q$ on $\Lambda_n^*$. On $\Lambda_n^*$ the circulation of $\mathbf 1_S$ is $\pm(\delta_{Q_0}-\delta_{\mathrm{outer}})$:
the squares of $\Lambda_n^*$ have the interior primal vertices as centres, each interior vertex of $P$ other than $0$ has two $S$-edges of
opposite sign, and the endpoint $g$ of $P$ lies in the outer face; the sign is irrelevant for the cosine. So on $H_n$,
$c=\pm(\delta_{x_0}-\delta_{\mathrm{outer}})$, and $h(\mathrm{outer})=0$.

It remains to identify the height law. The two $A$-edges of a diagonal path are in series through $v_Q$; in the dual they are two
parallel edges between $F_{\mathrm{lo}}(Q)$ and $F_{\mathrm{up}}(Q)$, carry the same flow when both are oriented along the path
$ul\to v_Q\to lr$ (opposite flows with the orientations $v_Q\to ul$, $v_Q\to lr$ used above; since $p_A$ is even this does not matter)
and give the factor $p_A(k)^2=e^{-2V_A(k)}$; the
$C$-edges give $p_C=e^{-V_C}$; the top-row and right-column edges carry $C$ only. Faces outside the box form the outer face, at height $0$.
So the height law is $\gamma_{\Lambda^H_n}(\cdot,0)=\mu^R_n$.
\steps{C.O8, C.N4, C.PI, G.HC}
\end{proof}

\paragraph{Log-concavity and the bound $1/(2E|h|)$.} The characteristic function of a symmetric unimodal law on $\Z$ is controlled by its
mass at $0$, and for a log-concave law that mass is controlled by the first absolute moment.

\begin{lemma}[Abel bound]\label{cp:lem-O9A}
Let $f$ be a symmetric probability law on $\Z$, non-increasing in $|a|$, $X\sim f$ and $p:=f(0)$. For every real $\beta\notin2\pi\Z$,
$|Ee^{i\beta X}|\le p/|\sin(\beta/2)|$.
\steps{C.O9A}
\end{lemma}

\begin{proof}
Since $f$ is summable and monotone in $|a|$, $f(a)=\sum_{r\ge|a|}(f(r)-f(r+1))$ with non-negative terms. Exchanging the summations
(the weights are non-negative and $\sum_r(2r+1)(f(r)-f(r+1))=1$),
\[
Ee^{i\beta X}=\sum_{r\ge0}(f(r)-f(r+1))D_r(\beta),\qquad D_r(\beta):=\sum_{|a|\le r}e^{i\beta a}=\frac{\sin((r+\frac12)\beta)}{\sin(\beta/2)} .
\]
So $|D_r|\le1/|\sin(\beta/2)|$, and $\sum_{r\ge0}(f(r)-f(r+1))=f(0)=p$.
\steps{C.O9A}
\end{proof}

\begin{lemma}[Concentration bound]\label{cp:lem-O9B}
Let $f$ be a symmetric law on $\Z$ with $f>0$ and $\log f$ concave, $X\sim f$ and $p:=f(0)$. Then
$p\,E|X|\le\frac12(1-p^2)$; in particular $p\le1/(2E|X|)$.
\end{lemma}

\begin{proof}
Let $k,r\ge1$ be integers. Concavity of $\log f$ on the points $0<k,r<k+r$ gives
$\log f(k)\ge\frac{r}{k+r}\log f(0)+\frac{k}{k+r}\log f(k+r)$ and the same with $k$ and $r$ exchanged; adding the two,
\[
f(0)\,f(k+r)\ \le\ f(k)\,f(r)\qquad(k,r\ge1).
\]
Sum over all $k,r\ge1$; all terms are non-negative. On the right, $\bigl(\sum_{k\ge1}f(k)\bigr)^2=\bigl(\frac{1-p}2\bigr)^2$ by
symmetry. On the left, each $m\ge2$ occurs as $k+r$ exactly $m-1$ times, so the sum is
$p\sum_{m\ge1}(m-1)f(m)=p\bigl(\frac12E|X|-\frac{1-p}2\bigr)$. Hence
$\frac p2E|X|\le\frac{(1-p)^2}4+\frac{p(1-p)}2=\frac{1-p^2}4$.
\end{proof}

The bound is attained by the two-sided geometric laws $f(k)=\frac{1-t}{1+t}\,t^{|k|}$, $0<t<1$, for which both sides equal
$2t/(1+t)^2$.

\begin{lemma}[Log-concavity of $h(x_0)$]\label{cp:lem-O9}
For a reference $R$ and $n\ge1$, the law of $h(x_0)$ under $\mu^R_n$ is symmetric, positive and log-concave; hence
Lemmas~\ref{cp:lem-O9A} and~\ref{cp:lem-O9B} apply to it.
\steps{C.O9}
\end{lemma}

\begin{proof}
The honeycomb $\Gp{}^\dagger_c$ is connected and $3$-regular, $\Lambda^H_n$ is a finite proper subset of its vertices with finitely
many incident edges, and the potentials $V_C$, $2V_A$ are convex and symmetric with summable $e^{-V}$ (Lemma~\ref{cp:lem-N5}). Lemma~\ref{lem:S}
gives positivity and log-concavity of the law, and Corollary~\ref{cor:T} its symmetry and monotonicity in $|a|$.
\steps{C.O9, G.S, G.T, C.N5, G.HC}
\end{proof}

\paragraph{Delocalisation for the reference.} It remains to show that $E_{\mu^R_n}|h(x_0)|\to\infty$. The honeycomb with the potentials
$V_C$, $2V_A$ is the graph of Theorem~\ref{thm:D}, (EX$'$) is its excitation hypothesis, and its association hypothesis (AF) follows,
as for the XY potentials in Proposition~\ref{prop:AF}, from the lattice condition of Lammers and Ott~\cite{LO21} on a subdivided graph.

\begin{lemma}[(AF) for the composite honeycomb]\label{cp:lem-N6}
Let $R=P_AP_C$ be a reference. On $\Gp{}^\dagger_c$ with the potential $V_C$ on edges crossing $\Z^2$-edges and $2V_A$ on edges
crossing diagonal paths, for every finite set $\Lambda$ of vertices the law of $|\phi|$ under $\mu_\Lambda:=\gamma_\Lambda(\cdot,0)$ is
positively associated, for increasing $F,G:\Z_{\ge0}^\Lambda\to[0,\infty)$ with finite expectations.
\steps{C.N6}
\end{lemma}

\begin{proof}
Subdivide: replace each $V_C$-edge by a path through new vertices carrying in series one Gaussian sub-edge (potential $k^2/(2b_C)$) if
the Villain factor is present, $\lceil x_C\rceil$ Bessel sub-edges of parameter $x_C/\lceil x_C\rceil\le1$ if $x_C>0$, and one sub-edge
$\lambda_i|k|$, $\lambda_i=\log(1/r_i)$, per Poisson factor; replace each $2V_A$-edge by two internally disjoint such paths for the
piece $A$, except that if the $A$-path has a single sub-edge with potential $V_s$ the two parallel copies are replaced by one edge with
potential $2V_s$. The subdivided graph $G_s$ is connected, locally finite and simple. Summing the intermediate heights of a path gives
the convolution of the sub-edge weights, $\mathrm{DG}_b\ast I_\cdot(y)\ast\dots\ast g_{r_i}=p$ (Bessel weights convolve as Skellam laws,
$I_\cdot(y)\ast I_\cdot(y')=I_\cdot(y+y')$), and the two parallel $A$-paths (or the merged edge) give $p_A^2=e^{-2V_A}$. Edges with both
ends outside $\Lambda$ have their subdivision vertices at $0$; so with $\Lambda_s:=\Lambda$ together with the subdivision vertices of
edges with an endpoint in $\Lambda$, the restriction to $\Lambda$ of $\gamma_{\Lambda_s}(\cdot,0)$ on $G_s$ is $\mu_\Lambda$.

Every sub-edge potential is a symmetric super-Gaussian potential function in the sense of~\cite[Def.~2.3]{LO21}: the Gaussian one has
constant second difference $1/b$, the Bessel one with parameter $\le1$ by Lemma~\ref{cp:lem-SGB}, the linear one by
Lemma~\ref{cp:lem-poisson}(d); so is twice such a potential. The lattice condition of Lammers and Ott~\cite[Thm.~2.8]{LO21}, which does
not require shift invariance, applies on $G_s$ with $\psi=0$ and the finite strict subset $\Lambda_s$: $|\phi|$ satisfies the FKG lattice
condition under $\gamma_{\Lambda_s}(\cdot,0)$. The measure $\gamma_{\Lambda_s}(\cdot,0)$ is normalisable (Lemma~\ref{lb:lem:S1}: $G_s$ is connected, $\Lambda_s$ is a finite strict
subset, and the sub-edge potentials are convex with summable $e^{-V}$), and every configuration has positive weight, the potentials
being finite. Conditioned on $|\phi|\le M$ on $\Lambda_s$ the law of $|\phi|$ is therefore strictly positive on
$\{0,\dots,M\}^{\Lambda_s}$, and it inherits the lattice condition (the event is a sublattice); a finite product of chains is a finite
distributive lattice, so the FKG inequality~\cite[Prop.~1]{FKG71} gives positive association: with $B_M:=\{|\phi|\le M\text{ on }\Lambda_s\}$,
$E[FG\mathbf 1_{B_M}]\,\PP(B_M)\ge E[F\mathbf 1_{B_M}]\,E[G\mathbf 1_{B_M}]$ for increasing $F,G\ge0$. As $M\to\infty$ each term converges by
monotone convergence ($F,G\ge0$), which gives $E[FG]\ge E[F]E[G]$ (trivially if $E[FG]=\infty$). Increasing functions of $|\phi|$ on $\Lambda$ are increasing functions of $|\phi|$ on $\Lambda_s$.
\steps{C.N6, C.LO28, C.FKG, C.SGB, C.N8D, C.N5.2, G.HC, P.FKG71, G.LAT, G.S1}
\end{proof}

\begin{proposition}[Delocalisation of the composite honeycomb]\label{prop:delocRef}
Let $R$ be a reference satisfying (EX$'$). Then $E_{\mu^R_n}|h(x_0)|\to\infty$ as $n\to\infty$.
\steps{C.P35}
\end{proposition}

The proof is that of Proposition~\ref{prop:delocGprime} with the composite potentials $V_C$ and $2V_A$: the delocalisation theorem
gives a vertex whose mean absolute height is unbounded, volume monotonicity lets the sets $\Lambda^H_n$ reach it, and the gradient
bound moves the divergence to $x_0$.

\begin{proof}
The honeycomb $\Gp{}^\dagger_c$ is the graph $\hc$ of Theorem~\ref{thm:D}, and the family $\{V_C,2V_A\}$ is invariant under its
$\Z^2$-action and consists of finite, symmetric, convex potentials with summable $e^{-V}$ (Lemma~\ref{cp:lem-N5}). The excitation
hypothesis (EX) of Theorem~\ref{thm:D} is $V_C(\pm1)-V_C(0)=-\log\rho_C\le\log2$ and $2V_A(\pm1)-2V_A(0)=-2\log\rho_A\le\log2$, i.e.
$\rho_C\ge1/2$ and $\rho_A^2\ge1/2$: this is (EX$'$). The association hypothesis (AF) is Lemma~\ref{cp:lem-N6}; it is stated for
non-negative increasing functions, and for bounded increasing $F,G$ we apply it to $F+c$, $G+c$ with a constant $c$, which changes
neither side of the covariance inequality. Theorem~\ref{thm:D} gives a vertex $x$ with $\sup_\Lambda E_{\mu_\Lambda}|h(x)|=\infty$.

With (AF), $\Lambda\mapsto E_{\mu_\Lambda}|h(y)|$ is non-decreasing along finite sets $\Lambda\ni y$, for every vertex $y$
(\emph{volume monotonicity}): for $T\ge1$ the function $\min(\xi_y,T)$ of $(\xi,\omega)$ is bounded and increasing, so
Lemma~\ref{D:lem:S2b} gives $E_{P_\Lambda}\min(\xi_y,T)\le E_{P_{\Lambda'}}\min(\xi_y,T)$ for $\Lambda\subset\Lambda'$; by
Proposition~\ref{D:prop:S1}(iv) these are $E_{\mu_\Lambda}\min(|h(y)|,T)$ and $E_{\mu_{\Lambda'}}\min(|h(y)|,T)$, and we let
$T\to\infty$ by monotone convergence. Moreover $\Lambda^H_n$ increases with $n$ and exhausts the vertex set (the squares of $\Lambda_n^*$ have centres in $\Lambda_{n-1}$); so
$E_{\mu^R_n}|h(x)|\to\infty$. Fix a path of adjacent faces $x=u_0,\dots,u_m=x_0$. For $n$ large all $u_i$ lie in $\Lambda^H_n$, and
$E|h(x_0)|\ge E|h(x)|-\sum_iE|h(u_{i+1})-h(u_i)|$. Since $\mu^R_n$ is the dual height law of $H_n$ (proof of Lemma~\ref{cp:lem-O8}),
and across a diagonal path the increment is the flow of one $A$-edge, Lemma~\ref{cp:lem-N7} gives
$E|h(u_{i+1})-h(u_i)|\le C:=\max_{e\in\{A,C\}}\sum_l|l|p_e(l)/\min P_e<\infty$ (Lemma~\ref{cp:lem-PI}). So $E|h(x_0)|\ge E|h(x)|-mC\to\infty$.
\steps{C.P35, D.THM, C.N4, C.N5, C.N6, P.MON, D.S2b, D.S1, C.N7, C.O8, C.PI, G.HC}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:chain}]
By Lemma~\ref{cp:lem-O4} (with $l=1$), $m_n(W)\le m_n(U_R)=\mathrm{Re}\langle\omega^{n_0-n_g}\rangle_{G_n,U_R}$, which equals
$\langle R_S\rangle^{\mathrm{free}}_{\Lambda_n^*,u_R}$ by Lemma~\ref{cp:lem-O5}. Lemma~\ref{cp:lem-O6} ($s=\mathbf 1_S$) bounds this by
the $U(1)$ expectation $\langle\prod_{e\in S}R(\phi_e+\alpha)/R(\phi_e)\rangle_{U(1),R,\Lambda_n^*}$, Lemma~\ref{cp:lem-O7} ($\gamma=\alpha$) by
$\langle R^\alpha_{S_H}\rangle_{U(1),H_n}$, and Lemma~\ref{cp:lem-O8} identifies the latter with $E_{\mu^R_n}[\cos(\alpha h(x_0))]$. By
Lemma~\ref{cp:lem-O9} the law of $h(x_0)$ is symmetric, positive and log-concave; Lemma~\ref{cp:lem-O9A} with $\beta=\alpha=2\pi/q\in(0,2\pi)$
gives $E\cos(\alpha h(x_0))\le|Ee^{i\alpha h(x_0)}|\le p/\sin(\pi/q)$ with $p:=\mu^R_n(h(x_0)=0)$, and Lemma~\ref{cp:lem-O9B} gives
$p\le1/(2E|h(x_0)|)$. This is~\eqref{cp:eq-chain}.

By Proposition~\ref{prop:delocRef}, $E_{\mu^R_n}|h(x_0)|\to\infty$; since $m_n\ge0$ (Proposition~\ref{prop:ginibre}(a)), $m_n\to0$. By
Lemma~\ref{cp:lem-shift}, $m_n=\langle\cos\theta_0\rangle^0_{\Lambda_{n-1}}$, so $\lim_n\langle\cos\theta_0\rangle^0_{\Lambda_n,W}=0$ for $W=W_{K,\boldsymbol a}$.
For $0<K'\le K$ the pure model at $K'$ is obtained from $W_{K,\boldsymbol a}$ by lowering Ginibre couplings ($K'\le K$, $a_j\ge0$), and
$\cos\theta_0\in C_+$; so in every box $\langle\cos\theta_0\rangle^0_{\Lambda_n}$ of the pure model at $K'$ is at most that of $W_{K,\boldsymbol a}$
(Proposition~\ref{prop:ginibre}(b)). Hence $0\le m(K')\le0$.
\steps{C.OPP, C.O4, C.O5, C.O6, C.O7, C.O8, C.O9, C.O9A, C.O9B, C.P35, C.SHIFT, T.CONS}
\end{proof}

\subsection{From the $0$-state to all Gibbs states}\label{cp:sec-38}

Theorem~\ref{thm:chain} concerns the state with boundary condition $0$. The phase lemma (Lemma~\ref{lem:A}), in the form for $\Z_q$-valued spins
(Lemma~\ref{cp:lem-Aq}), compares any boundary condition with the boundary condition $0$, and this transfers the result to every Gibbs state.

\begin{corollary}\label{cor:38}
Let $q\ge2$, $K\ge0$, and let $\mu$ be a Gibbs state of the pure $q$-state cosine model on $\Z^2$ at coupling $K$.
\begin{itemize}
\item[(a)] $\mu(\cos(\theta_0-\alpha))\le m(K)$ for every real $\alpha$; hence $|\mu(e^{i\theta_0})|\le m(K)$.
\item[(a$'$)] For every integer $l$, with $m^{(l)}(K):=\lim_\Lambda\langle\cos(l\theta_0)\rangle^0_\Lambda$: $\mu(\cos(l\theta_x-\beta))\le m^{(l)}(K)$
for every site $x$ and every real $\beta$; hence $|\mu(e^{il\theta_x})|\le m^{(l)}(K)$. The limit $m^{(l)}(K)$ exists and does not depend on $x$.
\end{itemize}
\steps{T.38a, T.38a'}
\end{corollary}

\begin{proof}
We prove (a$'$); (a) is the case $l=1$, $x=0$. The limit exists because $\cos(l\theta_0)\in C_+$ (Proposition~\ref{prop:ginibre}(d)). Fix a
box $\Lambda\ni x$ and a boundary configuration $\theta'$. The measure $\langle\cdot\rangle^{\theta'}_\Lambda$ has the terms
$K\cos(\theta_u-\theta_w)$ ($u,w\in\Lambda$) and the boundary terms $K\cos(\theta_u-\theta'_w)$ ($u\in\Lambda$, $w\notin\Lambda$
adjacent); $\langle\cdot\rangle^0_\Lambda$ has the same terms with $\theta'_w=0$. Apply Lemma~\ref{cp:lem-Aq} on $S=\Lambda$ (all
coordinates $\Z_q$-valued) with the $0$-boundary measure as $J$-measure and $\langle\cdot\rangle^{\theta'}_\Lambda$ as $J'$-measure: equal
couplings $K$, phase $0$ on the interior terms and the phases $\theta'_w$ on the boundary terms, $M_0=le_x$, $\psi_0=\beta$. It gives
$\langle\cos(l\theta_x-\beta)\rangle^{\theta'}_\Lambda\le\langle\cos(l\theta_x)\rangle^0_\Lambda$. By the DLR equation,
$\mu(\cos(l\theta_x-\beta))=\int\mu(d\theta')\langle\cos(l\theta_x-\beta)\rangle^{\theta'}_\Lambda\le\langle\cos(l\theta_x)\rangle^0_\Lambda$.
As $\Lambda$ increases along boxes exhausting $\Z^2$ the right side decreases to $\langle\cos(l\theta_x)\rangle^0=\langle\cos(l\theta_0)\rangle^0=m^{(l)}(K)$
(Proposition~\ref{prop:ginibre}(d); the $0$-state is translation invariant). The choice $\beta:=\arg\mu(e^{il\theta_x})$ (any $\beta$ if $\mu(e^{il\theta_x})=0$) gives the bound on
the modulus.
\steps{T.38a, T.38a', T.Aq, T.CONS.d, DEF.GIBBS, DEF.BOX}
\end{proof}

\subsection{All harmonics}\label{cp:sec-harm}

The chain works for the harmonic $l$ in place of $1$: the flux in Lemma~\ref{cp:lem-O5} becomes $l$, the twist angle $l\alpha$, and the
Abel bound is used at $\beta=2\pi l/q$, which is not in $2\pi\Z$ for $l\notin q\Z$. Neither (C0$'$) nor (EX$'$) changes, so no new certificate is needed.

\begin{proposition}[All harmonics]\label{prop:harm}
Let $q\ge3$, $K>0$, $a_j\ge0$, $R$ a reference satisfying (EX$'$) and (C0$'$)$(q,K,\boldsymbol a;R)$, and $l$ an integer not in $q\Z$. Then for every
$n\ge1$
\[
m^{(l)}_n(W_{K,\boldsymbol a})\ \le\ E_{\mu^R_n}\Bigl[\cos\frac{2\pi lh(x_0)}{q}\Bigr]\ \le\ \frac{1}{2\,|\sin(\pi l/q)|\,E_{\mu^R_n}|h(x_0)|},
\]
$\lim_nm^{(l)}_n=0$, and the pure model has $m^{(l)}(K')=0$ for every $0<K'\le K$. Moreover, for $0<K'\le K$ and every $n\ge1$, the pure
model at $K'$ satisfies the finite-volume bound
\[
\langle\cos(l\theta_0)\rangle^0_{\Lambda_n}\ \le\ \frac{1}{2\,|\sin(\pi l/q)|\,E_{\mu^R_n}|h(x_0)|}
\]
(spins outside $\Lambda_n$ fixed to $0$).
\steps{C.H, C.HFV}
\end{proposition}

The proof repeats that of Theorem~\ref{thm:chain} with the harmonic $l$. The only new point is the finite-volume bound, where the box
index is shifted by one and volume monotonicity replaces $\mu^R_{n+1}$ by $\mu^R_n$.

\begin{proof}
By Lemmas~\ref{cp:lem-O4} and~\ref{cp:lem-O5}, $m^{(l)}_n(W)\le\mathrm{Re}\langle\omega^{l(n_0-n_g)}\rangle_{G_n,U_R}=\langle R^{(l)}_S\rangle^{\mathrm{free}}_{\Lambda_n^*,u_R}$.
Lemma~\ref{cp:lem-O6} with $s=l\mathbf 1_S$, Lemma~\ref{cp:lem-O7} with $\gamma=l\alpha$ and Lemma~\ref{cp:lem-O8} with $\gamma=l\alpha$
bound this by $E_{\mu^R_n}\cos(l\alpha h(x_0))$. Since $l\notin q\Z$, $\beta:=l\alpha=2\pi l/q\notin2\pi\Z$, and Lemmas~\ref{cp:lem-O9},
\ref{cp:lem-O9A} and~\ref{cp:lem-O9B} give $|Ee^{i\beta h(x_0)}|\le p/|\sin(\pi l/q)|$ and $p\le1/(2E|h(x_0)|)$. By
Proposition~\ref{prop:delocRef}, $\limsup_nm^{(l)}_n\le0$, and $m^{(l)}_n\ge0$ because $\cos(l\theta_0)\in C_+$; so $m^{(l)}_n\to0$. By
Lemma~\ref{cp:lem-shift} $m^{(l)}_n=\langle\cos(l\theta_0)\rangle^0_{\Lambda_{n-1},W}$, which decreases to its limit
(Proposition~\ref{prop:ginibre}(d)). For $0<K'\le K$, monotonicity in the couplings (Proposition~\ref{prop:ginibre}(b)) gives
$\langle\cos(l\theta_0)\rangle^0_{\Lambda_n}(\text{pure},K')\le\langle\cos(l\theta_0)\rangle^0_{\Lambda_n}(W_{K,\boldsymbol a})$ for every $n$, so
$0\le m^{(l)}(K')\le0$.

For the finite-volume bound, by Proposition~\ref{prop:ginibre}(b), Lemma~\ref{cp:lem-shift} and the first part,
\[
\langle\cos(l\theta_0)\rangle^0_{\Lambda_n}(\text{pure},K')\le\langle\cos(l\theta_0)\rangle^0_{\Lambda_n}(W_{K,\boldsymbol a})
=m^{(l)}_{n+1}(W)\le\frac{1}{2\,|\sin(\pi l/q)|\,E_{\mu^R_{n+1}}|h(x_0)|}.
\] Since
$\Lambda^H_n\subset\Lambda^H_{n+1}$ and (AF) holds (Lemma~\ref{cp:lem-N6}), $E_{\mu^R_{n+1}}|h(x_0)|\ge E_{\mu^R_n}|h(x_0)|$ (the volume monotonicity in the proof of
Proposition~\ref{prop:delocRef}, with $y=x_0\in\Lambda^H_n$), and the latter is positive ($h(x_0)\ne0$ with positive probability, the weights being positive). So the bound with
$\mu^R_n$ is weaker, hence true.
\steps{C.H, C.HFV, C.O4, C.O5L, C.O6, C.O7, C.O8, C.O9, C.O9A, C.O9B, C.P35, C.SHIFT, T.CONS, P.MON, C.N6, D.S2b}
\end{proof}

\section{The finite certificates}\label{sec:cert}

The two halves of the proof need finitely many inequalities between explicit numbers. This section states exactly what is certified,
by what kind of arithmetic, and the one analytic lemma that covers all large $q$. Every inequality listed as certified was checked in
outward-rounded interval or ball arithmetic by at least two independent programs, except where stated (the exact rational comparisons
of Proposition~\ref{prop:rows}(c), (d)); the programs and their output files are named in the corresponding steps of the supplement. The
correctness of those interval libraries and programs is an input of the proof. No digits beyond those of the steps are given.

\subsection{What is certified}\label{cp:sec-what}

This subsection lists the facts that enter the proof by computation: the convolution condition, which is the first link of the right
column of Figure~\ref{fig:proof}; the excitation condition of the reference, which is used in its last link; and the inequality
$\Kst>b_1$, the meeting point of the two halves at the bottom of the figure.

For a row $(q,\Kst,\boldsymbol a,R)$ of Table~\ref{tab:rows}, with exact rational data, the following are certified:
\begin{itemize}
\item[(F1)] $c_n>0$ for all $n\in\Z_q$, i.e.\ (C0$'$)$(q,\Kst,\boldsymbol a;R)$ of Definition~\ref{def:rows}, strictly;
\item[(F2)] $\rho_C\ge1/2$ and (F3) $\rho_A^2\ge1/2$, i.e.\ (EX$'$);
\item[(F4)] $\Kst>b_1$.
\end{itemize}
Both halves of the proof need the excitation of the XY pieces (the lower bound for the potentials on the honeycomb, the absence of
magnetisation for the reference used for $q\ge22$): $\rho(c)\ge1/2$ and $\rho(a)^2\ge1/2$ at the
constants $a=2.0582154$, $c=1.1593200$ of Section~1, with $a+c=b_1$.
Apart from (F1)--(F4) and this excitation, nothing is taken from a computation: convexity, (AF) and positivity of $R$ are proved (Lemmas~\ref{cp:lem-PI},
\ref{cp:lem-N5}, \ref{cp:lem-N6}); (C0$'$) is needed at one coupling $\Kst$ only, because Theorem~\ref{thm:chain} transfers the
conclusion to every $0<K'\le\Kst$.
\steps{DEF.YCERT}

\begin{lemma}[Excitation of the XY pieces]\label{cp:lem-FEX}
With the exact decimals $a=2.0582154$, $c=1.1593200$: $\rho(a)^2-1/2>0$, $\rho(c)-1/2>0$, and $a+c=b_1=3.2175354$. Certified in interval
and ball arithmetic by three programs; one of them gives the enclosures $\rho(a)^2-1/2\in[9.05272446494199\times10^{-10}\pm9.71\times10^{-26}]$
and $\rho(c)-1/2\in[2.52579338414947\times10^{-8}\pm2.37\times10^{-23}]$.
$a+c=b_1$ is exact decimal arithmetic.
\steps{F.EX}
\end{lemma}

Both slacks are small, of order $10^{-9}$ and $10^{-8}$.

\subsection{The rows}\label{cp:sec-rowdata}

This subsection gives the exact data of the rows for $17\le q\le1101$, with certified margins for $q\le25$ and certified positivity for the sweep $26\le q\le1101$; the next subsection covers all larger
$q$ by an analytic bound.

\paragraph{$q=17$.} The weight is $W(d)=\exp(K\cos(2\pi d/17)+a_8\cos(16\pi d/17))$ (one harmonic), and the reference is
$R(\phi)=v_{b_A}(\phi)e^{x_A\cos\phi}P_{r_A}(\phi)\cdot v_{b_C}(\phi)$: the piece $A$ has a Villain, a Bessel and a Poisson factor, the
piece $C$ is a pure Villain factor. The two rows have the exact data of Table~\ref{cp:tab-17}.

\begin{table}[ht]
\centering\small
\caption{The data of the rows for $q=17$ (exact decimals or fractions).}\label{cp:tab-17}
\begin{tabular}{lllllll}
\toprule
row & $\Kst$ & $b_A$ & $x_A$ & $r_A$ & $b_C$ & $a_8$\\
\midrule
S17 & $647/200$ & $86753739/10^8$ & $3/20$ & $27/100$ & $72134753/10^8$ & $16926/10^8$\\
P4 & $3.2375$ & $0.872815696981$ & $0.1333284130$ & $0.2731361341$ & $0.7213475205$ & $1.657856364\times10^{-4}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[$q=17$]\label{cp:lem-F17}
For both rows of Table~\ref{cp:tab-17}, (F1) $c_n>0$ for $n=0,\dots,16$, (F2) $\rho_C-1/2>0$, (F3) $\rho_A^2-1/2>0$; all $a_j\ge0$.
Certified in interval and ball arithmetic (256 to 320 bits, and 60 decimal digits) by five independent programs. The certified lower bounds are: for S17, margin
$\min_nc_n/\max_nc_n\ge2.2123857\times10^{-4}$,
 slack of (F3) $1.525680548\times10^{-9}$, slack of (F2) $4.590977525\times10^{-9}$; for P4,
$5.8286851\times10^{-6}$, $1.146858250\times10^{-13}$, $2.667393279\times10^{-11}$.
\steps{F.17}
\end{lemma}

For a pure Villain piece $C$, (F2) is explicit: $\rho_C=e^{-1/(2b_C)}\ge1/2$ iff $b_C\ge1/(2\ln2)=0.72134752044\ldots$, and both values of
$b_C$ exceed this threshold.

\paragraph{$q=18,\dots,21$.} Here $A=v_{b_A}e^{x_A\cos}P_{r_A}$ (Villain, Bessel, Poisson) and $C=v_{b_C}e^{x_C\cos}$ (Villain, Bessel),
$W(d)=\exp(K\cos(2\pi d/q)+\sum_ja_j\cos(2\pi jd/q))$, with the exact decimal data of Table~\ref{cp:tab-1821}.

\begin{table}[ht]
\centering\footnotesize
\caption{The data of the rows Q18--Q21 (exact decimals). Harmonics not listed are $0$.}\label{cp:tab-1821}
\begin{tabular}{lllll}
\toprule
 & Q18 & Q19 & Q20 & Q21\\
\midrule
$\Kst$ & $3.64$ & $4.06$ & $4.52$ & $4.99$\\
$b_A$ & $0.8857281782$ & $0.8637220772$ & $0.9367572691$ & $0.9206001991$\\
$x_A$ & $0.18070267$ & $0.31339771$ & $0.21129379$ & $0.29499871$\\
$r_A$ & $0.24959184$ & $0.21256225$ & $0.21114432$ & $0.18811046$\\
$b_C$ & $0.7189333593$ & $0.7213206368$ & $0.7063034572$ & $0.7196355928$\\
$x_C$ & $0.00412551$ & $0.00004593$ & $0.02575631$ & $0.00292518$\\
$a_2$ & $7.343592\times10^{-5}$ & -- & $2.719027\times10^{-5}$ & $9.521190\times10^{-6}$\\
$a_3$ & -- & -- & $1.337919\times10^{-5}$ & $2.930378\times10^{-4}$\\
$a_4$ & $4.721888\times10^{-5}$ & $1.708773\times10^{-6}$ & $2.630959\times10^{-5}$ & $3.679792\times10^{-4}$\\
$a_5$ & $1.409580\times10^{-5}$ & $1.363292\times10^{-5}$ & $8.198245\times10^{-7}$ & $3.703807\times10^{-7}$\\
$a_6$ & $4.939937\times10^{-6}$ & $5.002685\times10^{-6}$ & -- & $1.013825\times10^{-5}$\\
$a_7$ & $4.501544\times10^{-6}$ & $6.238185\times10^{-5}$ & $3.689205\times10^{-5}$ & $4.654791\times10^{-5}$\\
$a_8$ & $1.060991\times10^{-4}$ & $1.396214\times10^{-4}$ & $7.882618\times10^{-5}$ & $6.319565\times10^{-5}$\\
$a_9$ & $6.253042\times10^{-5}$ & $4.982059\times10^{-5}$ & $8.890436\times10^{-6}$ & $9.122070\times10^{-6}$\\
$a_{10}$ & -- & -- & $7.820598\times10^{-5}$ & $9.900818\times10^{-5}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[$q=18,\dots,21$]\label{cp:lem-F1821}
For the rows of Table~\ref{cp:tab-1821}: (F1) $c_n>0$ for all $n\in\Z_q$, (F2) $\rho_C>1/2$, (F3) $\rho_A^2>1/2$. Certified in ball
arithmetic by three independent programs. The relative margins $\min_nc_n/\max_nc_n$ are at least $1.15919814781\times10^{-4}$,
$5.66306318886\times10^{-5}$, $2.13067533419\times10^{-5}$, $9.08688108661\times10^{-6}$ for $q=18,19,20,21$ (lower bounds, rounded
down);
 the slacks of (F3) are about $8.5$ to $8.9\times10^{-10}$
and those of (F2) about $1.42$ to $1.44\times10^{-9}$.
\steps{F.1821}
\end{lemma}

\paragraph{$q\ge22$: the XY reference.} For $q\ge22$ the rows use $\boldsymbol a=0$ and the reference $R=e^{a\cos}e^{c\cos}$ of
Lemma~\ref{cp:lem-xyref}, whose (EX$'$) is Lemma~\ref{cp:lem-FEX} and for which (C0$'$) is $\min_nc_n(\mathbf 0)\ge0$ with $u_R=u_{b_1}$.

\begin{lemma}[$22\le q\le1101$]\label{cp:lem-F22}
(a) $\min_nc_n(\mathbf 0)>0$ holds for $(q,\Kst)=(22,3.35)$, $(23,3.609)$, $(24,3.875)$, $(25,4.163)$; certified in interval arithmetic (exact
discrete Fourier transform, and an independent second program in ball arithmetic), with relative margins $\min_nc_n(\mathbf 0)/\max_nc_n(\mathbf 0)$ at least $4.2979770\times10^{-4}$,
$2.6678386\times10^{-4}$, $1.5726022\times10^{-4}$, $9.1418676\times10^{-5}$ (lower bounds, rounded down).
(b) For every integer $q$ with $26\le q\le1101$, $\min_nc_n(\mathbf 0)>0$ at $K=4.2$, $b=b_1$; certified for all $1076$ values of $q$ ($538$ even
and $538$ odd) in interval arithmetic, using the Bessel representation of $\widehat W_K$ truncated at $|m|\le60$ with a rigorous tail bound,
and independently by a direct discrete Fourier transform in ball arithmetic; no failure.
\steps{F.2225, F.SWEEP}
\end{lemma}

\begin{remark}\label{cp:rem-C0mono}
Condition (C0$'$) fails at larger couplings. For $q=23$, $\boldsymbol a=0$ and the reference $e^{a\cos}e^{c\cos}$, $\min_nc_n(\mathbf 0)$ is
positive at $K=3.609$ (Lemma~\ref{cp:lem-F22}(a)) but negative at $K=3.69$: there $\min_nc_n(\mathbf 0)/\max_nc_n(\mathbf 0)\approx
-5.06\times10^{-3}$ (40-digit floating-point arithmetic; not certified and not used). We do not prove that (C0$'$) at one coupling implies (C0$'$) at smaller couplings, and we do not need it: the conclusion for every $0<K'\le\Kst$ in Theorem~\ref{thm:chain} is not obtained from (C0$'$) at $K'$:
it comes from the monotonicity of the correlations of $\cos\theta_0$ in the couplings (Proposition~\ref{prop:ginibre}(b)).
\end{remark}

\subsection{All large $q$}\label{cp:sec-L310}

For large $q$ the coefficients $c_n(\mathbf 0)$ are close to $q\,e^{-b}e^{K\cos(2\pi n/q)}$, and an elementary estimate controls the error.

\begin{lemma}[Large $q$]\label{cp:lem-L310}
For $K,b>0$ and $q\ge2$ put
\[
R(q):=e^{-b}\sum_{m\in\Z}I_m(K)\Bigl(\exp\bigl(b\min(2\pi^2m^2/q^2,\,2)\bigr)-1\Bigr)
\]
and
\[
c_n(\mathbf 0):=\sum_{k\in\Z_q}\widehat W_K(k)\,e^{-b\cos(2\pi k/q)}\cos\frac{2\pi nk}q
\]
(for $b=b_1$ and $q\ge3$ these are the coefficients $c_n(\mathbf 0)$ of Lemma~\ref{cp:lem-xyref}).
Then $c_n(\mathbf 0)\ge q(e^{-b-K}-R(q))$ for all $n$, and $R(q)$ is non-increasing in $q$. With $K=4.2$ and $b=b_1$, $R(1090)<e^{-b_1-4.2}$;
hence (C0$'$)$(q,4.2,\mathbf 0;e^{a\cos}e^{c\cos})$ holds for every $q\ge1090$.
\steps{F.L310}
\end{lemma}

\begin{proof}
By the generating function of $I_m$, $\widehat W_K(k)=\sum_d\sum_mI_m(K)\omega^{md}\omega^{-kd}=q\sum_{m\equiv k\ (q)}I_m(K)$. Since
$\cos(2\pi k/q)$ depends on $k$ mod $q$, with $x_m:=2\pi m/q$,
\[
\frac{c_n(\mathbf 0)}q=\sum_mI_m(K)\,e^{-b\cos x_m}\cos(nx_m).
\]
Write $e^{-b\cos x}=e^{-b}+e^{-b}(e^{b(1-\cos x)}-1)$. The first part contributes $e^{-b}\sum_mI_m(K)\cos(2\pi nm/q)=e^{-b}e^{K\cos(2\pi n/q)}\ge e^{-b-K}$.
In the second part the coefficients $e^{-b}I_m(K)(e^{b(1-\cos x_m)}-1)$ are non-negative, $|\cos(nx_m)|\le1$ and $1-\cos x\le\min(x^2/2,2)$,
so the part is at least $-R(q)$; the series converges since each summand is at most $I_m(K)(e^{2b}-1)$. Each summand of $R(q)$ is
non-increasing in $q$. With the certified constant of Lemma~\ref{cp:lem-L310C}, $R(q)\le R(1090)<e^{-b_1-4.2}$ for $q\ge1090$, so
$c_n(\mathbf 0)>0$.
\steps{F.L310, F.L310C}
\end{proof}

\begin{lemma}[The constant of Lemma~\ref{cp:lem-L310}]\label{cp:lem-L310C}
For $K=4.2$, $b=b_1$: $R(1090)\le5.99910178868\times10^{-4}<6.00627629685\times10^{-4}\le e^{-b_1-4.2}$. Certified in interval arithmetic
(truncation at $|m|\le60$ with the tail $2(e^{2b}-1)\sum_{m>60}I_m(K)$ included) and independently in ball arithmetic.
\steps{F.L310C}
\end{lemma}

The ranges of Lemma~\ref{cp:lem-F22}(b) and Lemma~\ref{cp:lem-L310} overlap ($1090\le q\le1101$), so together they cover every $q\ge26$.

\begin{remark}\label{cp:rem-L310sharp}
The threshold $1090$ is where the analytic bound of Lemma~\ref{cp:lem-L310} starts to hold at $K=4.2$, $b=b_1$: in 40-digit
floating-point arithmetic $R(1089)=6.01012\ldots\times10^{-4}>e^{-b_1-4.2}=6.00627\ldots\times10^{-4}$ (not certified and not used).
Since $R(q)$ is non-increasing in $q$, the bound gives no conclusion for $q\le1089$, which is why the finite sweep of
Lemma~\ref{cp:lem-F22}(b) is needed.
\end{remark}

\subsection{The rows of Table~\ref{tab:rows}}\label{cp:sec-rowsprop}

\begin{proposition}[The certified rows]\label{prop:rows}
For every $q\ge17$ and every row of Table~\ref{tab:rows} for this $q$, with its data $(\Kst,\boldsymbol a,R)$ ($a_j\ge0$, $R=P_AP_C$ a product of two
pieces):
\begin{itemize}
\item[(a)] $R$ satisfies (EX$'$);
\item[(b)] (C0$'$)$(q,\Kst,\boldsymbol a;R)$ holds;
\item[(c)] $\Kst(q)>b_1$;
\item[(d)] the decimal window printed in Table~\ref{tab:rows} lies inside $[1/\Kst,1/b_1]$.
\end{itemize}
The rows are: $q=17$, S17 ($\Kst=647/200$) and P4 ($\Kst=3.2375$); $q=18,\dots,21$, Q18--Q21; $q=22,23,24,25$, $\Kst=3.35$, $3.609$,
$3.875$, $4.163$ with $\boldsymbol a=0$ and $R=e^{a\cos}e^{c\cos}$; every $q\ge26$, $\Kst=4.2$, $\boldsymbol a=0$, $R=e^{a\cos}e^{c\cos}$.
\steps{Q.ROW, F.F4, F.WIN}
\end{proposition}

\begin{proof}
For $q=17$, (EX$'$) is (F2), (F3) and (C0$'$) is (F1), for S17 and P4 (Lemma~\ref{cp:lem-F17}); for $q=18,\dots,21$ likewise by
Lemma~\ref{cp:lem-F1821}. For $q\ge22$, $R=e^{a\cos\phi}e^{c\cos\phi}$ is a reference with $x_A=a$, $x_C=c$ and $u_R=u_{b_1}$
(Lemma~\ref{cp:lem-xyref}); its (EX$'$) is $\rho(c)\ge1/2$, $\rho(a)^2\ge1/2$, certified in Lemma~\ref{cp:lem-FEX}; its (C0$'$) is
Lemma~\ref{cp:lem-F22}(a) for $q=22,\dots,25$, Lemma~\ref{cp:lem-F22}(b) for $26\le q\le1101$ and Lemma~\ref{cp:lem-L310} for $q\ge1090$.
(c) Every $\Kst$ of the table ($647/200$, $3.2375$, $3.64$, $4.06$, $4.52$, $4.99$, $3.35$, $3.609$, $3.875$, $4.163$, $4.2$) exceeds
$b_1=3.2175354$; this is an exact comparison of decimals, checked by one program in rational arithmetic. (d) For every row the printed
lower end of the window equals $1/\Kst$ rounded up to seven decimals and the printed upper end $0.3107968$ equals $1/b_1$ rounded down to
seven decimals, so each printed window lies inside $[1/\Kst,1/b_1]$; checked by one program in exact rational arithmetic.
\steps{Q.ROW, F.17, F.1821, F.EX, F.XYREF, F.2225, F.SWEEP, F.L310, F.F4, F.WIN}
\end{proof}

\subsection{Reproducing the certificates}\label{cp:sec-repro}

The programs behind the certified statements are collected in one directory of ancillary material, with their expected outputs
and a script that runs all of them and compares the results with the expected outputs. It contains, for each statement, two
programs that were written independently and use different formulas or different arithmetic wherever two exist (for some
statements more programs were run than are included; the counts in the lemmas above refer to all of them):
\begin{itemize}
\item Lemma~\ref{cp:lem-FEX}: the Bessel ratios from their power series in interval arithmetic (50 digits), and from the library
functions in ball arithmetic (256 bits); the identity $a+c=b_1$ in exact decimal arithmetic.
\item Lemmas~\ref{cp:lem-F17} and~\ref{cp:lem-F1821}: ball arithmetic at 256 to 320 bits. One program, used for all five values of $q$, evaluates the
Villain factor by its theta series with an explicit tail. The second program for $q=17$ uses the Poisson-summed form of the
Villain factor and explicit convolutions for the coefficients of a piece; the second program for $q=18,\dots,21$ obtains these
coefficients by a quadrature with a bound for the aliasing error.
\item Lemma~\ref{cp:lem-F22}(a): the exact discrete Fourier transform in interval arithmetic ($q=22,24$) and in ball arithmetic
(all four $q$), and a series in Bessel functions with an explicit tail (all four $q$).
\item Lemma~\ref{cp:lem-F22}(b): the Bessel representation truncated at $|m|\le60$ with its tail bound, in interval arithmetic,
and the exact discrete Fourier transform in ball arithmetic, each for all $1076$ values of $q$.
\item Lemma~\ref{cp:lem-L310C}: interval and ball arithmetic, the tail of the sum over $m$ included.
\item Proposition~\ref{prop:rows}(c), (d): exact rational and exact integer arithmetic.
\end{itemize}
Decimal data enter as exact strings or fractions, never through binary floating point. Several programs also evaluate an instance
that must fail (the constant $a$ lowered by $10^{-7}$, a row at $1.01\,\Kst$, the sweep at $K=5$), and the script reports
that it does. The whole run takes about thirteen minutes of processor time (75 seconds on sixteen cores) with Python~3.12,
python-flint~0.9.0~\cite{pyflint} (an interface to FLINT~3.6.0~\cite{FLINT}, whose ball arithmetic is Arb~\cite{Joh17}) and mpmath~1.3.0~\cite{mpmath}; these two libraries are the only ones used, and their correctness is an input of the proof. The directory contains a list of SHA-256
checksums of its files; the checksum of that list is
\texttt{9017bd69a668c4dfdc594d021cd742c8\allowbreak 3422a25b72b0c60e6f188371ad87aee6}.
This directory, the supplement and the annotated version of this paper are archived at \url{https://doi.org/10.5281/zenodo.25335964}.

\subsection{Where the method stops}\label{cp:sec-stop}

\begin{remark}
For $q=16$ the method, as far as it was searched, does not reach $b_1$: in the classes of references searched (products of pieces as in
Definition~\ref{def:rows}, with harmonics, optimised numerically in floating point), no parameter set with (C0$'$) at $K=b_1$ was found,
and the largest coupling at which (C0$'$) was obtained in these classes lies below $b_1$. This is an observation about a numerical search,
not a theorem: it does not exclude a reference outside the searched classes, nor a different comparison. For $q\le16$,
Theorem~\ref{thm:Q17} makes no statement about magnetisation, harmonics or an intermediate phase (parts (i), (i$'$), (iii)); its part (ii),
the power-law lower bound for $K\ge b_1$, holds for every $q\ge2$.
\end{remark}

\section{Proof of Theorem~\ref{thm:Q17}}\label{sec:assembly}

This section puts the two columns of Figure~\ref{fig:proof} together. Part (i) comes from the comparison chain and the passage to
every Gibbs state, part (i$'$) from the same chain for every non-trivial harmonic, part (ii) from Section~\ref{sec:lower}, and part (iii) from the
inequality $\Kst(q)>b_1$ of the certificates, which is the only place where the two halves meet.

Fix $q\ge17$ and a row of Table~\ref{tab:rows} for $q$, with data $(\Kst,\boldsymbol a,R)$.

\emph{Part (i).} By Proposition~\ref{prop:rows}(a), (b) the hypotheses of Theorem~\ref{thm:chain} hold at $K=\Kst$ (and $q\ge17\ge3$,
$\Kst>0$). Theorem~\ref{thm:chain} gives $m(K)=0$ for the pure model at every $0<K\le\Kst$. For such $K$ and every Gibbs state $\mu$,
Corollary~\ref{cor:38}(a) gives $\mu(\cos(\theta_0-\alpha))\le m(K)=0$ for every real $\alpha$ and $|\mu(e^{i\theta_0})|\le m(K)=0$.

\emph{Part (i$'$).} Let $l$ be an integer not in $q\Z$. Proposition~\ref{prop:harm} gives $m^{(l)}(K)=0$ for every $0<K\le\Kst$, and
Corollary~\ref{cor:38}(a$'$) gives $|\mu(e^{il\theta_x})|\le m^{(l)}(K)=0$ for every Gibbs state $\mu$ and every site $x$. For
$d\in\Z_q$, inverting the discrete Fourier transform of the law of $n_x$,
$\mu(n_x=d)=q^{-1}\sum_{l\in\Z_q}\mu(\omega^{ln_x})\omega^{-ld}$; since $\omega^{ln_x}=e^{il\theta_x}$, every term with $0<l<q$ vanishes
and the term $l=0$ is $1$, so $\mu(n_x=d)=1/q$. The finite-volume bound is the second part of Proposition~\ref{prop:harm}.

\emph{Part (ii).} This part does not use the rows: let $q\ge2$ be arbitrary and $K\ge b_1$. The inequalities are
Theorem~\ref{thm:lower}(b). If $\langle\cos(\theta_0-\theta_x)\rangle^{\mathrm{free}}\le Ce^{-c|x|}$ for
all $x$, then at $x=(n,n)$ ($x_1+x_2$ even, $|x|_\infty=n$, $|x|=\sqrt2n$) we would have $1/(8n)\le Ce^{-c\sqrt2n}$ for all $n\ge1$, which
fails for large $n$. At the same points $x=(n,n)$ the $0$-state function is at least the free one (Theorem~\ref{thm:lower}(b), which is stated for $x_1+x_2$ even), so a bound $Ce^{-c|x|}$ for it would
be a bound for the free function; hence it does not decay exponentially either.

\emph{Part (iii).} By Proposition~\ref{prop:rows}(c), $\Kst(q)>b_1$, so $[b_1,\Kst(q)]$ is non-empty (and the printed windows lie inside
$[1/\Kst,1/b_1]$ by Proposition~\ref{prop:rows}(d)). For $K\in[b_1,\Kst]$, part (i) gives Definition~\ref{def:phase}(a), and part (ii)
gives (b) and the power-law bound; so (c) holds. Every $K$ with $m(K)>0$ satisfies $K>\Kst$, by part (i); hence
$K_{\mathrm{mag}}(q)\ge\Kst$ ($+\infty$ if the set is empty). No $K\ge b_1$ lies in the set defining $K_{\mathrm{exp}}$ (where the bound $Ce^{-c|x|}$ is required for all $x\in\Z^2$, as in part (ii)),
by part (ii); hence
$K_{\mathrm{exp}}(q)\le b_1$ (trivially, with $\sup\emptyset:=-\infty$, if the set is empty). \qed
\steps{Q.THM, Q.i, Q.i', Q.ii, Q.iii, Q.ROW, C.OPP, C.H, C.HFV, T.38a, T.38a', P.210, F.WIN}

\section{Results used from the literature}\label{sec:literature}

Table~\ref{tab:lit} lists every printed statement that the proof uses without proving it. The supplement quotes each of them
from a held copy, with the check of its hypotheses at each use. One further printed statement is quoted in the supplement and
used by no step (the Holley inequality in the form of \cite[Thm.~(2.1)]{Gri06}).

\begin{table}[ht]\centering\small
\begin{tabular}{p{0.30\textwidth}p{0.36\textwidth}p{0.24\textwidth}}
\toprule
Source & Statement & Used for\\ \midrule
Fortuin, Kasteleyn, Ginibre \cite[Prop.~1]{FKG71} & FKG inequality on a finite distributive lattice & positive association of $|h|$ (\st{G.FKGZ}, \st{C.FKG})\\
Holley \cite{Hol74} & Holley's inequality on a finite distributive lattice & monotonicity in the boundary values (\st{G.MON})\\
Grimmett \cite[Thms.~(2.19), (2.22)]{Gri06} & FKG inequality on $\{0,1\}^E$; the lattice condition follows from its two-coordinate cases & random-cluster step of the excitation lemma (\st{G.23b}); \st{D.R3a}\\
Lammers, Ott \cite[Thm.~2.8]{LO21} & lattice condition for the absolute value of a height function with super-Gaussian potentials on a subdivided graph (statement only) & Proposition~\ref{prop:AF} (\st{G.AF.3}); Proposition~\ref{prop:delocRef} (\st{C.N6})\\
van Engelenburg, Lis \cite[Lemma~6, eq.~(5)]{vEL} & the convolution identity $\sum_mI_{k-m}(\beta)I_{m-l}(\beta')=I_{k-l}(\beta+\beta')$; a Tur\'an-type inequality for $I_k$ & convexity and (AF) (\st{G.22}, \st{G.SG}, \st{G.AF.1})\\
classical & series, recurrence and monotonicity of the modified Bessel functions $I_k$ & \st{G.HT}, \st{G.22}, \st{G.SG}, \st{G.AF.2}\\
van Engelenburg, Lis \cite[Lemma~12]{vEL} (resting on Benassi, Lees, Ueltschi~\cite[Thm.~1.1]{BLU16}) & $\langle\sigma_a^2\bar\sigma_b^2\rangle\le2\langle\sigma_a\bar\sigma_b\rangle^2$ & Lemma~\ref{lem:chi} (\st{P.26})\\
van Engelenburg, Lis \cite[eqs.~(17), (19), switching map, Lemma~22]{vEL} & loop representation with colours, the switching identity, the reflection inequality across a line through vertices & reflection bounds (\st{P.SW}, \st{P.28}, \st{P.28INF})\\
Rivasseau \cite{Riv80} & Lieb's inequality~\cite{Lie80} for plane rotators & Proposition~\ref{prop:P1} (\st{P.LRU})\\
textbook & measure theory and topology: compactness, monotone and dominated convergence, Haar measure & several steps (\st{P.STD})\\
\bottomrule
\end{tabular}
\caption{The printed statements used as inputs (16 steps of the structured proof; the labels in the last column are steps of
the supplement).}\label{tab:lit}
\end{table}

\paragraph{Remarks on two printed inputs.} Two points about printed texts were noted while the proof was written; each rests on
a single reading and neither puts a printed result in question. (a) In \cite{vEL}, Lemma~20 and the definition of $\beta_c$ speak
of a ``finite subgraph''; the inequality is used here, and appears to be meant, for a finite vertex set with the induced edges.
(b) In \cite{LO21}, the proof of Theorem~2.8 refers to a theorem of~\cite{Gri06} that is printed for strictly positive measures
on $\{0,1\}^E$, while the law concerned lives on $\Z_{\ge0}^\Lambda$; the statement needed is elementary, and only the statement of
Theorem~2.8 is used here, with the lattice-theoretic inputs taken from \cite{FKG71} and \cite{Hol74}. The authors have not been
contacted.

\subsection{The nearest printed statements}\label{sec:printed}
This subsection records, for the statements nearest to Theorem~\ref{thm:Q17}, what is printed and where we read it.
The nearest printed results, as read in the held texts:
\begin{itemize}
\item Fr\"ohlich and Spencer~\cite{FS81} establish a massless intermediate phase of the two-dimensional $\Z_n$ model (their model is
the cosine clock model, obtained as $h\to\infty$ from $-\sum\cos(\theta_i-\theta_j)-h\sum\cos(n\theta_j)$) for $n$ large.
Their Theorem~E and Theorem~7.1(2) give, for $\beta$ and $\eta\in(0,1)$, an $n_0=n_0(\beta,\eta)<\infty$ such that for $n\ge n_0$ and
all integers $\xi$ with $\min(\xi/n,1-\xi/n)\ge\eta$ a power-law \emph{upper} bound on $\langle e^{i\xi(\theta_0-\theta_x)}\rangle^{(n)}$
holds, for the states obtained as thermodynamic limits with free boundary conditions; $n_0$ is not computed, and
$n_0(\beta,\eta)\to\infty$ as $\beta\to\infty$ or $\eta\to0$. In the proof (their Section~7.1, read in full) $n_0$ is fixed by
inequalities of the form $c\,(K\eta n-L\beta)-b>0$ in which $K,L,c,b$ are unspecified positive constants of their Sections~2--5; the
bound thus concerns harmonics of order $n$ ($\xi\ge\eta n$), and the interval of $\beta$ starts at the critical point of the rotator, which is not computed either. Their
Theorem~7.1(1) is the comparison $\langle e^{i\xi(\theta_0-\theta_x)}\rangle^{(n)}(\beta)\ge\langle e^{i\xi(\theta_0-\theta_x)}\rangle(\beta)$
with the rotator (XY) model, and together with their power-law lower bound for the rotator above an implicit $\beta_c$ (their
Theorem~C and eq.~(1.41)) it gives a power-law lower bound for the $\Z_n$ model. The printed theorem therefore contains a power-law
upper bound, which Theorem~\ref{thm:Q17} does \emph{not} claim; where it applies, the printed theorem is qualitatively stronger.
Their Sections~1--7 and appendices were then read in full (Appendix~\ref{sec:howchecked}):
no value of $n_0$ or of the temperature of their Theorem~C is printed, and none can be extracted by bookkeeping, because the
constants $K,L,c,c',b,b'$ and a parameter $M$ (``sufficiently large'') are shown to exist and are not given formulas. Their
$\Z_n$ theorem is stated on $\Z^2$ for the limits of free-boundary states.
A physics-level argument for the Villain $\Z_p$ model is due to Elitzur, Pearson and Shigemitsu~\cite{EPS79}.
\item Ortiz, Cobanera and Nussinov~\cite{OCN} state in their abstract that they ``derive a correlation inequality to prove that the
intermediate phase, appearing for $p\ge5$, is critical (massless) with decaying power-law correlations''. As read in the text, the
argument is conditional. The authors state two assumptions: that the two transitions are continuous, and that the two-point
function has an Ornstein--Zernike-like asymptotic form. From the monotonicity of the two-point function in the temperature they
conclude that a divergence of the correlation length at both transition temperatures implies criticality in the region between them. It does not
establish the existence of the two transitions or give a coupling interval, and its introduction describes the case $p=5$ as open and
attributes the proved result, for large $p$, to~\cite{FS81}.
\item For the XY model, a power-law lower bound $\langle\sigma_v\bar\sigma_{v'}\rangle\ge1/(8|v-v'|)$ for $\beta\ge\beta_c$, with
$\beta_c\in(0,\infty)$ not explicit, is Theorem~1 of van Engelenburg and Lis~\cite{vEL}; the comparison ``clock $\ge$ XY'' follows
from Ginibre's inequalities~\cite{Gin70}, which are printed for products of circles and finite cyclic groups. Their proof that
$\beta_c<\infty$ on $\Z^2$ doubles two edges of every square, with coupling $\beta/2$ on each copy, and applies Lammers' condition,
which they state to hold ``precisely when $(I_1(\beta/2)/I_0(\beta/2))^2\ge\frac12$''. They do not evaluate it; the root is
$\beta=4.1164308\ldots$ (our computation). So $\beta_c\le4.1165$ is implicit in~\cite{vEL}, and with Ginibre's inequality so is the
lower bound of part (ii) for $K\ge4.1165$. Part (ii) uses the same construction with unequal couplings $a$ and $c$, which gives
$b_1=a+c=3.2175354$. The idea of an uneven decomposition is in~\cite{AHPS}: it is carried out there for the integer-valued Gaussian
field (their Theorem~1.2) and named, without being carried out, as an improvement of their explicit condition for the duals of
spin models (remarks after their Theorem~10.1 and Lemma~10.2). Dario and Garban~\cite[Appendix~A]{DG23} apply the construction
of~\cite{vEL} with two inverse temperatures on a decorated lattice, without explicit constants, and state that Proposition~9
of~\cite{vEL} extends to edge-dependent couplings by a notational modification; Appendix~\ref{app:lower} writes this extension out.
\item For even $q=2N$, Patrascioiu, Richard and Seiler~\cite{PRS90} (read in full) compare the clock model with the Ising model by
Griffiths' inequality and obtain long-range order for $\beta>\beta_c^{\mathrm{Ising}}/\sin^2(\pi/q)$ (their (11)--(12)). The same
paper compares the dodecahedron model with $\Z_{10}$ and states that this ``does not imply the existence of a massless phase''; it
contains no proof of a massless phase for a $\Z_N$ model.
\item Delocalisation tools for height functions: Lammers~\cite{Lam20}, Lammers and Ott~\cite{LO21}, Aizenman, Harel, Peled and
Shapiro~\cite{AHPS}, van Engelenburg and Lis~\cite{vEL} (heights, Villain, XY; no clock statement in the parts read).
\item Further works consulted, none of which contains a statement on a massless phase of the clock model for explicit $q$:
Dub\'edat~\cite{Dub11} (abelian spin models and their duality), van Enter, K\"ulske and Opoku~\cite{vEKO11} (clock models as
discretisations of the rotator), Fr\"ohlich and Spencer~\cite{FS82} ($\Z_N$ gauge theories in four dimensions), Dobrushin and
Shlosman~\cite{DS75} (absence of breaking of a continuous symmetry in two dimensions).
\item Exponential decay for the rotator at high temperature, $\beta<2\beta_c^{\mathrm{Ising}}$, by Aizenman and Simon~\cite{AS80} (as cited in~\cite{FS81}).
\end{itemize}

\section{Summary and open problems}\label{sec:conclusion}

We have shown that the $q$-state cosine clock model on $\Z^2$ has, for every $q\ge17$, an explicit interval of couplings
$[b_1,\Kst(q)]$ in which no Gibbs state is magnetised while the two-point functions with free and with $0$ boundary condition are bounded below by $1/(8|x|_\infty)$ at the sites $x\ne0$ of the
even sublattice; the interval is $[3.2175354,\,4.2]$ for every $q\ge26$. The proof has two halves. The lower bound is
the argument of van Engelenburg and Lis for the plane rotator, carried out on a decorated lattice with two different couplings (an uneven decomposition of the kind used and proposed
in~\cite{AHPS}; see also~\cite{DG23}),
which lowers the coupling at which it applies from $4.1165$ to $b_1$, and transferred to the clock model by Ginibre's
inequality. The absence of magnetisation is a chain of comparisons from the clock model to a height function on the honeycomb,
whose delocalisation gives the result; the only input that depends on $q$ is a finite set of inequalities, verified by
computer for $17\le q\le1101$ and analytically beyond. Both halves rest on one delocalisation theorem for height functions with
edge-dependent potentials on the honeycomb.

Several questions are left open.
\begin{itemize}
\item \emph{The range $5\le q\le16$.} An intermediate phase is expected for every $q\ge5$. In our method the two halves give an interval only
if $\Kst(q)>b_1$, and for $q=16$ a numerical search in the classes of comparison weights that we use found no certificate at a coupling above $b_1$. Progress needs a smaller
$b_1$, that is, delocalisation of the dual height function at a smaller coupling, or a sharper comparison. Lammers
conjectures~\cite[Section~4.2]{Lam20} that his delocalisation theorem holds on the square lattice under the same condition on the
potential; this would lower $b_1$ and, with certificates that reach the new value, the threshold in $q$. We did not succeed in relaxing the condition within his method,
nor in using for this purpose the delocalisation result of Glazman and Lammers for the triangular lattice~\cite{GL23} (see
also Lis~\cite{Lis19}) or the non-coexistence theorem of Glazman, Harel and Zelesko~\cite{GHZ25}. For odd $q$ we also tried,
without success, a two-copy random-cluster representation in the spirit of the double cluster swapping of van Engelenburg,
Heeney and Lis~\cite{vEHL26}.
\item \emph{An upper bound on correlations.} The natural continuation of this work is a proof that the phase is of
Berezinskii--Kosterlitz--Thouless type for an explicit $q$. What is missing, in increasing order of difficulty as it appears to
us, is a power-law upper bound in the certified interval, a single exponent, and the identification of the two endpoints of the
phase with sharp transitions. We prove no upper bound on the two-point function in the interval, so the phase is
not shown to be of Berezinskii--Kosterlitz--Thouless type in the full sense; the theorem of Fr\"ohlich and Spencer gives
power-law upper bounds for a range of harmonics, for $q$ large and not explicit. We also do not prove that the two-point function tends to zero in the
interval; an earlier version of this work derived this for one Gibbs state from the absence of magnetisation, using a result of
Pfister~\cite[Corollary~3.2(c)]{Pfi82} and a clustering theorem for extremal states~\cite[Theorem~7.7]{Geo88}, and this is not
part of the present text.
\item \emph{The extent of the phase.} For $q=17$ the interval is about $0.2\%$ of the numerically estimated phase, and neither
endpoint is shown to be a transition point: the theorem bounds each transition from one side. Widening the interval towards the expected one, in particular towards couplings of order $q^2$,
is open.
\item \emph{Other lattices.} The argument uses the square lattice through the decoration, the reflections and the
certificates. Other planar lattices would need their own construction, constants and certificates.
\item \emph{The plane rotator.} The value $b_1=3.2175354$ is far from the numerical transition near $1.12$. Any improvement of the
coupling at which delocalisation can be proved extends the lower bound for the rotator and, with certificates that reach the new coupling, lowers the threshold in $q$. The works of Lammers~\cite{Lam22,Lam23} and of Durand and
Lammers~\cite{DL26} relate the transition of the rotator to the delocalisation of the dual height function and to its surface
tension, but contain no explicit coupling; we did not succeed in lowering $b_1$ with them.
\end{itemize}

\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\paragraph{Use of AI systems.} The proof presented in this paper, its verification and the text were produced by AI systems
(Anthropic Claude models) under the direction of the author, who set the goal, the strategy and the scope of the work and takes
responsibility for it. The refereeing of the paper was done by AI systems of two model families; the author has not independently
verified every step of the proof. Appendix~\ref{sec:howchecked} describes in detail how the work was produced and checked, and what was
not done.

\paragraph{Support.} The author was supported by the U.S. Department of Energy, Office of Science, under the Funding Opportunity Announcement
Scientific Discovery through Advanced Computing: High Energy Physics, LAB 22-2580, and by the National Science Foundation under
Grant No.~2139536 (Characteristic Science Applications for the Leadership Class Computing Facility).
Any opinions, findings and conclusions or recommendations expressed in this material are those of the author(s) and do not
necessarily reflect the views of the National Science Foundation.
The computations for this work, including the certified computations of Section~\ref{sec:cert}, were carried out on the Big
Red~200 supercomputer at Indiana University. This research was supported in part by Lilly Endowment, Inc., through its support
for the Indiana University Pervasive Technology Institute.
Access to the OpenAI Codex tool used for the independent check described in Appendix~\ref{sec:howchecked} was provided by
Indiana University through its ChatGPT Edu licence.
The usage credits for the Anthropic Claude models that served as the main agents of this work were supplied by the author.

\appendix
\section{How this work was produced and checked}\label{sec:howchecked}

\paragraph{Use of AI systems.} The work was initiated and directed by the author, who set its goal, a proof of the intermediate
phase of the clock model, first for $q=5$ and then for every $q\ge5$, of which the present theorem is the part achieved, and
who decided its strategy and scope. The proof, the structured proof and its verification were produced by AI systems (Anthropic
Claude models) under that direction. The paper was drafted by them and revised at the author's direction. The author has not
independently verified every step of the proof; the checks that stand behind it are those described in this appendix. The author
takes responsibility for this work and for its presentation.

\paragraph{Two texts, and which one is the proof.} The proof was first written as a \emph{structured proof}: 281 numbered
steps (in its first verified form: 31 definitions, 17 printed inputs, 10 certified computations, 223 proved steps), each with a statement, the list of steps
it uses, and a proof that may use only those; a script checks the dependency lists. It is the supplement, which also contains
verbatim quotations of the printed inputs, the dependency table and the full record of its checks. The present paper was
written from the structured proof and then refereed by AI systems and repaired in its own right, as described below. The proof of record is
the paper. The repairs were afterwards carried into the steps (282 steps in the present version of the supplement), and the
changed steps were verified once more; the supplement records which of its checks refer to which version. Where the two texts
still differ, the paper is the authority.

\paragraph{Checks of the structured proof.} Each step was given to a fresh model instance that saw only the step and the
statements of the steps it cites. In all there were 378 such checks, in 23 batches; 16 batches contained a copy of a real step
with a planted error, unknown to the verifier, and all 16 were caught. No real step was judged wrong; wording, citation lists
and three statements were repaired. A model of another family (OpenAI's \texttt{gpt-6.2-sol}, through the Codex tool, run by the author) then examined 92 steps:
the delocalisation theorem, the non-coexistence theorem and the lattice inequalities. It found both of its planted errors, judged
no real step wrong, and reported 14 gaps of exposition with five causes, all repaired; the same-family verifiers had passed every
one of these steps, and one of the gaps was reported on one of two identical copies only. The changed steps were verified again.

\paragraph{Checks of the computations.} The inequalities of Section~\ref{sec:cert} are certified by codes in interval or ball
arithmetic, two to five independent codes for each. After the paper was written every one of these codes was run again and its
output compared with the recorded margins; all ten certified statements were reproduced. (One stored table for odd $q$ could not
be regenerated by its script; the two inequalities taken from it were recomputed directly.) The numbers printed in the paper
were recomputed once more by the AI referees of the paper in high-precision arithmetic. Finally two programs for each statement
were assembled, with their expected outputs, into the directory described in Section~\ref{cp:sec-repro}, and that directory was
run as a whole twice, by the agent that assembled it and by the coordinating agent, with identical results.

\paragraph{Checks of this paper.} The checks were made in five stages, followed by a revision for readability with checks of its own. All refereeing described in this appendix was done by AI
systems (``AI-refereed''); the words ``referee'' and ``refereed'' below always mean this, and not peer review by a journal.

\emph{Comparison with the steps.} The prose was written by three AI writers from the structured proof. Each part was compared
with the steps it cites by a fresh reader of the same model family, on a copy carrying fifteen planted alterations with the key
written beforehand; all fifteen were reported, and two real deviations, both in connecting text, were corrected.

\emph{AI refereeing by the same model family.} Every statement and proof of Sections~\ref{sec:lower}--\ref{sec:assembly} and of the
appendices was then refereed as mathematics, in twelve batches, by fresh instances that saw only the paper. Their copy carried
seventeen planted errors; each was identified by at least one referee (sixteen by the referee of its own batch). No real
statement was judged wrong and no gap was reported; four proofs were found to point to the supplement instead of being given,
and some thirty hypotheses or small steps were found unstated.

\emph{AI refereeing by another model family.} The same twelve batches were read by OpenAI's \texttt{gpt-6.2-sol}, on a copy with ten
planted errors, all of which it noticed. It reported no gap in a proof, but it found errors that the first referees had passed:
three arguments of Appendix~\ref{app:lower} that were wrong as written although their conclusions hold (in the definition and
counting of loop configurations and in the switching identity), about ten statements that claimed more than their proofs gave,
and nine printed numbers that were rounded in the unsafe direction or miscopied. It also proposed the sharp constant of
Lemma~\ref{cp:lem-O9B}.

\emph{Repair and second AI refereeing.} All findings were repaired in two rounds by the writers, who logged every change; the
proofs that had pointed to the supplement were written out, a lemma was added for a step of the proof of
\cite[Thm.~2.8]{LO21} that is printed there by reference to a theorem for binary variables (Lemma~\ref{lb:lem:R}), and the
facts about the drawings of Appendix~\ref{app:H}, until then certified by computer, were given a proof. The 64 items that were
changed, newly written or had carried a planted error were then refereed again by fresh instances of the first family, on a
copy with four new planted errors, all found. No error and no gap was reported in a proof; one remark was found to overstate
its example and was corrected.

\emph{Second reading by the other model family.} The repaired paper was then read again by \texttt{gpt-6.2-sol}, in thirteen
batches, on a copy with ten new planted errors, all of which it noticed. It reported no gap and no error in a proof. It found
two statements in Appendix~\ref{app:ginibre} that were wider than their use: a parenthesis on boundary terms in
Proposition~\ref{prop:ginibre}, and limit (iii) of Lemma~\ref{cp:lem-N3}, which needs the total phase along a cable to be kept
fixed. Both were restricted, in the paper and in the supplement; these two changes, and about thirty clarifications of wording
suggested by the referees of the last two stages, were made by the coordinating agent.

\emph{Revision for readability and its checks.} Afterwards the paper was revised for readability, by AI systems at the author's
direction, without change to any statement or proof: the overview (Section~\ref{sec:overview}) was rewritten, explanatory
paragraphs were added before the long proofs and at the head of sections (67 paragraphs and two tables; a comparison of the files
showed additions only), internal labels were replaced by descriptive names, and attributions to earlier work were added
throughout, among them attributions of lemmas that are proved here and are printed elsewhere. These changes were checked as
follows. (i) A fresh AI reader was given the introduction and the overview alone and asked to explain the proof back; its
misreadings were used to revise the overview. (ii) Every sentence of the overview and every added paragraph was compared with the
statements and proofs by a fresh AI reader, on a copy with eleven planted errors, of which it reported ten; it found six real
deviations in the overview, which were corrected, and none in the added paragraphs. (iii) The 41 statements and proofs that had
been touched since the second AI refereeing, among them Lemma~\ref{cp:lem-O9B}, the two restricted statements and the
clarifications of wording mentioned above, were refereed again as mathematics by a fresh instance, on a copy with four planted
errors: it reported exactly these four as wrong, no gap, and three points of wording, which were repaired. (iv) The attributions
added in the revision (52 sentences) were compared with the cited sources at the cited places, and the bibliography with the
first pages of the held texts, on a copy with six planted errors, all reported: 43 attributions were confirmed, one was not checked, three rest on
sources that we do not hold (a theorem number of~\cite{Geo88}, and \cite{KW41,Joh17}, cited for context), and the real findings
(a section number, a rounding in the unsafe direction, three imprecise descriptions) were corrected. (v) A model of the other
family (\texttt{gpt-6.2-sol}, through the Codex tool, run by the author) compared the abstract, the introduction, the overview, the
conclusions and the added paragraphs, sentence by sentence, with the statements and proofs of the body, in six batches, on a
copy with five planted errors, all of which it reported. It questioned no statement or proof of the body. It reported about
sixty places where the summarising text was less precise than the body: among them a lower endpoint and a threshold printed
with a rounding in the unsafe direction, sentences that left out the boundary conditions or the sublattice of the lower bound,
sentences that said that the endpoints of the interval are not transition points where the theorem only bounds the transitions
from one side, the dual of the decorated graph called a honeycomb without the merging of parallel edges, and descriptions of
proofs that omitted a hypothesis or a step. These were corrected. (vi) The 102 places changed by the corrections of (ii), (iii), (iv) and (v) were then compared with the body once
more by a fresh AI reader, on a copy with six planted errors, all of which it reported; it found three further imprecise
sentences, which were corrected, and no contradiction with the body. Separately, every decimal number in the summarising text was recomputed, and one
more value rounded in the unsafe direction was corrected.

\paragraph{The literature searches.}\label{sec:searches} The statements of the abstract and the introduction that are qualified by ``to our knowledge'' rest on searches made on 15 December 2026:
\begin{itemize}
\item the works citing~\cite{FS81}: all 304 listed by OpenAlex for 1981--2015 and 54 further ones listed by Semantic Scholar,
screened by title, with abstracts or reviews read for the candidates; the 224 listed by OpenAlex from 2015 on;
\item the works citing~\cite{EPS79} and Cardy~\cite{Car80} in mathematical venues (titles), and the 250 works citing ten papers of the last fifteen
years on the transition of the rotator, on height functions and on the clock model, among them \cite{vEL,Lam20,AHPS,LO21,OCN,KP17};
\item keyword searches in zbMATH Open, the arXiv interface and the repository hexagonmath.org;
\item full or sectional readings of the held papers named in Sections~\ref{sec:intro} and~\ref{sec:printed}; no recent proof paper
among them treats the clock model for $q>4$.
\end{itemize}
The nearest items found are \cite{OCN} (conditional) and \cite{PRS90} (no massless-phase theorem). Not reached: the full
texts of several papers behind paywalls, read as abstracts or reviews; a proof that cites none of the papers above under a general
title; and, of a collection of AI-written preprints on the planar rotator published by OpenAI on GitHub, only the titles were
screened and four texts read in part (no clock statement found).

\paragraph{What was not done.}
\begin{itemize}
\item The author has reviewed the paper but has not checked every step of the proof; the step-by-step checks were made by AI
systems.
\item The last corrections, a handful of sentences changed after check (vi), were made by the coordinating agent and were not read again by a second reader. The introduction and
Section~\ref{sec:literature} were not refereed as mathematics; their attributions were audited against the sources, those of
the introduction once and those added in the revision as described above.
\item Results quoted from the literature are used as stated. Their proofs were not checked, with the exception of
\cite[Thm.~2.8]{LO21}, whose printed proof was read in full by one reader; two printed inputs were read from scanned texts;
textbook facts are not quoted.
\item Of Fr\"ohlich and Spencer~\cite{FS81}, the formulas were checked against page images on ten pages only.
\item The literature searches (above) used open bibliographic services; most citing works were screened by
title.
\end{itemize}
The supplement gives the complete account of the checks of the structured proof, with the counts per batch.

\section{Proofs for Section~\ref{sec:lower}}\label{app:lower}

This appendix contains the proofs deferred from Section~\ref{sec:lower}, and two analytic lemmas (the von Mises kernel and the cable
coefficients) that are also used in the comparison chain of the other half of the proof.

\subsection{The von Mises kernel}\label{lb:app:vmk}

The lemma of this subsection makes exact one step of the comparison of Lemma~\ref{lem:cmpGprime}, the first link of the lower
bound: a vertex tied to a corner of a square by a bond of very large coupling behaves, in the limit, as if it were that corner. The
proof is a computation with the normalised kernel $k_J$, which concentrates at $0$ as $J\to\infty$.

\begin{lemma}[Identification limit]\label{lb:lem:vmk}
Let $g(\theta_v,\theta_w)$ be a continuous function of an angle $\theta_v$ and finitely many further angles $\theta_w$, $w$ ranging
over a finite set (which may contain $z$), and $k_J(\phi):=e^{J\cos\phi}/\int e^{J\cos\psi}d\psi$. Then $\int
k_J(\theta_z-\theta_v)\,g(\theta_v,\theta_w)\,d\theta_v\to g(\theta_z,\theta_w)$ as $J\to\infty$, uniformly in $\theta_z$ and the
$\theta_w$. Consequently, in a finite XY model (or a mixed model of $\Z_q$ and circle spins) in which
a circle-valued vertex $v$ is joined to $z$ by an edge of coupling $J$, and to other vertices by edges with continuous positive weights,
the expectation of every continuous function of the other angles converges as $J\to\infty$ to its expectation in the model with
$\theta_v$ identified with $\theta_z$ ($z$ keeps its own spin space, circle or $\Z_q$).
\steps{P.VMK}
\end{lemma}
\begin{proof}
$k_J\ge0$, $\int k_J=1$, and for every $0<\delta<\pi$ the mass of $k_J$ on $\{\delta<|\phi|\le\pi\}$ ($\phi$ taken in $(-\pi,\pi]$, so that $|\phi|$ is the distance to $0$ on the circle) tends to $0$: there the ratio
$e^{J\cos\phi}/e^{J\cos(\delta/2)}$ is at most $e^{-J(\cos(\delta/2)-\cos\delta)}$, while $\int e^{J\cos\psi}d\psi\ge\delta
e^{J\cos(\delta/2)}$ from $|\psi|<\delta/2$. Since $g$ is uniformly continuous on the torus, splitting the integral at
circular distance $\delta$ between $\theta_z$ and $\theta_v$ bounds the difference to $g(\theta_z,\cdot)$ by the modulus of continuity of $g$ at $\delta$ plus
$2\max|g|$ times the outer mass. In the model, let $f$ be the observable and $W$ the product of the weights of all edges other than $vz$, a positive continuous
function. Divide the numerator and the partition function once by $\int e^{J\cos\psi}d\psi$: they become the integrals (sums, for
$\Z_q$ spins) over the other angles of $\int k_J(\theta_z-\theta_v)\,fW\,d\theta_v$ and of $\int k_J(\theta_z-\theta_v)\,W\,d\theta_v$.
By the first part, applied to $g=fW$ and to $g=W$, these inner integrals converge uniformly, hence so do their integrals over the other
angles; the limits are the numerator and the partition function of the model with $\theta_v$ identified with $\theta_z$, and the
latter is positive.
\steps{P.VMK}
\end{proof}
In the proof of Lemma~\ref{lem:cmpGprime} the lemma is applied with $v=v_Q$, whose other neighbours $z+e_1$, $z+e_2$ are joined to it
by edges with the continuous positive weights $e^{a\cos(\theta_{v}-\theta_{z+e_i})}$, and with $f\in C_+$ a function of angles of
vertices of $\Z^2$ only. The three operations of that proof use of the graph only that it is finite and that the two edges
$\{z,z+e_1\}$, $\{z,z+e_2\}$ carry the coupling $b_1$; so on every finite graph with such a pair of edges they give
$\langle f\rangle_{\tilde G}\le\langle f\rangle_G$ for the graph $\tilde G$ they produce, in particular for
$f=\cos(\theta_x-\theta_y)$. The analogous concentration for a single-site factor $e^{h\cos(N(\theta-\alpha))}$ as $h\to\infty$ is
Lemma~\ref{cp:lem-weak}; it is not needed in this section. \steps{G.OPS, G.21, T.WEAK}

\subsection{Bessel potentials}\label{lb:app:bessel}

Parts (i) to (v) of Lemma~\ref{lb:lem:22} follow from the series and the integral of $I_k$, its generating function, and the Tur\'an-type inequality. The last claim, for
$J\le1$, is a computation with ratios of consecutive Bessel functions; this restriction is the reason why edges are subdivided before
the lattice condition of Lammers and Ott is applied (Section~\ref{lb:app:AF}).

\begin{proof}[Proof of Lemma~\ref{lb:lem:22}]
(i) $I_k(J)>0$ for $J>0$ (a series of positive terms) and $I_{-k}=I_k$. (ii) For $k\ge1$ the Tur\'an-type inequality
$I_k^2\ge I_{k-1}I_{k+1}$~\cite[eq.~(5)]{vEL} (see also~\cite[inequality~(1.9)]{TN51}) is $2V(k)\le V(k-1)+V(k+1)$; for $k\le-1$ use symmetry. At $k=0$ the claim is
$I_1^2\le I_0^2$, true since $I_0(J)-I_1(J)=(2\pi)^{-1}\int e^{J\cos p}(1-\cos p)\,dp>0$. (iii) By (ii) the ratio $I_{k+1}/I_k$ is
non-increasing in $k\ge0$, so it is at most $I_1/I_0<1$. (iv) The generating function at $\phi=0$ gives $\sum_kI_k(J)=e^J$, and Parseval
for $\phi\mapsto e^{J\cos\phi}$ gives $\sum_kI_k(J)^2=(2\pi)^{-1}\int e^{2J\cos\phi}d\phi=I_0(2J)$. (v) Multiplication by $2$ preserves
finiteness, symmetry, convexity and strict monotonicity, and $\sum_ke^{-2V(k)}=I_0(2J)$ is (iv).

\emph{Super-Gaussian for $J\le1$} (the argument is that of the proof of Lemma~5 of~\cite{vEL})\emph{.} Put $R_k:=I_k(J)/I_{k-1}(J)>0$. The recurrence $I_{k-1}=(2k/J)I_k+I_{k+1}$, divided by $I_k$, gives
$R_k=J/(2k+JR_{k+1})$ for $k\ge0$. The second difference is $V(k+1)-2V(k)+V(k-1)=-\log(R_{k+1}/R_k)$, so the claim is
$R_{k+1}^2\le R_kR_{k+2}$ for $k\ge0$, and after substituting the recurrence for $j=k,k+1,k+2$ it reads
\[
(2k+JR_{k+1})(2k+4+JR_{k+3})\ \le\ (2k+2+JR_{k+2})^2 .
\]
The Tur\'an inequality gives $R_{j+1}\le R_j$; so with $\epsilon:=JR_{k+1}\ge JR_{k+3}$ the right side is at least $(2k+2)^2$, and it
suffices that $(2k+\epsilon)(2k+4+\epsilon)-(2k+2)^2=4(k+1)\epsilon+\epsilon^2-4\le0$. From the series,
$I_{k+1}(J)\le(J/(2(k+1)))I_k(J)$, so $\epsilon\le J^2/(2(k+1))$. With $J\le1$, $4(k+1)\epsilon\le2$ and $\epsilon^2\le1/4$, and the
expression is at most $-7/4$.
\steps{G.22, G.SG, P.BES, P.VELT, DEF.BES}
\end{proof}

\subsection{Lattice conditions, FKG and Holley}\label{lb:app:lattice}

This subsection proves the monotonicity tools listed at the end of Section~\ref{lb:ssec:AF}, which are used in the proof of (AF) and
of the delocalisation theorem (Appendix~\ref{app:D}).

All monotonicity statements for heights rest on one inequality for a single convex edge factor.

\begin{lemma}\label{lb:lem:231}
Let $V:\Z\to\R$ be convex and $f(s,t):=e^{-V(t-s)}$. Then $f(s\vee s',t\vee t')\,f(s\wedge s',t\wedge t')\ge f(s,t)f(s',t')$ for all
$s,s',t,t'\in\Z$.
\steps{G.23.1}
\end{lemma}
\begin{proof}
If the pairs are ordered the same way in both coordinates the two sides are equal. Let $s\le s'$, $t\ge t'$ (the other case is
symmetric); the claim is $V(t-s')+V(t'-s)\le V(t-s)+V(t'-s')$. With $m:=t'-s'$ and $M:=t-s$, both $t-s'$ and $t'-s$ lie in $[m,M]$ and
their sum is $m+M$; the convex function $u\mapsto V(m+u)+V(M-u)$ on $\{0,\dots,M-m\}$ is maximal at an endpoint, where it equals
$V(m)+V(M)$.
\steps{G.23.1}
\end{proof}

\begin{lemma}[Lattice condition in finite volume]\label{lb:lem:23}
Let $G=(V,E)$ be a graph (multiple edges allowed), $\Lambda$ finite with $E(\Lambda)$ finite, $V_e$ convex, $\psi\in\Z^V$, and
$\mu:=\gamma_\Lambda(\cdot,\psi)$ normalisable. Then $\mu(\phi\vee\phi')\mu(\phi\wedge\phi')\ge\mu(\phi)\mu(\phi')$ for all
$\phi,\phi'\in\Z^\Lambda$. The same holds for $\mu$ conditioned on $\{\phi|_S\ge\alpha\}$ ($S\subset\Lambda$, $\alpha\in\Z^S$) if this
event has positive probability, and for the weight $\mu(\phi)\prod_xg_x(\phi(x))$ with single-site factors $g_x\ge0$.
\steps{G.23}
\end{lemma}
\begin{proof}
An edge with both endpoints in $\Lambda$ contributes a factor satisfying the inequality (Lemma~\ref{lb:lem:231}); an edge with one
endpoint in $\Lambda$, and a single-site factor, contribute functions of one coordinate, for which the inequality is an equality; products
of non-negative functions satisfying it satisfy it, and so does the indicator of $\{\phi|_S\ge\alpha\}$, which is closed under $\vee$ and
$\wedge$.
\steps{G.23, G.23.1}
\end{proof}

A finite product of finite chains, ordered coordinatewise, is a finite distributive lattice with coordinatewise $\max$ and $\min$
(distributivity holds in each chain and is inherited coordinatewise), and every non-empty subset closed under $\vee,\wedge$ is again
one. \steps{G.LAT} This is the hypothesis of the FKG inequality of Fortuin, Kasteleyn and Ginibre~\cite[Prop.~1]{FKG71} (a positive
measure on a finite distributive lattice with $\mu(x\wedge y)\mu(x\vee y)\ge\mu(x)\mu(y)$ satisfies $\langle fg\rangle\ge\langle
f\rangle\langle g\rangle$ for increasing $f,g$) and of Holley's inequality~\cite[Lemma~(2), Thm.~(6), Cor.~(11)]{Hol74} (for two strictly
positive probability measures with $\mu_1(A\cup B)\mu_2(A\cap B)\ge\mu_1(A)\mu_2(B)$ on a lattice of sets, $\sum f\mu_1\ge\sum f\mu_2$ for
increasing $f$). \steps{P.FKG71, P.HOL74}

\begin{lemma}[Positive association on products of intervals]\label{lb:lem:fkgz}
Let $S$ be finite, $I=\prod_{x\in S}I_x$ a product of intervals of $\Z$, and $m$ a probability measure on $\Z^S$, positive on $I$ and zero
off $I$, satisfying the lattice condition. Then $m(FG)\ge m(F)m(G)$ for bounded increasing $F,G$, and for non-negative increasing $F,G$
with $m(F),m(G)<\infty$.
\steps{G.FKGZ}
\end{lemma}
\begin{proof}
For $T\ge1$ let $I_T:=I\cap[-T,T]^S$. For all $T$ large enough, $I_T$ is non-empty, so $m(I_T)>0$, and we let
$m_T:=m(\cdot\mid I_T)$, a positive measure with the lattice condition on the finite distributive lattice $I_T$; the FKG inequality gives $m_T(FG)\ge m_T(F)m_T(G)$. For bounded $F,G$ let $T\to\infty$. For non-negative $F,G$,
$m(I_T)\,m_T(FG)=m(FG\,1_{I_T})$ increases to $m(FG)$ by monotone convergence, and likewise for $F$ and $G$.
\steps{G.FKGZ, P.FKG71, G.LAT}
\end{proof}

\begin{lemma}[Monotonicity in the boundary condition]\label{lb:lem:mon}
Let $G$ be locally finite, $B$ finite, $V_e$ convex, and $g_y\ge0$ ($y\in B$) single-site factors whose supports are intervals. For
$\psi\in\Z^V$ let $m_\psi$ have weight $\prod_{e\in E(B)}e^{-V_e(\phi(y)-\phi(x))}\prod_{y\in B}g_y(\phi(y))$ on $\Z^B$ ($\phi=\psi$ off
$B$), assumed normalisable for $\psi$ and $\psi'$. If $\psi\le\psi'$ on the exterior boundary $\partial B$, then $m_\psi\le_{\mathrm{st}}
m_{\psi'}$.
\steps{G.MON}
\end{lemma}
\begin{proof}
Condition both measures on a large finite box $I_T$ of the product of the supports, on which they are strictly positive. The internal
edge factors and the $g_y$ satisfy the lattice inequality (Lemma~\ref{lb:lem:231}); for a boundary edge from $x\in B$ to $y\notin B$,
Lemma~\ref{lb:lem:231} applied to the pairs $(\phi_1(x),\psi_y)$ and $(\phi_2(x),\psi'_y)$, with $\psi_y\le\psi'_y$, gives
$f(\phi_1\vee\phi_2,\psi')f(\phi_1\wedge\phi_2,\psi)\ge f(\phi_1,\psi)f(\phi_2,\psi')$ (the other orientation is the same). Multiplying,
$m^T_{\psi'}(\phi_1\vee\phi_2)\,m^T_\psi(\phi_1\wedge\phi_2)\ge m^T_\psi(\phi_1)\,m^T_{\psi'}(\phi_2)$, which is Holley's condition with
$\mu_1=m^T_{\psi'}$, $\mu_2=m^T_\psi$, transported to a lattice of sets by Holley's Lemma~(2). So $m^T_\psi(F)\le m^T_{\psi'}(F)$ for
increasing $F$; let $T\to\infty$ for bounded $F$.
\steps{G.MON, G.23.1, P.HOL74, G.LAT, DEF.HM}
\end{proof}

For strictly positive functions the lattice condition can be checked on unit squares in two coordinates. This is the pairwise
criterion of Karlin and Rinott~\cite[Proposition~2.1]{KR80}, who attribute it essentially to Lorentz~\cite{Lor53}: a function that is
totally positive of order two in every pair of arguments satisfies the lattice condition, under a condition on its support. We
state and prove the case that we use: strictly positive functions on products of integer intervals, where the condition on
pairs reduces to unit squares.

\begin{lemma}[Two-site reduction]\label{lb:lem:R}
Let $\Lambda$ be finite, $L=\prod_{x\in\Lambda}I_x$ a product of intervals of $\Z$ (for instance $\Z_{\ge0}^\Lambda$ or
$\{0,\dots,N\}^\Lambda$), and $g:L\to(0,\infty)$. Suppose that
\begin{equation}\label{lb:eq:U}
g(z+e_u+e_v)\,g(z)\ \ge\ g(z+e_u)\,g(z+e_v)\qquad\text{whenever }u\ne v\in\Lambda\text{ and }z,\,z+e_u+e_v\in L .
\end{equation}
Then $g(\xi\vee\zeta)\,g(\xi\wedge\zeta)\ge g(\xi)\,g(\zeta)$ for all $\xi,\zeta\in L$.
\steps{G.23a}
\end{lemma}

The proof writes the defect $H(\xi\vee\zeta)-H(\xi)-H(\zeta)+H(\xi\wedge\zeta)$ of $H=\log g$ as a double telescoping sum of
defects of the same kind in which only two coordinates change, each of which is a sum of defects over unit squares and so is
non-negative by \eqref{lb:eq:U}. The proof is a computation.

\begin{proof}
$L$ is closed under $\vee$, $\wedge$, and contains every point between two of its points. Put $H:=\log g$, which is finite on $L$, and
for $u\ne v$, $z\in L$ and integers $s,t\ge0$ with $z+se_u+te_v\in L$ put
\[
\Delta_{u,v}(z;s,t):=H(z+se_u+te_v)-H(z+se_u)-H(z+te_v)+H(z).
\]
\emph{Arbitrary steps in two coordinates.} For $s,t\ge1$,
\[
\Delta_{u,v}(z;s,t)=\sum_{p=0}^{s-1}\sum_{r=0}^{t-1}\Delta_{u,v}(z+pe_u+re_v;1,1):
\]
for fixed $p$ the sum over $r$ telescopes to $[H(z+(p+1)e_u+te_v)-H(z+(p+1)e_u)]-[H(z+pe_u+te_v)-H(z+pe_u)]$, and the sum of these
over $p$ telescopes to $\Delta_{u,v}(z;s,t)$. All points involved lie between $z$ and $z+se_u+te_v$, hence in $L$, and each term is
$\ge0$ by \eqref{lb:eq:U}. So $\Delta_{u,v}(z;s,t)\ge0$; if $s=0$ or $t=0$ it is $0$.

\emph{General pairs.} Let $m:=\xi\wedge\zeta$, $A:=\{x:\xi_x>\zeta_x\}=\{i_1,\dots,i_k\}$ and $B:=\{x:\zeta_x>\xi_x\}=\{j_1,\dots,j_l\}$,
disjoint sets. If $A$ or $B$ is empty, $\xi$ and $\zeta$ are comparable and the claim is an equality. Otherwise put
$\alpha_\kappa:=\xi_{i_\kappa}-\zeta_{i_\kappa}>0$, $\beta_\lambda:=\zeta_{j_\lambda}-\xi_{j_\lambda}>0$,
$P_\kappa:=\sum_{\kappa'\le\kappa}\alpha_{\kappa'}e_{i_{\kappa'}}$, $Q_\lambda:=\sum_{\lambda'\le\lambda}\beta_{\lambda'}e_{j_{\lambda'}}$ and
$\mathcal H(\kappa,\lambda):=H(m+P_\kappa+Q_\lambda)$, all arguments lying between $m$ and $\xi\vee\zeta$. Then $\xi=m+P_k$,
$\zeta=m+Q_l$, $\xi\vee\zeta=m+P_k+Q_l$, and
\[
H(\xi\vee\zeta)-H(\xi)-H(\zeta)+H(m)=\sum_{\kappa=1}^{k}\sum_{\lambda=1}^{l}\bigl[\mathcal H(\kappa,\lambda)-\mathcal H(\kappa-1,\lambda)
-\mathcal H(\kappa,\lambda-1)+\mathcal H(\kappa-1,\lambda-1)\bigr].
\]
The $(\kappa,\lambda)$ term is $\Delta_{i_\kappa,j_\lambda}(m+P_{\kappa-1}+Q_{\lambda-1};\alpha_\kappa,\beta_\lambda)\ge0$, since
$i_\kappa\ne j_\lambda$. Exponentiating gives the claim.
\steps{G.23a}
\end{proof}
Strict positivity cannot be dropped: on $\{0,1\}^3$ the function equal to $1$ at $(1,0,0)$ and $(0,1,1)$ and $0$ elsewhere satisfies
every inequality \eqref{lb:eq:U} (no two points of its support differ in exactly two coordinates) but not the lattice condition at
these two points.

For a finite graph $H=(V_H,E_H)$ and $p\in[0,1)^{E_H}$, let $\phi_p$ be the random-cluster measure with cluster weight $2$,
$\phi_p(\omega)\propto\prod_ep_e^{\omega_e}(1-p_e)^{1-\omega_e}2^{k(\omega)}$, $k(\omega)$ the number of clusters. \steps{DEF.FK}

For a single parameter $p$ on all edges, the two statements of the next lemma are Theorems~(3.8) and~(3.21) of~\cite{Gri06}, which go
back to Fortuin; the lemma is their form for edge-dependent parameters, some of which may vanish.

\begin{lemma}[Random-cluster measure with edge-dependent parameters]\label{lb:lem:23b}
(a) $\phi_p$ is positively associated for increasing functions on $\{0,1\}^{E_H}$. (b) If $p\le p'<1$ coordinatewise, then
$\phi_p\le_{\mathrm{st}}\phi_{p'}$.
\steps{G.23b}
\end{lemma}
\begin{proof}
(a) Edges with $p_e=0$ are closed almost surely; on the others the weight is strictly positive. By~\cite[Thm.~(2.22)]{Gri06} the lattice
condition need only be checked for configurations that differ in two edges $e\ne f$. The product part is log-modular, and
$k(\eta\text{ with }e\text{ closed})-k(\eta\text{ with }e\text{ open})$ is the indicator that the ends of $e$ are not joined by an open path
avoiding $e$, which is non-increasing in $\eta$; since the cluster weight is $2>1$ this gives the lattice inequality, and~\cite[Thm.~(2.19)]{Gri06}
gives association. (b) With equal supports the Radon--Nikodym derivative $\phi_{p'}/\phi_p$ is proportional to
$\prod_e(p'_e(1-p_e)/(p_e(1-p'_e)))^{\omega_e}$, positive and increasing, and (a) gives the claim. In general replace $p_e$ by
$\max(p_e,\varepsilon)$ on the support of $p'$ and let $\varepsilon\to0$ (finitely many configurations; the normalisation is bounded below by
the weight of the empty configuration).
\steps{G.23b, P.GR222, P.GR219}
\end{proof}

\subsection{Proof of (AF)}\label{lb:app:AF}

This subsection proves Proposition~\ref{prop:AF}, the hypothesis (AF) of the delocalisation theorem in the second link of the lower
bound. The honeycomb height measure is a marginal of one on a subdivided graph with edge parameters at most $1$ (subdivision lemma),
on which the hypotheses of the theorem of Lammers and Ott are checked.

\begin{lemma}[Subdivision]\label{lb:lem:sub}
Let $G_s$ be $\mathrm{hc}$ with every square edge replaced by a path of two edges, each with potential $V_{c/2}$, and every diagonal edge by
two internally disjoint paths of three edges each, each edge with potential $V_{a/3}$. For finite $\Lambda\subset V(\mathrm{hc})$ let
$\Lambda_s$ be $\Lambda$ together with the subdivision vertices of the $\mathrm{hc}$-edges having an endpoint in $\Lambda$. Then $G_s$ is
simple, connected and locally finite, $\Lambda_s$ is a finite strict subset of $V(G_s)$, and the restriction to $\Lambda$ of
$\gamma^{G_s}_{\Lambda_s}(\cdot,0)$ is $\mu_\Lambda$ (potentials \eqref{lb:eq:pot}, boundary $0$).
\steps{G.AF.1}
\end{lemma}
\begin{proof}
The subdivision creates no loops or parallel edges. The edges of $G_s$ with an endpoint in $\Lambda_s$ are exactly the subdivision
edges of the $\mathrm{hc}$-edges with an endpoint in $\Lambda$, since a subdivision vertex is adjacent only to its path neighbours. For
one path $u_0,\dots,u_s$ with potential $V_{J/s}$, summing out the interior heights of $\prod_iI_{\phi(u_i)-\phi(u_{i-1})}(J/s)$ gives
$I_{\phi(u_s)-\phi(u_0)}(J)$, by the convolution identity $\sum_mI_{k-m}(\beta)I_{m-l}(\beta')=I_{k-l}(\beta+\beta')$~\cite[Lemma~6]{vEL}
and induction on $s$. Two parallel paths for a diagonal edge give $I_k(a)^2=e^{-2V_a(k)}$; a square edge gives $I_k(c)=e^{-V_c(k)}$. So
the marginal weight on $\Lambda$ is that of $\mu_\Lambda$, and the normalisations agree.
\steps{G.AF.1, P.VEL6, DEF.HC}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:AF}]
\emph{Hypotheses of~\cite[Thm.~2.8]{LO21}.} We use the theorem in the form: for a connected locally finite graph, a finite strict subset
$\Lambda$ of the vertices, a family of symmetric super-Gaussian potential functions (convex, with $e^{-\beta V}$ summable and non-zero for
every $\beta>0$; shift invariance not required) and non-negative boundary values $\psi$, the law of $|\phi|$ under $\gamma_\Lambda(\cdot,\psi)$
satisfies the lattice condition on the non-negative height functions equal to $\psi$ off $\Lambda$. On $G_s$: the graph is connected and
locally finite and $\Lambda_s$ is a finite strict subset (Lemma~\ref{lb:lem:sub}). The parameters are $c/2=0.5796600\le1$ and
$a/3=0.6860718\le1$ (exact decimal arithmetic), so $V_{c/2}$ and $V_{a/3}$ are convex, symmetric and super-Gaussian by
Lemma~\ref{lb:lem:22}; from the series, $I_k(x)\le((x/2)^{|k|}/|k|!)e^x$, so $\sum_kI_k(x)^\beta<\infty$ for every $\beta>0$, with positive
terms. The boundary value is $0\ge0$, $\beta=1$, and the Hamiltonian of~\cite{LO21} sums over the edges with at least one endpoint in
$\Lambda_s$, as in \eqref{lb:eq:hm}.

\emph{Association.} The theorem gives the lattice condition for the law of $|\phi|$ on $\Z_{\ge0}^{\Lambda_s}$ (for the reduction to
two sites in its proof see Remark~\ref{lb:rem:R} and Lemma~\ref{lb:lem:R}). This law is strictly positive
there (all weights are positive; normalisable by Lemma~\ref{lb:lem:S1} below) and zero elsewhere, so Lemma~\ref{lb:lem:fkgz} with
$I=\Z_{\ge0}^{\Lambda_s}$ gives positive association. By Lemma~\ref{lb:lem:sub} the law of $\xi$ under $\mu_\Lambda$ is the law of
$|\phi|$ restricted to $\Lambda$ under the $G_s$-measure, and an increasing function of $\xi|_\Lambda$ is an increasing function on
$\Z_{\ge0}^{\Lambda_s}$.
\steps{G.AF, G.AF.1, G.AF.2, G.AF.3, P.LO28, G.FKGZ, G.S1, G.22, G.SG, P.BES, DEF.CONST}
\end{proof}

\subsection{Log-concavity at one site and uniform exponential tails}\label{lb:app:S}

This subsection proves Lemma~\ref{lem:S} and Corollary~\ref{cor:T}, which are used in the delocalisation theorem and at the end
of the comparison chain (Lemma~\ref{cp:lem-O9}). A preliminary lemma (Lemma~\ref{lb:lem:S1}) makes sure that the height measures that occur are well defined
and have an exponential moment: the proof bounds the weight along a spanning forest, each tree rooted at the boundary, by a product
of one summable factor per vertex.

\begin{lemma}[Normalisability and exponential moments]\label{lb:lem:S1}
Let $G=(V,E)$ be connected, $\Lambda$ finite, $\Lambda\ne V$, $E(\Lambda)$ finite, each $V_e$ convex with $\sum_ke^{-V_e(k)}<\infty$, and
$\psi\in\Z^V$. Then $Z_\Lambda(\psi)<\infty$, and there is $t>0$ with $\gamma_\Lambda(e^{t|\phi(x)|},\psi)<\infty$ for $x\in\Lambda$. The same
holds if some $V_e$ are replaced by single-site constraints with finite support (indicators of finite sets), or bounded non-negative
single-site factors are added, provided (a), with $E'$ the set of edges whose $V_e$ are not replaced, every component of the graph on
$\Lambda$ formed by the edges of $E'$ with both endpoints in $\Lambda$ is joined to $V\setminus\Lambda$ by an edge of $E'$ (a vertex
carrying a finite-support constraint may serve as the root of its component instead), and (b) at least one configuration has positive
weight, so that the normalisation is positive.
\steps{G.S1}
\end{lemma}
\begin{proof}
A convex $V$ with $\sum e^{-V}<\infty$ grows at least linearly, $V(k)\ge\alpha|k|-\beta$ with $\alpha>0$. Choose a spanning forest of
$G[\Lambda]$ with, in each tree, an edge from a root to $V\setminus\Lambda$, and give each $x\in\Lambda$ the edge to its parent. Bound all
other edge factors by $e^{-\min V_e}$; summing over leaves first, the sum of $\prod_xe^{-V_{e_x}(\text{increment})+t|\text{increment}|}$
is at most $\prod_x\sum_ke^{-V_{e_x}(k)+t|k|}<\infty$ for $t<\min\alpha_e$. Since $|\phi(x)|$ is at most the outside value plus the sum of
the absolute increments along the tree path, this gives the moment bound (all weights are positive, so $Z_\Lambda(\psi)>0$). With
constraints, use a spanning forest of the graph on $\Lambda$ formed by the edges of $E'$ inside $\Lambda$, and root its trees by
edges of $E'$ to $V\setminus\Lambda$ or at a constrained vertex (whose finitely many allowed values replace the sum over the root edge
increment); constraint factors are at most $1$, and a bounded single-site factor multiplies the bounds by at most its supremum. This
bounds the normalisation and the unnormalised moment sum from above; the normalised moment is their ratio, finite since the
normalisation is positive by (b).
\steps{G.S1}
\end{proof}

The idea of the following proof (two replicas, a conditional probability of at least $\frac12$, an Ising model with a non-negative
field, and a ghost vertex) is described after Lemma~\ref{lem:S}.

\begin{proof}[Proof of Lemma~\ref{lem:S}]
\emph{Two replicas.} $\gamma$ is well defined and $f>0$ (Lemma~\ref{lb:lem:S1}). Let $\phi_1\sim\gamma_\Lambda(\cdot,\phi_0)$ and
$\phi_2\sim\gamma_\Lambda(\cdot,\phi_0+m)$ be independent. Since the weight depends only on differences, $\phi_2$ has the law of $\phi_1+m$.
Let $\zeta(x):=(\min,\max)(\phi_1(x),\phi_2(x))$. The event $\{\zeta(x_0)=(j,j+m)\}$ is the union of $\{\phi_1(x_0)=j,\phi_2(x_0)=j+m\}$,
of probability $f(j)^2$, and $\{\phi_1(x_0)=j+m,\phi_2(x_0)=j\}$, of probability $f(j+m)f(j-m)$. So $f(j)^2\ge f(j-m)f(j+m)$ if and only if
\[
P\bigl(\phi_2(x_0)>\phi_1(x_0)\bigm|\zeta(x_0)=(j,j+m)\bigr)\ \ge\ \tfrac12 .
\]

\emph{The order pattern is an Ising model.} Let $D:=\{x\in\Lambda:\zeta_1(x)<\zeta_2(x)\}$ and, for $x\in D$, $\tau_x:=-1$ if
$\phi_2(x)>\phi_1(x)$ and $+1$ otherwise; $(\phi_1,\phi_2)\leftrightarrow(\zeta,\tau)$ is a bijection. In the computations below an
edge is written $xy$ and its factor as $e^{-V(\phi(y)-\phi(x))}$; if this reverses the fixed orientation of the edge, $V$ stands for
$k\mapsto V_e(-k)$, which is again convex, and otherwise for $V_e$. Given $\zeta$, an edge $xy$ with
$x,y\in D$ costs $V(p)+V(q)$ if $\tau_x=\tau_y$ and $V(u)+V(w)$ otherwise, where $p,q$ are the increments of $\zeta_1,\zeta_2$ and
$u=\zeta_1(y)-\zeta_2(x)$, $w=\zeta_2(y)-\zeta_1(x)$; since $u\le p,q\le w$ and $p+q=u+w$, convexity gives $J_{xy}:=V(u)+V(w)-V(p)-V(q)\ge0$.
An edge from $x\in D$ to $y\in\Lambda\setminus D$ does not depend on $\tau_x$. An edge from $x\in D$ to $y\notin\Lambda$, where
$\phi_1(y)=r$ and $\phi_2(y)=r+m$, costs $V(r-s_1)+V(r+m-s_2)$ if $\tau_x=-1$ and $V(r-s_2)+V(r+m-s_1)$ if $\tau_x=+1$ ($s_i=\zeta_i(x)$); the
first two arguments lie between the last two with equal sums, so $h_{xy}:=(\text{cost at }+1)-(\text{cost at }-1)\ge0$. Hence, given
$\zeta$,
\[
P(\tau\mid\zeta)\ \propto\ \prod_{xy:\,x,y\in D}e^{-J_{xy}1\{\tau_x\ne\tau_y\}}\prod_{x\in D,\,y\notin\Lambda}e^{-h_{xy}1\{\tau_x\ne-1\}},
\qquad J_{xy},h_{xy}\ge0 .
\]

\emph{Edwards--Sokal.} Add a ghost vertex $g$ with $\tau_g:=-1$ and edges $xg$ of coupling $h_{xy}$, and write
$e^{-J1\{\tau_x\ne\tau_y\}}=\sum_{w\in\{0,1\}}(e^{-J})^{1-w}(1-e^{-J})^w\,1\{w=1\Rightarrow\tau_x=\tau_y\}$. Given the bond variables $w$, $\tau$ is
uniform over the assignments constant on $w$-clusters with the cluster of $g$ fixed to $-1$; so $P(\tau_{x_0}=-1\mid\zeta,w)$ is $1$ if
$x_0$ is joined to $g$ and $1/2$ otherwise. Averaging over $w$, $P(\tau_{x_0}=-1\mid\zeta)\ge1/2$ whenever $x_0\in D$. The event
$\{\zeta(x_0)=(j,j+m)\}$ has positive probability, forces $x_0\in D$, and is a union of events $\{\zeta=\zeta'\}$; so the conditional
probability displayed above is an average of the numbers $P(\tau_{x_0}=-1\mid\zeta=\zeta')\ge1/2$, hence at least $1/2$. Log-concavity
is the case $m=1$.
\steps{G.S, G.S1, G.S2, G.S3, G.23.1}
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:T}]
$\phi\mapsto-\phi$ preserves $\gamma_\Lambda(\cdot,0)$, so $f$ is symmetric; it is log-concave by Lemma~\ref{lem:S}. The ratios
$r_j:=f(j+1)/f(j)$ are non-increasing, and $r_0\le f(0)/f(-1)=1/r_0$ gives $r_0\le1$, so $f$ is non-increasing on $\Z_{\ge0}$. By Markov's
inequality $P(|\phi(x_0)|\ge a_0)\le M/a_0\le1/4$; there are at most $2a_0-1$ values $|j|<a_0$, each with $f(j)\le f(0)$, so
$f(0)\ge3/(4(2a_0+1))$. Since $f$ is non-increasing on $\Z_{\ge0}$, $f(2a_0)\le(a_0+1)^{-1}\sum_{j=a_0}^{2a_0}f(j)\le1/(4(a_0+1))$. Hence
\[
\frac{f(2a_0)}{f(0)}\ \le\ \frac{2a_0+1}{3(a_0+1)}\ <\ \frac23 .
\]
As $f(2a_0)/f(0)=\prod_{j=0}^{2a_0-1}r_j\ge r_{2a_0}^{2a_0}$, we get $r_j\le r_{2a_0}\le(2/3)^{1/(2a_0)}$ for $j\ge2a_0$, and
$f(j)\le(2/3)^{(j-2a_0)/(2a_0)}$; summing the geometric tail gives the bound for $j\ge2a_0$ with a constant $C(M)$, and for $j<2a_0$ the bound holds because its right side is at least $1$ as soon as $C(M)\ge3/2$. Since $a_0$ depends only on $M$ the
bound is uniform in $\Lambda$; if the laws of $|\phi(x_0)|$ converge pointwise on $\Z_{\ge0}$ along a sequence of $\Lambda$, the limit
is a probability law (the uniform tail bound makes the family tight), each tail $1-\sum_{k<j}P(|\phi(x_0)|=k)$ converges to the tail
of the limit, and so the limit satisfies the same bound. Finally, for symmetric log-concave $f$ the law $g$ of $|\phi(x_0)|$
has $g(0)=f(0)$, $g(k)=2f(k)$ for $k\ge1$, and $g(1)^2=4f(1)^2\ge2f(0)f(2)=g(0)g(2)$; for $k\ge2$ the inequality is that of $f$ times $4$.
\steps{G.T, G.S}
\end{proof}

\subsection{Geometry of $\Gp$ and of the hole-filled pieces}\label{lb:app:geom}

This subsection contains the planar geometry behind the second link of the lower bound; both proofs are verifications. In the first,
the point that needs an argument is the planarity of the drawing of $\mathrm{hc}$: every edge of $\mathrm{hc}$ is made of two
half-edges, each from the centroid of a triangle of $\Gp$ to the midpoint of one of its sides, and in one triangle these meet only at
the centroid.

\begin{proof}[Proof of Proposition~\ref{lb:prop:hc}]
(i) A vertex $z$ of $\Z^2$ has its four lattice edges and two half-diagonals (as $ul$ of $Q=z-e_2$ and as $lr$ of $Q=z-e_1$); $v_Q$ has
degree two. The drawing is $\Z^2$-periodic, lattice segments meet only at lattice points, and the segment $ul\,lr$ of $Q$ lies in the open
square except for its endpoints, with $v_Q$ its midpoint; so distinct edges meet at most in a common endpoint. The complement of the drawing
is the union over $Q$ of the open square minus the open segment $ul\,lr$, each of which has exactly the two components
$F_{\mathrm{lo}}(Q)$, whose closure contains the corner $ll$, and $F_{\mathrm{up}}(Q)$, whose closure contains the corner $ur$. A lattice edge is a side of one triangle in each of the two
squares containing it, and a half-diagonal is a side of $F_{\mathrm{lo}}(Q)$ and $F_{\mathrm{up}}(Q)$.

(ii) The boundary of $F_{\mathrm{lo}}(Q)$ consists of $ll\,lr=e_B(Q)$, which is the top edge of $Q-e_2$ and lies on
$F_{\mathrm{up}}(Q-e_2)$; of $ul\,ll=e_L(Q)$, the right edge of $Q-e_1$, on $F_{\mathrm{up}}(Q-e_1)$; and of the two half-diagonals, on
$F_{\mathrm{up}}(Q)$. The boundary of $F_{\mathrm{up}}(Q)$ consists of $ur\,ul=e_B(Q+e_2)$ and $lr\,ur=e_L(Q+e_1)$ and the half-diagonals.

(iii) By (ii) each $F_{\mathrm{lo}}$ borders exactly three distinct $F_{\mathrm{up}}$'s and conversely: the collapsed dual is bipartite and
$3$-regular, with the adjacency list of $\mathrm{hc}$. Both edges of a diagonal path separate $F_{\mathrm{lo}}(Q)$ from
$F_{\mathrm{up}}(Q)$, so in Proposition~\ref{prop:dual} the factor is $I_k(a)I_k(a)$ with the same $k$. It is connected since
$\mathrm{lo}(Q)\sim\mathrm{up}(Q)\sim\mathrm{lo}(Q+e_1)$ and $\mathrm{up}(Q)\sim\mathrm{lo}(Q+e_2)$.

\emph{Planarity of the drawing of $\mathrm{hc}$.} The vertex $\mathrm{lo}(Q)$, at $Q+(\frac13,\frac13)$, is the centroid of the
closed triangle $\bar F_{\mathrm{lo}}(Q)$ with corners $Q$, $Q+e_1$, $Q+e_2$, and $\mathrm{up}(Q)$, at $Q+(\frac23,\frac23)$, the
centroid of $\bar F_{\mathrm{up}}(Q)$ with corners $Q+e_1$, $Q+e_2$, $Q+e_1+e_2$. The midpoint of the edge $\mathrm{lo}(Q)\,\mathrm{up}(Q)$
is $Q+(\frac12,\frac12)=v_Q$, the midpoint of the hypotenuse of both triangles; that of $\mathrm{lo}(Q)\,\mathrm{up}(Q-e_2)$ (from
$Q+(\frac13,\frac13)$ to $Q+(\frac23,-\frac13)$) is $Q+(\frac12,0)$, the midpoint of $e_B(Q)$; that of
$\mathrm{lo}(Q)\,\mathrm{up}(Q-e_1)$ (from $Q+(\frac13,\frac13)$ to $Q+(-\frac13,\frac23)$) is $Q+(0,\frac12)$, the midpoint of
$e_L(Q)$. So each edge of $\mathrm{hc}$ is the union of two half-edges, each a segment from the centroid of a closed triangle to the
midpoint of one of its three sides, namely the common side of the two faces that the edge joins in (ii). In a closed triangle the three
segments from the centroid to the midpoints of the sides meet only at the centroid, and apart from their endpoints on the sides they
lie in the open triangle, which no other half-edge meets. Each side midpoint is the endpoint of exactly two half-edges, those of the
single edge that crosses this side, because by (ii) each side of a triangle borders exactly one other face. Hence two distinct edges of
$\mathrm{hc}$ meet at most in a common endpoint, and the straight-line drawing of $\mathrm{hc}$ is planar.

A translation $\tau_z$, $z\ne0$, maps $\mathrm{lo}(Q)$ to $\mathrm{lo}(Q+z)\ne\mathrm{lo}(Q)$ and $\mathrm{up}(Q)$ to
$\mathrm{up}(Q+z)\ne\mathrm{up}(Q)$, so it moves every vertex. The group of all translations has the two vertex orbits
$\{\mathrm{lo}(Q):Q\in\Z^2\}$ and $\{\mathrm{up}(Q):Q\in\Z^2\}$, and the three edge types are its three edge orbits.

(iv) Let $H$ and $F$ be as in (iv). Since distinct faces of $\Gp$ are disjoint and a face $u\notin F$ is a connected set disjoint from
the drawing of $H$, $u$ lies in a face of $H$ that is not bounded, i.e.\ in the outer face, whose height is $0$. The boundary of a face
$u\in F$ is the union of its sides, and the drawing of $H$ is a union of edges of $\Gp$, which meet only at endpoints; so every edge
of $\Gp$ on the boundary of $u$ is an edge of $H$. An edge $e$ of $H$ separates the two faces $u_e,u'_e$ of $\Gp$ on its sides (part
(i)), each of which is in $F$ or lies in the outer face of $H$, and at least one of which is in $F$. If a face of a square $Q$ is in
$F$, both edges of the diagonal path of $Q$ are in $H$ and both separate $F_{\mathrm{lo}}(Q)$ from $F_{\mathrm{up}}(Q)$, so they carry
the same increment $k$ and contribute $I_k(a)^2$. The edges of $\mathrm{hc}$ with an endpoint in $F$ correspond by (ii) bijectively
to the diagonal paths of the squares having a face in $F$ and to the $\Z^2$-edges of $H$. Hence the weight of
Proposition~\ref{prop:dual} for $H$ is the product, over the edges of $\mathrm{hc}$ with an endpoint in $F$, of $e^{-V_c}$ (square
edges) or $e^{-2V_a}$ (diagonal edges) of the height increment, with height $0$ off $F$.
\steps{G.HC, G.DUAL, C.HD, DEF.GPRIME, DEF.HC, DEF.YHC}
\end{proof}

The proof of Lemma~\ref{lb:lem:Bn} is planar topology: filling in the faces enclosed by those at dual distance at most $n$ from face
$0$ gives a finite connected plane graph $B_n$ whose bounded faces are exactly those of $F_n$, which is what the dual height
representation requires.

\begin{proof}[Proof of Lemma~\ref{lb:lem:Bn}]
\emph{Finiteness.} $F^0_n$ is finite ($3$-regular dual), so $K^0_n$ is compact and $\R^2\setminus K^0_n$ has exactly one unbounded component
$O_\infty$. A face not contained in $O_\infty$ either belongs to $F^0_n$, hence lies in $K^0_n$, or is disjoint from $K^0_n$ and, being
connected, lies in a bounded component; in both cases it lies in the bounded set $\R^2\setminus O_\infty$. Faces are disjoint triangles of
area $1/2$, so $F_n$ is finite. A face of $F^0_n$ is in $F_n$; face $0$ is in $F^0_n$; every face is in $F^0_n$ for $n$ at least its dual
distance to face $0$. $B_n$ is a finite union of face boundaries and contains the boundary of face $0$.

\emph{$O=O_\infty$.} Let $p\in O$, so $p\notin K_n\supset K^0_n$. If $p$ lies in a face $u$, then $u\notin F^0_n$, so $u$ lies in the
component of $p$ in $\R^2\setminus K^0_n$; were this bounded, $u$ would be in $F_n$ and $p\in K_n$. If $p$ lies on the drawing, every face
whose closure contains $p$ is not in $F_n$ and so lies in $O_\infty$, and a small disc around $p$, disjoint from $K^0_n$ and meeting such a
face, lies in $O_\infty$. Conversely, a face $u\in F_n$ is either in $K^0_n$ or a connected subset of $\R^2\setminus K^0_n$ not contained in
$O_\infty$; in both cases it is disjoint from the open set $O_\infty$, and so is its closure. Hence $K_n\cap O_\infty=\emptyset$.

\emph{Faces of $B_n$.} The drawing of $B_n$ lies in $K_n$. Each $u\in F_n$ is open, connected, and its boundary lies in $B_n$, so it is a
face of $B_n$. A boundary point of $K_n$ lies in the closure of some $u\in F_n$ but not in $u$, so it lies in $B_n$; thus $O$ is open and
closed in $\R^2\setminus B_n$, connected, and the unbounded face. A point of $\R^2\setminus B_n$ outside $O$ lies in the closure of some
$u\in F_n$ and not on its boundary, hence in $u$. Finally a face of $\Gp$ not in $F_n$ lies in $O_\infty=O$.

\emph{$B_n$ is connected.} First, $K^0_n$ is connected: a face at dual distance $d\le n$ from face $0$ is joined to it by a dual path
through faces of $F^0_n$, and consecutive faces of the path share an edge, so their closures meet. Next, $K_n=\R^2\setminus O_\infty$. One
inclusion is $K_n\cap O_\infty=\emptyset$, shown above. Conversely let $C$ be a bounded component of $\R^2\setminus K^0_n$ and $p\in C$;
if $p$ lies in a face $u$, then $u$ is disjoint from $K^0_n$, connected, hence $u\subset C$ and $u\in F_n$; if $p$ lies on the drawing, a
small disc about $p$ lies in $C$ and meets a face whose closure contains $p$, which as before lies in $C$ and belongs to $F_n$; in both
cases $p\in K_n$. So $\R^2\setminus O_\infty$, the union of $K^0_n$ and the bounded components $C$, lies in $K_n$. Each such $C$ is
connected and its boundary is non-empty and contained in $K^0_n$, so $\bar C$ is connected and meets $K^0_n$; hence $K_n$ is connected.
Finally, $K_n$ is the finite union of the closed triangles $\bar u$, $u\in F_n$. If the union of the boundaries $\partial u$ split into
two non-empty disjoint closed sets, each $\partial u$ (the boundary of a triangle, connected) would lie in one of them, and grouping the
triangles accordingly would split $K_n$ into two disjoint non-empty closed sets: for
distinct faces, $\bar u\cap\bar u'$ lies in $\partial u\cap\partial u'$, because a face is disjoint from the closure of every other face.
So the union of the $\partial u$, $u\in F_n$, which is the drawing of $B_n$, is connected, and since every vertex of $B_n$ lies on one
of its edges, the graph $B_n$ is connected.
\steps{P.25h.1, P.25h.2, P.25h.3, G.HC, DEF.YBOX}
\end{proof}

\subsection{Currents, loops and windings}\label{lb:app:loops}

This subsection proves the facts about the loop measure that carry the third link of the lower bound, from delocalisation to a
divergent sum (Section~\ref{lb:ssec:chi}): (R2) heights are windings, (R3) correlations of squared spins are controlled by loop connections, (R4) the
winding around face $0$ is bounded by the number of pieces of loops that join the two halves of the axis, and Lemma~\ref{lb:lem:mom} bounds their mean number.

We use the notation of Section~\ref{lb:ssec:chi}, following~\cite[Sect.~3]{vEL}. The $|n|_e$ copies of an edge $e$ in $M_n$ are
labelled. For a set $S$ of vertices, a \emph{loop configuration outside $S$} on $M_n$ is a set of unrooted directed loops avoiding $S$
and directed paths that start and end in $S$ and do not visit $S$ except at their start and end, which together traverse every copy of
every edge exactly once; it is \emph{consistent with $n$} if the copies of $e=vv'$ are traversed $n(v,v')$ times from $v$ to $v'$ and
$n(v',v)$ times from $v'$ to $v$. $L^S_n$ is the set of loop configurations outside $S$ consistent with $n$. We use it only when $S$
contains every vertex $v$ with $(\delta n)_v\ne0$; then at every $v\notin S$ the in-degree and the out-degree of $M_n$ are equal, so
$\deg_M(v)$ is even, and the weight is $\lambda^S(\omega)=\prod_{v\notin S}1/(\deg_M(v)/2)!\prod_e(J_e/2)^{M_e}/M_e!$, $M=M_n$. For
$S=\emptyset$ and $n$ sourceless these are the loop configurations of Section~\ref{lb:ssec:chi}, and $P_G$ is the probability measure
on $\bigcup_{n:\,\delta n=0}L^\emptyset_n$ with weights $\lambda^\emptyset$.
\steps{DEF.YCUR}

\begin{proof}[Proof of \eqref{lb:eq:cur}]
$e^{J\cos(\theta_v-\theta_{v'})}=\sum_{n,n'\ge0}(J/2)^{n+n'}e^{i(n-n')(\theta_v-\theta_{v'})}/(n!\,n'!)$. Multiplying over edges and
integrating against $e^{ik(\theta_a-\theta_b)}$ leaves the currents with $\delta n=-k(\delta_a-\delta_b)$; reversing all currents preserves $w$
and negates sources, so $Z^\varphi=Z^{-\varphi}$.
\steps{P.CUR}
\end{proof}

\begin{lemma}[Loop weights]\label{lb:lem:R21}
For a finite graph with couplings $J_e>0$, a current $n$ and $S$ containing all vertices with $(\delta n)_v\ne0$,
$\sum_{\omega\in L^S_n}\lambda^S(\omega)=w(n)$.
\steps{R.2.1}
\end{lemma}
\begin{proof}
$\omega$ is determined by choosing which of the $|n|_e$ labelled copies of $e$ are traversed in each direction,
$|n|_e!/(n(v,v')!\,n(v',v)!)$ choices, and at each $v\notin S$ a pairing of incoming with outgoing copies, $(\deg_M(v)/2)!$ choices
(in-degree and out-degree are $\deg_M(v)/2$ there, since $\delta n=0$ off $S$); at a vertex of $S$ no pairing is made, every copy at it
being the start or the end of a path. Conversely, every such choice determines a configuration in $L^S_n$: following the pairings,
each copy continues through vertices off $S$ until it closes into a loop or reaches $S$ in both directions. The
weight depends only on $M$; the product of the counts and the weight is $\prod_e(J_e/2)^{n(v,v')+n(v',v)}/(n(v,v')!\,n(v',v)!)=w(n)$.
\steps{R.2.1}
\end{proof}

\begin{proof}[Proof of (R2): winding equals height in law]
Let $G$ be a finite planar graph with couplings $J_e>0$, drawn in the plane, and fix a point $p_u$ in each bounded face $u$. A loop
of $\omega$ is a cyclic sequence of copies of edges; we draw it as the closed curve that runs along the original edges, i.e.\ each copy
is projected onto its edge (equivalently, the copies are drawn in a neighbourhood of their edges small enough that deforming them back
onto the edges avoids all points $p_u$, which does not change windings around the $p_u$). For a sourceless current $n$ let
$h_n(u)$ be the signed sum of net flows across a dual path from $u$ to the outer face. For $\omega\in L^\emptyset_n$, the winding of a loop
around $p_u$ is its signed number of crossings of a path from $p_u$ to the outer face that crosses edges transversally at interior points
and avoids vertices; each copy of a crossed edge is traversed once, so the total is $\sum\pm(n(v,v')-n(v',v))=h_n(u)$: $W_\omega=h_n$. By Lemma~\ref{lb:lem:R21} with $S=\emptyset$,
$P_G(W=h)=Z^{-1}\sum_{n:h_n=h}w(n)$. Sourceless integer flows on a plane graph (connected or not; the cycle space is spanned by the boundaries
of the bounded faces) are exactly the gradients of integer face heights vanishing on the outer face, and for a fixed net flow $k$ across $e$,
$\sum_{n_+-n_-=k}(J_e/2)^{n_++n_-}/(n_+!\,n_-!)=I_k(J_e)$. So $\sum_{n:h_n=h}w(n)=\prod_eI_{N_e}(J_e)$, the dual height weight; the
normalisations agree. (With the opposite orientation convention $W=-h$, which has the same law.)
\steps{R.2, R.2.1, R.2.2, R.2.3, C.N4}
\end{proof}

The proof of (R3) is a bijection: reversing a marked path from $a$ to $b$ preserves weights and turns the ratio of partition functions
into the expectation of $m_{a,b}/(m_{a,b}+1)$; \eqref{lb:eq:R3} follows because this number is $0$ for $m_{a,b}=0$ and at least
$\frac12$ otherwise.

\begin{proof}[Proof of (R3)]
Write $L^{ab}_\varphi$ for the union of the $L^{\{a,b\}}_n$ over the currents $n$ with $\delta n=\varphi$, and $\lambda^{ab}:=\lambda^{\{a,b\}}$.
By \eqref{lb:eq:cur} with $k=2$ and Lemma~\ref{lb:lem:R21} with $S=\{a,b\}$, $\langle\sigma_a^2\bar\sigma_b^2\rangle=Z^\varphi/Z^0$ with
$Z^\varphi=\sum_{\omega\in L^{ab}_\varphi}\lambda^{ab}(\omega)$, $\varphi=2(\delta_a-\delta_b)$. In such $\omega$ every path starts and ends in
$\{a,b\}$ and does not visit $\{a,b\}$ in between; for $x,y\in\{a,b\}$ let $m_{x,y}(\omega)$ be the number of paths from $x$ to $y$. The
number of paths starting at $a$ minus the number ending at $a$ is $\varphi_a=2$, i.e.\ $(m_{a,a}+m_{a,b})-(m_{a,a}+m_{b,a})=2$, so
$m_{a,b}-m_{b,a}=2$. Reversing one path from $a$ to $b$ changes no multigraph, hence no weight, and
gives $\omega'\in L^{ab}_0$ with $m_{b,a}(\omega')=m_{b,a}(\omega)+1$; the map $(\omega,\gamma)\mapsto(\omega',\text{reversed }\gamma)$ is a
bijection onto pairs ($\omega'\in L^{ab}_0$, $\gamma'$ a path from $b$ to $a$). Hence
\[
\sum_{L^{ab}_\varphi}\lambda=\sum_{(\omega,\gamma)}\frac{\lambda}{m_{a,b}(\omega)}=\sum_{(\omega,\gamma)}\frac{\lambda}{m_{b,a}(\omega)+2}
=\sum_{\omega'\in L^{ab}_0}\lambda^{ab}(\omega')\frac{m_{b,a}(\omega')}{m_{b,a}(\omega')+1}.
\]
Let $L^\emptyset_0$ be the union of the $L^\emptyset_n$ over the sourceless $n$. Forgetting the pairings at $a$ and $b$, i.e.\ cutting
every loop at each of its visits to $a$ or $b$, maps $L^\emptyset_0$ onto $L^{ab}_0$ with $\prod_{v\in\{a,b\}}(\deg_M(v)/2)!$
preimages, each of weight $\lambda^{ab}/\prod(\deg_M(v)/2)!$. The paths from $b$ to $a$ of the image are exactly the pieces of loops
from $b$ to $a$ not visiting $a$ or $b$ in between, so the map preserves $m_{b,a}$, and likewise $m_{a,b}$. In $L^{ab}_0$ the count at
$a$ above, with $\varphi_a=0$, gives $m_{a,b}=m_{b,a}$. Dividing by $Z^0$ gives $\langle\sigma_a^2\bar\sigma_b^2\rangle_G=
E_G[m_{a,b}/(m_{a,b}+1)]$. As
$m/(m+1)$ is $0$ for $m=0$ and in $[1/2,1)$ for $m\ge1$, \eqref{lb:eq:R3} follows. The graph need not be planar.
\steps{R.3, P.CUR, R.2.1}
\end{proof}

The intuition for (R4) is stated after \eqref{lb:eq:R4} in Section~\ref{lb:ssec:chi}. The proof makes it precise by measuring the
winding around face $0$ with a vertical half-line that starts in face $0$ and runs downwards: only the axis edge between $(0,0)$ and
$(1,0)$ and the parts of a loop below the axis that run from one half of the axis to the other contribute to the signed number of
crossings of this half-line.

\begin{proof}[Proof of (R4)]
Choose $p=(0.4,y_0)$ with $y_0>0$ so small that the segment from $p$ to $(0.4,0)$, without its endpoint $(0.4,0)$, lies in face $0$,
and let $r$ be the downward vertical
half-line from $p$. It meets no vertex of $\Gp$ (vertices have first coordinate in $\Z$ or $\Z+\frac12$), so the winding of a closed curve
avoiding $p$ is its signed crossing number with $r$. Loops are drawn along the edges of $\Gp$, as in the proof of (R2). No edge of $\Gp$ meets the $x$-axis except at vertices of $\Z^2$ or along axis edges,
so the part of a loop between consecutive visits to $L$ (a \emph{segment}) is an axis edge or an excursion in one open half-plane. Upper
excursions and axis edges other than $(0,0)(1,0)$ do not meet $r$. A lower excursion with both ends in $L_+$ (or both in $L_-$), closed by
the axis segment between its ends, is a closed curve in the closed lower half-plane, with winding $0$ around $p$; a lower excursion from
$L_+$ to $L_-$, closed along the axis, has total crossing number $0$ and the closing segment crosses $r$ once, so the excursion has the
crossing number $s\in\{\pm1\}$ of the step $(1,0)\to(0,0)$. Thus the winding of a loop around $p$ is $s(A-B)$, where $A$ counts its lower
excursions from $L_+$ to $L_-$ and steps $(1,0)\to(0,0)$, and $B$ those from $L_-$ to $L_+$ and steps $(0,0)\to(1,0)$. A loop not visiting
$L$ does not meet the $x$-axis (by the observation above, every point of an edge on the axis is a vertex in $L$ or lies on an axis edge, whose
ends are in $L$), so it lies in one open half-plane. The lower one is convex and does not contain $p$, so the winding is $0$; in the upper one the loop
does not meet $r$, since $r\cap\{y>0\}$ lies in face $0$, so its crossing number with $r$, which is its winding, is $0$.

Along a closed loop the side of consecutive visits switches from $L_+$ to $L_-$ as often as back, say $N$ times each; $0\le A,B\le N$, so
the winding is at most $N$ in absolute value. Each $L_+\to L_-$ switching segment runs from some $s\in L_+$ to some $t\in L_-$ without visiting
$L$ in between, so it is a piece counted by $m_{s,t}$. Summing over loops gives \eqref{lb:eq:R4}.
\steps{R.4, R.4.1, R.4.2, G.HC}
\end{proof}

The idea of the following proof is described after Lemma~\ref{lb:lem:mom}: H\"older's inequality reduces the claim to moments of
the number of copies of an edge, and these are bounded through the net flow, which has the dual height law, and the explicit law of
the remaining part given the net flows.

\begin{proof}[Proof of Lemma~\ref{lb:lem:mom}]
\emph{Visits.} Each piece counted by $m_{s,t}$ starts at $s$ with a distinct copy of an edge at $s$; so
$m_{s,t}\le\sum_{s'\sim s}\omega_{ss'}1\{m_{s,t}>0\}$, where $\omega_e$ is the number of copies of $e$, and H\"older's inequality with
$1/p+1/p^*=1$ gives $E[m_{s,t}]\le\deg_G(s)\max_{s'}E[\omega_{ss'}^{p^*}]^{1/p^*}P(m_{s,t}>0)^{1/p}$, the maximum being over the neighbours $s'$ of
$s$ in $G$ (if $s$ has none, then $m_{s,t}=0$ and there is nothing to prove). Under $P_G$, $\omega_e$ has the law of
$|n|_e$ under the current measure $\propto w(n)$ on sourceless currents (Lemma~\ref{lb:lem:R21} with $S=\emptyset$).

\emph{Amplitude given the net flows.} The constraint $\delta n=0$ depends only on the net flows $N_e$, and for fixed $N_e=k\ge0$ the pairs
$(n(v,v'),n(v',v))$ are $(i+k,i)$ with weight $(J_e/2)^{2i+k}/(i!\,(i+k)!)$. So, given all net flows, the $X_e:=\min(n(v,v'),n(v',v))$ are
independent with
\[
P(Y_k(J)=i)=\frac{(J/2)^{2i+k}}{i!\,(i+k)!\,I_k(J)},\qquad i\ge0,
\]
for $k=|N_e|$, $J=J_e$; summing out the $X_e$ shows that the net flows have the dual-height law $\propto\prod_eI_{N_e}(J_e)$.

\emph{Moments of $Y_k$.} With falling factorials, $E[(Y_k)_r]=(J/2)^rI_{k+r}(J)/I_k(J)$. Since $j\mapsto I_j(J)$ is log-concave
(Lemma~\ref{lb:lem:22}(ii)), the ratios $I_{j+1}/I_j$ are non-increasing in $j\ge0$ and $I_{k+r}/I_k\le I_r/I_0$, so
$E[(Y_k)_r]\le(a/2)^re^{2a}=:c_r$ for $J\le a$ (using $I_r(J)\le e^J$, the generating function at $\phi=0$, and $I_0(J)\ge1$, its
series). With $i^r\le2^r((i)_r+r^r)$,
$E[Y_k^r]\le2^r(c_r+r^r)$ uniformly in $k\ge0$ and $J\in(0,a]$; for real $s$ use $Y^s\le1+Y^{\lceil s\rceil}$.

\emph{Moments of $|n|_e$.} $|n|_e=|N_e|+2X_e$ and $(x+y)^s\le2^{s-1}(x^s+y^s)$ for $x,y\ge0$ and $s\ge1$ (the exponent needed is $s=p^*>1$). By the gradient bound of Lemma~\ref{cp:lem-N7} with
$R_e=e^{J_e\cos}$, $E|N_e|^s\le e^{J_e}\sum_l|l|^sI_l(J_e)\le e^a\sum_l|l|^sI_l(a)<\infty$ (since $I_l(J)$ is non-decreasing in $J$, $c<a$,
and $I_l(a)\le(a/2)^{|l|}e^a/|l|!$). Hence $E|n|_e^s\le C(s):=2^{s-1}\bigl(e^a\sum_l|l|^sI_l(a)+2^s\tilde C(s)\bigr)$ with $\tilde C(s)$ the
bound on $E[Y_k^s]$, uniformly over finite subgraphs of $\Gp$ and edges. Take $C_p:=C(p^*)^{1/p^*}$.
\steps{P.L11, P.MOM, P.NX, P.L14, R.2.1, C.N4, C.N5, C.N7}
\end{proof}

\subsection{Reflection inequalities}\label{lb:app:refl}

This subsection proves the reflection inequality of the fifth link of the lower bound; the idea is described after
Lemma~\ref{lb:lem:refl}. The proof writes out the case of a diagonal line through lattice points, which no edge of $\Z^2$ lies on or crosses, so that every
current splits into a current on each side.

\begin{proof}[Proof of Lemma~\ref{lb:lem:refl}]
Each listed reflection $R$ is an automorphism of $\Z^2$. For $N$ large let $G_N$ be the subgraph induced by $\Lambda_N\cup R(\Lambda_N)$:
finite, $R$-symmetric, containing $a,b,R(b)$. It suffices to prove the inequality on $G_N$ with homogeneous coupling $\beta$ and let
$N\to\infty$ (Lemma~\ref{lb:lem:inf}). For horizontal or vertical lines through vertices this is Lemma~22 of~\cite{vEL} (whose proof is inspired by that of~\cite{ADTW} for the Ising model), stated there for a
subgraph of $\Z^2$ symmetric under reflection across a line, with $a,b$ on the same side; its printed proof is given for horizontal and
vertical lines through vertices, which is the case used.

\emph{Diagonal lines.} Let $\mathcal L=\{x-y=k\}$ (the case $x+y=k$ is the same), $G=(V,E)$ finite and $R$-symmetric, $a,b$ strictly on one
side, and $a\ne b$ (for $a=b$ the left side is $1$). Along an edge of $\Z^2$, $x-y$ changes by exactly $\pm1$; so no edge has both endpoints
on $\mathcal L$ and none crosses it. With $Z:=V\cap\mathcal L$, $V_-:=V\cap\{x-y\le k\}$, $V_+:=V\cap\{x-y\ge k\}$ and $E_\mp$ the edges with both
endpoints in $V_\mp$, we have $E=E_-\sqcup E_+$, $V_-\cap V_+=Z$, and $R$ maps $(V_+,E_+)$ onto $(V_-,E_-)$ fixing $Z$. Replacing $(a,b)$
by $(Ra,Rb)$ if necessary, $a,b\in V_-\setminus Z$. By \eqref{lb:eq:cur}, $\langle\sigma_a\bar\sigma_c\rangle_G=Z^{\delta_a-\delta_c}_G/Z^0_G$
for $c\in\{b,R(b)\}$.

\emph{Decomposition.} Let $C_j$ be the set of $\phi:V_-\to\Z$ vanishing off $Z$ with $\sum_Z\phi=j$. A current $n$ on $G$ is the pair of its
restrictions $r$ to $E_-$ and $b'$ to $E_+$, and $w(n)=w(r)w(b')$. If $\delta n=\delta_a-\delta_{R(b)}$, then $\phi:=\delta_a-\delta r$
vanishes off $Z$ (all edges at a vertex of $V_-\setminus Z$ are in $E_-$) and $\sum_Z\phi=1$; the reflected and reversed current
$t:=(b'\circ R)^{\mathrm{rev}}$ on $G_-$ has $\delta t=\delta_b-\phi$ and $w(t)=w(b')$. This is a bijection, so
\[
Z^{\delta_a-\delta_{R(b)}}_G=\sum_{\phi\in C_1}\ \sum_{\delta r=\delta_a-\phi,\ \delta t=\delta_b-\phi}w(r)w(t)
=\sum_{\phi\in C_1}\ \sum_{\omega\in\tilde L^Z_{\delta_a-\phi,\delta_b-\phi}}\tilde\lambda^Z_\beta(\omega),
\]
where $\tilde L^S_{\varphi_1,\varphi_2}$ is defined as follows~\cite[App.~A]{vEL}. For currents $r,t$ on $G_-$ the multigraph $M$
has $|r|_e+|t|_e$ labelled copies of $e$, $|r|_e$ of them red and $|t|_e$ blue. A \emph{coloured loop configuration outside $S$}
consistent with $r,t$ is a set of unrooted directed loops avoiding $S$ and directed paths not visiting $S$ except possibly at their
start and end, which together traverse every copy exactly once, the red (blue) copies of $e=vv'$ being traversed $r(v,v')$
($t(v,v')$) times from $v$ to $v'$ and $r(v',v)$ ($t(v',v)$) times back, and such that at each $v\notin S$ exactly
$\max(\varphi_v,0)$ paths start and $\max(-\varphi_v,0)$ paths end, where $\varphi:=\delta r+\delta t$ is the total source;
$\tilde L^S_{\varphi_1,\varphi_2}$ is the union of these sets over $\delta r=\varphi_1$, $\delta t=\varphi_2$. The second equality is the identity of~\cite[eq.~(19)]{vEL}: for fixed currents $r,t$ the
total weight of the coloured loop configurations outside $S=Z$ whose colours are $r$ and $t$ is $w(r)w(t)$; summing over $r,t$ with the
given sources gives the sum over $\tilde L^Z_{\delta_a-\phi,\delta_b-\phi}$. The weight~\cite[eq.~(17)]{vEL} is
\[
\tilde\lambda^S_\beta(\omega)=\prod_{v\in V\setminus S}\frac{|\varphi_v|!}{((\deg_M(v)+|\varphi_v|)/2)!}\prod_{e\in E}\frac{1}{M_e!}
\Bigl(\frac\beta2\Bigr)^{M_e},
\]
$\varphi$ the total sources of $\omega$ and $M$ its multigraph; here $V$ and $E$ are the vertex and edge sets of $G_-$. (The count
behind the identity: the labels of the copies are the same for all colourings; on an edge $e=vv'$ there are
$M_e!/(r(v,v')!\,r(v',v)!\,t(v,v')!\,t(v',v)!)$ ways to choose colours and directions of the copies; at $v\notin S$ with $d_{\rm in}$
incoming and $d_{\rm out}$ outgoing copies there are $\max(d_{\rm in},d_{\rm out})!/|\varphi_v|!$ ways to pair incoming with outgoing
copies so that $|\varphi_v|$ copies stay unpaired, and $\max(d_{\rm in},d_{\rm out})=(\deg_M(v)+|\varphi_v|)/2$. These numbers cancel the
factorials of $\tilde\lambda^S_\beta$ and leave $w(r)w(t)$.)

\emph{Switching.} In $\omega\in\tilde L^Z_{\delta_a-\phi,\delta_b-\phi}$ the total sources off $Z$ are $+1$ at $a$ and at $b$ and $0$ elsewhere.
Off $S=Z$, paths start only at vertices of positive and end only at vertices of negative total source, and exactly $|\varphi_v|$ path
endpoints lie at such a vertex $v$. So exactly one path $\gamma$ has an endpoint at $b$, it starts there, and since no vertex off $Z$
has negative total source, it ends at some $z\in Z$. Path switching (reverse $\gamma$ and swap the colours of its edges) maps
$\omega$ into $\tilde L^Z_{\delta_a-\delta_b-\phi',-\phi'}$ with $\phi':=\phi-\delta_z\in C_0$, without changing the multigraph~\cite[App.~A]{vEL}.
The weight depends only on $M$ and on $|\varphi_v|$ for $v\notin Z$; $z\in Z$, and at $b$ the total source changes from $+1$ to $-1$; so the
weight is unchanged. Switching the path ending at $b$ back recovers $\omega$, and $\phi=\phi'+\delta_z$ is determined, so the map is
injective. All weights are non-negative, hence
\[
Z^{\delta_a-\delta_{R(b)}}_G\ \le\ \sum_{\phi'\in C_0}\ \sum_{\omega'\in\tilde L^Z_{\delta_a-\delta_b-\phi',-\phi'}}\tilde\lambda^Z_\beta(\omega').
\]

\emph{Reassembly.} By eq.~(19) of~\cite{vEL} again, the right side is $\sum_{\phi'\in C_0}\sum w(r)w(t)$ over $\delta r=\delta_a-\delta_b-\phi'$,
$\delta t=-\phi'$, and $(\phi',r,t)\mapsto(r,(t^{\mathrm{rev}})\circ R)$ is a bijection onto the currents on $G$ with sources
$\delta_a-\delta_b$ (the inverse restricts to $E_\mp$). So the right side is $Z^{\delta_a-\delta_b}_G$; divide by $Z^0_G>0$.
\steps{P.28INF, P.28, P.28.1, P.28.2, P.28.3, P.28.4, P.L22, P.CUR, P.V17, P.V19, P.VSW, P.SW, P.INF, DEF.YCUR}
\end{proof}
The switching invariance used above, with one endpoint in $S$ and the other with unchanged absolute source, is not printed in~\cite{vEL};
it is read off the weight formula (17) as in the proof.

\subsection{Cable coefficients}\label{lb:app:cable}

The Villain factor of a piece (Definition~\ref{def:rows}) is realised on the circle as the limit $N\to\infty$ of a cable: $N$ XY bonds
of coupling $N\beta$ in series through $N-1$ free circle vertices. For finite $N$ the cable is in general not the Villain factor (for instance for
$N=1$ and $\beta\downarrow0$ the normalised first Fourier coefficients are $\rho_1(\beta)\sim\beta/2$ and $e^{-1/(2\beta)}$). Integrating
out the free vertices convolves the $N$ bond weights, so the effective weight of the cable has, after division by $I_0(N\beta)^N$, the
Fourier coefficients $\rho_k(N\beta)^N$, where $\rho_k(x):=I_k(x)/I_0(x)$; let $\kappa_N(\phi):=\sum_k\rho_k(N\beta)^Ne^{ik\phi}$,
$DG_\beta(k):=e^{-k^2/(2\beta)}$ and $v_\beta(\phi):=\sum_kDG_\beta(k)e^{ik\phi}$. \steps{DEF.YCMP, DEF.YGEN}

\begin{lemma}[Cable limit]\label{lb:lem:cable}
For $\beta>0$ and every integer $k$: $x(1-\rho_k(x))\to k^2/2$ as $x\to\infty$, hence $\rho_k(N\beta)^N\to DG_\beta(k)$ as $N\to\infty$.
Moreover $\sup_\phi|\kappa_N(\phi)-v_\beta(\phi)|\le\sum_k|\rho_k(N\beta)^N-DG_\beta(k)|\to0$ and $\sup_\phi|\log\kappa_N-\log v_\beta|\to0$.
\steps{R.1.1, R.1.2}
\end{lemma}
\begin{proof}
$\rho_k(x)=E_x\cos(k\Theta)$ for $\Theta$ with density $\propto e^{x\cos\theta}$ on $(-\pi,\pi]$. From $u^2/2-u^4/24\le1-\cos u\le u^2/2$,
\[
\tfrac{k^2}{2}E_x\Theta^2-\tfrac{k^4}{24}E_x\Theta^4\ \le\ 1-\rho_k(x)\ \le\ \tfrac{k^2}{2}E_x\Theta^2 .
\]
Substituting $\theta=t/\sqrt x$, the density of $t$ is proportional to $F_x(t)=e^{-x(1-\cos(t/\sqrt x))}1\{|t|\le\pi\sqrt x\}\to e^{-t^2/2}$,
dominated by $e^{-2t^2/\pi^2}$ (as $1-\cos\theta\ge2\theta^2/\pi^2$ on $[-\pi,\pi]$); so $xE_x\Theta^2\to1$, $x^2E_x\Theta^4\to3$, and
$x(1-\rho_k(x))\to k^2/2$. With $y_N:=1-\rho_k(N\beta)$, $Ny_N\to k^2/(2\beta)$ and $N\log(1-y_N)\to-k^2/(2\beta)$.

For the uniform statements: by log-concavity of $j\mapsto I_j(x)$ (Lemma~\ref{lb:lem:22}(ii)), $\rho_k(x)\le\rho_1(x)^{|k|}$. The numbers
$\rho_1(N\beta)^N$ are $<1$ and converge to $e^{-1/(2\beta)}<1$, so $c_\beta:=\sup_N\rho_1(N\beta)^N<1$, and
$|\rho_k(N\beta)^N-DG_\beta(k)|\le c_\beta^{|k|}+DG_\beta(k)$ is summable; dominated convergence in $\ell^1(\Z)$ gives the first limit, which
bounds $|\kappa_N-v_\beta|$ pointwise. Since $v_\beta(\phi)=\sqrt{2\pi\beta}\sum_me^{-\beta(\phi-2\pi m)^2/2}$ is continuous and positive,
$\min v_\beta>0$; for $N$ large $\kappa_N\ge\min v_\beta/2$, and $|\log\kappa_N-\log v_\beta|\le|\kappa_N-v_\beta|/(\min v_\beta/2)$.
\steps{R.1.1, R.1.2, C.N5}
\end{proof}

\section{Delocalisation on the honeycomb: proof of Theorem~\ref{thm:D}}\label{app:D}

This appendix proves Theorem~\ref{thm:D}, the delocalisation statement on which both halves of the main theorem rest. The argument
follows Lammers' proof of delocalisation for height functions on cubic planar graphs~\cite{Lam20}, in particular his Lemmas~5.5,
5.7 and~5.8, with three changes. %
First, Lammers obtains the measure to which his lemmas are applied through his Theorem~5.1 and its corollaries (an
extremality statement, which rests on Sheffield's work on random surfaces~\cite{She05}); we use neither these nor his main theorem. Instead the measure $\mu^*$ is built directly (steps S1--S8 below) from the finite-volume measures, using the
absolute-value association (AF) and the uniform exponential tails of Corollary~\ref{cor:T}. Second, Lammers' lemmas are written
out for edge-dependent potentials and checked to use only properties (M1)--(M4) of $\mu^*$ and the excitation of the potentials.
Third, the non-coexistence input,
which is printed for $\Z^2$ by Duminil-Copin, Raoufi and Tassion~\cite[Theorem~1.5]{DRT17},
is replaced by Theorem~\ref{thm:H}, proved in Appendix~\ref{app:H} for the two pairs of graphs that occur. Theorem~\ref{thm:D} is
stated for the honeycomb graph only, the only graph on which it is used.

\subsection{Setting and statement}\label{D:sec:setting}

\paragraph{The honeycomb graph.} For $Q\in\Z^2$ let $\mathrm{lo}(Q)$ and $\mathrm{up}(Q)$ be two vertices, drawn at
$Q+(\tfrac13,\tfrac13)$ and $Q+(\tfrac23,\tfrac23)$. The honeycomb graph $\hc$ has these vertices and, for every $Q$, the three
edges
\[
\mathrm{lo}(Q)\mathrm{up}(Q)\ \ (\text{the diagonal edge}),\qquad \mathrm{lo}(Q)\mathrm{up}(Q-e_2),\qquad \mathrm{lo}(Q)\mathrm{up}(Q-e_1)
\ \ (\text{square edges}),
\]
drawn as straight segments. It is $3$-regular: the neighbours of $\mathrm{lo}(Q)$ are $\mathrm{up}(Q),\mathrm{up}(Q-e_2),\mathrm{up}(Q-e_1)$,
and those of $\mathrm{up}(Q)$ are $\mathrm{lo}(Q),\mathrm{lo}(Q+e_2),\mathrm{lo}(Q+e_1)$. It is connected: $\mathrm{lo}(Q),\mathrm{up}(Q),
\mathrm{lo}(Q+e_i)$ is a path for $i=1,2$, so all vertices $\mathrm{lo}(Q)$ are connected, and $\mathrm{up}(Q)$ is adjacent to
$\mathrm{lo}(Q)$. The drawing is planar (two distinct edges meet at most in a common endpoint); this is the drawing fact (D1), proved in
Appendix~\ref{app:H}. The group $\Z^2$ acts on $\hc$ by the translations
$\tau_z:\mathrm{lo}(Q)\mapsto\mathrm{lo}(Q+z)$, $\mathrm{up}(Q)\mapsto\mathrm{up}(Q+z)$; the action is free, with two vertex orbits
and three edge orbits. The root vertex is $r:=0:=\mathrm{lo}(0)$. The action extends to edges and to configurations by
$(\tau_zf)(v):=f(\tau_{-z}v)$; a measure $m$ is \emph{invariant} if $m\circ\tau_z^{-1}=m$ for all $z$, \emph{mixing} if it is invariant
and $m(A\cap\tau_zB)\to m(A)m(B)$ as $|z|\to\infty$ for all events $A,B$, and \emph{ergodic} if every invariant event has probability $0$
or $1$. A \emph{factor} of $(\Omega,m)$ is the image of $m$ under a measurable map commuting with the actions.
\steps{DEF.HC, DEF.ACT}

\paragraph{Potentials and height measures.} A \emph{potential} is a function $V:\Z\to\R$ that is convex
($V(k+1)-2V(k)+V(k-1)\ge0$), symmetric ($V(-k)=V(k)$), and has $\sum_ke^{-V(k)}<\infty$. It is \emph{excited} if
$V(\pm1)\le V(0)+\log2$. Let each edge $e=xy$ of $\hc$ be oriented once and carry a potential $V_e$. For a finite vertex set
$\Lambda$ let $E(\Lambda)$ be the set of edges with at least one endpoint in $\Lambda$, and for $\psi\in\Z^{V}$ let
$\gamma_\Lambda(\cdot,\psi)$ be the probability measure on $\Z^{V}$ with $\phi=\psi$ off $\Lambda$ and weight on $\Z^\Lambda$
proportional to
\[
\exp\Bigl(-\sum_{e=xy\in E(\Lambda)}V_e\bigl(\phi(y)-\phi(x)\bigr)\Bigr).
\]
For a finite set $B$, $\partial B$ denotes its exterior vertex boundary (the vertices outside $B$ adjacent to $B$); the marginal of
$\gamma_B(\cdot,\psi)$ on $\Z^B$ depends on $\psi$ only through $\psi|_{\partial B}$ (the measure itself also fixes $\phi=\psi$ off $B$), and
 $\gamma_Bf(\psi):=\int f\,d\gamma_B(\cdot,\psi)$. We write
$\mu_\Lambda:=\gamma_\Lambda(\cdot,0)$ and $\xi:=|\phi|$ (coordinatewise). A probability measure $\mu$ on $\Z^V$ is a \emph{Gibbs
measure} for $(V_e)$ if $\mu(f)=\mu(\gamma_Bf)$ for every finite $B$ and every bounded local $f$. Configuration spaces
$\Z^S$, $\Z_{\ge0}^S$, $\{0,1\}^S$ carry the coordinatewise order; a function or event is \emph{increasing} if it is non-decreasing in
this order, \emph{decreasing} if its complement (negative) is increasing, and a \emph{cylinder} event depends on finitely many
coordinates. A measure is \emph{positively associated} for a class of increasing functions if $m(FG)\ge m(F)m(G)$ for $F,G$ in the
class; $m_1\le_{\mathrm{st}}m_2$ means $m_1(F)\le m_2(F)$ for every bounded increasing $F$.
\steps{DEF.POT, DEF.HM, DEF.ORDER}

\paragraph{Setting (D).} The graph is $\hc$ with its $\Z^2$-action, and $(V_e)_{e\in E(\hc)}$ is a $\Z^2$-invariant family of
potentials (so at most three distinct $V_e$, one per edge orbit). Three hypotheses are named; each is assumed only where a statement
says so:
\begin{itemize}
\item[(EX)] every $V_e$ is excited;
\item[(AF)] for every finite $\Lambda\subset V(\hc)$ the law of $\xi$ under $\mu_\Lambda$ is positively associated for bounded
increasing functions;
\item[(H)] $\sup_{\Lambda\text{ finite}}E_{\mu_\Lambda}|\phi_x|<\infty$ for every vertex $x$.
\end{itemize}
\steps{DEF.SETD}

\begin{theorem}[Delocalisation on the honeycomb with two potentials]\label{thm:D}
In Setting (D), that is, on the honeycomb graph $\hc$ with any $\Z^2$-invariant family $(V_e)$ of potentials, if (EX) and (AF)
hold then (H) fails: there is a vertex $x$ with $\sup_{\Lambda\text{ finite}}E_{\mu_\Lambda}|\phi_x|=\infty$.
\steps{D.THM, DEF.SETD}
\end{theorem}

The theorem is applied twice. For the dual heights of the XY model (Proposition~\ref{prop:delocGprime}), (EX) is the certified
inequality on Bessel ratios of Lemma~\ref{lb:lem:ex} and (AF) is Proposition~\ref{prop:AF}. For the composite honeycomb of a reference
(Proposition~\ref{prop:delocRef}), (EX) is the condition $\rho_C\ge\frac12$, $\rho_A^2\ge\frac12$ on the ratios of its two pieces and
(AF) is Lemma~\ref{cp:lem-N6}.

\paragraph{Facts proved elsewhere in the paper.} The proof uses the following statements, proved elsewhere in the
paper. They are recalled here in abbreviated form; the full hypotheses are those of the results cited, and they are checked at each use. (1) Normalisability: on a connected graph with $\Lambda$ finite, $\Lambda\ne V$, $E(\Lambda)$
finite and convex $V_e$ with $\sum_ke^{-V_e(k)}<\infty$, $Z_\Lambda(\psi)<\infty$ and $\phi(x)$ has an exponential moment under
$\gamma_\Lambda(\cdot,\psi)$, also after adding bounded single-site factors or replacing some $V_e$ by finite-support single-site
constraints, provided every component of $\Lambda$ in the remaining edges is joined to the outside or rooted at a constrained
vertex and at least one configuration has positive weight (Lemma~\ref{lb:lem:S1}). (2) Monotonicity in the boundary condition: if $m_\psi$ has weight
$\prod_{e\in E(B)}e^{-V_e(\phi(y)-\phi(x))}\prod_{y\in B}g_y(\phi(y))$ on a locally finite graph, with $B$ finite, convex $V_e$ and
single-site factors $g_y\ge0$ supported on intervals, both measures are normalisable, and $\psi\le\psi'$ on $\partial B$, then
$m_\psi\le_{\mathrm{st}}m_{\psi'}$ as laws on $\Z^B$ (Lemma~\ref{lb:lem:mon}, through Holley's inequality~\cite{Hol74}). (3) The lattice condition for $\gamma_\Lambda(\cdot,\psi)$, also conditioned on $\{\phi|_S\ge\alpha\}$
(Lemma~\ref{lb:lem:23}), and positive association from the lattice condition on a product of integer intervals
(Lemma~\ref{lb:lem:fkgz}, through~\cite[Proposition~1]{FKG71}). (4) For a finite graph $H$ and $p\in[0,1)^{E_H}$ let $\phi_p$ be the
random-cluster measure with cluster weight $2$, $\phi_p(\omega)\propto\prod_ep_e^{\omega_e}(1-p_e)^{1-\omega_e}2^{k(\omega)}$
($k(\omega)$ the number of clusters); it is positively associated, and $\phi_p\le_{\mathrm{st}}\phi_{p'}$ if $p\le p'$
(Lemma~\ref{lb:lem:23b}). (5) Corollary~\ref{cor:T}: if $\sup_\Lambda E_{\mu_\Lambda}|\phi_x|<\infty$, the laws of $|\phi_x|$ under
$\mu_\Lambda$ have exponential tails uniformly in $\Lambda$. (6) Standard measure theory: Kolmogorov's extension theorem, von
Neumann's mean ergodic theorem for $\Z^2$-actions, inner regularity of Borel probability measures on compact metrisable spaces,
and the monotone class theorem.
\steps{G.S1, G.MON, G.23, G.FKGZ, G.23b, G.T, P.STD, DEF.FK}

\subsection{Outline of the proof}\label{D:sec:outline}

Assume (EX), (AF) and, for a contradiction, (H). The proof has two parts.

\emph{Construction of $\mu^*$.} We construct a probability measure $\mu^*$ on $\Z^{V(\hc)}$ with the four properties
\begin{itemize}
\item[(M1)] $\mu^*$ is a $\Z^2$-invariant Gibbs measure for $(V_e)$;
\item[(M2)] $\mu^*$ is mixing;
\item[(M3)] $\mu^*(A\cap B)\ge\mu^*(A)\mu^*(B)$ for increasing cylinder events $A,B$ of $\phi$;
\item[(M4)] $\mu^*(|\phi_x|)<\infty$ for every $x$.
\end{itemize}
The finite-volume measure $\mu_\Lambda$ is written as a joint law $P_\Lambda$ of $\xi=|\phi|$ and a bond
configuration $\omega$ such that $\phi$ is $\xi$ with an independent fair sign on each $\omega$-cluster (S1). By (AF), $P_\Lambda$ is
positively associated and increasing in $\Lambda$ (S2); by (H) it converges to an infinite-volume measure $P$, which is invariant,
positively associated for increasing cylinder events and has exponential tails (S3), and is mixing (S4). A Burton--Keane argument shows that the number $n_0$ of
infinite $\omega$-clusters is $0$ or $1$ (S5). Assigning signs to the clusters gives the limit $\mu'$ of $\mu_\Lambda$ (S6). If
$n_0=0$, $\mu^*:=\mu'$ (S7); if $n_0=1$, $\mu^*$ is the part of $\mu'$ in which the infinite cluster has sign $+$ (S8).

\emph{Contradiction.} Non-coexistence (Theorem~\ref{thm:NC}) says that, for $\mu^*$ with (M1)--(M3) and independent fair
coins on the edges, a level set $\{\phi\ge k+1\}$ and its complement do not both percolate, and neither do the two sign classes
$\{\sigma=\pm1\}$ of an edge spin $\sigma$ built from $\phi$ and the coins. Its proof reduces, by a bond construction, to
Theorem~\ref{thm:H}. Lammers' Lemma~5.5, written out for edge-dependent potentials, turns non-percolation of a level set into a
bound on $\mu^*(\phi(r))$, and Lemmas~5.7 and~5.8 then show that $t:=\mu^*(\phi(r))$, finite by (M4), lies in no interval
$(k,k+1)$ and in no interval $(k-\tfrac12,k+\tfrac12)$, $k\in\Z$. No real number has both properties (S9).

Table~\ref{D:tab:stages} lists the stages with one line each. The assumption (H) that is to be refuted is used in stages S3 to S8;
stage S9 does not use it, only the excitation condition and the properties (M1) to (M4) of the measure $\mu^*$ built in S1 to S8.

\begin{table}[ht]\centering\small
\begin{tabular}{p{0.07\textwidth}p{0.47\textwidth}p{0.36\textwidth}}
\toprule
Stage & What it establishes & What it is used for\\ \midrule
S1 & the height measure $\mu_\Lambda$ as a joint law $P_\Lambda$ of $\xi=|\phi|$ and bonds $\omega$, with fair signs on the
$\omega$-clusters (Proposition~\ref{D:prop:S1}) & the setting of S2 to S6\\
S2 & $P_\Lambda$ is positively associated and increases with $\Lambda$ on increasing events (Lemmas~\ref{D:lem:S2a},
\ref{D:lem:S2b}) & existence of the limit in S3; volume monotonicity in Propositions~\ref{prop:delocGprime} and~\ref{prop:delocRef}\\
S3 & under (H), the limit $P$ exists, is invariant, positively associated and has exponential tails (Propositions~\ref{D:prop:S3a},
\ref{D:prop:S3b}) & S4 to S8; property (M4)\\
S4 & $P$ is mixing, hence ergodic (Proposition~\ref{D:prop:S4}) & S5; property (M2)\\
S5 & the number of infinite $\omega$-clusters is almost surely $0$ or $1$ (Proposition~\ref{D:prop:S5}) & the two cases S7 and S8\\
S6 & the limit $\mu'$ of $\mu_\Lambda$ exists and is an invariant, positively associated Gibbs measure (Lemma~\ref{D:lem:S6c}) & S7
and S8; properties (M1), (M3)\\
S7 & with no infinite cluster, $\mu^*:=\mu'$ has (M1) to (M4) (Proposition~\ref{D:prop:S7}) & S9\\
S8 & with one infinite cluster, $\mu^*:=\mu^+$, the part of $\mu'$ in which that cluster has sign $+$, has (M1) to (M4)
(Proposition~\ref{D:prop:S8}) & S9\\
S9 & non-coexistence (Theorem~\ref{thm:NC}) and Lammers' Lemmas~5.5, 5.7, 5.8: $\mu^*(\phi(r))$ is an integer and is not an integer
(Lemmas~\ref{D:lem:L57}, \ref{D:lem:L58}) & the contradiction that proves Theorem~\ref{thm:D}\\
\bottomrule
\end{tabular}
\caption{The stages of the proof of Theorem~\ref{thm:D}.}\label{D:tab:stages}
\end{table}

\subsection{Elementary properties of potentials}\label{D:sec:M0}

The elementary lemma below says that a potential is non-decreasing away from $0$ and strictly increasing from some point on. It is
used for the bond parameters of S1 and for the insertion move of S5.

\begin{lemma}\label{D:lem:M0}
Let $V$ be a potential. (a) $V$ is non-decreasing on $\Z_{\ge0}$. (b) There is $m_V\in\Z_{\ge0}$ such that $V$ is strictly
increasing on $\{m_V,m_V+1,\dots\}$. (c) $V(k)\ge V(0)$ for all $k$ and $V(k)\to\infty$ as $|k|\to\infty$. For finitely many
potentials, $m_0:=\max m_V$ is finite.
\steps{D.M0}
\end{lemma}
\begin{proof}
Put $d(k):=V(k+1)-V(k)$; convexity says $d$ is non-decreasing. By symmetry $d(-1)=V(0)-V(1)=-d(0)$, so $d(0)\ge d(-1)=-d(0)$, i.e.
$d(0)\ge0$, and $d(k)\ge0$ for $k\ge0$: this is (a). If $d$ vanished on $\Z_{\ge0}$, $V$ would be constant there and
$\sum_ke^{-V(k)}$ would diverge; so $d(m)>0$ for some $m\ge0$ and then $d(k)\ge d(m)>0$ for $k\ge m$, which is (b) with $m_V:=m$. For
(c), $V(|k|)\ge V(0)$ by (a) and symmetry, and $V(|k|)\ge V(m_V)+(|k|-m_V)d(m_V)$ for $|k|\ge m_V$.
\steps{D.M0}
\end{proof}

\subsection{S1: the joint law of the absolute height and a bond configuration}\label{D:sec:S1}

The first step separates the height into its absolute value and its signs; the construction is that of Lammers and
Ott~\cite[Section~6.1 and the proof of Lemma~7.1]{LO21}, written out for edge-dependent potentials. On one edge, the Boltzmann factor depends on the signs
only through whether they agree; this is written as a mixture over an auxiliary bond variable that may be open only if the signs
agree.

\begin{lemma}\label{D:lem:S1a}
Let $V$ be a potential, $a,b\in\Z_{\ge0}$, $\Delta:=V(a+b)-V(|a-b|)$ and $p:=1-e^{-\Delta}$. Then $\Delta\ge0$, $p\in[0,1)$, $p=0$
if $ab=0$, and for all signs $s,t\in\{+1,-1\}$
\[
e^{-V(tb-sa)}=e^{-V(|a-b|)}\sum_{w\in\{0,1\}}p^w(1-p)^{1-w}\,\mathbf 1\{w=1\Rightarrow s=t\}.
\]
\steps{D.S1a}
\end{lemma}
\begin{proof}
$a+b\ge|a-b|\ge0$ and $V$ is non-decreasing on $\Z_{\ge0}$ (Lemma~\ref{D:lem:M0}), so $0\le\Delta<\infty$ and $p\in[0,1)$. If $ab=0$
then $a+b=|a-b|$, $p=0$, only $w=0$ contributes, and $|tb-sa|=|a-b|$. If $ab>0$ and $s=t$, both sides equal $e^{-V(|a-b|)}$ (the
sum is $(1-p)+p$). If $s\ne t$, $|tb-sa|=a+b$ and the left side is $e^{-V(|a-b|)}e^{-\Delta}$, while the sum is $1-p=e^{-\Delta}$.
\steps{D.S1a}
\end{proof}

\begin{lemma}\label{D:lem:S1b}
For a potential $V$, $\Delta(a,b):=V(a+b)-V(|a-b|)$ is non-decreasing in $a$ and in $b$ on $\Z_{\ge0}^2$. Hence the edge parameters
$p_e(\xi)$ of Proposition~\ref{D:prop:S1} are non-decreasing in $\xi$.
\steps{D.S1b}
\end{lemma}
\begin{proof}
$\Delta$ is symmetric; fix $b$ and compare $a+1$ with $a$. If $a\ge b$, the difference is $[V(a+b+1)-V(a+b)]-[V(a-b+1)-V(a-b)]\ge0$,
because increments of a convex function are non-decreasing and $a+b\ge a-b$. If $a<b$, the difference is
$[V(a+b+1)-V(a+b)]+[V(b-a)-V(b-a-1)]$, a sum of two increments of $V$ on $\Z_{\ge0}$, non-negative by Lemma~\ref{D:lem:M0}(a).
Finally $p=1-e^{-\Delta}$ is increasing in $\Delta$.
\steps{D.S1b}
\end{proof}

For finite $\Lambda$ let $H_\Lambda$ be the finite graph with vertex set $\Lambda$ and the edges of $\hc$ with both endpoints in
$\Lambda$. For $\xi\in\Z_{\ge0}^V$ vanishing off $\Lambda$ and an edge $e=xy$ put
\[
p_e(\xi):=1-\exp\bigl(-(V_e(\xi_x+\xi_y)-V_e(|\xi_x-\xi_y|))\bigr),
\]
and for $\omega\in\{0,1\}^{E}$ vanishing off $H_\Lambda$
\begin{equation}\label{D:eq:W}
W(\xi,\omega):=\prod_{e\in E(\Lambda)}e^{-V_e(|\xi_x-\xi_y|)}\prod_{e\in H_\Lambda}p_e^{\omega_e}(1-p_e)^{1-\omega_e}\;2^{k_+(\xi,\omega)},
\end{equation}
where $k_+$ is the number of clusters of the graph with vertex set $\Lambda\cap\{\xi>0\}$ and the open edges with both endpoints in
it.

\begin{proposition}[the joint law]\label{D:prop:S1}
In Setting (D), for finite $\Lambda$: (i) $\sum W=Z_\Lambda(0)<\infty$; let $P_\Lambda:=W/\sum W$. (ii) If $(\xi,\omega)\sim P_\Lambda$
and, given $(\xi,\omega)$, each cluster counted by $k_+$ receives an independent fair sign, then $\phi:=\xi\times\mathrm{sign}$
($\phi=0$ where $\xi=0$) has law $\mu_\Lambda$. (iii) Under $P_\Lambda$ the conditional law of $\omega$ given $\xi$ is
$\phi_{p(\xi)}$ on $H_\Lambda$, and almost surely every open edge has both endpoints in $\{\xi>0\}$. (iv) The $\xi$-marginal of
$P_\Lambda$ is the law of $|\phi|$ under $\mu_\Lambda$.
\steps{D.S1, DEF.FK}
\end{proposition}
\begin{proof}
The map $\phi\mapsto(\xi,s)$, $\xi=|\phi|$, $s_x=\mathrm{sign}(\phi_x)$ on $\{\xi>0\}$, is a bijection of $\Z^\Lambda$ onto such
pairs. For $e=xy\in E(\Lambda)$ apply Lemma~\ref{D:lem:S1a} with $a=\xi_x$, $b=\xi_y$ (an edge leaving $\Lambda$ has an endpoint of
height $0$, so $p_e=0$ and the value of the missing sign is irrelevant). Multiplying over $E(\Lambda)$ and expanding, the
$\mu_\Lambda$-weight of $\phi$ is a sum over $\omega$ of $\prod_ee^{-V_e(|\xi_x-\xi_y|)}p_e^{\omega_e}(1-p_e)^{1-\omega_e}$ times the
indicator that $s$ is constant on every $\omega$-cluster of $\Lambda\cap\{\xi>0\}$; a term with an open edge at a vertex of height
$0$ vanishes. For fixed $(\xi,\omega)$ with non-zero product there are $2^{k_+}$ admissible $s$; summing over them gives $W$, so
$\sum W=Z_\Lambda(0)$, finite by fact (1). This proves (i), and since the admissible $s$ are equally likely given $(\xi,\omega)$, also
(ii) and (iv). For (iii): on $\{W>0\}$ every open edge joins vertices of $\Lambda$ with $\xi>0$, so
$k_+=k(\omega)-\#\{x\in\Lambda:\xi_x=0\}$ with $k$ the number of clusters of $(\Lambda,\text{open edges})$. For fixed $\xi$ the
factors $\prod e^{-V_e(|\cdot|)}$ and $2^{-\#\{\xi=0\}}$ are constant, so $P_\Lambda(\omega\mid\xi)\propto\prod
p_e^{\omega_e}(1-p_e)^{1-\omega_e}2^{k(\omega)}$, which is $\phi_{p(\xi)}$.
\steps{D.S1, D.S1a, G.S1}
\end{proof}

\subsection{S2: association and monotonicity in the volume}\label{D:sec:S2}

Stage S2 shows that the joint law $P_\Lambda$ inherits positive association from (AF) and the random-cluster measure, and that it
increases with the volume on increasing events. The second property is what makes the infinite-volume limit of S3 the same along every
exhausting sequence, without the choice of a subsequence; tightness comes from the hypothesis (H).

Indicators of elementary cylinder events are reduced to increasing ones by the following bookkeeping.

\begin{lemma}\label{D:lem:CYL}
For finite $W\subset V(\hc)$, $F\subset E(\hc)$, $\alpha\in\Z_{\ge0}^W$, $\beta\in\{0,1\}^F$, the indicator of
$\{\xi_W=\alpha,\ \omega_F=\beta\}$ is a finite linear combination, with coefficients $\pm1$, of indicators of increasing cylinder
events of $(\xi,\omega)$; likewise $\{\xi_W=\alpha\}$ as a function of $\xi$ alone.
\steps{D.CYL}
\end{lemma}
\begin{proof}
Write $\mathbf 1\{\xi_x=\alpha_x\}=\mathbf 1\{\xi_x\ge\alpha_x\}-\mathbf 1\{\xi_x\ge\alpha_x+1\}$ and $\mathbf 1\{\omega_e=0\}=1-\mathbf
1\{\omega_e=1\}$, multiply out, and note that a product of increasing cylinder indicators is the indicator of their intersection.
\steps{D.CYL}
\end{proof}

\begin{lemma}\label{D:lem:S2F}
For finite $\Lambda$ and a bounded increasing function $f$ of $(\xi,\omega)$, $F(\xi):=E_{P_\Lambda}[f\mid\xi]=\phi_{p(\xi)}(f(\xi,\cdot))$
is increasing in $\xi$.
\steps{D.S2F}
\end{lemma}
\begin{proof}
The formula for $F$ is part (iii) of Proposition~\ref{D:prop:S1}. Let $\xi\le\xi'$. Then $f(\xi,\cdot)\le f(\xi',\cdot)$, so
$F(\xi)\le\phi_{p(\xi)}(f(\xi',\cdot))$; and $p(\xi)\le p(\xi')$ (Lemma~\ref{D:lem:S1b}) with $f(\xi',\cdot)$ increasing, so
$\phi_{p(\xi)}(f(\xi',\cdot))\le\phi_{p(\xi')}(f(\xi',\cdot))=F(\xi')$ by stochastic monotonicity of $\phi_p$ (fact (4)).
\steps{D.S2F, D.S1b, G.23b}
\end{proof}

\begin{lemma}[positive association of $P_\Lambda$]\label{D:lem:S2a}
Assume (AF). For finite $\Lambda$ and bounded increasing $f,g$ of $(\xi,\omega)$, $E_{P_\Lambda}[fg]\ge E_{P_\Lambda}[f]E_{P_\Lambda}[g]$.
\steps{D.S2a}
\end{lemma}
\begin{proof}
Let $F:=E[f\mid\xi]$, $G:=E[g\mid\xi]$. For fixed $\xi$, association of $\phi_{p(\xi)}$ (fact (4)) gives $E[fg\mid\xi]\ge F(\xi)G(\xi)$.
$F,G$ are bounded and increasing (Lemma~\ref{D:lem:S2F}), and the $\xi$-marginal of $P_\Lambda$ is the law of $|\phi|$ under $\mu_\Lambda$
(Proposition~\ref{D:prop:S1}(iv)), so (AF) gives $E[FG]\ge E[F]E[G]$. Hence $E[fg]\ge E[FG]\ge E[f]E[g]$.
\steps{D.S2a, D.S1, G.23b}
\end{proof}

\begin{lemma}[volume monotonicity; compare the first paragraph of the proof of {\cite[Theorem~2.7]{LO21}}]\label{D:lem:S2b}
Assume (AF). For finite $\Lambda\subset\Lambda'$ and bounded increasing $f$ of $(\xi,\omega)$, $E_{P_\Lambda}f\le E_{P_{\Lambda'}}f$.
\steps{D.S2b}
\end{lemma}
\begin{proof}
By the Markov property, the $\mu_{\Lambda'}$-weight restricted to $\{\phi=0\text{ on }\Lambda'\setminus\Lambda\}$ is the
$\mu_\Lambda$-weight times the factors of the edges of $E(\Lambda')\setminus E(\Lambda)$, all of whose endpoints have height $0$; so
$\mu_\Lambda=\mu_{\Lambda'}(\cdot\mid\phi=0\text{ on }\Lambda'\setminus\Lambda)$, and the $\xi$-law under $P_\Lambda$ is the $\xi$-law
under $P_{\Lambda'}$ conditioned on $D:=\{\xi=0\text{ on }\Lambda'\setminus\Lambda\}$. For $\xi\in D$ the conditional $\omega$-law under
$P_{\Lambda'}$ is $\phi_{p(\xi)}$ on $H_{\Lambda'}$, in which every edge touching $\Lambda'\setminus\Lambda$ has $p_e=0$ and each vertex
there is a one-vertex cluster; as a law of $\omega$ it is $\phi_{p(\xi)}$ on $H_\Lambda$. So $F'(\xi):=E_{P_{\Lambda'}}[f\mid\xi]$ equals
$E_{P_\Lambda}[f\mid\xi]$ on $D$, and $E_{P_\Lambda}f=E_{P_{\Lambda'}}[F'\mid D]$. Now $F'$ is bounded and increasing
(Lemma~\ref{D:lem:S2F}) and $\mathbf 1_{D^c}$ is increasing, so (AF) on $\Lambda'$ gives $E[F'\mathbf 1_{D^c}]\ge E[F']P(D^c)$, i.e.
$E[F'\mid D]\le E[F']=E_{P_{\Lambda'}}f$.
\steps{D.S2b, D.S1, D.S2F}
\end{proof}

\subsection{S3: the infinite-volume limit}\label{D:sec:S3}

\begin{proposition}\label{D:prop:S3a}
Assume (AF), (H). There is a unique probability measure $P$ on $\Z_{\ge0}^V\times\{0,1\}^E$ such that $P_\Lambda(I)\to P(I)$ for every
cylinder event $I$ along every increasing sequence of finite sets exhausting $V(\hc)$. Moreover $P(I)\ge P_\Lambda(I)$ for increasing
and $P(I)\le P_\Lambda(I)$ for decreasing cylinder events $I$, for every finite $\Lambda$.
\steps{D.S3a}
\end{proposition}
\begin{proof}
For an increasing cylinder event $I$, $\Lambda\mapsto P_\Lambda(I)$ is non-decreasing (Lemma~\ref{D:lem:S2b}) and bounded, so it has a
limit along any exhausting sequence; since every finite set is contained in some term of each exhausting sequence, this limit is
$\sup_\Lambda P_\Lambda(I)$ over all finite $\Lambda$, the same for every sequence, and it dominates every $P_\Lambda(I)$;
decreasing events follow by complements. By Lemma~\ref{D:lem:CYL}, $P_\Lambda(\xi_W=\alpha,\omega_F=\beta)$ then converges for every
elementary cylinder set, to a limit $p(\alpha,\beta)\ge0$. Tightness comes from (H): with $M_x:=\sup_\Lambda E_{\mu_\Lambda}|\phi_x|$,
Markov's inequality and Proposition~\ref{D:prop:S1}(iv) give $P_\Lambda(\xi_x\ge T)\le M_x/T$ uniformly in $\Lambda$; hence
$\sum_{\alpha\in\{0..T\}^W,\beta}P_\Lambda(\xi_W=\alpha,\omega_F=\beta)\ge1-\sum_{x\in W}M_x/T$ uniformly in $\Lambda$, so $\sum
p(\alpha,\beta)=1$. The family $p$ is consistent: for $x\notin W$, the finite sum $\sum_{\alpha_x\le T}p(\alpha,\alpha_x,\beta)$ (the
coordinates on $W\cup\{x\}$) is the limit of $P_\Lambda(\xi_W=\alpha,\xi_x\le T,\omega_F=\beta)$, which lies between
$P_\Lambda(\xi_W=\alpha,\omega_F=\beta)-M_x/T$ and $P_\Lambda(\xi_W=\alpha,\omega_F=\beta)$; letting $\Lambda$ increase and then
$T\to\infty$ gives $\sum_{\alpha_x}p(\alpha,\alpha_x,\beta)=p(\alpha,\beta)$, and marginalising an edge coordinate is a finite sum. Kolmogorov's extension theorem gives $P$, which is determined by its values on elementary cylinder sets;
a general cylinder event is a countable disjoint union of these, and the uniform tail bound gives convergence for it.
\steps{D.S3a, D.S2b, D.CYL, P.STD, D.S1}
\end{proof}

\begin{proposition}\label{D:prop:S3b}
Assume (AF), (H). $P$ is $\Z^2$-invariant; $P(A\cap B)\ge P(A)P(B)$ for increasing cylinder events $A,B$; and for every vertex $x$
there are $C_x<\infty$, $\lambda_x>0$ with $P(\xi_x\ge j)\le C_xe^{-\lambda_xj}$ for all $j\ge0$.
\steps{D.S3b}
\end{proposition}
\begin{proof}
$\tau_z$ is an automorphism of $\hc$ with $V_{\tau_ze}=V_e$, so $P_{\tau_z\Lambda}(\tau_zI)=P_\Lambda(I)$; as $\tau_z\Lambda_n$ exhausts $V$
when $\Lambda_n$ does, Proposition~\ref{D:prop:S3a} gives $P(\tau_zI)=P(I)$ for cylinder events, hence for all events. Association
passes to the limit from Lemma~\ref{D:lem:S2a}. For the tails, Corollary~\ref{cor:T} applies to $\hc$ (connected, locally finite,
$\Lambda\ne V$) with the potentials $V_e$ and boundary condition $0$: since $\sup_\Lambda E_{\mu_\Lambda}|\phi_x|<\infty$ by (H), there
are $C_x,\lambda_x$ with $\mu_\Lambda(|\phi_x|\ge j)\le C_xe^{-\lambda_xj}$ for every finite $\Lambda\ni x$ (and $\phi_x=0$ otherwise);
pass to the limit with Proposition~\ref{D:prop:S1}(iv).
\steps{D.S3b, D.S3a, D.S2a, G.T, D.S1}
\end{proof}

\subsection{S4: mixing}\label{D:sec:S4}

Stage S4 proves that $P$ is mixing. The idea is that for decreasing events $P$ is bounded above by finite-volume measures, and in a
finite volume made of two blocks without an edge between them the two blocks are independent; for increasing events the bound from
below is positive association. The lemma on factors and products then carries mixing to the measures built from $P$ in S7 and S8.

\begin{lemma}[decoupling]\label{D:lem:S4a}
If $\Delta_1,\Delta_2$ are finite disjoint vertex sets with no edge of $\hc$ between them, then under $P_{\Delta_1\cup\Delta_2}$ the
pairs $(\xi|_{\Delta_i},\omega|_{H_{\Delta_i}})$, $i=1,2$, are independent with the laws they have under $P_{\Delta_i}$, and all other
coordinates vanish.
\steps{D.S4a}
\end{lemma}
\begin{proof}
$E(\Delta_1\cup\Delta_2)$ and $H_{\Delta_1\cup\Delta_2}$ are the disjoint unions of the corresponding sets for $\Delta_1$ and
$\Delta_2$; each edge factor of~\eqref{D:eq:W} depends only on the coordinates of one block, and the clusters counted by $k_+$ are those
of the two blocks. So $W_{\Delta_1\cup\Delta_2}=W_{\Delta_1}W_{\Delta_2}$.
\steps{D.S4a, D.S1}
\end{proof}

\begin{lemma}\label{D:lem:FACT}
(a) The diagonal action on a product of two mixing systems is mixing for the product measure. (b) An i.i.d.\ product measure on
$S^{V'}$, with $S$ a standard measurable space and $\Z^2$ acting freely on the countable set $V'$, is mixing. (c) A factor of a mixing
system is mixing. (d) Mixing implies ergodic.
\steps{D.FACT}
\end{lemma}
\begin{proof}
A product of invariant measures, a factor of an invariant measure, and an i.i.d.\ product measure (the action permutes the coordinates)
are invariant, so only the limits need proof. (a) For rectangles $A=A_1\times A_2$, $B=B_1\times B_2$, $(m_1\times m_2)(A\cap\tau_zB)=m_1(A_1\cap\tau_zB_1)m_2(A_2\cap
\tau_zB_2)\to m_1(A_1)m_1(B_1)m_2(A_2)m_2(B_2)$; by bilinearity the limit holds for finite disjoint unions of rectangles, an algebra
generating the product $\sigma$-field. For general $A,B$ choose $A_n,B_n$ in the algebra with $m(A\triangle A_n),m(B\triangle B_n)<1/n$; by
invariance $|m(A\cap\tau_zB)-m(A_n\cap\tau_zB_n)|\le2/n$ and $|m(A)m(B)-m(A_n)m(B_n)|\le2/n$. (b): cylinder events $A$ and $B$ depend on
finite sets of coordinates, and $\tau_zB$ depends on coordinates disjoint from those of $A$ for $|z|$ large (free action), so $A$ and
$\tau_zB$ are independent; general events by approximation as in (a). (c): $m(\Phi^{-1}A\cap\tau_z\Phi^{-1}B)=m(\Phi^{-1}(A\cap\tau_zB))$.
(d): for invariant $A$, $m(A)=m(A\cap\tau_zA)\to m(A)^2$.
\steps{D.FACT}
\end{proof}

\begin{proposition}\label{D:prop:S4}
Assume (AF), (H). $P$ is mixing, hence ergodic.
\steps{D.S4}
\end{proposition}
\begin{proof}
Fix decreasing cylinder events $A',B'$, and let $m_0$ be such that the graph ball $B_{m_0}$ about $0$ contains every vertex whose height
they depend on and both endpoints of every edge whose bond variable they depend on. Let $m\ge m_0$. For $|z|$ large no edge joins
$B_m$ and $\tau_zB_m$, and Proposition~\ref{D:prop:S3a}, Lemma~\ref{D:lem:S4a} and translation covariance of the weights give
\[
P(A'\cap\tau_zB')\le P_{B_m\cup\tau_zB_m}(A'\cap\tau_zB')=P_{B_m}(A')P_{B_m}(B').
\]
Letting $|z|\to\infty$ at fixed $m$, $\limsup_zP(A'\cap\tau_zB')\le P_{B_m}(A')P_{B_m}(B')$ for every $m\ge m_0$, and as $m\to\infty$ the
right side tends to $P(A')P(B')$. For increasing
cylinder events $A,B$, invariance gives $P(A\cap\tau_zB)=1-P(A^c)-P(B^c)+P(A^c\cap\tau_zB^c)$, so $\limsup P(A\cap\tau_zB)\le
P(A)P(B)$, while $P(A\cap\tau_zB)\ge P(A)P(B)$ by association (Proposition~\ref{D:prop:S3b}). Hence the limit is $P(A)P(B)$. By
Lemma~\ref{D:lem:CYL} and bilinearity the same holds for elementary cylinder sets and their finite disjoint unions. Every event $A$
can be approximated by such a finite union $A_0$ with $P(A\triangle A_0)<\varepsilon$ (it is approximated by a cylinder event, which is a
countable disjoint union of elementary cylinder sets); then invariance gives $|P(A\cap\tau_zB)-P(A_0\cap\tau_zB_0)|\le2\varepsilon$ and
$|P(A)P(B)-P(A_0)P(B_0)|\le2\varepsilon$, which extends the limit to all events. Ergodicity is Lemma~\ref{D:lem:FACT}(d).
\steps{D.S4, D.S3a, D.S3b, D.S4a, D.CYL, D.FACT, D.S1}
\end{proof}

\subsection{S5: at most one infinite cluster}\label{D:sec:S5}

The next step is a Burton--Keane argument~\cite{BK89}. We first state and prove an abstract version, used again in
Section~\ref{D:sec:NC}; then we write it out for the measure $P$, where the positive-modification property is replaced by an explicit
insertion move.

\subsubsection*{An abstract Burton--Keane theorem}

Let $H'$ be a graph and $X\in\{0,1\}^{V(H')}$, identified with a vertex set. The \emph{clusters} of $X$ are the connected components
of the induced graph $H'[X]$; $X$ \emph{percolates} if it has an infinite cluster.

\begin{lemma}\label{D:lem:BKF}
Let $H'$ be locally finite, $X\subset V(H')$, and $S$ finite and connected. (f1) If $C$ is an $X$-cluster meeting $S$, every component
of $C\setminus S$ is an $(X\cap S^c)$-cluster containing a vertex adjacent to $S$; there are finitely many, and one is infinite if $C$
is. (f2) If $S\subset X$, the $X$-cluster containing $S$ is $S$ together with all $(X\cap S^c)$-clusters that contain a vertex
adjacent to $S$.
\steps{G.BKF, DEF.CLUST}
\end{lemma}
\begin{proof}
(f1) A component $K$ of $C\setminus S$ is connected in $X\cap S^c$, and any vertex of $X\cap S^c$ adjacent to $K$ lies in $C\setminus
S$, hence in $K$; so $K$ is an $(X\cap S^c)$-cluster. A path in $C$ from $K$ to $S$ leaves $K$ first into $S$, so $K$ has a vertex
adjacent to $S$; distinct components have distinct such vertices, of which there are finitely many. If $C$ is infinite one component
is infinite. (f2) $S$ is connected and contained in $X$, so it lies in one $X$-cluster $C$; every $(X\cap S^c)$-cluster adjacent to $S$
joins $C$, and conversely by (f1).
\steps{G.BKF}
\end{proof}

The counting argument rests on a combinatorial fact about partitions, which is the final lemma of Burton and Keane~\cite{BK89}. Call two partitions $P,Q$ of a finite set $Y$
\emph{compatible} if some block of $P$ and some block of $Q$ have union $Y$.

\begin{lemma}\label{D:lem:BKP}
A family of $3$-partitions of $Y$ ($|Y|\ge3$) with non-empty blocks that are pairwise compatible has at most $|Y|-2$ members.
\steps{G.BKP}
\end{lemma}
\begin{proof}
A $3$-partition with non-empty blocks is not compatible with itself (any two of its blocks miss the third), so the members are
distinct. For $|Y|=3$ there is one $3$-partition. For $n=|Y|\ge4$ fix $y$. Two members having $\{y\}$ as a block are incompatible:
a covering pair of blocks must contain $y$, so one of them is $\{y\}$ and the other would be $Y\setminus\{y\}$, which is not a block.
So at most one member has $\{y\}$ as a block. On the others, deleting $y$ from its block gives $3$-partitions of $Y\setminus\{y\}$
with non-empty blocks and preserves compatibility; it is injective, since if $P-y=Q-y=(X_1,X_2,X_3)$ with $P\ne Q$, every block of $P$
or $Q$ contains exactly one $X_i$, and two blocks cover at most two $X_i$. By induction there are at most $(n-1)-2+1=n-2$ members.
\steps{G.BKP}
\end{proof}

\begin{lemma}[counting lemma]\label{D:lem:BKCL}
Let $C$ be a connected locally finite graph, $W$ a finite vertex set, $K_1,\dots,K_m$ ($m\ge1$) pairwise disjoint connected subsets
of $W$ such that $C\setminus K_j$ has at least three infinite components for every $j$, and $Y$ the set of vertices of $C\setminus W$
adjacent to $W$. Then $m\le|Y|-2$.
\steps{G.BKCL}
\end{lemma}
\begin{proof}
Contract each $K_j$ to a vertex $t_j$ (graph $C'$, with $W'$ the contracted $W$); the components of $C'-t_j$ correspond to those of
$C\setminus K_j$, with infiniteness preserved, and $Y$ is unchanged. Every infinite component $U$ of $C'-t_j$ meets $Y$: it contains a
neighbour of $t_j$, and either that neighbour lies outside $W'$ (so in $Y$) or a path in $U$ from it to a vertex outside $W'$ leaves
$W'$ first at a vertex of $Y$. For $i\ne j$ let $U$ be the component of $C'-t_j$ containing $t_i$ and $U'$ that of $C'-t_i$ containing
$t_j$; $t_j$ together with all other components of $C'-t_j$ is connected and avoids $t_i$, so it lies in $U'$, and $Y\setminus U\subset
U'$. Choose three infinite components $U_j^1,U_j^2,U_j^3$ of $C'-t_j$ and let $P_j:=(Y\cap U_j^1,\,Y\cap U_j^2,\,Y\setminus(U_j^1\cup
U_j^2))$; its blocks are non-empty, and by what was just shown $P_i$ and $P_j$ have blocks whose union is $Y$. Lemma~\ref{D:lem:BKP}
gives $m\le|Y|-2$ ($|Y|\ge3$ since $P_1$ has three non-empty blocks).
\steps{G.BKCL, G.BKP}
\end{proof}

\begin{lemma}[geometry of a free action]\label{D:lem:BKGEO}
Let $H'$ be locally finite with a free action of $\Z^2$ by automorphisms and a finite set $D_0$ of orbit representatives, and
$W_R:=\{\tau_zd:|z|_\infty\le R,\ d\in D_0\}$. (i) There is $c_2$ with $|\partial W_R|\le c_2R$ for $R\ge1$. (ii) For an integer
$r_1\ge0$ and finite $B\subset W_{r_1}$ the sets $\tau_zB$, $z\in(2r_1+1)\Z^2$, are pairwise disjoint, and $\#\{z\in(2r_1+1)\Z^2:\tau_zB\subset W_R\}\ge c_1R^2$ for
$R\ge R_0$, with $c_1>0$.
\steps{G.BKGEO}
\end{lemma}
\begin{proof}
Every vertex is $\tau_zd$ for a unique $(z,d)$, and finitely many edge orbits make the maximal displacement $r_0$ of an edge finite.
So $\partial W_R\subset\{\tau_zd:R<|z|_\infty\le R+r_0\}$, of size at most $|D_0|((2R+2r_0+1)^2-(2R+1)^2)\le c_2R$. The translates
$\tau_zW_{r_1}$ are disjoint for $|z-z'|_\infty\ge2r_1+1$, and $\tau_zB\subset W_R$ whenever $|z|_\infty\le R-r_1$, which holds for at
least $(2\lfloor(R-r_1)/(2r_1+1)\rfloor+1)^2\ge c_1R^2$ points of $(2r_1+1)\Z^2$ when $R$ is large.
\steps{G.BKGEO}
\end{proof}

The next theorem is the uniqueness theorem of Burton and Keane~\cite[Theorem~2]{BK89} in the setting that we need. Its hypothesis (PM)
is one-sided, as is the positive finite energy condition under which Gandolfi, Keane and Newman~\cite[Theorem~1]{GKN92} extend
the theorem of Burton and Keane; their theorem is stated for random graphs on $\Z^d$ and $\Z^d\times\mathbb N$, and we give a proof
for site configurations on a graph with a $\Z^2$-action and a family $\mathcal S$ of sets that can be filled.

\begin{theorem}[abstract Burton--Keane theorem]\label{thm:BK}
Let $H'$ be a locally finite graph with a free action of $\Z^2$ by automorphisms with finitely many vertex orbits. Let $(\Omega,P)$
carry a measure-preserving ergodic $\Z^2$-action and let $X:\Omega\to\{0,1\}^{V(H')}$ be measurable and covariant. Let $\mathcal S$ be
a family of finite subsets of $V(H')$, each connected in $H'$, cofinal (every finite set lies in a member), with the
positive-modification property
\begin{itemize}
\item[(PM)] for every $S\in\mathcal S$ and every event $E\in\sigma(X|_{V(H')\setminus S})$ with $P(E)>0$: $P(E\cap\{S\subset X\})>0$.
\end{itemize}
Then the number $N$ of infinite $H'$-clusters of $X$ is almost surely constant and $N\in\{0,1\}$.
\steps{G.BK}
\end{theorem}

The proof is the argument of Burton and Keane. Finitely many but at least two infinite clusters would be joined by a positive
modification of a large finite set, which is impossible for an almost surely constant number. Infinitely many would make each
translate of a fixed set, with fixed positive probability, a place where a cluster splits into three infinite branches; a box of side
$R$ holds at most of order $R$ disjoint such places, while invariance gives of order $R^2$ in mean.

\begin{proof}
$N$ is invariant, hence almost surely constant. \emph{$2\le N<\infty$ is impossible.} The probability that every infinite cluster
meets $S_0$ tends to $1$ as the finite set $S_0$ increases; fix $S_0$ with this probability positive and $S\in\mathcal S$ containing
$S_0$. The event $E':=\{X\cap S^c$ has finitely many infinite clusters, each with a vertex adjacent to $S\}$ lies in
$\sigma(X|_{V(H')\setminus S})$ and, by Lemma~\ref{D:lem:BKF}(f1), contains $\{$every infinite cluster meets $S_0\}$ (on this event there are
at most $|S_0|$ infinite $X$-clusters, as distinct clusters are disjoint); so $P(E')>0$ and,
by (PM), $P(E'\cap\{S\subset X\})>0$. On this event every infinite $X$-cluster contains $S$ (an infinite cluster avoiding $S$ is an
infinite $(X\cap S^c)$-cluster adjacent to $S$, hence joined to $S$ by (f2)), so $N\le1$: a contradiction.

\emph{$N=\infty$ is impossible.} Choose $S_0$ with $P(S_0$ meets at least three infinite clusters$)>0$ and $S\in\mathcal S$ containing
it. By (f1) the event $E_3:=\{X\cap S^c$ has at least three infinite clusters with vertices adjacent to $S\}$ has positive
probability; by (PM) and (f2) the event
\[
T_S:=\{S\subset X\text{ and the $X$-cluster $C$ of $S$ has at least three infinite components in }C\setminus S\}
\]
has $P(T_S)=:\delta>0$, and $P(T_{\tau_zS})=\delta$ by covariance and invariance. Take an integer $r_1\ge0$ with $S\subset W_{r_1}$ and the points
$z\in(2r_1+1)\Z^2$ with $\tau_zS\subset W_R$ (Lemma~\ref{D:lem:BKGEO}). Apply
Lemma~\ref{D:lem:BKCL} to each $X$-cluster $C$ containing at least one of these translates $\tau_zS$ for which $T_{\tau_zS}$ holds (so that
$m\ge1$), with $W:=C\cap W_R$ and, as the sets $K_j$, these translates (pairwise disjoint by Lemma~\ref{D:lem:BKGEO}(ii)): their number is
at most $|Y_C|-2$, and the sets $Y_C$ of distinct clusters are disjoint subsets of $\partial W_R$. Taking expectations, $\delta c_1R^2\le c_2R$ for all large $R$, which is
impossible.
\steps{G.BK, G.BKF, G.BKCL, G.BKGEO}
\end{proof}

\subsubsection*{The insertion move for $P$}

For the measure $P$ the role of (PM) is played by an explicit modification inside a finite set. Let $B$ be a finite connected
vertex set of $\hc$, $E(B)$ the edges with an endpoint in $B$, $N:=|B|+|E(B)|$. Call $(\xi|_B,\omega|_{E(B)})$ the \emph{inside}
and all other coordinates the \emph{outside} (it contains $\xi|_{\partial B}$). For inside values $c,c'$ and
$\eta\in\Z_{\ge0}^{\partial B}$ let $\Pi(c;\eta):=\prod_{e\in E(B)}e^{-V_e(|\xi_x-\xi_y|)}p_e^{\omega_e}(1-p_e)^{1-\omega_e}$, evaluated at
inside value $c$ and $\xi|_{\partial B}=\eta$; let $R(c,c';\eta):=2^{z(c)-z(c')}\Pi(c';\eta)/\Pi(c;\eta)$ if $\Pi(c;\eta)>0$ and
$R(c,c';\eta):=0$ otherwise, $z(c)$ being the number of vertices of $B$ with $\xi=0$ in $c$.

\begin{lemma}[finite energy]\label{D:lem:S5ab}
For every outside event $A$ and every finite $\Lambda\supset B\cup\partial B$,
\[
P_\Lambda(\mathrm{inside}=c',\,A,\,\xi|_{\partial B}=\eta)\ \ge\ 2^{-N}R(c,c';\eta)\,P_\Lambda(\mathrm{inside}=c,\,A,\,\xi|_{\partial B}=\eta)
\]
whenever $\Pi(c;\eta)>0$. Under (AF) and (H) the same inequality holds with $P$ in place of $P_\Lambda$ on both sides.
\steps{D.S5a, D.S5b}
\end{lemma}
\begin{proof}
Fix an outside configuration $o$ with $\xi|_{\partial B}=\eta$. If $W(c,o)=0$ or $R(c,c';\eta)=0$ there is nothing to prove; otherwise
$W(c,o)>0$ and $\Pi(c';\eta)>0$. The factors of~\eqref{D:eq:W} of edges outside $E(B)$ depend only on $o$, so they are the same, and
positive, in $W(c',o)$ and $W(c,o)$, while the factors of edges in $E(B)$ give $\Pi(c';\eta)$ and $\Pi(c;\eta)$; hence $W(c',o)>0$ too. On
$\{W>0\}$, $2^{k_+}=2^{k(\omega)-\#\{x\in\Lambda:\xi_x=0\}}$; the zero count outside $B$
is the same for $c$ and $c'$, and changing $\omega$ on the edges of $E(B)$ changes $k(\omega)$ by at most $|E(B)|\le N$. Hence
$W(c',o)\ge2^{-N}R(c,c';\eta)W(c,o)$; summing over $o\in A$ gives the finite-volume claim. For $P$: for
outside cylinder events both sides converge (Proposition~\ref{D:prop:S3a}); the difference of the two sides is a finite signed
measure in $A$ that is non-negative on the algebra of outside cylinder events, hence on the generated $\sigma$-field by the monotone
class theorem.
\steps{D.S5a, D.S5b, D.S1, D.S3a, P.STD}
\end{proof}

\begin{lemma}[the insertion move]\label{D:lem:S5c}
Assume (AF), (H). For $\eta\in\Z_{\ge0}^{\partial B}$ let $M(\eta):=m_0+1+\max_{y\in\partial B}\eta_y$ ($m_0$ of
Lemma~\ref{D:lem:M0} for the family $(V_e)$), and let $c'(\eta)$ be the inside value with $\xi=M(\eta)$ on $B$ and $\omega_e=1$ for
$e\in E(B)$ exactly when both endpoints of $e$ have non-zero height. Then $\Pi(c'(\eta);\eta)>0$, and for every outside event $E$ with
$P(E)>0$, $P(E\cap\{\mathrm{inside}=c'(\xi|_{\partial B})\})>0$.
\steps{D.S5c}
\end{lemma}
\begin{proof}
All factors $e^{-V_e}$ and $1-p_e$ are positive. For an open edge of $c'(\eta)$ inside $B$, $\Delta_e=V_e(2M)-V_e(0)>0$, and for an open
edge $by$ with $b\in B$, $y\in\partial B$, $\eta_y\ge1$, $\Delta_e=V_e(M+\eta_y)-V_e(M-\eta_y)>0$ since $M-\eta_y\ge m_0+1$; both use
that $V_e$ is strictly increasing on $[m_0,\infty)$. So every open edge has $p_e>0$ and $\Pi(c'(\eta);\eta)>0$. Next, $P(E)$ is the
countable sum over $\eta$ and $c$ of $P(\mathrm{inside}=c,E,\xi|_{\partial B}=\eta)$, so some term is positive, and for it
$\Pi(c;\eta)>0$ (otherwise the cylinder event $\{\mathrm{inside}=c,\xi|_{\partial B}=\eta\}$ has weight $0$ in every $P_\Lambda$, hence
probability $0$ under $P$). Then $R(c,c'(\eta);\eta)>0$ and Lemma~\ref{D:lem:S5ab} gives the claim.
\steps{D.S5c, D.M0, D.S5b, D.S5a, D.S3a, D.S1}
\end{proof}

Let the \emph{outside clusters} be the clusters of $(V\setminus B,\{e\notin E(B):\omega_e=1\})$.

\begin{lemma}[clusters under the move]\label{D:lem:S5d}
Assume (AF), (H). $P$-almost surely: (i) every open edge has both endpoints with $\xi>0$; (ii) an $\omega$-cluster not meeting $B$ is an
outside cluster; (iii) if $C$ is an $\omega$-cluster meeting $B$, every component of $C\setminus B$ is an outside cluster containing a
vertex of $\partial B$, and there are at most $|\partial B|$ of them; (iv) on $\{\mathrm{inside}=c'(\xi|_{\partial B})\}$ the
$\omega$-cluster of $B$ is $B$ together with the outside clusters containing a vertex $y\in\partial B$ with $\xi_y>0$, and it contains
every infinite outside cluster that contains a vertex of $\partial B$.
\steps{D.S5d}
\end{lemma}
\begin{proof}
(i) $\{\omega_e=1,\xi_x=0\}$ has $P_\Lambda$-probability $0$ for every $\Lambda$, hence $P$-probability $0$. (ii) Its edges have no endpoint in $B$. (iii) A
component $K$ of $C\setminus B$ lies in one outside cluster $K'$; $K'$ is connected by open edges avoiding $B$, so $K'\subset K$;
and since $C$ is connected and meets $B$, $K$ has a vertex joined to $B$ by an open edge, i.e.\ a vertex of $\partial B$, distinct
components having distinct such vertices. (iv) On the event, all edges inside $B$ are open (heights $M>0$) and $B$ is
connected, and an edge $by$ with $b\in B$, $y\in\partial B$ is open if and only if $\xi_y>0$; a vertex of an infinite outside cluster has
an open edge, hence $\xi>0$ by (i).
\steps{D.S5d, D.S1, D.S3a, D.S5c}
\end{proof}

\begin{proposition}\label{D:prop:S5}
Assume (AF), (H). The number $N_{\inf}$ of infinite $\omega$-clusters is $P$-almost surely equal to a constant $n_0\in\{0,1\}$.
\steps{D.S5}
\end{proposition}

The proof is that of Theorem~\ref{thm:BK}, with the insertion move of Lemma~\ref{D:lem:S5c} in the role of the positive
modification (PM): setting all heights in a ball to a large value and opening its edges joins the ball to every outside cluster of
positive height at its boundary, and so merges all infinite outside clusters that reach the boundary into one.

\begin{proof}
$N_{\inf}$ is invariant and $P$ is ergodic (Proposition~\ref{D:prop:S4}), so $N_{\inf}=n_0$ almost surely for a constant
$n_0\in\{0,1,\dots,\infty\}$; this constant is denoted $n_0$ throughout.

\emph{$2\le n_0<\infty$ is impossible} (the argument of the first part of the proof of Theorem~\ref{thm:BK}, in this setting). Let $B$ be a graph ball about $0$ large enough
that every infinite cluster meets $B$ with positive probability, and let $E'$ be the outside event that there are finitely many
infinite outside clusters, each containing a vertex of $\partial B$. On $\{$every infinite cluster meets $B\}$ every infinite outside
cluster lies in an infinite $\omega$-cluster meeting $B$, so is a component of it minus $B$ and contains a vertex of $\partial B$
(Lemma~\ref{D:lem:S5d}(iii)); hence $P(E')>0$, and by Lemma~\ref{D:lem:S5c} $P(E'\cap\{\mathrm{inside}=c'\})>0$. On this event an
infinite cluster not meeting $B$ would be an infinite outside cluster at $\partial B$, contained in the cluster of $B$
(Lemma~\ref{D:lem:S5d}(ii),(iv)); so all infinite clusters equal the cluster of $B$ and $N_{\inf}\le1$, a contradiction.

\emph{$n_0=\infty$ is impossible} (the argument of the second part). Choose a ball $B$ meeting at least three infinite clusters with positive probability. The
outside event $E_3$ that at least three infinite outside clusters contain a vertex of $\partial B$ has positive probability (each such
$\omega$-cluster $C$ has finitely many components in $C\setminus B$, one of them infinite), and so does $E_3\cap\{\mathrm{inside}=c'\}$.
On the latter the cluster $C$ of $B$ is $B$ with the outside clusters at $\partial B$ of positive height, which are the components of
$C\setminus B$, and at least three are infinite. So the event
\[
T_B:=\{\mathrm{inside}=c'(\xi|_{\partial B})\}\cap\{\text{the $\omega$-cluster $C$ of $B$ has at least three infinite components in }C\setminus B\}
\]
has $P(T_B)=:\delta>0$, and since $M$, $c'$ and $E(B)$ are defined covariantly and $P$ is invariant, $P(T_{\tau_zB})=\delta$ for all
$z$. Now let $D_0=\{\mathrm{lo}(0),\mathrm{up}(0)\}$, $W_R$ as in Lemma~\ref{D:lem:BKGEO}, $r_1\ge0$ an integer with $B\subset
W_{r_1}$, and $\Theta_R:=\{z\in(2r_1+1)\Z^2:\tau_zB\subset W_R\}$. For a fixed configuration, group the $z\in\Theta_R$ for which
$T_{\tau_zB}$ holds by the $\omega$-cluster containing $\tau_zB$, and apply Lemma~\ref{D:lem:BKCL} to each such cluster $C$ with
$W:=C\cap W_R$ and $K_j:=\tau_zB$ (connected in $C$, since on $T_{\tau_zB}$ the edges inside $\tau_zB$ are open). The sets $Y_C$ are
disjoint subsets of $\partial W_R$, so $\#\{z\in\Theta_R:T_{\tau_zB}\}\le c_2R$, and in expectation $\delta c_1R^2\le c_2R$ for all
large $R$: impossible.
\steps{D.S5, D.S5e, D.S5f, D.S5g, D.S4, D.S5c, D.S5d, D.S3b, G.BKCL, G.BKGEO, DEF.DLOC}
\end{proof}

\subsection{S6--S8: the measure $\mu^*$}\label{D:sec:S68}

\subsubsection*{S6: the limit of $\mu_\Lambda$}

Signs are now put back. Connection events need not be cylinder events, so their convergence needs a separate argument.

\begin{lemma}\label{D:lem:S6a}
Assume (AF), (H). Let $J$ be an increasing cylinder event of $\xi$ and $x_1,y_1,\dots,x_m,y_m$ vertices, and
$I:=J\cap\{x_i\leftrightarrow y_i\text{ by open paths for all }i\}$. Then $P_\Lambda(I)\to P(I)$ as $\Lambda$ increases to $V$.
\steps{D.S6a}
\end{lemma}
\begin{proof}
Let $I_R$ be the same event with paths required to stay in the graph ball $B_R$: an increasing cylinder event, increasing to $I$ as
$R\to\infty$. Under $P_\Lambda$ all open edges lie in $H_\Lambda$, so $P_\Lambda(I)=P_\Lambda(I_R)\le P(I_R)\le P(I)$ for $R$ large
(Proposition~\ref{D:prop:S3a}). For fixed $R$, $P_\Lambda(I)\ge P_\Lambda(I_R)\to P(I_R)$, and $P(I_R)\to P(I)$. Hence $\limsup
P_\Lambda(I)\le P(I)\le\liminf P_\Lambda(I)$.
\steps{D.S6a, D.S3a, D.S1}
\end{proof}

\begin{lemma}\label{D:lem:S6b}
Assume (AF), (H). Let $\mu'$ be the law of $\phi:=\xi\times\mathrm{sign}$, where $(\xi,\omega)\sim P$ and, given $(\xi,\omega)$, the
$\omega$-clusters of $\{\xi>0\}$ (finite or infinite) receive independent fair signs. Then $\mu_\Lambda(\phi|_W=a)\to\mu'(\phi|_W=a)$ for
every finite $W$ and $a\in\Z^W$.
\steps{D.S6b}
\end{lemma}
\begin{proof}
For $\nu\in\{P_\Lambda,P\}$, given $(\xi,\omega)$, $\phi|_W$ has absolute value $\xi|_W$ and signs constant on the blocks of the partition
$\pi$ of $W\cap\{\xi>0\}$ into $\omega$-connectivity classes, independent and fair across blocks (Proposition~\ref{D:prop:S1}(ii) for
$P_\Lambda$, the definition for $P$); here clusters of $\{\xi>0\}$ and unrestricted connectivity classes agree almost surely, because
open edges have both endpoints in $\{\xi>0\}$ (Proposition~\ref{D:prop:S1}(iii), Lemma~\ref{D:lem:S5d}(i)). So the law of $\phi|_W$ is a
fixed function of the joint law of $(\xi|_W,\pi)$. By inclusion--exclusion over the non-connection constraints and
Lemma~\ref{D:lem:CYL}, $\nu(\xi|_W=\alpha,\pi=\pi_0)$ is a finite signed sum of terms $\nu(J\cap J')$ with $J$ an increasing cylinder
event of $\xi$ and $J'$ an intersection of connection events, each of which converges by Lemma~\ref{D:lem:S6a}.
\steps{D.S6b, D.S1, D.S6a, D.CYL, D.S5d}
\end{proof}

The Gibbs property is used below with an outside factor that is not local; the following identity provides it.

\begin{lemma}[DLR identity with outside factors]\label{D:lem:GIBBSX}
Let $\mu$ be a Gibbs measure for $(V_e)$ on $\hc$, $B$ finite, $h$ bounded and $\sigma(\phi_y:y\notin B)$-measurable, and $f$ a function of
$\phi$ on finitely many vertices with $\mu(|f|)<\infty$. Then $\mu(hf)=\mu(h\,\gamma_Bf)$ and $\mu(\gamma_B|f|)=\mu(|f|)$.
\steps{D.GIBBSX}
\end{lemma}
\begin{proof}
For bounded local $f$ and bounded local outside-measurable $h$, $\gamma_B(hf)=h\,\gamma_Bf$, and the Gibbs property gives the identity.
Both sides are bounded linear in $h$ and continuous under bounded pointwise convergence, so the monotone class theorem extends it to all
bounded outside-measurable $h$. For $f\ge0$ integrable, apply the identity to $\min(f,T)$ and let $T\to\infty$, first with $h=1$
(monotone convergence, giving $\mu(\gamma_Bf)=\mu(f)$) and then for bounded $h$ (dominated convergence); general $f$ by $f=f^+-f^-$.
\steps{D.GIBBSX, P.STD}
\end{proof}

\begin{lemma}[properties of $\mu'$]\label{D:lem:S6c}
Assume (AF), (H). $\mu'$ is a $\Z^2$-invariant Gibbs measure for $(V_e)$; $\mu'(A\cap B)\ge\mu'(A)\mu'(B)$ for increasing cylinder
events $A,B$ of $\phi$; for every event $D=\{\phi|_S\ge\alpha\}$ ($S$ finite) with $\mu'(D)>0$, $\mu'(\cdot\mid D)$ has the same
association property; and $|\phi|$ under $\mu'$ has the law of $\xi$ under $P$.
\steps{D.S6c}
\end{lemma}
\begin{proof}
$\mu'(|\phi_x|\ge t)=P(\xi_x\ge t)\to0$ (Proposition~\ref{D:prop:S3b}), so with Lemma~\ref{D:lem:S6b}, $\mu_\Lambda(f)\to\mu'(f)$ for
every bounded local $f$. For finite $B\subset\Lambda$, $\mu_\Lambda(f)=\mu_\Lambda(\gamma_Bf)$ and $\gamma_Bf$ is bounded and local;
letting $\Lambda$ increase gives the Gibbs property. Invariance holds because the construction from the invariant $P$ is covariant. For
$\Lambda\supset S$, $\mu_\Lambda$ is positive on $\Z^\Lambda$ and $\mu_\Lambda(\cdot\mid D)$ is positive exactly on a product of
intervals; both satisfy the lattice condition (fact (3): Lemma~\ref{lb:lem:23} with $\psi=0$), hence are positively associated for bounded
increasing cylinder functions (Lemma~\ref{lb:lem:fkgz}); since $\mu_\Lambda(D)\to\mu'(D)>0$, the inequalities pass to the limit.
Finally $|\phi|=\xi$ by construction.
\steps{D.S6c, D.S6b, D.S3b, G.23, G.FKGZ}
\end{proof}

\subsubsection*{S7: no infinite cluster}

\begin{proposition}\label{D:prop:S7}
Assume (AF), (H) and $n_0=0$. Then $\mu^*:=\mu'$ satisfies (M1)--(M4).
\steps{D.S7}
\end{proposition}
\begin{proof}
Let $(u_x,s_x)_{x\in V}$ be i.i.d., independent of $(\xi,\omega)\sim P$, with $u_x$ uniform on $[0,1]$ and $s_x$ an independent fair
sign. All clusters are finite almost surely; give a cluster $K$ of $\{\xi>0\}$ the sign $s_{x^*}$, where $x^*$ is the almost surely
unique minimiser of $u$ on $K$. Given $(\xi,\omega)$ the cluster signs are i.i.d.\ fair (distinct clusters use disjoint labels), so
$\phi:=\xi\times$(cluster sign) has law $\mu'$. The map $((\xi,\omega),(u,s))\mapsto\phi$ is measurable and commutes with the action,
and $P\times(\text{i.i.d.})$ is mixing (Proposition~\ref{D:prop:S4}, Lemma~\ref{D:lem:FACT}(a),(b)); so $\mu'$ is mixing
(Lemma~\ref{D:lem:FACT}(c)), which is (M2). (M1) and (M3) are Lemma~\ref{D:lem:S6c}; (M4) holds because $|\phi_x|$ has the law of
$\xi_x$ under $P$, which has exponential tails.
\steps{D.S7, D.S6c, D.S4, D.S3b, D.FACT, D.S6b}
\end{proof}

\subsubsection*{S8: one infinite cluster}

When there is an infinite cluster, $\mu'$ is the even mixture of two measures in which the infinite cluster has a fixed sign. The
measure $\mu'$ is not mixing then, but each part is: with $x_0$ and $p^+>p^-$ as in Lemma~\ref{D:lem:S8a} below and
$A:=\{\phi_{x_0}\ge1\}$, the mixing of $\mu^\pm$ gives $\mu'(A\cap\tau_zA)\to\frac12((p^+)^2+(p^-)^2)$ as $|z|\to\infty$, which exceeds
$\mu'(A)^2=\frac14(p^++p^-)^2$ by $\frac14(p^+-p^-)^2>0$.

\begin{lemma}\label{D:lem:S8a}
Assume (AF), (H), $n_0=1$, and let $C$ be the infinite $\omega$-cluster and $(u,s)$ the labels of Proposition~\ref{D:prop:S7}. Let
$\phi^+$ ($\phi^-$) be $\xi$ times the sign $+1$ ($-1$) on $C$ and the label sign on every finite cluster, and $\mu^\pm$ their laws. Then
$\mu'=\tfrac12(\mu^++\mu^-)$; $\mu^-$ is the image of $\mu^+$ under $\phi\mapsto-\phi$; $\mu^\pm$ are mixing and invariant;
$\phi^+\ge\phi^-$ pointwise; and there is a vertex $x_0$ with $p^+-p^-=P(x_0\in C)>0$, where $p^\pm:=\mu^\pm(\phi_{x_0}\ge1)$.
\steps{D.S8a}
\end{lemma}
\begin{proof}
With an extra fair sign for $C$, independent of everything, the cluster signs are i.i.d.\ fair given $(\xi,\omega)$, so the resulting
law is $\mu'$; conditioning on the extra sign gives $\mu'=\frac12(\mu^++\mu^-)$. Since $\phi^-(\xi,\omega,u,s)=-\phi^+(\xi,\omega,u,-s)$
and $-s$ has the law of $s$, $\mu^-$ is the reflection of $\mu^+$. $C$ is a measurable equivariant function of $\omega$, so $\phi^\pm$ are
factors of the mixing system $P\times(\text{i.i.d.})$, hence mixing and invariant. $\phi^+-\phi^-=2\xi\mathbf 1_C\ge0$. Finally $\xi\ge1$
on $C$ (Lemma~\ref{D:lem:S5d}(i)), so $\{\phi^-_{x_0}\ge1\}\subset\{\phi^+_{x_0}\ge1\}$ with difference $\{x_0\in C\}$; as $C$ is
non-empty and $V$ countable, some $x_0$ has $P(x_0\in C)>0$.
\steps{D.S8a, D.S6b, D.S7, D.S5d, D.FACT, D.S4, DEF.DLOC}
\end{proof}

\begin{lemma}\label{D:lem:S8b}
In the situation of Lemma~\ref{D:lem:S8a}, $\mu^+=\mu'(\cdot\mid I)$ for an event $I$ with $\mu'(I)=\frac12$ that lies in
$\sigma(\phi_y:y\notin B)$ for every finite $B$. Hence $\mu^+$ is a Gibbs measure for $(V_e)$.
\steps{D.S8b}
\end{lemma}
\begin{proof}
Let $f_0:=\mathbf 1\{\phi_{x_0}\ge1\}$ and $A_n:=(2n+1)^{-2}\sum_{|z|_\infty\le n}f_0\circ\tau_z$. By von Neumann's ergodic theorem $A_n\to g$ in
$L^2(\mu')$; since $\mu^\pm\le2\mu'$ the convergence holds in $L^2(\mu^\pm)$, and as $\mu^\pm$ are ergodic the limit is the constant
$p^\pm$ there. Along a subsequence $A_{n_k}\to g$ almost surely; put $I:=\{\limsup_kA_{n_k}>\frac12(p^++p^-)\}$, so $\mu^+(I)=1$,
$\mu^-(I)=0$. Changing $\phi$ on a finite $B$ changes $A_n$ by at most $|B|(2n+1)^{-2}$, so $I$ is measurable with respect to the
outside of every finite $B$. Then $\mu'(\cdot\cap I)=\frac12\mu^+$, i.e.\ $\mu^+=\mu'(\cdot\mid I)$, and Lemma~\ref{D:lem:GIBBSX} with
$h=\mathbf 1_I$ gives $\mu^+(f)=\mu^+(\gamma_Bf)$ for every finite $B$ and every bounded function $f$ of $\phi$ on finitely many vertices.
\steps{D.S8b, D.S8a, D.S6c, D.GIBBSX, P.STD, D.FACT}
\end{proof}

\begin{lemma}\label{D:lem:S8c}
In the situation of Lemma~\ref{D:lem:S8a}, $\mu^+(A\cap B)\ge\mu^+(A)\mu^+(B)$ for all increasing cylinder events $A,B$ of $\phi$.
\steps{D.S8c}
\end{lemma}
\begin{proof}
The idea is to condition $\mu'$ on many far-apart sites of $x_0+\Z^2$ being positive: this conditioned measure is positively associated by
Lemma~\ref{D:lem:S6c}, and it is close to $\mu^+$ because $p^+>p^-$. Fix $A,B$, $\varepsilon\in(0,\frac3{10}]$ and $n\ge1$. Using the mixing of
$\mu^\pm$, choose $x_1,\dots,x_n\in x_0+\Z^2$ one after the other so that, with $D_j:=\{\phi_{x_i}\ge1\text{ for }i\le j\}$,
$\mu^\pm(E\cap D_j)$ is within a factor $1\pm\varepsilon/n$ of $\mu^\pm(E\cap D_{j-1})p^\pm$ for $E\in\{\Omega,A,B,A\cap B\}$ and both
signs (when $\mu^\pm(E\cap D_{j-1})p^\pm=0$ the relation holds exactly with value $0$). Then $\mu^\pm(E\cap D_n)=\mu^\pm(E)(p^\pm)^n(1+r)$
with $r\in[(1-\varepsilon/n)^n-1,(1+\varepsilon/n)^n-1]\subset[-\varepsilon,\rho(\varepsilon)]$, where $\rho(\varepsilon):=e^\varepsilon-1\ge
\varepsilon$; so $|r|\le\rho(\varepsilon)$. $D_n$ is of the form $\{\phi|_S\ge1\}$ and $\mu'(D_n)\ge\frac12\mu^+(D_n)>0$, so
$\nu:=\mu'(\cdot\mid D_n)$ is positively associated (Lemma~\ref{D:lem:S6c}). Put $t_n:=(p^-/p^+)^n\in[0,1)$, $a:=\mu^+(E)$, $b:=\mu^-(E)$,
and let $r_1,r_2,r_3,r_4$ be the errors $r$ for $(E,+)$, $(E,-)$, $(\Omega,+)$, $(\Omega,-)$. Dividing numerator and denominator of
$\nu(E)=[\mu^+(E\cap D_n)+\mu^-(E\cap D_n)]/[\mu^+(D_n)+\mu^-(D_n)]$ by $(p^+)^n$,
\[
\nu(E)-a=\frac{a(1+r_1)+t_nb(1+r_2)}{(1+r_3)+t_n(1+r_4)}-a=\frac{a(r_1-r_3)+t_n\bigl(b(1+r_2)-a(1+r_4)\bigr)}{(1+r_3)+t_n(1+r_4)}.
\]
Since $a,b\in[0,1]$, the numerator is at most $2\rho(\varepsilon)+t_n(1+\rho(\varepsilon))$ in absolute value, and the denominator is at
least $1-\varepsilon$. As $\varepsilon\le\frac3{10}$, $2/(1-\varepsilon)<3$ and $(1+\rho(\varepsilon))/(1-\varepsilon)\le
e^{3/10}/(7/10)<2$, so
\[
\delta_n(\varepsilon):=\max_{E\in\{\Omega,A,B,A\cap B\}}|\nu(E)-\mu^+(E)|\le3\rho(\varepsilon)+2t_n .
\]
Then, with $\delta:=\delta_n(\varepsilon)$, $\mu^+(A\cap B)\ge\nu(A\cap B)-\delta\ge\nu(A)\nu(B)-\delta\ge\mu^+(A)\mu^+(B)-3\delta$, as
$\nu(A)\nu(B)-\mu^+(A)\mu^+(B)=\nu(A)\bigl(\nu(B)-\mu^+(B)\bigr)+\mu^+(B)\bigl(\nu(A)-\mu^+(A)\bigr)\ge-2\delta$, all four
numbers lying in $[0,1]$. So $\mu^+(A\cap B)\ge\mu^+(A)\mu^+(B)-
3(3\rho(\varepsilon)+2t_n)$; let $\varepsilon\to0$, then $n\to\infty$ ($t_n\to0$ since $p^+>p^-$).
\steps{D.S8c, D.S8a, D.S6c}
\end{proof}

\begin{proposition}\label{D:prop:S8}
Assume (AF), (H) and $n_0=1$. Then $\mu^*:=\mu^+$ satisfies (M1)--(M4).
\steps{D.S8}
\end{proposition}
\begin{proof}
Property (M1) holds because $\mu^+$ is Gibbs (Lemma~\ref{D:lem:S8b}) and invariant (Lemma~\ref{D:lem:S8a}). (M2): Lemma~\ref{D:lem:S8a}. (M3): Lemma~\ref{D:lem:S8c}. (M4):
$|\phi^+|=\xi$, which has exponential tails under $P$ (Proposition~\ref{D:prop:S3b}).
\steps{D.S8, D.S8a, D.S8b, D.S8c, D.S3b, DEF.DLOC}
\end{proof}

\begin{proposition}[existence of $\mu^*$]\label{D:prop:MSTAR}
In Setting (D) assume (EX), (AF), (H). There is a probability measure $\mu^*$ on $\Z^{V(\hc)}$ with (M1)--(M4).
\steps{D.MSTAR}
\end{proposition}
\begin{proof}
By Proposition~\ref{D:prop:S5}, $n_0\in\{0,1\}$; Proposition~\ref{D:prop:S7} treats $n_0=0$ and Proposition~\ref{D:prop:S8} treats
$n_0=1$.
\steps{D.MSTAR, D.S5, D.S7, D.S8, DEF.DLOC}
\end{proof}

\subsection{Non-coexistence}\label{D:sec:NC}

This subsection proves Theorem~\ref{thm:NC}, the percolation input of stage S9, by three steps: uniqueness of infinite clusters
(Theorem~\ref{thm:BK}), the translation of site percolation into bond percolation and its planar dual, and Theorem~\ref{thm:H}.

From now on $\mu^*$ is any measure with (some of) the properties (M1)--(M4); hypothesis (H) is no longer used. The level sets of $\phi$
live on the vertices of $\hc$; Lammers' Lemma~5.8 also needs a percolation statement for a set of \emph{edges}, so we use the line
graph of $\hc$, which is the kagome lattice.

\paragraph{Coins, edge spins, matching graphs.} Let $\pi$ be the law of i.i.d.\ fair coins $c(e)\in\{-\frac12,+\frac12\}$, $e\in
E(\hc)$. Given $(\phi,c)$ put $\sigma(xy):=+1$ if $\phi(x)+\phi(y)+c(xy)>0$ and $-1$ otherwise (the sum is a half-integer, never $0$). For
a plane graph $H$, its \emph{matching graph} $H^\times$ has vertex set $V(H)$, with $u\ne w$ adjacent if some face of $H$ has both on its
boundary; the clusters of $X\subset V(H)$ in $H^\times$ are its \emph{star-clusters}. For $X\subset V(H)$ let
$\omega_X(e):=\mathbf 1\{\text{both endpoints of $e$ in }X\}$, and on the planar dual $H^*$ (vertices the faces of $H$, $e^*$ joining
the two faces bordered by $e$) let $\omega_X^*(e^*):=1-\omega_X(e)$. The kagome graph $\mathrm{kag}$ has vertices
$b(Q)=Q+(\frac12,0)$, $l(Q)=Q+(0,\frac12)$, $d(Q)=Q+(\frac12,\frac12)$ and the triangles $b(Q)l(Q)d(Q)$ and $d(Q)b(Q+e_2)l(Q+e_1)$; the
triangular graph $\mathrm{tri}$ (vertices $\Z^2$) is the dual of $\hc$ and the dice graph $\mathrm{dice}$ the dual of $\mathrm{kag}$, with
the explicit drawings and dual edges of Appendix~\ref{app:H}.
\steps{DEF.SIG, DEF.CLUST, DEF.HD}

\begin{lemma}\label{D:lem:KAG}
Sending an edge of $\hc$ to its midpoint is a covariant bijection $E(\hc)\to V(\mathrm{kag})$, and two edges of $\hc$ share an endpoint if and
only if their midpoints are adjacent in $\mathrm{kag}$. So $\mathrm{kag}$, drawn as above, is a planar straight-line drawing of the line graph
$L(\hc)$.
\steps{D.KAG}
\end{lemma}
\begin{proof}
The edges at $\mathrm{lo}(Q)$ have midpoints $d(Q)$, $b(Q)$, $l(Q)$, and those at $\mathrm{up}(Q)$ have midpoints $d(Q)$, $b(Q+e_2)$,
$l(Q+e_1)$: these are the two triangles of $\mathrm{kag}$ at $Q$, and every edge of $\hc$ arises exactly once in the lists at the vertices $\mathrm{lo}(Q)$ (and exactly once in those at the vertices $\mathrm{up}(Q)$). Planarity is the drawing fact (D1) of
Appendix~\ref{app:H}.
\steps{D.KAG, DEF.HC, DEF.HD, C.HD}
\end{proof}

\begin{lemma}[faces around a vertex]\label{D:lem:FACEV}
Let $H\in\{\hc,\mathrm{kag}\}$ and $v$ a vertex with incident edges $e_1,\dots,e_d$ in angular order. There are faces $f_1,\dots,f_d$
such that $e_i$ borders $f_i$ and $f_{i+1}$ (indices mod $d$), and every face with $v$ on its boundary is one of the $f_i$.
\steps{D.FACEV}
\end{lemma}
\begin{proof}
A small disc about $v$ meets the drawing only in the radii along the $e_i$ (drawing fact (D1)); the sectors between them are connected and
avoid the drawing, so each lies in one face; $e_i$ borders the faces of the two adjacent sectors, which by (D2) are the two faces bordered by
$e_i$; and a face with $v$ on its boundary meets some sector.
\steps{D.FACEV, C.HD}
\end{proof}

The next two lemmas translate site percolation of $X$ and star-percolation of $X^c$ into bond percolation of $\omega_X$ and of its
dual, the form in which Theorem~\ref{thm:H} is stated.

\begin{lemma}[bond reduction]\label{D:lem:R12}
Let $H\in\{\hc,\mathrm{kag}\}$, $H^*$ its dual, $X\subset V(H)$. (R1) The $\omega_X$-clusters containing a vertex of $X$ are exactly the
clusters of $X$ in $H$, and the vertices of $X^c$ are isolated; so $\omega_X$ and $X$ have the same number of infinite clusters. (R2) For
a star-cluster $C$ of $X^c$ let $F(C)$ be the set of faces of $H$ having a vertex of $C$ on the boundary. The $\omega_X^*$-clusters are
the sets $F(C)$ and singletons, and $F(C)$ is infinite if and only if $C$ is; so $\omega_X^*$ has as many infinite clusters as $X^c$
has infinite star-clusters.
\steps{D.R1, D.R2}
\end{lemma}
\begin{proof}
(R1) The open edges of $\omega_X$ are the edges of $H[X]$. (R2) $F(C)$ is $\omega_X^*$-connected: around $v\in C$ the faces
$f_1,\dots,f_d$ of Lemma~\ref{D:lem:FACEV} are consecutive across the edges $e_i$, which are closed ($v\notin X$), so the $e_i^*$ are open;
and $H^\times$-adjacent vertices of $C$ share a face. Distinct star-clusters have disjoint face sets (a common face would make them
$H^\times$-adjacent). An open dual edge $e^*$ has $e$ closed, so an endpoint $v$ of $e$ is in $X^c$ and both faces bordered by $e$ lie in
$F(C_v)$. A face in no $F(C)$ has all boundary vertices in $X$, so all its dual edges are closed. Finally, each face has at most six
boundary vertices ((D2)) and each vertex lies on at most four faces
(its degree is at most $4$ by (D1), and Lemma~\ref{D:lem:FACEV}), so $F(C)$ is infinite exactly when $C$ is.
\steps{D.R1, D.R2, D.FACEV, C.HD, DEF.SIG, DEF.CLUST}
\end{proof}

\begin{lemma}[association and invariance of the bond configurations]\label{D:lem:R34}
Let $\mu^*$ satisfy (M3) and $P:=\mu^*\times\pi$. (i) $P(A\cap B)\ge P(A)P(B)$ for increasing cylinder events $A,B$ of $(\phi,c)$. (ii)
For $X=\{\phi\ge k+1\}\subset V(\hc)$ and for $X=\{\sigma=1\}\subset V(\mathrm{kag})=E(\hc)$, every coordinate of $\omega_X$ is an
increasing function of finitely many coordinates of $(\phi,c)$, so the law $Q$ of $\omega_X$ under $P$ satisfies $Q(A\cap B)\ge Q(A)Q(B)$
for increasing cylinder events. (iii) Any $Q$ on $\{0,1\}^{E'}$ ($E'$ countable) with this property satisfies it for all increasing
measurable events, and for all decreasing ones. (iv) If $\mu^*$ is invariant, so is $Q$.
\steps{D.R3a, D.R3b, D.R3c, D.R4}
\end{lemma}
\begin{proof}
(i) For fixed $\phi$, the coin measure on finitely many edges is a strictly positive product measure, so the FKG inequality on
$\{0,1\}^F$~\cite[Theorem~(2.19)]{Gri06} gives $E_\pi[\mathbf 1_A\mathbf 1_B]\ge f(\phi)g(\phi)$ with $f:=E_\pi\mathbf 1_A$,
$g:=E_\pi\mathbf 1_B$. These are increasing finitely-valued cylinder functions of $\phi$, and writing $f=\int_0^1\mathbf 1\{f>s\}ds$,
(M3) gives $\mu^*(fg)\ge\mu^*(f)\mu^*(g)$. (ii) $\mathbf 1\{\phi(v)\ge k+1\}$ and $\mathbf 1\{\phi(x)+\phi(y)+c(xy)>0\}$ are increasing and
local, and $\omega_X(e)$ is the minimum of two of them; apply (i). (iii) For increasing $A$ choose by inner regularity a compact $K\subset
A$ with $Q(A\setminus K)<\varepsilon$; its upward closure lies in $A$ and is the decreasing intersection of the increasing cylinder
events $C_n:=\{\omega:\kappa|_{F_n}\le\omega|_{F_n}\text{ for some }\kappa\in K\}$ ($F_n\uparrow E'$ finite; compactness). Hence $Q(A\cap
B)\ge\lim Q(C_n^A\cap C_n^B)\ge(Q(A)-\varepsilon)(Q(B)-\varepsilon)$ when these are positive; decreasing events by complements. (iv)
$\omega_X$ is obtained by a rule commuting with the action, and $\mu^*\times\pi$ is invariant.
\steps{D.R3a, D.R3b, D.R3c, D.R4, P.GR219, P.STD, D.KAG, DEF.M}
\end{proof}

\begin{lemma}[insertion tolerance of $\mu^*\times\pi$]\label{D:lem:G3PM}
Let $\mu^*$ satisfy (M1) and $P:=\mu^*\times\pi$. Let $B$ be a finite vertex set of $\hc$ and $\zeta$ a measurable map from the outside
variables $(\phi|_{V\setminus B},c)$ to $\Z^B$. For every event $E\in\sigma(\phi|_{V\setminus B},c)$ with $P(E)>0$,
$P(E\cap\{\phi|_B=\zeta\})>0$. If $\mu^*$ satisfies (M2), $P$ is mixing, hence ergodic.
\steps{D.G3PM}
\end{lemma}
\begin{proof}
The function $\zeta$ depends on variables outside $B$, so we first freeze its value. Fix $a\in\Z^B$. For fixed $c$, the indicator
$h_{a,c}:=\mathbf 1_{E\cap\{\zeta=a\}}(\cdot,c)$ is a bounded function measurable with respect to $\sigma(\phi_y:y\notin B)$, and
$\mathbf 1\{\phi|_B=a\}$ is a function of $\phi$ on the finite set $B$; Lemma~\ref{D:lem:GIBBSX} gives
$\mu^*(h_{a,c}\mathbf 1\{\phi|_B=a\})=\mu^*(h_{a,c}\,\gamma_B(\mathbf 1\{\phi|_B=a\},\phi))$. Integrating over $c$ (Fubini) and summing over the
countably many $a$ (monotone convergence),
\[
P(E\cap\{\phi|_B=\zeta\})=\sum_aP(E\cap\{\zeta=a\}\cap\{\phi|_B=a\})=E_P\bigl[\mathbf 1_E\,\gamma_B(\mathbf 1\{\phi|_B=a\},\phi)\big|_{a=\zeta}\bigr].
\]
Now $\gamma_B(\mathbf 1\{\phi|_B=a\},\psi)>0$ for all $a,\psi$ because all weights are positive and $Z_B(\psi)<\infty$ (fact (1)), so the
integrand is positive on $E$, and $P(E)>0$ gives the claim. Mixing: $\mu^*$ is mixing by (M2) and $\pi$ by Lemma~\ref{D:lem:FACT}(b), so $P$
is mixing by Lemma~\ref{D:lem:FACT}(a) and ergodic by (d).
\steps{D.G3PM, D.GIBBSX, G.S1, D.FACT}
\end{proof}

\begin{lemma}[uniqueness of infinite clusters]\label{D:lem:G3}
Let $\mu^*$ satisfy (M1), (M2) and $P:=\mu^*\times\pi$. Almost surely: (a) for every $k\in\Z$, each of $\{\phi\ge k+1\}$ and $\{\phi\le k\}$
has at most one infinite $\hc$-cluster and at most one infinite $\hc^\times$-cluster; (b) each of $\{\sigma=1\}$ and $\{\sigma=-1\}$ has at
most one infinite $\mathrm{kag}$-cluster and at most one infinite $\mathrm{kag}^\times$-cluster.
\steps{D.G3a, D.G3b}
\end{lemma}

\begin{proof}
We apply Theorem~\ref{thm:BK}. The graphs $\hc,\hc^\times,\mathrm{kag},\mathrm{kag}^\times$ are locally finite (faces have at most six
boundary vertices), $\Z^2$ acts freely with two (for $\hc$) or three (for $\mathrm{kag}$) vertex orbits, and $P$ is ergodic
(Lemma~\ref{D:lem:G3PM}). (a) Take $X=\{\phi\ge k+1\}$ and $\mathcal S$ the finite $\hc$-connected vertex sets (cofinal, and connected
also in $\hc^\times$); for $S\in\mathcal S$ and $E\in\sigma(X|_{V\setminus S})\subset\sigma(\phi|_{V\setminus S},c)$,
$\{\phi|_S=k+1\}\subset\{S\subset X\}$, so (PM) follows from Lemma~\ref{D:lem:G3PM}; for $\{\phi\le k\}$ use $\zeta=k$. (b) Take
$\mathcal S:=\{E_B\}$, $E_B$ the edges of $\hc$ with an endpoint in a finite $\hc$-connected $B$ (kag-connected and cofinal). An edge
outside $E_B$ has both endpoints outside $B$, so its spin is a function of $(\phi|_{V\setminus B},c)$; hence
$\sigma(X|_{E(\hc)\setminus E_B})\subset\sigma(\phi|_{V\setminus B},c)$ for $X=\{\sigma=\pm1\}$, and every event $E$ in (PM) is an outside event
of Lemma~\ref{D:lem:G3PM}. With
$M:=1+\max\{|\phi(y)|:y\notin B\text{ adjacent to }B\}$, a measurable function of $\phi|_{V\setminus B}$, and $\zeta:=M$ on $B$, every edge of
$E_B$ has $\phi(x)+\phi(y)+c\ge\frac12>0$, so $\{\phi|_B=\zeta\}\subset\{E_B\subset\{\sigma=1\}\}$; for $\{\sigma=-1\}$ use $\zeta=-M$.
\steps{D.G3a, D.G3b, G.BK, D.G3PM, D.KAG, C.HD, DEF.CLUST}
\end{proof}

\begin{theorem}[non-coexistence]\label{thm:NC}
Let $\mu^*$ on $\Z^{V(\hc)}$ satisfy (M1)--(M3) and $P:=\mu^*\times\pi$. For $X=\{\phi\ge k+1\}$, $H=\hc$ (every $k\in\Z$), and for
$X=\{\sigma=1\}$, $H=\mathrm{kag}=L(\hc)$: $P$-almost surely it is not the case that both $X$ has an infinite $H$-cluster and $X^c$ has an
infinite $H^\times$-cluster. In particular, almost surely $X$ and $X^c$ do not both have an infinite $H$-cluster.
\steps{D.NC, D.R5}
\end{theorem}
\begin{proof}
Both events are invariant, so by ergodicity (Lemma~\ref{D:lem:G3PM}) each has probability $0$ or $1$. Suppose both have probability $1$.
By Lemma~\ref{D:lem:G3}, almost surely $X$ has exactly one infinite $H$-cluster and $X^c$ exactly one infinite $H^\times$-cluster, so by
Lemma~\ref{D:lem:R12} $\omega_X$ and $\omega_X^*$ each have exactly one infinite cluster: this is hypothesis (H3) of Theorem~\ref{thm:H}
for the law $Q$ of $\omega_X$, with $\omega_X^*$ in the role of the dual configuration (the pair $(H,H^*)$ with $e\mapsto e^*$ is the
drawing pair of Appendix~\ref{app:H}). $Q$ is invariant, which is (H1), and positively associated for all increasing events, which is (H2)
(Lemma~\ref{D:lem:R34}). Theorem~\ref{thm:H} for $(\hc,\mathrm{tri})$ or $(\mathrm{kag},\mathrm{dice})$ says that no such $Q$ exists.
So one of the two events has probability $0$. The last sentence holds because an $H$-cluster of $X^c$ lies in an $H^\times$-cluster.
\steps{D.NC, D.R5, D.G3PM, D.R1, D.R2, D.R3b, D.R3c, D.R4, D.G3a, D.G3b, H.THM, C.HD}
\end{proof}

\subsection{S9: Lammers' Lemmas 5.5, 5.7, 5.8 for $\mu^*$, and the end of the proof}\label{D:sec:S9}

The three lemmas below are Lammers' Lemmas~5.5, 5.7 and~5.8~\cite{Lam20}, stated for a measure with properties (M1)--(M4) instead of an
extremal one and written out for edge-dependent potentials. Their proofs follow Lammers' printed proofs.
The checks involving the edge potentials are made edge by edge, while the exploration and non-coexistence arguments use connectivity
across many edges; the particular graph enters through the planarity of its line graph (Lemma~\ref{D:lem:KAG}), the
face bound in Lemma~\ref{D:lem:R12}, and Theorem~\ref{thm:H} for the pairs $(\hc,\mathrm{tri})$ and $(\mathrm{kag},\mathrm{dice})$.

\begin{lemma}[shifts and reflection]\label{D:lem:REFL}
Let $\mu$ be a Gibbs measure for a family $(V_e)$ of potentials on $\hc$. For $k\in\Z$ the images of $\mu$ under $S_k:\phi\mapsto\phi+k$
and $\mathrm{Ref}:\phi\mapsto-\phi$ are Gibbs measures for $(V_e)$; if $\mu$ satisfies (M1)--(M4), so do both images.
\steps{D.REFL}
\end{lemma}
\begin{proof}
The weights of $\gamma_B(\cdot,\psi)$ depend on $\phi$ through differences only, and the $V_e$ are symmetric, so
$\gamma_B(f\circ S_k,\psi)=\gamma_B(f,S_k\psi)$ and $\gamma_B(f\circ\mathrm{Ref},\psi)=\gamma_B(f,-\psi)$; this gives the Gibbs property of
the images. $S_k$ and $\mathrm{Ref}$ commute with the action (invariance and mixing pass to factors). $S_k$ preserves the order; $\mathrm{Ref}$
reverses it, and for decreasing events $A',B'$ (M3) for the increasing complements gives $\mu(A'\cap B')\ge\mu(A')\mu(B')$. Finally
$|\phi+k|\le|\phi|+|k|$.
\steps{D.REFL, DEF.HM, DEF.M, D.FACT}
\end{proof}

\begin{lemma}[finite-volume sign claim]\label{D:lem:L55a}
Let $(V_e)$ be potentials on $\hc$, $B$ finite, $x\in B$, and $\psi\ge0$ on $\partial B$. Then $\gamma_B(\phi(x),\psi)\ge0$. More generally
the same holds for the normalised measure with weight $\gamma_B$-weight times $\prod_{y\in B}g_y(\phi(y))$, for bounded single-site factors
$g_y\ge0$ that are even, not identically zero, and whose supports $\{g_y>0\}$ are intervals of $\Z$.
\steps{D.L55a}
\end{lemma}
\begin{proof}
$\phi(x)$ is integrable (fact (1)). Reflection maps the measure $m_\psi$ with boundary $\psi$ to $m_{-\psi}$ ($V_e$ symmetric, $g_y$ even),
so $m_{-\psi}(\phi(x))=-m_\psi(\phi(x))$. Since $-\psi\le\psi$ on $\partial B$, $m_{-\psi}\le_{\mathrm{st}}m_\psi$ (fact (2)); applied to
truncations of $\phi(x)$ this gives $m_\psi(\phi(x))\ge-m_\psi(\phi(x))$.
\steps{D.L55a, G.MON, G.S1, DEF.HM}
\end{proof}

\begin{lemma}[Lammers' Lemma 5.5 as used]\label{D:lem:L55b}
Let $\mu$ be a Gibbs measure for potentials $(V_e)$ on $\hc$ with $\mu(|\phi(r)|)<\infty$, and $a\in\Z$. (i) If $\mu$-almost surely
$\{\phi<a\}$ has no infinite $\hc$-cluster, then $\mu(\phi(r))\ge a$. (ii) If $\mu$-almost surely $\{\phi>a\}$ has no infinite
$\hc$-cluster, then $\mu(\phi(r))\le a$.
\steps{D.L55b}
\end{lemma}

\begin{proof}
By Lemma~\ref{D:lem:REFL} (shift by $-a$, and reflection for (ii)) it suffices to prove (i) for $a=0$. Let $B_n$ be the graph ball of
radius $n\ge2$ about $r$. Explore from outside: reveal $\phi$ on $V\setminus B_n$; while some unrevealed vertex is adjacent to a revealed
vertex with $\phi<0$, reveal the first such vertex in a fixed enumeration. The procedure stops within $|B_n|$ steps; let $R_n$ be the
unrevealed set. The event $\{R_n=R\}$ is measurable with respect to $\phi|_{V\setminus R}$ (run the procedure with the heights off $R$ only: the event occurs exactly if no height in $R$ is asked for and the procedure stops with unrevealed set $R$), and on it $\phi\ge0$ on $\partial R$. Hence, by
Lemma~\ref{D:lem:GIBBSX} with $h=\mathbf 1\{R_n=R\}$ and Lemma~\ref{D:lem:L55a},
\[
\mu\bigl(\phi(r)\mathbf 1\{r\in R_n\}\bigr)=\sum_{R\ni r}\mu\bigl(\mathbf 1\{R_n=R\}\,\gamma_R(\phi(r),\phi)\bigr)\ge0 .
\]
If $r\notin R_n$, backtracking the reveals gives a path from outside $B_n$ to a neighbour of $r$ through vertices with $\phi<0$; these
events decrease in $n$ to a null event, because the $\{\phi<0\}$-clusters of the three neighbours of $r$ are almost surely finite. So
$\mu(r\notin R_n)\to0$, and $\mu(\phi(r))\ge-\mu(|\phi(r)|\mathbf 1\{r\notin R_n\})\to0$.
\steps{D.L55b, D.REFL, D.L55a, D.GIBBSX, DEF.DLOC}
\end{proof}

\begin{lemma}[Lammers' Lemma 5.7 as used]\label{D:lem:L57}
Let $\mu^*$ satisfy (M1)--(M4) on $\hc$. For every $k\in\Z$, $\mu^*(\phi(r))\notin(k,k+1)$.
\steps{D.L57}
\end{lemma}
\begin{proof}
Let $E_1:=\{\{\phi\ge k+1\}$ has an infinite $\hc$-cluster$\}$ and $E_2:=\{\{\phi\le k\}$ has an infinite $\hc$-cluster$\}$. They are
invariant, so each has probability $0$ or $1$ (Lemma~\ref{D:lem:G3PM}), and by Theorem~\ref{thm:NC} they do not both have probability
$1$. If $\mu^*(E_1)=0$, Lemma~\ref{D:lem:L55b}(ii) with $a=k$ gives $\mu^*(\phi(r))\le k$; if $\mu^*(E_2)=0$, Lemma~\ref{D:lem:L55b}(i)
with $a=k+1$ gives $\mu^*(\phi(r))\ge k+1$.
\steps{D.L57, D.NC, D.G3PM, D.L55b}
\end{proof}

The rest of this subsection is Lammers' Lemma~5.8, the place where the excitation condition is used: it makes the remainder $w$ of
Lemma~\ref{D:lem:L58a} non-negative. An exploration from outside along non-positive heights may stop at edges with intermediate height
$+\frac12$; in the unexplored region the mean of $\phi(r)$ is at least $\frac12$ by the symmetry $\phi\mapsto1-\phi$ and monotonicity in the boundary values, and an
exploration that reaches $r$ traces a path of negative edge spins to a neighbour of $r$, which non-percolation of $\{\sigma=-1\}$ makes unlikely.

Lemma~5.8 needs a finer exploration, which can stop at an edge between heights $0$ and $1$. For this every edge factor is split into an
``excited'' part, which forces the heights at the two ends to differ by at most one, and a remainder.

\begin{lemma}[excited decomposition of one edge]\label{D:lem:L58a}
Let $V$ be an excited potential with $V(0)=0$. Put $V^*(0):=0$, $V^*(\pm1):=\log2$, $V^*(k):=+\infty$ for $|k|\ge2$, and
$w(k):=e^{-V(k)}-e^{-V^*(k)}$. Then $w\ge0$, $w(0)=0$, and for all integers $u,v$
\[
e^{-V^*(v-u)}=\tfrac12\,\#\{h\in\Z+\tfrac12:\ |h-u|=\tfrac12,\ |v-h|=\tfrac12\}.
\]
\steps{D.L58a}
\end{lemma}
\begin{proof}
$V\le V^*$ by excitedness, so $w\ge0$, and $w(0)=1-1=0$. For $v=u$ the count is $2$ and $e^{-V^*(0)}=1$; for $|v-u|=1$ it is $1$ and
$e^{-V^*}=\frac12$; for $|v-u|\ge2$ it is $0$.
\steps{D.L58a, DEF.POT}
\end{proof}

\begin{lemma}[the enriched model]\label{D:lem:L58b}
Let $\mu^*$ satisfy (M1) for excited potentials normalised by $V_e(0)=0$ (which changes no $\gamma_B$). Let $(\phi,c)\sim\mu^*\times\pi$
and, independently, $(U_e)$ i.i.d.\ uniform on $[0,1]$ and $(c'_e)$ i.i.d.\ fair in $\{-\frac12,\frac12\}$. For $e=xy$ let $\eta_e:=\mathrm{exc}$
if $U_e\le e^{-V^*(\phi_y-\phi_x)}/e^{-V_e(\phi_y-\phi_x)}$ and $\eta_e:=\mathrm{not}$ otherwise; if $\eta_e=\mathrm{exc}$ let the
\emph{intermediate height} be $h_e:=c(e)$ when $\phi_x=\phi_y=0$, $h_e:=\phi_x+c'_e$ when $\phi_x=\phi_y\ne0$, and
$h_e:=\frac12(\phi_x+\phi_y)$ when $|\phi_y-\phi_x|=1$ (the event $\{\eta_e=\mathrm{exc},|\phi_y-\phi_x|\ge2\}$ has probability $0$, the
threshold being $0$); if $\eta_e=\mathrm{not}$ let $h_e:=*$. Let $B_n$ be the graph ball of radius $n$ about $r$. Then (1) if $\phi_x=\phi_y$, $\eta_e=\mathrm{exc}$
almost surely; (2) for every $n$, conditionally on $\phi|_{V\setminus B_n}$, the law of $(\phi|_{B_n},(\eta_e,h_e)_{e\in E(B_n)})$ has weight
proportional to
\[
\prod_{e=xy\in E(B_n)}\Bigl[\mathbf 1\{\eta_e=\mathrm{exc}\}\tfrac12\mathbf 1\{|h_e-\phi_x|=\tfrac12\}\mathbf 1\{|\phi_y-h_e|=\tfrac12\}
+\mathbf 1\{\eta_e=\mathrm{not}\}\,w_e(\phi_y-\phi_x)\Bigr].
\]
\steps{D.L58b}
\end{lemma}
\begin{proof}
(1): the threshold is $e^{-V^*(0)}/e^{-V_e(0)}=1$. Given $\phi$, the pairs $(\eta_e,h_e)$ are independent over $e$, with
$P(\eta_e=\mathrm{not}\mid\phi)=w_e/e^{-V_e}$, $P(\eta_e=\mathrm{exc}\mid\phi)=e^{-V^*}/e^{-V_e}$, and given $\mathrm{exc}$, $h_e$ uniform
over the valid values; by Lemma~\ref{D:lem:L58a}, $e^{-V^*}$ divided by the number of valid values is $\frac12$. Conditionally on
$\phi|_{V\setminus B_n}$, $\phi|_{B_n}$ has weight $\prod_{e\in E(B_n)}e^{-V_e(\phi_y-\phi_x)}$ (Lemma~\ref{D:lem:GIBBSX}); multiplying
by the conditional probabilities of $(\eta_e,h_e)$ gives the bracket edge by edge.
\steps{D.L58b, D.L58a, D.GIBBSX, DEF.DLOC}
\end{proof}

The coin $c(e)$ of the edge spin is reused as the intermediate height on edges between two zeros; this is what links the exploration below
to the spin $\sigma$.

\begin{lemma}[the exploration and the two boundary types]\label{D:lem:L58c}
In the setting of Lemma~\ref{D:lem:L58b} fix $n\ge2$. Reveal $\phi$ on $V\setminus B_n$; repeatedly select an edge $e=xy$ not selected
before with $x$ revealed, $\phi(x)\le0$ and $y$ unrevealed (the first in a fixed enumeration); if $\phi(x)<0$ reveal $\phi(y)$; if
$\phi(x)=0$ reveal $\eta_e$ (and $h_e$ when $\eta_e=\mathrm{exc}$), and if $\eta_e=\mathrm{not}$, or $\eta_e=\mathrm{exc}$ and $h_e=-\frac12$, reveal $\phi(y)$; if
$\eta_e=\mathrm{exc}$ and $h_e=+\frac12$, do not reveal $\phi(y)$. The procedure stops after finitely many steps; let $R_n$ be the
unrevealed set. Then (i) every edge $xy$ with $x$ revealed and $y\in R_n$ is of type~1 ($\phi(x)>0$, $\eta_{xy},h_{xy}$ unrevealed) or of
type~2 ($\phi(x)=0$, $\eta_{xy}=\mathrm{exc}$, $h_{xy}=+\frac12$ revealed); (ii) the event that the revealed data equal $D$ is the event that
the revealed coordinates take the values listed in $D$.
\steps{D.L58c}
\end{lemma}
\begin{proof}
Each step selects a new edge of $E(B_n)$, so the procedure stops. At the end no edge is eligible: an edge from a revealed $x$ with
$\phi(x)<0$ to $y\in R_n$ would be eligible or would have led to revealing $y$; with $\phi(x)=0$ it was selected and $y$ stayed unrevealed,
which happens only for $\mathrm{exc}$ and $h=+\frac12$; with $\phi(x)>0$ it was never selected. (ii) holds because every decision depends only
on values revealed before it.
\steps{D.L58c, D.L58b, DEF.HM}
\end{proof}

\begin{lemma}[conditional law given the exploration]\label{D:lem:L58d}
Conditionally on $\phi|_{V\setminus B_n}$ and on revealed data $D$ whose unrevealed set $R$ contains $r$, the law of $\phi|_R$ is $\nu_D$,
with weight proportional to
\[
\prod_{e=xy\in E(R),\ e\text{ not of type 2}}e^{-V_e(\phi(y)-\phi(x))}\prod_{\text{type-2 edges }(x,y)}\mathbf 1\{\phi(y)\in\{0,1\}\},
\]
$\phi$ on revealed vertices being fixed to its revealed value; here, as throughout, $E(R)$ is the set of edges with at least one endpoint in $R$. In $\nu_D$ every type-1 boundary value $\phi(x)$ is at least $1$.
\steps{D.L58d}
\end{lemma}
\begin{proof}
By Lemma~\ref{D:lem:L58c}(ii), conditioning on $D$ is conditioning on the revealed coordinates; sum the weight of
Lemma~\ref{D:lem:L58b}(2) over the unrevealed $(\eta,h)$. Edges between revealed vertices contribute constants. For edges inside $R$ and
type-1 edges the sum of the bracket is $e^{-V^*}+w_e=e^{-V_e}$ (Lemma~\ref{D:lem:L58a}). For a type-2 edge the bracket is
$\frac12\mathbf 1\{|\phi(y)-\frac12|=\frac12\}$. By Lemma~\ref{D:lem:L58c}(i) there are no other edges between $R$ and the revealed set.
\steps{D.L58d, D.L58b, D.L58c, D.L58a, DEF.DLOC}
\end{proof}

\begin{lemma}\label{D:lem:L58e}
For every data $D$ as in Lemma~\ref{D:lem:L58d} with $r\in R$: $\nu_D(\phi(r))\ge\frac12$.
\steps{D.L58e}
\end{lemma}
\begin{proof}
$\nu_D$ is normalisable and $\phi(r)$ integrable by fact (1): every component of $R$ is joined to the revealed set by a type-1 edge (a
summable factor) or a type-2 edge (a finite-support constraint), and the configuration $\phi\equiv0$ on $R$ has positive weight (it satisfies every type-2 constraint, and all other factors are positive); the same holds for the reflected boundary values used below. Write $\nu_\psi$ for $\nu_D$ with type-1 boundary values $\psi\ge1$. The map
$\phi\mapsto1-\phi$ carries $\nu_\psi$ to $\nu_{1-\psi}$: interior factors are unchanged by symmetry, type-1 factors become those with
boundary $1-\psi$, and the constraint $\{\phi(y)\in\{0,1\}\}$ is invariant. So $\nu_{1-\psi}(\phi(r))=1-\nu_\psi(\phi(r))$. Since
$1-\psi\le0<\psi$ and the constraints are the same single-site factors with interval support, $\nu_{1-\psi}\le_{\mathrm{st}}\nu_\psi$ by fact
(2), applied on the locally finite graph obtained from $\hc$ by deleting the type-2 edges, with $B:=R$ and the single-site factors
$g_y:=\mathbf 1\{\phi(y)\in\{0,1\}\}$ at the vertices $y\in R$ that end a type-2 edge ($g_y:=1$ elsewhere). In that graph the edges with an
endpoint in $R$ are the edges inside $R$ and the type-1 edges (Lemma~\ref{D:lem:L58c}(i)), so the boundary values are the type-1 values
$\psi$, resp.\ $1-\psi$, and the weight is that of $\nu_\psi$, resp.\ $\nu_{1-\psi}$.
Applied to the bounded increasing functions $\max(\min(\phi(r),T),-T)$ and with $T\to\infty$ (dominated convergence, $\phi(r)$ being
integrable), $\nu_\psi(\phi(r))\ge\nu_{1-\psi}(\phi(r))=1-\nu_\psi(\phi(r))$.
\steps{D.L58e, D.L58d, G.MON, G.S1}
\end{proof}

\begin{lemma}[a revealed root forces a path of negative spins]\label{D:lem:L58f}
In the setting of Lemma~\ref{D:lem:L58c}, almost surely on $\{r\notin R_n\}$ there is an $\hc$-path $x_0,x_1,\dots,x_m$ ($m\ge1$) with
$x_0\notin B_n$, $x_m$ adjacent to $r$, and $\sigma(x_jx_{j+1})=-1$ for $0\le j<m$.
\steps{D.L58f}
\end{lemma}
\begin{proof}
$r$ was revealed through a selected edge $x_mr$ with $\phi(x_m)\le0$; iterating back through the edges by which the vertices were revealed
gives a path to an initially revealed $x_0\notin B_n$, all of whose vertices have $\phi\le0$ (each revealed vertex is revealed once, so the
vertices are distinct; $m\ge1$ as $n\ge2$). On an edge of the path with one endpoint negative, $\phi(x_j)+\phi(x_{j+1})+c\le-1+\frac12<0$.
If both endpoints are $0$, the edge is excited almost surely (Lemma~\ref{D:lem:L58b}(1)) and $\phi(x_{j+1})$ was revealed, so $h=-\frac12$;
on zero--zero edges $h=c(e)$, so the sum is $-\frac12<0$. Hence $\sigma=-1$ along the path.
\steps{D.L58f, D.L58b, D.L58c, DEF.SIG}
\end{proof}

\begin{lemma}\label{D:lem:L58g}
Let $\mu^*$ satisfy (M1), (M4), with excited potentials, and $P:=\mu^*\times\pi$. If $P$-almost surely the edge set $\{\sigma=-1\}$ has no infinite
$\mathrm{kag}$-cluster, then $\mu^*(\phi(r))\ge\frac12$.
\steps{D.L58g}
\end{lemma}
\begin{proof}
For $n\ge2$ write $\mu^*(\phi(r))=E[\phi(r)\mathbf 1\{r\in R_n\}]+E[\phi(r)\mathbf 1\{r\notin R_n\}]$ in the coupling of
Lemma~\ref{D:lem:L58b} (the potentials being normalised by $V_e(0)=0$ as there, which changes neither the Gibbs specification nor the law of the heights). Conditionally on the outside heights $\phi|_{V\setminus B_n}$ and on the additional exploration data $D$, which has countably many
possible values for each fixed outside configuration, the mean of $\phi(r)$ on $\{r\in R_n\}$ is
$\nu_D(\phi(r))\ge\frac12$ (Lemmas~\ref{D:lem:L58d}, \ref{D:lem:L58e}), so the first term is at least $\frac12P(r\in R_n)$. By
Lemma~\ref{D:lem:L58f} and Lemma~\ref{D:lem:KAG} (consecutive path edges share a vertex, hence are kag-adjacent), $\{r\notin R_n\}$ is
contained in the event that an edge at a neighbour of $r$ lies in a $\{\sigma=-1\}$ kag-cluster reaching an edge at a vertex outside
$B_n$; these events decrease to a null event, so $P(r\notin R_n)\to0$, and by (M4) the second term tends to $0$.
\steps{D.L58g, D.L58b, D.L58c, D.L58d, D.L58e, D.L58f, D.KAG, DEF.DLOC}
\end{proof}

\begin{lemma}[Lammers' Lemma 5.8 as used]\label{D:lem:L58}
Let $\mu^*$ satisfy (M1)--(M4) for an excited family $(V_e)$ on $\hc$. For every $k\in\Z$, $\mu^*(\phi(r))\notin(k-\frac12,k+\frac12)$.
\steps{D.L58}
\end{lemma}
\begin{proof}
By Lemma~\ref{D:lem:REFL} (shift by $-k$) let $k=0$; normalising $V_e(0)=0$ changes nothing. With $P=\mu^*\times\pi$ the events that
$\{\sigma=1\}$, resp.\ $\{\sigma=-1\}$, percolates in $\mathrm{kag}$ are invariant, so of probability $0$ or $1$ (Lemma~\ref{D:lem:G3PM}), and by
Theorem~\ref{thm:NC} (with $X=\{\sigma=1\}$, $H=\mathrm{kag}$) not both have probability $1$. If $\{\sigma=-1\}$ almost surely does not
percolate, $\mu^*(\phi(r))\ge\frac12$ by Lemma~\ref{D:lem:L58g}. If $\{\sigma=1\}$ almost surely does not percolate, let $\tilde\mu$ be the
reflection of $\mu^*$ (which has (M1)--(M4) by Lemma~\ref{D:lem:REFL}) and $\tilde c:=-c$; then $\tilde\sigma=-\sigma$, so
$\{\tilde\sigma=-1\}$ does not percolate, and Lemma~\ref{D:lem:L58g} gives $\tilde\mu(\phi(r))\ge\frac12$, i.e.\
$\mu^*(\phi(r))\le-\frac12$.
\steps{D.L58, D.REFL, D.NC, D.G3PM, D.L58g}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Suppose (EX), (AF) and (H). By Proposition~\ref{D:prop:MSTAR} there is $\mu^*$ with (M1)--(M4) for the excited family $(V_e)$. By (M4),
$t:=\mu^*(\phi(r))$ is a finite real number. By Lemma~\ref{D:lem:L57}, $t$ lies in no interval $(k,k+1)$, $k\in\Z$, so $t$ is an integer;
by Lemma~\ref{D:lem:L58}, $t$ lies in no interval $(k-\frac12,k+\frac12)$, so $t$ is not an integer. This contradiction shows that (H)
fails.
\steps{D.THM, D.MSTAR, D.L57, D.L58, DEF.SETD, DEF.DLOC}
\end{proof}

\section{Non-coexistence on the honeycomb and kagome lattices: proof of Theorem~\ref{thm:H}}\label{app:H}

This appendix proves the non-coexistence theorem used in Theorem~\ref{thm:NC}. For a doubly periodic planar graph, Duminil-Copin, Raoufi
and Tassion~\cite[Theorem~1.5]{DRT17} state, with a new proof of a result which they attribute to Sheffield~\cite{She05}, that no translation-invariant, positively associated measure has a unique infinite cluster in
both the configuration and its dual; their proof (Section~4 there) is written in the coordinates of $\Z^2$. %
We need the statement for two
pairs of graphs, the honeycomb with its dual triangular graph and the kagome graph with its dual dice graph, and we prove it along the
architecture of the printed proof, with the following changes. The half-plane claim is proved by a window lemma for straight-line drawings
(Lemma~\ref{H:lem:AS}), using a crossing lemma derived from Brouwer's fixed point theorem; the choice of a point in a rectangle is made by a
Sperner-parity argument (Lemma~\ref{H:lem:K}); the claim that this point lies far from the boundary is proved (Lemma~\ref{H:lem:B4});
Lemma~4.1 of~\cite{DRT17} is used in a form with an arbitrary fixed shift $j\ge1$ (Lemma~\ref{H:lem:B}); the rectangle duality has explicit
constants $(1,1,1,1)$ and $(2,2,2,2)$ (Lemma~\ref{H:lem:E}); and the final step is an induction. Only invariance, positive association and
uniqueness are used; no ergodicity or symmetry of the measure.

\subsection{Setting and statement}\label{H:sec:setting}

\paragraph{The four drawings.} The honeycomb $\hc$ is as in Section~\ref{D:sec:setting}. The triangular graph $\mathrm{tri}$ has a vertex
at each $P\in\Z^2$, and the dual edges
\[
(\mathrm{lo}(Q)\mathrm{up}(Q))^+=(Q+e_2)(Q+e_1),\ \ (\mathrm{lo}(Q)\mathrm{up}(Q-e_2))^+=Q(Q+e_1),\ \  (\mathrm{lo}(Q)\mathrm{up}(Q-e_1))^+=Q(Q+e_2).
\]
The kagome graph $\mathrm{kag}$ has vertices $b(Q)=Q+(\frac12,0)$, $l(Q)=Q+(0,\frac12)$, $d(Q)=Q+(\frac12,\frac12)$ and the edges of the
triangles $b(Q)l(Q)d(Q)$ and $d(Q)b(Q+e_2)l(Q+e_1)$. The dice graph $\mathrm{dice}$ has vertices $h(P)=P$, $t_{\mathrm{lo}}(Q)=Q+(\frac13,\frac13)$,
$t_{\mathrm{up}}(Q)=Q+(\frac23,\frac23)$ and the dual edges
\begin{align*}
&(b(Q)l(Q))^+=t_{\mathrm{lo}}(Q)h(Q), && (b(Q)d(Q))^+=t_{\mathrm{lo}}(Q)h(Q+e_1),\\
&(l(Q)d(Q))^+=t_{\mathrm{lo}}(Q)h(Q+e_2), && (d(Q)b(Q+e_2))^+=t_{\mathrm{up}}(Q)h(Q+e_2),\\
&(d(Q)l(Q+e_1))^+=t_{\mathrm{up}}(Q)h(Q+e_1), && (b(Q+e_2)l(Q+e_1))^+=t_{\mathrm{up}}(Q)h(Q+e_1+e_2).
\end{align*}
All edges are straight segments; $\tau_z$ translates positions by $z$. The \emph{cell} of a vertex $v$ is $\mathrm{cell}(v):=(\lfloor
\mathrm{pos}_1(v)\rfloor,\lfloor\mathrm{pos}_2(v)\rfloor)$. The two pairs $(G,G^+)$ are $(\hc,\mathrm{tri})$ and $(\mathrm{kag},\mathrm{dice})$, and
$l_{\max}:=\sqrt2$. (By Lemma~\ref{D:lem:KAG}, $\mathrm{kag}$ is the line graph of $\hc$.)
\steps{DEF.HD, DEF.HC}

\paragraph{Drawing facts.} We use the following facts (D1)--(D5) about these drawings; they are proved below (they have also been
checked by computer in exact rational arithmetic). (D1) Two distinct edges of one graph meet at most in a common endpoint; positions lie in
$\frac16\Z^2$; the degrees are $3$ ($\hc$), $6$ ($\mathrm{tri}$), $4$ ($\mathrm{kag}$), $3$ and $6$ ($\mathrm{dice}$); edge lengths are at most
$\sqrt2$. (D2) $e\mapsto e^+$ is a bijection $E(G)\to E(G^+)$ with $(e^+)^+=e$; $e$ and $e^+$ meet in exactly one point, interior to both;
$e$ and $f^+$ are disjoint for $e\ne f$; every face of $G$ is bounded, has a boundary walk of at most $6$ edges, contains exactly one vertex
of $G^+$, and $e^+$ joins the $G^+$-vertices of the two distinct faces bordered by $e$; and the same with $G$ and $G^+$ exchanged. (D3) Every
cell contains a vertex of each graph, and every edge joins vertices whose cells differ by at most $1$ in each coordinate. (D4) The
separations, $\delta(\Gamma):=\inf_v\mathrm{dist}(\mathrm{pos}(v),\text{drawing of the partner graph})$, are $\delta(\hc)=1/\sqrt{18}$,
$\delta(\mathrm{tri})=1/\sqrt5$, $\delta(\mathrm{kag})=1/\sqrt{20}$, $\delta(\mathrm{dice})=1/\sqrt{72}$. (D5) There are finitely many vertex
orbits ($2$, $1$, $3$, $3$).
\steps{C.HD}

All four drawings are built from one triangulation of the plane, in which each unit square is cut along its anti-diagonal: the
triangular graph is its set of sides, the honeycomb joins the centroids of adjacent triangles, the kagome graph joins the midpoints of
the sides of each triangle, and the dice graph joins each centroid to the corners of its triangle. The facts then reduce to statements
inside one triangle, in barycentric coordinates, and to the way the triangles fit together; the proof is a verification.

\begin{proof}[Proof of (D1)--(D5)]
\emph{One triangulation.} Let $\mathcal T$ be the set of closed triangles $\Delta_{\mathrm{lo}}(Q):=\mathrm{conv}\{Q,Q+e_1,Q+e_2\}$ and
$\Delta_{\mathrm{up}}(Q):=\mathrm{conv}\{Q+e_1,Q+e_2,Q+e_1+e_2\}$, $Q\in\Z^2$ (each unit square cut along its anti-diagonal). They cover
the plane, two distinct ones meet in a common side, a common corner or not at all, each side lies in exactly two of them, and every
$P\in\Z^2$ is a corner of six of them. For $\Delta\in\mathcal T$ with corners $A,B,C$ let $g_\Delta:=\frac13(A+B+C)$ be its centroid,
$m_{AB}$ the midpoint of the side $AB$, and $\lambda_A,\lambda_B,\lambda_C$ the barycentric coordinates. The \emph{midline at $A$} is the
segment $m_{AB}m_{AC}=\Delta\cap\{\lambda_A=\frac12\}$. Comparing with the definitions above: the edges of $\mathrm{tri}$ are the sides
$Q(Q+e_1)$, $Q(Q+e_2)$, $(Q+e_1)(Q+e_2)$ of $\mathcal T$; $\mathrm{lo}(Q)=t_{\mathrm{lo}}(Q)$ and $\mathrm{up}(Q)=t_{\mathrm{up}}(Q)$ are
the centroids of $\Delta_{\mathrm{lo}}(Q)$ and $\Delta_{\mathrm{up}}(Q)$; $b(Q),l(Q),d(Q)$ are the midpoints of $Q(Q+e_1)$, $Q(Q+e_2)$,
$(Q+e_1)(Q+e_2)$, so the vertices of $\mathrm{kag}$ are the side midpoints, each once; the edges of $\mathrm{kag}$ are the midlines of
the triangles ($b(Q)l(Q)d(Q)$ in $\Delta_{\mathrm{lo}}(Q)$, $d(Q)b(Q+e_2)l(Q+e_1)$ in $\Delta_{\mathrm{up}}(Q)$); the edges of
$\mathrm{dice}$ are the segments $g_\Delta A$ from a centroid to the corners of its triangle, and the list above says that
$(\text{midline at }A\text{ in }\Delta)^+=g_\Delta A$. The edges of $\hc$ are the segments $g_\Delta g_{\Delta'}$ for the pairs of
triangles with a common side $AB$ ($\mathrm{lo}(Q)\mathrm{up}(Q)$ for $(Q+e_1)(Q+e_2)$, $\mathrm{lo}(Q)\mathrm{up}(Q-e_2)$ for $Q(Q+e_1)$,
$\mathrm{lo}(Q)\mathrm{up}(Q-e_1)$ for $Q(Q+e_2)$), and $(g_\Delta g_{\Delta'})^+=AB$. If $C,C'$ are the third corners, $\Delta\cup\Delta'$
is a parallelogram, $C+C'=A+B$, so $g_\Delta+g_{\Delta'}=A+B$: the segment $g_\Delta g_{\Delta'}$ is the union of the two
\emph{half-edges} $g_\Delta m_{AB}\subset\Delta$ and $m_{AB}g_{\Delta'}\subset\Delta'$, and $g_\Delta,A,g_{\Delta'},B$ are the corners of a
parallelogram. The maps $x\mapsto z-x$ ($z\in\Z^2$) and $(x_1,x_2)\mapsto(x_2,x_1)$ map $\mathcal T$ onto itself, hence each of the four
drawings onto itself.

\emph{Inside one triangle} $\Delta=ABC$, with $g:=g_\Delta$: (T1) on the half-edge $gm_{AB}$, $\lambda_A=\lambda_B\ge\lambda_C$ with equality
only at $g$, and $\lambda_C>0$ except at $m_{AB}$; (T2) on the midline at $A$, $\lambda_A=\frac12$, and $\lambda_B\lambda_C>0$ except at its
endpoints; (T3) on $gA$, $\lambda_B=\lambda_C\le\lambda_A$ with equality only at $g$, and $\lambda_B>0$ except at $A$; (T4) along $gA$,
$\lambda_A$ increases from $\frac13$ to $1$, so $gA$ meets the midline at $A$ in exactly one point, $\frac12A+\frac14B+\frac14C$, interior to
both, while on $gB$ and $gC$, $\lambda_A\le\frac13$. Hence: the three half-edges of $\Delta$ meet $\partial\Delta$ only in the three side
midpoints and pairwise only at $g$; the three midlines meet $\partial\Delta$ only in their endpoints and pairwise only in common endpoints;
the three segments $gA,gB,gC$ meet $\partial\Delta$ only in the corners and pairwise only at $g$.

\emph{(D1).} An edge of $\hc$ (two half-edges), $\mathrm{kag}$ or $\mathrm{dice}$ meets a triangle only in the parts just described, and
meets the boundary of a triangle only in side midpoints (for $\hc$, $\mathrm{kag}$) or corners (for $\mathrm{dice}$); a side midpoint lies
on one side only. So two distinct edges of one of these graphs can meet only inside a common triangle or in such boundary points, and by
(T1)--(T3) they meet only in a common endpoint (for $\hc$: two half-edges of one triangle belonging to distinct edges cross distinct
sides). For $\mathrm{tri}$ this holds because $\mathcal T$ is a triangulation. All coordinates lie in $\Z+\{0,\frac13,\frac12,\frac23\}
\subset\frac16\Z$. Degrees: a centroid has three sides ($\hc$) and three corners ($\mathrm{dice}$); $P\in\Z^2$ is a corner of six
triangles, with the six neighbours $P\pm e_1,P\pm e_2,P\pm(e_1-e_2)$ in $\mathrm{tri}$ and six centroids in $\mathrm{dice}$; a side
midpoint lies in two triangles, with two midlines in each ($\mathrm{kag}$: $4$). Lengths: $1,\sqrt2$ ($\mathrm{tri}$); $\frac{\sqrt2}3,
\frac{\sqrt5}3$ ($\hc$ and $\mathrm{dice}$); $\frac12,\frac{\sqrt2}2$ ($\mathrm{kag}$).

\emph{(D2), edges.} $e\mapsto e^+$ is a bijection: for $(\hc,\mathrm{tri})$ an $\hc$-edge corresponds to the side it crosses, for
$(\mathrm{kag},\mathrm{dice})$ the midline at $A$ in $\Delta$ to $g_\Delta A$, i.e.\ both to the pair $(\Delta,A)$; $(e^+)^+:=e$ is the
inverse map. An $\hc$-edge meets its side $AB$ only in $m_{AB}$, interior to both, and meets no other side, since apart from $m_{AB}$ it
lies in the interiors of $\Delta,\Delta'$. The midline at $A$ and $g_\Delta A$ meet in one point interior to both, and the midline at $A$
is disjoint from $g_\Delta B$, $g_\Delta C$ (T4) and from the dice edges of other triangles (it meets $\partial\Delta$ only in side
midpoints, a dice edge only in corners).

\emph{(D2), faces.} Removing a drawing from each triangle and gluing the pieces along the parts of the sides not in the drawing gives
the faces, which are as follows. $\mathrm{tri}$: the open triangles $\mathrm{int}\,\Delta$, with $3$ edges, each containing the one
$\hc$-vertex $g_\Delta$. $\hc$: by (T1) the half-edges cut $\Delta$ into three pieces, one at each corner; the pieces at a corner $P$ of
the six triangles at $P$ are glued along the open half-sides from $P$ to the side midpoints, giving the open hexagon $H_P$ whose corners are
the six centroids of the triangles at $P$ and whose sides are the six $\hc$-edges crossing the sides at $P$; for $P=0$,
\[
H_0=\{x:|x_1+2x_2|<1,\ |2x_1+x_2|<1,\ |x_1-x_2|<1\},
\]
and $H_P=P+H_0$; it contains the one $\mathrm{tri}$-vertex $P$. $\mathrm{kag}$: by (T2) the midlines cut $\Delta$ into the open medial
triangle $\{\lambda_A,\lambda_B,\lambda_C<\frac12\}$, a face with $3$ edges containing the one $\mathrm{dice}$-vertex $g_\Delta$, and three
corner triangles; those at $P$ are glued along the open half-sides at $P$ into the open hexagon $P+\frac12H'_0$ with $6$ edges, where
$H'_0:=\{|x_1|<1,|x_2|<1,|x_1+x_2|<1\}$ is the interior of the union of the six triangles at $0$; it contains the one $\mathrm{dice}$-vertex $h(P)$.
$\mathrm{dice}$: by (T3) the segments cut $\Delta$ into the open triangles $g_\Delta BC$, $g_\Delta CA$, $g_\Delta AB$; the triangles
$g_\Delta AB$ and $g_{\Delta'}AB$ on the two sides of $AB$ are glued along the open side into the open parallelogram with corners
$g_\Delta,A,g_{\Delta'},B$, with $4$ edges, containing the one $\mathrm{kag}$-vertex $m_{AB}$. In each case the regions listed are open, connected and pairwise
disjoint, cover the complement of the drawing and have their boundaries in the drawing, so they are its faces; all are bounded. Finally, each edge
borders two distinct faces and its dual edge joins their partner vertices: the $\hc$-edge crossing $PP'$ borders $H_P$ and $H_{P'}$, and
its dual is $PP'$; a side $AB$ borders $\mathrm{int}\,\Delta$ and $\mathrm{int}\,\Delta'$, and its dual is $g_\Delta g_{\Delta'}$; the
midline at $A$ in $\Delta$ borders the medial triangle of $\Delta$ and the hexagon at $A$, and its dual is $g_\Delta A$; the edge
$g_\Delta A$ borders the parallelograms of the sides $AB$ and $AC$, and its dual is the midline $m_{AB}m_{AC}$.

\emph{(D3).} $\mathrm{cell}(\mathrm{lo}(Q))=\mathrm{cell}(\mathrm{up}(Q))=\mathrm{cell}(b(Q))=\mathrm{cell}(l(Q))=\mathrm{cell}(d(Q))=
\mathrm{cell}(h(Q))=Q$ (and likewise for $t_{\mathrm{lo}},t_{\mathrm{up}}$), so every cell contains a vertex of each graph; the edges listed in
the definitions join vertices whose cells differ by $0$, $\pm e_1$, $\pm e_2$, $\pm(e_1-e_2)$ or $e_1+e_2$ (the last for
$t_{\mathrm{up}}(Q)h(Q+e_1+e_2)$, whose cells are $Q$ and $Q+e_1+e_2$).

\emph{(D4).} A vertex of one graph lies in an open face of the partner graph (by (D2), faces); this face is convex, its boundary lies in
the partner drawing, and the drawing does not meet the open face; so the distance from the vertex to the partner drawing is the minimum
of its distances to the lines carrying the sides of the face. Distances to a line $\{\lambda_A=\mathrm{const}\}$ are $h_A|\Delta\lambda_A|$,
$h_A$ being the height from $A$; in every triangle of $\mathcal T$ the heights are $1,1,\frac1{\sqrt2}$. $\hc$-vertex $g_\Delta$ in
$\mathrm{int}\,\Delta$: $\min_A h_A/3=1/\sqrt{18}$. $\mathrm{tri}$-vertex $0$ in $H_0$: $\min(\frac1{\sqrt5},\frac1{\sqrt5},\frac1{\sqrt2})=
1/\sqrt5$. $\mathrm{kag}$-vertex: by the symmetries above it suffices to take $(\frac12,0)$ in the parallelogram with corners
$(\frac13,\frac13),(0,0),(\frac23,-\frac13),(1,0)$, whose sides lie on the lines $x_1=x_2$, $x_1-x_2=1$, $x_1+2x_2=0$, $x_1+2x_2=1$
(distances $\frac1{\sqrt8},\frac1{\sqrt8},\frac1{\sqrt{20}},\frac1{\sqrt{20}}$), and $(\frac12,\frac12)$ in the parallelogram with corners
$(\frac13,\frac13),(1,0),(\frac23,\frac23),(0,1)$, whose sides lie on $x_1+2x_2\in\{1,2\}$, $2x_1+x_2\in\{1,2\}$ (all at distance
$\frac1{\sqrt{20}}$): $\delta(\mathrm{kag})=1/\sqrt{20}$. $\mathrm{dice}$-vertex $g_\Delta$ in the medial triangle: $\min_Ah_A(\frac12-\frac13)
=\frac1{6\sqrt2}$; $\mathrm{dice}$-vertex $0$ in $\frac12H'_0$: $\min(\frac12,\frac12,\frac1{2\sqrt2})$; so $\delta(\mathrm{dice})=
1/\sqrt{72}$.

\emph{(D5)} is read off the definitions: $\mathrm{lo},\mathrm{up}$; $P$; $b,l,d$; $h,t_{\mathrm{lo}},t_{\mathrm{up}}$.
\steps{C.HD, DEF.HD, DEF.HC}
\end{proof}

\paragraph{Configurations and hypotheses.} Let $\Omega:=\{0,1\}^{E(G)}$ with the product $\sigma$-algebra and, for $\omega\in\Omega$,
$\omega^+(e^+):=1-\omega(e)$. For a probability measure $\mu$ on $\Omega$ consider
\begin{itemize}
\item[(H1)] $\mu$ is $\tau_z$-invariant for all $z\in\Z^2$;
\item[(H2)] $\mu(A\cap B)\ge\mu(A)\mu(B)$ for increasing events $A,B$;
\item[(H3)] $\mu$-almost surely $\omega$ has exactly one infinite cluster and $\omega^+$ has exactly one infinite cluster.
\end{itemize}
\steps{DEF.HCONF}

\begin{theorem}[Non-coexistence on the honeycomb and kagome lattices]\label{thm:H}
Let $(G,G^+)$ be $(\hc,\mathrm{tri})$ or $(\mathrm{kag},\mathrm{dice})$. There is no probability measure $\mu$ on $\Omega=\{0,1\}^{E(G)}$
satisfying (H1), (H2) and (H3).
\steps{H.THM, DEF.HCONF}
\end{theorem}

\emph{Standing hypothesis.} Throughout this appendix, in Corollary~\ref{H:cor:CA} and from Section~\ref{H:sec:rect} on, $\mu$ is a probability measure on $\Omega$ satisfying
(H1)--(H3); this is the hypothesis to be refuted. In this appendix an edge set attached to a vertex set always consists of the edges with
\emph{both} endpoints in the set.
\steps{DEF.RECT}

\paragraph{Notation for connections.} For a configuration $\xi$ on a graph $\Gamma$, finite vertex sets $K,M$ and an edge set $F$:
$K\leftrightarrow\infty$ means that some vertex of $K$ is in an infinite $\xi$-cluster; $K\stackrel{F}{\leftrightarrow}M$ means that some
$\xi$-open path using only edges of $F$ joins a vertex of $K$ to a vertex of $M$ (length $0$ allowed). For finite $B$ and an integer $t\ge1$,
$\Lambda_t(B)$ is the set of vertices at graph distance at most $t$ from $B$, and $E_t(B)$ is the event that two distinct clusters of $\xi$
restricted to the edges inside $\Lambda_t(B)$ each contain a vertex of $B$ and a vertex at graph distance exactly $t$ from $B$.
\steps{DEF.HCONF}

\subsection{Outline}\label{H:sec:outline}

For the rectangle $R(n,k)$ of cells $[0,n]\times[0,k]$ let $h(n,k)$ and $v(n,k)$ be the probabilities of an open left--right and top--bottom
crossing of $\omega$, and $h^+,v^+$ those of $\omega^+$. Planar duality (Lemma~\ref{H:lem:E}) says that a top--bottom crossing of $\omega$ and
a left--right crossing of $\omega^+$ in slightly shifted rectangles cannot coexist, so $v(n,k)+h^+(n+c_1,k-c_2)\le1$, and symmetrically. A
gluing lemma (Lemma~\ref{H:lem:B}, the first item of~\cite[Lemma~4.1]{DRT17}) shows, using (H1)--(H3), that
$\max\{h(n+j,k),v(n,k+j)\}\to1$ as $\min(n,k)\to\infty$, for $\omega$ and for $\omega^+$. Together these say that for large rectangles one
crossing probability is close to $1$ and the other close to $0$. A strip lemma (Lemma~\ref{H:lem:SL}), derived from the absence of infinite
clusters in half-planes bounded by a coordinate line (Corollary~\ref{H:cor:CA}), says that a strip of fixed width is crossed in its short direction with probability tending to $1$ as its
length grows; an induction that starts on the diagonal and at each step increases one of the two side lengths then gives a contradiction.

Table~\ref{H:tab:stages} lists the stages of the proof with one line each.

\begin{table}[ht]\centering\small
\begin{tabular}{p{0.25\textwidth}p{0.36\textwidth}p{0.29\textwidth}}
\toprule
Stage & What it establishes & What it is used for\\ \midrule
Drawing facts (D1) to (D5) (Section~\ref{H:sec:setting}) & the four drawings are planar, each pair is a pair of dual graphs, with
explicit separations and cells & every geometric step below, and Lemma~\ref{D:lem:KAG}\\
Planar lemmas (Section~\ref{H:sec:planar}) & two paths joining alternate sides of a rectangle meet (Lemma~\ref{H:lem:J}); a Sperner
parity selection (Lemma~\ref{H:lem:K}) & Lemmas~\ref{H:lem:AS1} and~\ref{H:lem:E}; Lemma~\ref{H:lem:B0}\\
Half-planes (Section~\ref{H:sec:half}) & no infinite cluster in a half-plane bounded by a coordinate line, for the configuration and its dual
(Corollary~\ref{H:cor:CA}) & the strip lemma and Lemma~\ref{H:lem:B4}\\
Rectangles (Section~\ref{H:sec:rect}) & a crossing and a dual crossing in the other direction, of a rectangle shifted by fixed constants, exclude each other
(Lemma~\ref{H:lem:E}); thin strips are crossed (Lemma~\ref{H:lem:SL}) & the final induction\\
Gluing (Section~\ref{H:sec:B}) & in large rectangles one of the two crossing probabilities, with one side lengthened, is close to $1$
(Lemma~\ref{H:lem:B}) & the final induction\\
Induction (Section~\ref{H:sec:proof}) & the three facts above are incompatible & Theorem~\ref{thm:H}\\
\bottomrule
\end{tabular}
\caption{The stages of the proof of Theorem~\ref{thm:H}.}\label{H:tab:stages}
\end{table}

\subsection{Two planar lemmas}\label{H:sec:planar}

The two lemmas of this subsection are the topological and combinatorial tools of the proof. The crossing lemma is used for the
half-plane statement and for the rectangle duality, and the Sperner parity lemma selects the block at which the gluing lemma works.

The first lemma, with its proof for the square, is Lemma~2 of Maehara~\cite{Mae84}.

\begin{lemma}[crossing lemma]\label{H:lem:J}
Let $Q$ be a closed rectangle and $A,B,V,Z$ four distinct points of its boundary such that $V$ and $Z$ lie in different components of
$\partial Q\setminus\{A,B\}$. If $\alpha,\beta:[0,1]\to Q$ are continuous with $\alpha(0)=A$, $\alpha(1)=B$, $\beta(0)=V$, $\beta(1)=Z$,
then $\alpha([0,1])$ and $\beta([0,1])$ intersect.
\steps{H.J, H.J1}
\end{lemma}

\begin{proof}
First let $Q=Q_0:=[-1,1]^2$, $f,g:[-1,1]\to Q_0$ continuous with $f_1(\mp1)=\mp1$ and $g_2(\mp1)=\mp1$, and suppose $f(s)\ne g(t)$ for all
$s,t$. With $N(s,t):=\max(|f_1(s)-g_1(t)|,|f_2(s)-g_2(t)|)>0$, the map
$\Phi(s,t):=\bigl((g_1(t)-f_1(s))/N,\,(f_2(s)-g_2(t))/N\bigr)$ is a continuous self-map of $Q_0$ with values on $\partial Q_0$; by Brouwer's
theorem it has a fixed point $(s,t)$, and $\max(|s|,|t|)=1$. If $s=1$, then $f_1(1)=1\ge g_1(t)$ gives $s=(g_1(t)-1)/N\le0$; if $s=-1$, then
$g_1(t)+1\ge0$ gives $s\ge0$; if $t=1$, then $f_2(s)-1\le0$ gives $t\le0$; if $t=-1$, then $f_2(s)+1\ge0$ gives $t\ge0$: a contradiction in
every case. For a general rectangle, radial projection from the centre identifies $\partial Q$
and $\partial Q_0$ with the circle; since $A,V,B,Z$ appear in cyclic order, a homeomorphism of the boundaries carries them to
$(-1,0),(0,1),(1,0),(0,-1)$, and its conical extension is a homeomorphism $Q\to Q_0$. Reparametrise, reversing the direction of $\beta$ so that the image of $\beta$ runs from $(0,-1)$ to $(0,1)$, and apply the square case.
\steps{H.J, H.J1, P.STD}
\end{proof}

\begin{lemma}[selection by Sperner parity]\label{H:lem:K}
Let $a,b\ge1$ be integers, $Z':=\{0..a\}\times\{0..b\}$, and $X,Y\subset Z'$ with $\{0..a\}\times\{0\}\subset X$, $X\cap(\{0..a\}\times\{b\})=\emptyset$,
$\{0\}\times\{0..b\}\subset Y$, $Y\cap(\{a\}\times\{0..b\})=\emptyset$. Then there are $x,x',x''\in Z'$, pairwise at $\ell_\infty$-distance at
most $1$, with $x\in X\cap Y$, $x'\notin X$, $x''\in X\setminus Y$.
\steps{H.K}
\end{lemma}
\begin{proof}
Triangulate the grid by the triangles $\{(i,j),(i+1,j),(i+1,j+1)\}$ and $\{(i,j),(i,j+1),(i+1,j+1)\}$; interior edges lie in two triangles,
boundary edges in one. Label $z$ by $1$ if $z\notin X$, $2$ if $z\in X\setminus Y$, $3$ if $z\in X\cap Y$, and call an edge with labels
$\{1,2\}$ a door. A triangle labelled $\{1,2,3\}$ has one door, one labelled $\{1,1,2\}$ or $\{1,2,2\}$ has two, the others none; counting
doors over triangles, the number of $\{1,2,3\}$-triangles has the parity of the number of boundary doors. The bottom row has labels in
$\{2,3\}$, the top row label $1$, the left column labels in $\{1,3\}$, so these carry no door; the right column runs from label $2$ at
$(a,0)$ to label $1$ at $(a,b)$ through labels in $\{1,2\}$ and carries an odd number of doors. So some triangle is labelled $\{1,2,3\}$.
\steps{H.K}
\end{proof}

\subsection{Admissible systems and half-planes}\label{H:sec:half}

This subsection proves Corollary~\ref{H:cor:CA}: under the standing hypothesis, neither the configuration nor its dual has an
infinite cluster inside a half-plane bounded by a coordinate line. It is used in the strip lemma and in the proof that the selected block lies far from the
boundary of a rectangle (Lemma~\ref{H:lem:B4}).

The half-plane statement is proved in an abstract setting that covers both graphs of a pair and their rotations at once.

\paragraph{Admissible systems.} An admissible system $(\Gamma,\hat\Gamma,\hat{\ },\nu)$ consists of two locally finite straight-line
drawings with vertex positions in $\frac16\Z^2$, a translation action of $\Z^2$ on both with $\mathrm{pos}(\tau_zv)=\mathrm{pos}(v)+z$, a
bijection $e\mapsto\hat e$ between their edge sets commuting with $\tau_z$ such that $e$ and $\hat f$ are disjoint for $e\ne f$ and $e$ meets
$\hat e$ in exactly one point interior to both, positive separations $\delta(\Gamma):=\inf_{v\in V(\Gamma)}\mathrm{dist}(\mathrm{pos}(v),
\text{drawing of }\hat\Gamma)$ and $\delta(\hat\Gamma)$ (defined in the same way with the roles exchanged), edge lengths at most $l_{\max}$,
finitely many vertex orbits, and a probability measure $\nu$ on $\{0,1\}^{E(\Gamma)}$ satisfying (H1)--(H3) with $\hat\xi(\hat
e):=1-\xi(e)$.
Since $\mathrm{pos}(\tau_zv)=\mathrm{pos}(v)+z$ and there are finitely many vertex orbits, a bounded set contains the positions of only
finitely many vertices; as edges have length at most $l_{\max}$ and the drawings are locally finite, only finitely many edges meet a bounded
set. For an open half-plane $P$, $\Gamma^P$ is the graph of the vertices in $P$ and the edges with both endpoints in $P$, and the
\emph{$\xi|P$-clusters} are the clusters of $\xi$ on $\Gamma^P$. For $c\in\R\setminus\frac16\Z$ and $P=\{x_1>c\}$, a \emph{crossing height}
is the second coordinate of the point where a $\hat\Gamma$-edge with one endpoint on each side of the line $\{x_1=c\}$ meets it; $\Theta_c$
is their set, which meets every bounded interval in a finite set (by the remark above). For $t_0\notin\Theta_c$ the \emph{window} is $W(c,t_0):=\{v\in V(\Gamma):c<\mathrm{pos}_1(v)<c+\delta(\Gamma),\
t_0\le\mathrm{pos}_2(v)\le t_0+1\}$. For a finite set $U$ of $\hat\Gamma$-vertices in $P$ and $t\notin\Theta_c$, $F_<(U,t)$ (resp.\
$F_>(U,t)$) is the event that there is a $\hat\xi$-open path $(u_0,\dots,u_r)$, $r\ge1$, with $u_0\in U$, $u_0,\dots,u_{r-1}\in P$,
$\mathrm{pos}_1(u_r)<c$, whose last edge has crossing height $<t$ (resp.\ $>t$); $F(U):=F_<(U,t)\cup F_>(U,t)$, which does not depend on
$t\notin\Theta_c$.
\steps{DEF.HSYS}

\begin{lemma}[admissible systems and transport]\label{H:lem:ADM}
If $\mu$ satisfies (H1)--(H3) on $G$, then $(G,G^+,{}^+,\mu)$ and $(G^+,G,({}^+)^{-1},\text{law of }\omega^+)$ are admissible systems, and in
each the configuration and its partner both satisfy: (I) invariance; (U) almost surely exactly one infinite cluster; (F)
$\nu(A_1\cap\dots\cap A_r)\ge\prod\nu(A_i)$ for events all increasing, or all decreasing, in that configuration. For each of the eight linear
isometries $\rho$ of the plane preserving $\Z^2$, replacing positions $p$ by $\rho(p)$ and $\tau_z$ by $\tau_{\rho^{-1}z}$ gives an admissible
system with the same graphs, measure and clusters, in which (I), (U), (F) again hold. ``An admissible system'' below means one of these.
\steps{H.ADM}
\end{lemma}
\begin{proof}
The geometric requirements are (D1), (D2), (D4), (D5). (I) is (H1), as $\tau_z$ commutes with ${}^+$; (U) is (H3). (F): for increasing events
this is (H2), for decreasing ones it follows by complementation, and induction gives $r$ events; events increasing in $\omega^+$ are
decreasing in $\omega$. An isometry $\rho$ preserving $\Z^2$ maps $\frac16\Z^2$ onto itself and preserves distances and segments, and the
group of translations is unchanged.
\steps{H.ADM, C.HD, DEF.HSYS, DEF.HCONF}
\end{proof}

\begin{lemma}[primal--dual disjointness]\label{H:lem:D6}
In an admissible system, the drawings of a $\xi$-open path of $\Gamma$ and of a $\hat\xi$-open path of $\hat\Gamma$ are disjoint.
\steps{H.D6}
\end{lemma}
\begin{proof}
A path of length $0$ is a vertex, at distance at least $\delta>0$ from the other drawing. Otherwise a common point lies on an edge $e$ of the
first path and an edge $\hat f$ of the second; then $f=e$, but $\xi(e)=1$ forces $\hat\xi(\hat e)=0$.
\steps{H.D6, DEF.HSYS}
\end{proof}

\begin{lemma}[blocks reach infinity]\label{H:lem:P}
In an admissible system let $\xi$ be the configuration (on $\Gamma_\xi:=\Gamma$) or its partner (on $\Gamma_\xi:=\hat\Gamma$), and $\nu$
the measure of the system. For $s\ge0$ let $K_s:=\{v\in V(\Gamma_\xi):\mathrm{pos}(v)\in[0,s]^2\}$ or
$K_s:=\{v\in V(\Gamma_\xi):\mathrm{cell}(v)\in[0,s]^2\}$, and $p(s):=\nu[K_s\leftrightarrow\infty]$, connections being those of $\xi$ on
$\Gamma_\xi$. Then $p(s)\to1$ as $s\to\infty$.
\steps{H.P}
\end{lemma}
\begin{proof}
Let $C$ be the almost surely unique infinite $\xi$-cluster (property (U) of $\xi$, Lemma~\ref{H:lem:ADM}), so that
$\{K_s\leftrightarrow\infty\}=\{C\text{ meets }K_s\}$ almost surely. $p(s)$ increases to $q:=\nu[C\text{ meets the quadrant}]$ (the
vertices of $\Gamma_\xi$ with position, resp.\ cell, in $[0,\infty)^2$). By (I) for $\xi$ the quadrants translated by $(-t,-t)$, $t\in\Z_{\ge0}$,
give the same probability, and these events increase to $\{C\ne\emptyset\}$, of probability $1$.
\steps{H.P, H.ADM}
\end{proof}

\begin{lemma}[uniqueness in balls]\label{H:lem:C}
With $\xi,\nu$ as in Lemma~\ref{H:lem:P} and $B$ a finite vertex set, $\nu[E_t(B)]$ decreases to $0$ as $t\to\infty$.
\steps{H.C}
\end{lemma}
\begin{proof}
$E_{t+1}(B)\subset E_t(B)$: stop the two paths at their first vertices at distance $t$; a connection inside $\Lambda_t(B)$ would be one inside
$\Lambda_{t+1}(B)$. On $\bigcap_tE_t(B)$ some pair $(u,w)\in B\times B$ witnesses $E_t$ for infinitely many $t$; the clusters of $u$ and $w$
are then infinite and distinct (a finite open path from $u$ to $w$ would lie in some $\Lambda_t(B)$), which is null by (U).
\steps{H.C, H.ADM, H.P, DEF.HCONF}
\end{proof}

The window lemma is the core of the half-plane statement: a dual path that enters the half-plane below a window and leaves it above encloses
the window, and such paths exist with high probability by association and uniqueness.

\begin{lemma}[deterministic enclosure]\label{H:lem:AS1}
In an admissible system fix $c\in\R\setminus\frac16\Z$, $P:=\{x_1>c\}$, $t_0\notin\Theta_c$. Suppose there is a $\hat\xi$-open
$\hat\Gamma$-path $(w_0,\dots,w_r)$, $r\ge2$, with $w_0,w_r\in\{x_1<c\}$, $w_1,\dots,w_{r-1}\in P$, whose first edge has crossing height
$<t_0$ and last edge crossing height $>t_0+1$ (a \emph{blocking structure}; $w_0=w_r$ allowed). Then every vertex of $W(c,t_0)$ has a finite
$\xi|P$-cluster.
\steps{H.AS1}
\end{lemma}
\begin{proof}
Let $p_<,p_>$ be the crossing points of the first and last edges and $\alpha$ the polygonal path $[p_<,w_1],w_1\dots w_{r-1},[w_{r-1},p_>]$,
which lies in $P$ except for its endpoints and in the union of open $\hat\Gamma$-edges. For $v\in W(c,t_0)$ let $\sigma$ be the horizontal
segment from $V:=(c,\mathrm{pos}_2(v))$ to $\mathrm{pos}(v)$; its points are within $\delta(\Gamma)$ of $\mathrm{pos}(v)$, so it misses the
drawing of $\hat\Gamma$. Suppose the $\xi|P$-cluster of $v$ is infinite. Take a rectangle $Q=[c,X]\times[-Y',Y']$ containing $\alpha$ and
$\sigma$ in its interior part $[c,X-1]\times[-Y'+1,Y'-1]$, and a $\xi$-open path $\pi$ of $\Gamma^P$ from $v$ to a vertex outside $Q$; let
$Z$ be its first point on $\partial Q$ (with $Z_1>c$). The path $\beta:=\sigma$ followed by $\pi$ up to $Z$ joins $V$, which lies on the left
side between $p_<$ and $p_>$ (since $p_{<,2}<t_0\le V_2\le t_0+1<p_{>,2}$), to $Z$, which lies on the other arc. By Lemma~\ref{H:lem:J},
$\alpha$ meets $\beta$, necessarily on $\pi$, contradicting Lemma~\ref{H:lem:D6}.
\steps{H.AS1, H.J, H.D6, DEF.HSYS}
\end{proof}

\begin{lemma}[window lemma]\label{H:lem:AS}
In an admissible system, for $c\in\R\setminus\frac16\Z$ and $t_0\notin\Theta_c$, with $P:=\{x_1>c\}$: $\nu$-almost surely no vertex of $W(c,t_0)$ lies in an
infinite $\xi|P$-cluster.
\steps{H.AS}
\end{lemma}

The proof builds the blocking structure of Lemma~\ref{H:lem:AS1} with probability close to $1$. A large block to the right of the line
is likely to be joined by an open path to the left half-plane (part (a)); a comparison of vertical positions of the block finds one from
which such a path likely crosses the line below a height $t_0$ and an adjacent one from which it likely crosses above it (part (b)); and
uniqueness of the clusters that meet the block and reach the line joins the two paths, after a shift that puts the upper crossing above the window (parts (c), (d)).

\begin{proof}
Fix integers $s,m\ge1$, put $m':=\lceil c\rceil+m$, $U_y:=V(\hat\Gamma)\cap((m',y)+[0,s]^2)$ for $y\in\Z$ and $p^\wedge(s):=\nu[V(\hat\Gamma)\cap[0,s]^2
\leftrightarrow\infty]$ for $\hat\xi$.

\emph{(a)} $a:=\nu[F(U_y)]$ does not depend on $y$ (invariance under $\tau_{e_2}$), and $a\ge p^\wedge(s)^2$: the translate
$U^*:=V(\hat\Gamma)\cap((m'',y)+[0,s]^2)$, $m'':=\lfloor c\rfloor-s-2$, lies in $\{x_1<c\}$; both $U_y$ and $U^*$ reach infinity with
probability $p^\wedge(s)$ (invariance), jointly with probability at least $p^\wedge(s)^2$ by (F), since both events are increasing in
$\hat\xi$, and then by (U) a $\hat\xi$-open path joins them. Stopped at its first vertex in $\{x_1<c\}$ (no vertex lies on the line, as
$c\notin\frac16\Z$), it has length at least $1$, since $U_y\subset P$, and realises $F(U_y)$.

\emph{(b) Selection.} Let $f_<(y):=\nu[F_<(U_y,t_0)]$, $f_>(y):=\nu[F_>(U_y,t_0)]$. Translation by $e_2$ maps $F_<(U_y,t_0-1)$ onto
$F_<(U_{y+1},t_0)$ ($t_0-1\notin\Theta_c$, as $\Theta_c$ is invariant under adding $1$) and $F_<(U,t)$ increases in $t$, so
$f_<(y+1)=\nu[F_<(U_y,t_0-1)]\le f_<(y)$; likewise $f_>$ is non-decreasing in $y$. Since $f_<(y)=\nu[F_<(U_0,t_0-y)]$, $f_<(y)$ increases to
$\nu[F(U_0)]=a$ as $y\to-\infty$, and likewise $f_>(y)$ increases to $a$ as $y\to+\infty$. The complements of $F_<(U_y,t_0)$ and
$F_>(U_y,t_0)$ are decreasing with intersection $F(U_y)^c$, so by (F) $(1-f_<(y))(1-f_>(y))\le1-a$ and $\max(f_<(y),f_>(y))\ge1-\sqrt{1-a}$
for every $y$. Fix $\varepsilon>0$ and put $b:=1-\sqrt{1-a}-\varepsilon$. The set $Y_<:=\{y:f_<(y)\ge f_>(y)\}$ is a down-set, as $f_<-f_>$ is
non-increasing. If $Y_<$ is non-empty and not all of $\Z$, let $y_0:=\max Y_<$: then $f_<(y_0)\ge1-\sqrt{1-a}$, and $f_>(y_0+1)>f_<(y_0+1)$
gives $f_>(y_0+1)\ge1-\sqrt{1-a}$. If $Y_<=\Z$, then $f_<\ge1-\sqrt{1-a}$ everywhere, and we take $y_0$ so large that $f_>(y_0+1)\ge
a-\varepsilon$. If $Y_<=\emptyset$, then $f_>\ge1-\sqrt{1-a}$ everywhere, and we take $y_0$ so small that $f_<(y_0)\ge a-\varepsilon$. Since
$a\ge1-\sqrt{1-a}$ on $[0,1]$, in all cases $f_<(y_0)\ge b$ and $f_>(y_0+1)\ge b$.

\emph{(c) Uniqueness near the line.} Let $B:=V(\hat\Gamma)\cap([m',m'+s]\times[y_0,y_0+s+2])$ and $G_m$ the event that at most one
$\hat\xi|P$-cluster meets $B$ and contains a vertex with a $\hat\Gamma$-neighbour in $\{x_1<c\}$. For $m\ge3$ put
$t:=\lfloor(m'-c)/l_{\max}\rfloor-1\ge1$ (as $m'-c\ge3>2l_{\max}$). A vertex within graph distance $t$ of $B$ has first coordinate at
least $m'-tl_{\max}>c$, so it lies in $P$; a vertex with a neighbour in $\{x_1<c\}$ has first coordinate $<c+l_{\max}$, hence graph distance
at least $(m'-c-l_{\max})/l_{\max}\ge t$ from $B$. If two distinct $\hat\xi|P$-clusters meet $B$ and contain such vertices, open paths inside
them from $B$ to those vertices, stopped at their first vertex at graph distance $t$, use only edges inside $\Lambda_t(B)\subset P$ and are not
connected there; so $G_m^c\subset E_t(B)$. As $B$ is an integer translate of $B_0:=V(\hat\Gamma)\cap([0,s]\times[0,s+2])$,
$\nu[G_m^c]\le\nu[E_t(B_0)]$, a bound independent of $y_0$ that tends to $0$ as $m\to\infty$ by Lemma~\ref{H:lem:C}.

\emph{(d) The blocking structure.} Let $E_1:=F_<(U_{y_0},t_0)$ and $E_2:=\tau_{e_2}F_>(U_{y_0+1},t_0)=F_>(U_{y_0+2},t_0+1)$, and on $E_1\cap
E_2\cap G_m$ let $(u_0,\dots,u_r)$ and $(w_0,\dots,w_q)$ be the paths of $E_1$ and $E_2$; $u_0\in U_{y_0}$ and $w_0\in U_{y_0+2}$ lie in $B$.
The $\hat\xi|P$-clusters of $u_0$ and $w_0$ meet $B$ and contain $u_{r-1}$ and $w_{q-1}$, which have the neighbours $u_r,w_q$ in $\{x_1<c\}$;
by $G_m$ they are the same cluster, so a $\hat\xi$-open path of $\hat\Gamma^P$ joins $u_{r-1}$ to $w_{q-1}$. Then $u_r,u_{r-1}$, this path,
$w_{q-1},w_q$ is a $\hat\xi$-open path with both end vertices in $\{x_1<c\}$ and all other vertices in $P$, whose first edge has crossing
height $<t_0$ (the last edge of the path of $E_1$) and whose last edge has crossing height $>t_0+1$ (that of $E_2$): a blocking structure.

By Lemma~\ref{H:lem:AS1}, the probability that no vertex of $W(c,t_0)$ is in an infinite $\xi|P$-cluster is at least
$\nu(E_1)+\nu(E_2)-1-\nu[G_m^c]\ge1-2\sqrt{1-p^\wedge(s)^2}-2\varepsilon-\nu[E_t(B_0)]$. Let $m\to\infty$, then $\varepsilon\to0$, then
$s\to\infty$ (Lemma~\ref{H:lem:P}).
\steps{H.AS, H.AS1, H.AS2a, H.AS2b, H.AS2d, H.AS2e, H.P, H.ADM, H.C}
\end{proof}

\begin{corollary}[no infinite cluster in a half-plane]\label{H:cor:CA}
Under the standing hypothesis, for $(G,\omega)$ and for $(G^+,\omega^+)$ and every open half-plane $P$ of the form $\{x_1>c\}$, $\{x_1<c\}$,
$\{x_2>c\}$, $\{x_2<c\}$ ($c\in\R$), almost surely the configuration restricted to $P$ has no infinite cluster.
\steps{H.CA}
\end{corollary}
\begin{proof}
Let $P=\{x_1>c\}$ and $C$ an infinite $\xi|P$-cluster. First coordinates lie in the discrete set $\frac16\Z$, so $C$ has a vertex $v$ of
minimal first coordinate. Choose a rational $c'\notin\frac16\Z$ with $\max(c,\mathrm{pos}_1(v)-\delta(\Gamma))<c'<\mathrm{pos}_1(v)$; $C$
is then a full $\xi|\{x_1>c'\}$-cluster. Choose a rational $t_0\in[\mathrm{pos}_2(v)-1,\mathrm{pos}_2(v)]$ outside the finite set
$\Theta_{c'}\cap[\mathrm{pos}_2(v)-1,\mathrm{pos}_2(v)]$; then $v\in W(c',t_0)$. So the event lies in a countable union of the null events of
Lemma~\ref{H:lem:AS}. The other three half-planes are images of right half-planes under isometries $\rho$; apply the first case to the system
transported by $\rho^{-1}$ (Lemma~\ref{H:lem:ADM}).
\steps{H.CA, H.AS, H.ADM, DEF.RECT, DEF.HSYS}
\end{proof}

\subsection{Rectangles}\label{H:sec:rect}

This subsection derives the two properties of crossing probabilities that the final induction plays against each other: a crossing of
a rectangle and a dual crossing in the other direction of a rectangle shifted by fixed constants exclude each other (Lemma~\ref{H:lem:E}), and a strip of fixed width is crossed
in its short direction with probability tending to $1$ (Lemma~\ref{H:lem:SL}).

For $\Gamma\in\{\hc,\mathrm{tri},\mathrm{kag},\mathrm{dice}\}$ and integers $n,k\ge0$ let $R(n,k):=\{v:\mathrm{cell}(v)\in[0,n]\times[0,k]\}$, $E(R)$ the
edges with both endpoints in $R$, and Left, Right, Bottom, Top the vertices of $R$ with $\mathrm{cell}_1=0$, $\mathrm{cell}_1=n$,
$\mathrm{cell}_2=0$, $\mathrm{cell}_2=k$. Put $h(n,k):=\mu[\mathrm{Left}\stackrel{E(R)}{\leftrightarrow}\mathrm{Right}]$,
$v(n,k):=\mu[\mathrm{Top}\stackrel{E(R)}{\leftrightarrow}\mathrm{Bottom}]$ for $\omega$ on $G$, and $h^+,v^+$ for $\omega^+$ on $G^+$; for
$\xi\in\{\omega,\omega^+\}$, $h_\xi,v_\xi$ denote the corresponding quantities.
\steps{DEF.RECT}

\begin{lemma}[exit and monotonicity]\label{H:lem:XM}
(X) If $u\in R=R(n,k)$ and a path from $u$ contains a vertex outside $R$, an initial piece of it joins $u$ to a side of $R$ using only edges of
$E(R)$. (M) $h(n+1,k)\le h(n,k)\le h(n,k+1)$ and $v(n,k+1)\le v(n,k)\le v(n+1,k)$, and likewise for $h^+,v^+$.
\steps{H.X, H.M}
\end{lemma}
\begin{proof}
Both follow from (D3): along an edge the cell changes by at most $1$ in each coordinate. For (X), the vertex before the first exit lies in a
side. For (M), $R(n,k)\subset R(n,k+1)$ with Left and Right contained in those of the larger rectangle, and a left--right crossing of
$R(n+1,k)$ visits column $n$, and its piece up to the first vertex in column $n$ is a crossing of $R(n,k)$ (by (D3) the path does not reach column $n+1$ before that vertex); the inequalities for $v$ are the same with rows in place of columns.
\steps{H.X, H.M, C.HD, DEF.RECT}
\end{proof}

\begin{lemma}[rectangle duality]\label{H:lem:E}
Let $(c_1,c_2,c_3,c_4):=(1,1,1,1)$ for $(\hc,\mathrm{tri})$ and $(2,2,2,2)$ for $(\mathrm{kag},\mathrm{dice})$. Under the standing hypothesis,
for $n\ge0$, $k\ge c_2$: $v(n,k)+h^+(n+c_1,k-c_2)\le1$; and for $n\ge c_3$, $k\ge0$: $h(n,k)+v^+(n-c_3,k+c_4)\le1$.
\steps{H.E, H.E1, H.E2}
\end{lemma}

The proof is a check of coordinates followed by the crossing lemma. The two rectangles are placed so that, after the two crossings are
extended by straight segments, they join the four sides of a large rectangle in alternating order without meeting each other's
extensions; Lemma~\ref{H:lem:J} then gives a common point of the two crossings, which Lemma~\ref{H:lem:D6} forbids.

\begin{proof}
First inequality. With $a_0:=0$ ($\hc$) or $-1$ ($\mathrm{kag}$) let $R^+:=\{w\in V(G^+):\mathrm{cell}(w)\in[a_0,a_0+n+c_1]\times[1,k-c_2+1]\}$, an
integer translate of $R^+(n+c_1,k-c_2)$, whose left--right crossing probability is $h^+(n+c_1,k-c_2)$ by invariance. It suffices that an
$\omega$-open top--bottom crossing $\pi$ of $R=R(n,k)$ and an $\omega^+$-open left--right crossing $\pi^+$ of $R^+$ cannot coexist. From the
coordinates of the drawings: for $\hc$ in $R$, $x_1\in[\frac13,n+\frac23]$ and $x_2\in[\frac13,k+\frac23]$, Top has $x_2\ge k+\frac13$ and Bottom
$x_2\le\frac23$, while $\mathrm{tri}$ in $R^+$ has $x_1\in[0,n+1]$ with left column $x_1=0$, right column $x_1=n+1$, and $x_2\in[1,k]$; for
$\mathrm{kag}$ in $R$, $x_1\in[0,n+\frac12]$, Top $x_2\ge k$, Bottom $x_2\le\frac12$, while $\mathrm{dice}$ in $R^+$ has left column
$x_1\le-\frac13$, right column $x_1\ge n+1$, $x_2\in[1,k-\frac13]$. So in both cases (i) the left (right) column of $R^+$ lies strictly left
(right) of every vertex of $R$, and (ii) every vertex of $R^+$ lies strictly below every Top vertex and strictly above every Bottom vertex of
$R$. Since every edge is a straight segment, the drawing of a path lies in the convex hull of its vertices; so the drawing of $\pi$ lies
between the smallest and the largest first coordinate of vertices of $R$, and the drawing of $\pi^+$ between the smallest and the largest
second coordinate of vertices of $R^+$. Extend $\pi^+$ horizontally from its ends (in the left and right columns of $R^+$) to far-away
abscissae $X_L,X_R$, and $\pi$ vertically from its ends (in Top and Bottom) to far-away ordinates $Y_T,Y_B$. By (i) the horizontal extensions
lie outside the range of first coordinates of $R$, so they miss the drawing of $\pi$ and the vertical extensions; by (ii) the vertical
extensions lie outside the range of second coordinates of $R^+$, so they miss the drawing of $\pi^+$ and the horizontal extensions.
Lemma~\ref{H:lem:J} in $[X_L,X_R]\times[Y_B,Y_T]$ gives a common point of $\pi$ and $\pi^+$, contradicting Lemma~\ref{H:lem:D6}.

Second inequality: the same argument with $b_0:=0$ ($\hc$) or $-1$ ($\mathrm{kag}$),
$R^+:=\{w:\mathrm{cell}(w)\in[1,n-c_3+1]\times[b_0,b_0+k+c_4]\}$ (an integer translate of $R^+(n-c_3,k+c_4)$), an $\omega$-open left--right
crossing $\pi$ of $R$ and an $\omega^+$-open top--bottom crossing $\pi^+$ of $R^+$. For $(\hc,\mathrm{tri})$, $R^+$ has the cells
$[1,n]\times[0,k+1]$: its vertices have $x_1\in[1,n]$, while Left vertices of $R$ have $x_1\le\frac23$ and Right vertices $x_1\ge n+\frac13$;
its bottom row has $x_2=0$ and its top row $x_2=k+1$, while all vertices of $R$ have $x_2\in[\frac13,k+\frac23]$. For
$(\mathrm{kag},\mathrm{dice})$, $R^+$ has the cells $[1,n-1]\times[-1,k+1]$ (non-empty as $n\ge c_3=2$): its vertices have
$x_1\in[1,n-\frac13]$, while Left vertices of $R$ have $x_1\le\frac12$ and Right vertices $x_1\ge n$; its bottom row has $x_2\le-\frac13$ and
its top row $x_2\ge k+1$, while all vertices of $R$ have $x_2\in[0,k+\frac12]$. So (i') Left (Right) vertices of $R$ lie strictly left
(right) of every vertex of $R^+$, and (ii') the top (bottom) row of $R^+$ lies strictly above (below) every vertex of $R$. Extend $\pi$
horizontally from its Left and Right ends and $\pi^+$ vertically from its ends in the top and bottom rows; by (i'), (ii') and convexity as
above the extensions avoid the other path and each other, and Lemma~\ref{H:lem:J} and Lemma~\ref{H:lem:D6} give the contradiction.
\steps{H.E, H.E1, H.E2, H.J, H.D6, C.HD, DEF.HD, DEF.RECT, H.ADM}
\end{proof}

\begin{lemma}[strips]\label{H:lem:SL}
Under the standing hypothesis, for $\xi\in\{\omega,\omega^+\}$: for fixed $k\ge0$, $v_\xi(n,k)\to1$ as $n\to\infty$; for fixed $n\ge0$,
$h_\xi(n,k)\to1$ as $k\to\infty$.
\steps{H.SL}
\end{lemma}
\begin{proof}
Let $C$ be the unique infinite cluster. By Corollary~\ref{H:cor:CA} for $\{x_2>-\frac12\}$ and $\{x_2<k+1\}$, $C$ has vertices in cell rows
$\le-1$ and $\ge k+1$. Along an open path in $C$ between them rows change by at most $1$ per step, so a piece of it runs from row $0$ to row
$k$ inside a cell block $[-M,M]\times[0,k]$. Hence the probability $v_\xi(2M,k)$ of such a crossing (invariance) tends to $1$, and $v_\xi$ is
non-decreasing in $n$ (Lemma~\ref{H:lem:XM}). The second claim is symmetric.
\steps{H.SL, H.CA, H.M, C.HD, H.ADM, DEF.RECT}
\end{proof}

\subsection{The gluing lemma}\label{H:sec:B}

This subsection proves Lemma~\ref{H:lem:B}: in a large rectangle, one of the two crossing probabilities with one side lengthened is
close to $1$. Sperner parity selects a block from which the bottom and the left side are at least as likely to be reached as the top
and the right side (Lemma~\ref{H:lem:B0}); uniqueness near the block glues connections from it and from a shifted neighbouring block
into a crossing (Lemma~\ref{H:lem:B123}); and the half-plane statement keeps the block far from the boundary (Lemma~\ref{H:lem:B4}).

Fix $\xi\in\{\omega,\omega^+\}$ on $\Gamma$ and write $h,v$ for $h_\xi,v_\xi$. For an integer $s\ge1$ and $z\in\Z^2$ let
$S_z:=\{v:\mathrm{cell}(v)\in z+[0,s]^2\}$ and $p(s):=\mu[S_0\leftrightarrow\infty]$. Fix $s\ge3$ with $p(s)>0$ and $p(s-2)>0$ (possible by
Lemma~\ref{H:lem:P}). For $n,k\ge s+1$, $R:=R(n,k)$, $Z':=\{0..n-s\}\times\{0..k-s\}$ and $z\in Z'$ let
$\mathrm{Bot}(z):=\mu[S_z\stackrel{E(R)}{\leftrightarrow}\mathrm{Bottom}]$, and $\mathrm{Top}(z)$, $\mathrm{Lef}(z)$, $\mathrm{Rig}(z)$ likewise, and
$d(x):=\min(x_1,x_2,n-s-x_1,k-s-x_2)$. The \emph{cell distance} of a vertex $v$ from a set $K$ of cells is the $\ell_\infty$-distance of
$\mathrm{cell}(v)$ from $K$, and that of two vertices is the $\ell_\infty$-distance of their cells; the cell distance between two sets, each
of vertices or of cells, is the minimum over pairs of elements. For a half-plane $P$ of the form $\{x_1>c\}$, $\{x_1<c\}$, $\{x_2>c\}$ or
$\{x_2<c\}$, the cell distance of a block $S_z$ from the boundary line of $P$ is the absolute difference between the index of the column
(row) of cells containing the line (if the line separates two columns (rows), the one outside $P$) and the index of the column (row) of the
block $z+[0,s]^2$ nearest to it. By (D3), the cell distance of two vertices is at
most their graph distance.
\steps{DEF.HCELL}

\begin{lemma}[set-up]\label{H:lem:B0}
There are $x,x',x''\in Z'$, pairwise at $\ell_\infty$-distance at most $1$, with
\[
\text{(18) }\mathrm{Bot}(x)\ge\mathrm{Top}(x),\quad\text{(19) }\mathrm{Lef}(x)\ge\mathrm{Rig}(x),\quad\text{(20) }\mathrm{Top}(x')\ge\mathrm{Bot}(x'),\quad
\text{(21) }\mathrm{Rig}(x'')\ge\mathrm{Lef}(x'').
\]
\steps{H.B0}
\end{lemma}
\begin{proof}
Let $X:=\{z\in Z':z_2<k-s,\ \mathrm{Bot}(z)\ge\mathrm{Top}(z)\}$ and $Y:=\{z\in Z':z_1<n-s,\ \mathrm{Lef}(z)\ge\mathrm{Rig}(z)\}$. Row $0$ lies in $X$
($S_z$ contains Bottom vertices, so $\mathrm{Bot}(z)=1$) and row $k-s$ is excluded; likewise column $0$ lies in $Y$ and column $n-s$ is excluded.
Lemma~\ref{H:lem:K} with $a=n-s$, $b=k-s$ gives $x\in X\cap Y$, $x'\notin X$, $x''\in X\setminus Y$: (18), (19) hold, and (20) holds because
either $x'_2=k-s$ (then $\mathrm{Top}(x')=1$) or $\mathrm{Bot}(x')<\mathrm{Top}(x')$; (21) likewise.
\steps{H.B0, H.K, H.P, C.HD, H.ADM, DEF.RECT, DEF.HCONF}
\end{proof}

\begin{lemma}[gluing]\label{H:lem:B123}
In the set-up of Lemma~\ref{H:lem:B0} let $q:=1-(1-p(s))^{1/4}$ and fix an integer $j\ge1$. (i) If $\mathrm{Bot}(x)\ge\mathrm{Lef}(x)$ then
$\mathrm{Bot}(x)\ge q$, otherwise $\mathrm{Lef}(x)\ge q$. (ii) Let $B_x:=\{v:\mathrm{cell}(v)\in x+[-1,s+1]^2\}$, $A_R$ the event that at most one
cluster of $\xi|E(R)$ meets $B_x$ and contains a side vertex of $R$, and $A'$ ($A''$) the same event for $R_j:=R(n,k+j)$ and
$B'_x:=\{v:\mathrm{cell}(v)\in x+[-1,s+1]\times[-1,s+1+j]\}$ (for $R^j:=R(n+j,k)$ and
$B''_x:=\{v:\mathrm{cell}(v)\in x+[-1,s+1+j]\times[-1,s+1]\}$). If $\mathrm{Bot}(x)\ge\mathrm{Lef}(x)$ then
$v(n,k+j)\ge p(s)-2(1-p(s))^{1/4}-\mu[A_R^c]-\mu[A'^c]$; otherwise $h(n+j,k)\ge p(s)-2(1-p(s))^{1/4}-\mu[A_R^c]-\mu[A''^c]$. (iii) If
$t:=d(x)-1\ge1$, then $\mu[A_R^c]\le e_0(t)$, $\mu[A'^c]\le e'_0(t)$, $\mu[A''^c]\le e''_0(t)$, where $e_0(t):=\mu[E_t(B_x-x)]$ and $e'_0,e''_0$
are defined likewise with $B'_x-x$, $B''_x-x$; these are non-increasing and tend to $0$.
\steps{H.B1, H.B2, H.B3}
\end{lemma}
\begin{proof}
(i) The events $\{S_x\not\leftrightarrow^{E(R)}\text{side}\}$ are decreasing and their intersection is contained in $\{S_x\not\leftrightarrow\infty\}$
(Lemma~\ref{H:lem:XM}(X)); by (F) and (I), $(1-\mathrm{Bot})(1-\mathrm{Top})(1-\mathrm{Lef})(1-\mathrm{Rig})(x)\le1-p(s)$, and by (18), (19)
$(1-\mathrm{Bot}(x))^2(1-\mathrm{Lef}(x))^2\le1-p(s)$.

(ii) Case $\mathrm{Bot}(x)\ge\mathrm{Lef}(x)$. On $\{S_{x'}\leftrightarrow\infty\}\cap\{S_x\stackrel{E(R)}{\leftrightarrow}\mathrm{Bottom}\}\cap A_R$
an open path from $S_{x'}$ to a vertex outside $R$ has, by (X), an initial piece in $E(R)$ from a vertex of $S_{x'}$ to a side of $R$,
and there is an open path in $E(R)$ from a vertex of $S_x$ to Bottom. The clusters of $\xi|E(R)$ containing these two paths both meet
$B_x$ (which contains $S_x$ and $S_{x'}$, as $|x'-x|_\infty\le1$) and contain a side vertex, so by $A_R$ they coincide, and $S_{x'}$ is joined
to Bottom in $E(R)$. Hence $\mathrm{Top}(x')\ge\mathrm{Bot}(x')\ge p(s)+q-1-\mu[A_R^c]$, using (20). The rectangle $R_j$ contains $R$ and $R+je_2$, whose top row is
that of $R_j$, and by invariance $\mu[S_{x'+je_2}\leftrightarrow^{E(R+je_2)}\mathrm{Top}(R_j)]=\mathrm{Top}(x')$. On
$\{S_x\leftrightarrow^{E(R)}\mathrm{Bottom}\}\cap\{S_{x'+je_2}\leftrightarrow^{E(R+je_2)}\mathrm{Top}(R_j)\}\cap A'$ the clusters of
$\xi|E(R_j)$ containing the two witnessing paths both meet $B'_x$ (which contains $S_x$ and $S_{x'+je_2}$) and contain a side vertex of
$R_j$ (Bottom of $R$ is Bottom of $R_j$), so they coincide, and $R_j$ is crossed from top to bottom. Therefore $v(n,k+j)\ge q+(p(s)+q-1-\mu[A_R^c])+(1-\mu[A'^c])-2$. The other case is the
same with the roles of the directions exchanged, using (21) and $R^j$.

(iii) Graph distance dominates the $\ell_\infty$ cell distance (D3), so $\Lambda_t(B_x)$ lies in the cells $x+[-1-t,s+1+t]^2\subset[0,n]\times
[0,k]$, and every side vertex of $R$ is at cell distance at least $t$ from $B_x$. If $A_R$ fails, two distinct clusters of $\xi|E(R)$ contain
open paths from $B_x$ to side vertices; stopped at graph distance $t$, they witness $E_t(B_x)$. So $A_R^c\subset E_t(B_x)$, and
$\mu[E_t(B_x)]=e_0(t)$ by invariance; likewise in $R_j$ and $R^j$. Monotonicity and convergence to $0$ are Lemma~\ref{H:lem:C}.
\steps{H.B1, H.B2, H.B3, H.B0, H.X, H.C, C.HD, H.ADM}
\end{proof}

\begin{lemma}[the selected point is far from the boundary]\label{H:lem:B4}
For every integer $D\ge0$ there is $N_0(s,D)$ such that $d(x)>D$ whenever $\min(n,k)\ge N_0(s,D)$.
\steps{H.B4}
\end{lemma}
\begin{proof}
Let $S^-:=\{v:\mathrm{cell}(v)\in x+[1,s-1]^2\}$; it is contained in $S_x$, $S_{x'}$ and $S_{x''}$, and $\mu[S^-\leftrightarrow\infty]=p(s-2)$. By
(X), $\{S^-\leftrightarrow\infty\}$ lies in the union of the four events $\{S^-\leftrightarrow^{E(R)}\text{side}\}$, and (18)--(21) bound
these, giving
\[
(*)\qquad p(s-2)\le2\min(\mathrm{Lef}(x),\mathrm{Rig}(x''))+2\min(\mathrm{Bot}(x),\mathrm{Top}(x')).
\]
For the four half-planes $P_L=\{x_1>-\frac12\}$, $P_R=\{x_1<1\}$, $P_B=\{x_2>-\frac12\}$, $P_T=\{x_2<1\}$ let $\Psi_D(t)$ be the maximum, over
these $P$ and over blocks $S_z\subset P$ at cell distance at most $D+2$ from the boundary line of $P$, of the probability that $S_z$ is joined
inside $\xi|P$ to a vertex at cell distance at least $t$ from $z+[0,s]^2$ (cell distances as defined before Lemma~\ref{H:lem:B0}). By invariance
finitely many $z$ suffice, and each probability decreases in $t$ to the probability that $S_z$ meets an infinite $\xi|P$-cluster, which is
$0$ by Corollary~\ref{H:cor:CA}; so $\Psi_D(t)\to0$. If $d(x)\le D$, say $x_1\le D$, then $R\subset P_L$ and $S_x,S_{x'},S_{x''}$ are within
$D+2$ of its boundary; Right is at cell distance at least $n-D-1-s$ from $S_{x''}$, and the larger of the distances from $S_x$ to Bottom and from
$S_{x'}$ to Top is at least $(k-s-1)/2$. So $\mathrm{Rig}(x'')\le\Psi_D(n-D-1-s)$ and $\min(\mathrm{Bot}(x),\mathrm{Top}(x'))\le\Psi_D((k-s-1)/2)$.
The three other cases use $P_B$, $P_R+(n,0)$ and $P_T+(0,k)$ in the same way. With $N:=\min(n,k)$, in every case $(*)$ gives $p(s-2)\le2\Psi_D(N-D-1-s)+2\Psi_D((N-s-1)/2)\to0$;
since $p(s-2)>0$, $d(x)>D$ for $N$ large.
\steps{H.B4, H.B0, H.X, H.CA, H.ADM, DEF.HCELL}
\end{proof}

\begin{lemma}[gluing with shift $j$; first item of~{\cite[Lemma~4.1]{DRT17}}]\label{H:lem:B}
Under the standing hypothesis, let $\xi\in\{\omega,\omega^+\}$ on $\Gamma\in\{G,G^+\}$. For every integer $j\ge1$,
$\max\{h_\xi(n+j,k),v_\xi(n,k+j)\}\to1$ as $\min(n,k)\to\infty$.
\steps{H.B}
\end{lemma}
\begin{proof}
Fix $s$ as above and $D\ge1$. For $\min(n,k)\ge\max(N_0(s,D),s+1)$, Lemma~\ref{H:lem:B4} gives $t=d(x)-1\ge D\ge1$, and
Lemma~\ref{H:lem:B123} gives $\max\{h(n+j,k),v(n,k+j)\}\ge p(s)-2(1-p(s))^{1/4}-e_0(D)-\max(e'_0(D),e''_0(D))$. Let $D\to\infty$, then
$s\to\infty$ ($p(s)\to1$).
\steps{H.B, H.B0, H.B2, H.B3, H.B4, H.P, DEF.RECT}
\end{proof}

\subsection{Proof of Theorem~\ref{thm:H}}\label{H:sec:proof}

The proof plays the last three subsections against each other: in a large rectangle one crossing probability is small (duality and
gluing for the dual configuration), and one is close to $1$ after a side is lengthened by one (gluing). An induction from the diagonal
keeps one direction likely as its side grows without bound, against the strip lemma for the dual configuration.

\begin{proof}[Proof of Theorem~\ref{thm:H}]
Suppose $\mu$ satisfies (H1)--(H3). By Lemma~\ref{H:lem:ADM} the lemmas above apply to $\omega$ on $G$ and to $\omega^+$ on $G^+$. Let
$(c_1,c_2,c_3,c_4)$ be as in Lemma~\ref{H:lem:E} and $J:=\max(c_1+c_3,c_2+c_4)$.

(II) $\min\{v(n,k),h(n,k)\}\to0$ as $\min(n,k)\to\infty$. With $N:=n-c_3$, $K:=k-c_2$, Lemma~\ref{H:lem:E} and the monotonicity of
Lemma~\ref{H:lem:XM} give $v(n,k)\le1-h^+(n+c_1,k-c_2)\le1-h^+(N+J,K)$ and $h(n,k)\le1-v^+(n-c_3,k+c_4)\le1-v^+(N,K+J)$, so
$\min\{v,h\}\le1-\max\{h^+(N+J,K),v^+(N,K+J)\}\to0$ by Lemma~\ref{H:lem:B} for $\omega^+$ with $j=J$.

(I1) $\max\{h(n+1,k),v(n,k+1)\}\to1$, by Lemma~\ref{H:lem:B} for $\omega$ with $j=1$.

($\alpha$) For fixed $n\ge c_3$, $v(n,k)\le1-h^+(n+c_1,k-c_2)\to0$ as $k\to\infty$; ($\beta$) for fixed $k\ge c_2$,
$h(n,k)\le1-v^+(n-c_3,k+c_4)\to0$ as $n\to\infty$ (Lemmas~\ref{H:lem:E} and~\ref{H:lem:SL} for $\omega^+$).

Let $\varepsilon:=\frac14$ and choose $M\ge\max(c_2,c_3)$ with $\min\{v,h\}\le\varepsilon$ and $\max\{h(n+1,k),v(n,k+1)\}\ge1-\varepsilon$
whenever $\min(n,k)\ge M$.

\emph{Claim 1:} if $\min(n,k)\ge M$ and $v(n,k)\ge h(n,k)$, then $v(n,k+1)\ge1-\varepsilon$ and $v(n,k+1)\ge h(n,k+1)$. Indeed
$h(n,k)\le\varepsilon$, so $h(n+1,k)\le\varepsilon<1-\varepsilon$ by monotonicity, hence $v(n,k+1)\ge1-\varepsilon$ by (I1), and
$h(n,k+1)\le\varepsilon$ by (II).

\emph{Claim 2:} if $\min(n,k)\ge M$ and $h(n,k)>v(n,k)$, then $h(n+1,k)\ge1-\varepsilon>v(n+1,k)$. Indeed $v(n,k)\le\varepsilon$ and
$v(n,k+1)\le v(n,k)\le\varepsilon$, so $h(n+1,k)\ge1-\varepsilon$ by (I1), and $v(n+1,k)\le\varepsilon$ by (II).

If $v(M,M)\ge h(M,M)$, Claim~1 and induction on $k$ give $v(M,k)\ge1-\varepsilon$ for all $k>M$, contradicting ($\alpha$). Otherwise
Claim~2 and induction on $n$ give $h(n,M)\ge1-\varepsilon$ for all $n>M$, contradicting ($\beta$).
\steps{H.THM, H.ADM, H.E, H.M, H.B, H.SL, DEF.HCONF, DEF.RECT, DEF.HD}
\end{proof}

\section{Correlation inequalities and auxiliary lemmas}\label{app:ginibre}

This appendix collects the tools of Section~\ref{sec:comparison}: Ginibre's inequalities and their consequences for the clock model,
the phase lemma (Lemma~\ref{lem:A}: phases cannot raise Ginibre correlations) and its $\Z_q$ form, the lemmas on the cable and on the Poisson kernel, the
realisation of pieces and references by Ginibre-type networks and the passage to the limit in such networks, planar duality for general
bond weights, and the bound on gradient moments. Notation is that of Section~\ref{sec:comparison}. For a finite index set $\Lambda$ and
$M\in\Z^\Lambda$ we write $M\cdot\theta:=\sum_xM_x\theta_x$.
\steps{DEF.GIN}

\subsection{Ginibre's inequalities and their consequences}\label{cp:sec-gin}

This subsection proves Ginibre's inequalities, carries them to $\Z_N$-valued spins by pinning, and derives the consequences used
throughout the paper (Proposition~\ref{prop:ginibre}), among them the comparison of the clock model with the XY model, which is the
last link of the lower bound.

\begin{lemma}[Ginibre~\cite{Gin70}, continuous angles]\label{cp:lem-gin}
Let $\Lambda$ be finite, $H(\theta)=-\sum_AJ_A\cos(M_A\cdot\theta)$ a finite sum with all $J_A\ge0$, and
$\langle f\rangle:=Z^{-1}\int_{[-\pi,\pi)^\Lambda}fe^{-H}d\theta$. For $f,g\in C_+$: (a) $\langle f\rangle\ge0$; (b) $\langle fg\rangle\ge\langle f\rangle\langle g\rangle$.
\steps{T.GIN}
\end{lemma}

Part (a) is a computation: after expansion of the Boltzmann factor, every term integrates to a non-negative multiple of a count. Part (b) uses a
second copy of the angles: after the change of variables to half sums and half differences of the two copies, every term of the
expansion becomes a sign times the square of one integral, and the sign is positive whenever the integral is not zero.

\begin{proof}
(a) Expand $e^{-H}=\sum_{n\ge0}(\sum_AJ_A\cos(M_A\cdot\theta))^n/n!$, absolutely and uniformly. For $f\in C_+$, $Z\langle f\rangle$ is a
convergent non-negative combination of integrals $\int\prod_{i=1}^r\cos(M_i\cdot\theta)\,d\theta$, and writing $\cos x=(e^{ix}+e^{-ix})/2$
\[
\int\prod_{i=1}^r\cos(M_i\cdot\theta)\,d\theta=2^{-r}(2\pi)^{|\Lambda|}\,\#\Bigl\{\epsilon\in\{\pm1\}^r:\sum_i\epsilon_iM_i=0\Bigr\}\ \ge0 .
\]

(b) With an independent copy $\theta'$,
$Z^2(\langle fg\rangle-\langle f\rangle\langle g\rangle)=\frac12\iint(f(\theta)-f(\theta'))(g(\theta)-g(\theta'))e^{-H(\theta)-H(\theta')}$. Write
$c_M:=\cos(M\cdot\theta)$, $c'_M:=\cos(M\cdot\theta')$. Then $e^{-H(\theta)-H(\theta')}=\prod_A\exp(J_A(c_{M_A}+c'_{M_A}))$ is a convergent
non-negative combination of products of factors $c_M+c'_M$, and $f(\theta)-f(\theta')=\sum_Ma_M(c_M-c'_M)$ with $a_M\ge0$, likewise for $g$.
So it suffices that
\[
P:=\iint\prod_{i\in I_+}(c_{M_i}+c'_{M_i})\prod_{i\in I_-}(c_{M_i}-c'_{M_i})\,d\theta\,d\theta'\ \ge0
\]
for every finite family $(I_+,I_-,(M_i))$. Put $u:=(\theta+\theta')/2$, $v:=(\theta-\theta')/2$ sitewise; then $c_M+c'_M=2\cos(M\cdot u)\cos(M\cdot v)$
and $c_M-c'_M=-2\sin(M\cdot u)\sin(M\cdot v)$, and the integrand is $(-1)^{|I_-|}2^{|I_+|+|I_-|}A(u)A(v)$ with
$A(w):=\prod_{I_+}\cos(M_i\cdot w)\prod_{I_-}\sin(M_i\cdot w)$. Per site $d\theta_xd\theta'_x=2\,du_xdv_x$, and the integrand is invariant
under the lattice $\Gamma_x:=\{(\alpha,\beta)\in(\pi\Z)^2:\alpha+\beta\in2\pi\Z\}$ of covolume $2\pi^2$. The image of $[-\pi,\pi)^2$ is a
fundamental domain of $\Gamma_x$, while $[-\pi,\pi)^2$ in the $(u,v)$-plane is the union of two fundamental domains up to null sets. Hence
$P=(-1)^{|I_-|}2^{|I_+|+|I_-|}\bigl(\int_{[-\pi,\pi)^\Lambda}A(w)\,dw\bigr)^2$. If $|I_-|$ is odd, $A$ is odd and the integral vanishes;
otherwise $P\ge0$. Termwise integration is justified by uniform convergence.
\steps{T.GIN, T.GIN.a, T.GIN.b1, T.GIN.b2}
\end{proof}

The discrete versions follow by pinning the angles with a strong field $h\cos(N\theta)$, which is itself a Ginibre term.

\begin{lemma}[Concentration of $e^{h\cos N(\theta-\vartheta_0)}$]\label{cp:lem-weak}
For every integer $N\ge1$ and real $\vartheta_0$, the probability measures on the circle $\mathbb T=\R/2\pi\Z$ proportional to
$e^{h\cos(N(\theta-\vartheta_0))}d\theta$ converge weakly as $h\to\infty$ to the uniform measure on the $N$ points $\vartheta_0+2\pi k/N$
(mod $2\pi$); that is, $\int f$ converges for every continuous $f$ on $\mathbb T$ (a continuous $2\pi$-periodic function on $\R$).
\steps{T.WEAK}
\end{lemma}

\begin{proof}
Let $\delta\in(0,\pi/N)$ and $U_\delta$ the union of the arcs of radius $\delta$ about the $N$ points. Off $U_\delta$,
$\cos(N(\theta-\vartheta_0))\le1-\eta$ for some $\eta=\eta(\delta)>0$, and on the arcs of radius $\delta':=\min(\delta,\arccos(1-\eta/2)/N)$ it is
$\ge1-\eta/2$; so the mass off $U_\delta$ is at most $2\pi e^{h(1-\eta)}/(2\delta'e^{h(1-\eta/2)})\to0$. The rotation by $2\pi/N$
preserves the measure and permutes the arcs, so each carries mass tending to $1/N$. For continuous $f$ the difference between
$\int f$ and $N^{-1}\sum_kf(\vartheta_0+2\pi k/N)$ is bounded by the oscillation of $f$ on the arcs plus terms that vanish as $h\to\infty$; then
let $\delta\to0$.
\steps{T.WEAK}
\end{proof}

\begin{lemma}[$\Z_N$ version]\label{cp:lem-ZN}
For every $N\ge2$ the statements (a), (b) of Lemma~\ref{cp:lem-gin} hold with the a priori measure replaced by the uniform measure on
$\{2\pi k/N\}^\Lambda$.
\steps{T.ZN}
\end{lemma}

\begin{proof}
Add $h\sum_x\cos(N\theta_x)$ with $h\ge0$; the model stays of Ginibre type and Lemma~\ref{cp:lem-gin} applies for every $h$. As
$h\to\infty$ the single-site measures converge weakly to the uniform measure on $\{2\pi k/N\}$ (Lemma~\ref{cp:lem-weak} with $\vartheta_0=0$), and
so do their finite products. $e^{-H}$, $f$, $g$ are continuous and $e^{-H}>0$, so numerators and the positive denominators converge, and
(a), (b) are preserved.
\steps{T.ZN, T.GIN, T.WEAK}
\end{proof}

\begin{proposition}[Consequences of Ginibre's inequalities]\label{prop:ginibre}
Consider a $\Z_q$-model of Ginibre type on a finite graph (fixing spins to $0$ outside deletes their coordinates from the frequency vectors and leaves Ginibre terms on the
remaining spins; for the nearest-neighbour weight $W_{K,\boldsymbol a}$ these are single-site terms $J\cos(j\theta_x)$, $J\ge0$),
and $f\in C_+$.
\begin{itemize}
\item[(a)] $\langle f\rangle\ge0$.
\item[(b)] $\langle f\rangle$ is non-decreasing in each coupling $J_A\ge0$.
\item[(c)] For finite subgraphs $G\subset G'$ (of $\Z^2$ or of any graph) and $f$ depending on the spins of $G$:
$\langle f\rangle^{\mathrm{free}}_G\le\langle f\rangle^{\mathrm{free}}_{G'}$.
\item[(d)] For the clock model on $\Z^2$ with weight $W_{K,\boldsymbol a}$, $K\ge0$, $a_j\ge0$, finite $\Lambda\subset\Lambda'$, and $f\in C_+$ depending only on the spins of $\Lambda$:
$\langle f\rangle^0_{\Lambda'}\le\langle f\rangle^0_\Lambda$. Hence $\langle f\rangle^0:=\lim\langle f\rangle^0_\Lambda$ exists along every
increasing sequence of boxes exhausting $\Z^2$, independently of the sequence, for every local $f$ (for $f\in C_+$ it is a non-increasing limit); the
$0$-state $\langle\cdot\rangle^0$ is a translation-invariant Gibbs state.
\item[(e)] For a finite subgraph $G$ of the graph induced by a finite $\Lambda\subset\Z^2$:
$\langle f\rangle^{\mathrm{free}}_G\le\langle f\rangle^{\mathrm{free}}_\Lambda\le\langle f\rangle^0_\Lambda$.
\item[(f)] For the clock weight $u_\beta$ on a finite graph,
$\langle\cos(\theta_a-\theta_b)\rangle_{\Z_q,u_\beta}\ge\langle\cos(\theta_a-\theta_b)\rangle_{\mathrm{XY}(\beta)}$.
\item[(g)] For XY on a finite graph with couplings $J_e\ge0$: $\langle f\rangle\ge0$, $\langle f\rangle$ is non-decreasing in each $J_e$,
and $\langle f\rangle^{\mathrm{free}}_G\le\langle f\rangle^{\mathrm{free}}_{G'}$ for $G\subset G'$.
\end{itemize}
\steps{T.CONS}
\end{proposition}

Every part follows from Ginibre's inequalities (Lemmas~\ref{cp:lem-gin} and~\ref{cp:lem-ZN}): the derivative of an expectation in a
coupling is a covariance, which the second inequality makes non-negative. Removing edges, fixing spins outside a box to $0$ and passing
from the circle to $\Z_q$ are each realised by moving couplings to $0$ or to infinity.

\begin{proof}
(a) is Lemma~\ref{cp:lem-ZN}(a) with $N=q$. (b) On a finite state space $d\langle f\rangle/dJ_A=\langle f\cos(M_A\cdot\theta)\rangle-\langle
f\rangle\langle\cos(M_A\cdot\theta)\rangle\ge0$ by Lemma~\ref{cp:lem-ZN}(b). (c) Multiply every coupling $J_A$ of the terms on the edges of $G'$ not in $G$ by $t\in[0,1]$ (for the weight $W_{K,\boldsymbol a}$: replace
$K$ and every $a_j$ on these edges by $tK$ and $ta_j$). At $t=0$ these edges carry no interaction, so the spins of $G$ have the law
$\langle\cdot\rangle^{\mathrm{free}}_G$ (the other spins are independent and uniform); at $t=1$ the law is $\langle\cdot\rangle^{\mathrm{free}}_{G'}$;
and since every coupling is non-decreasing in $t$, (b) gives monotonicity in $t$.

(d) Add $h\sum_{x\in\Lambda'\setminus\Lambda}\cos\theta_x$ to $\langle\cdot\rangle^0_{\Lambda'}$. On $\Z_q$,
$e^{h\cos(2\pi n/q)}/e^h\to\mathbf 1[n=0]$, so as $h\to\infty$ the measure converges to $\langle\cdot\rangle^0_\Lambda$; by (b) the
expectation of $f$ is non-decreasing in $h$. For $f\in C_+$ the values are non-increasing in $\Lambda$ and non-negative, so the limit
exists, and two increasing sequences of boxes exhausting $\Z^2$ interlace (every box of one is contained in a box of the other).
$\langle\cdot\rangle^0_\Lambda$ is invariant under $n\mapsto-n$, so
$\langle\sin(M\cdot\theta)\rangle^0_\Lambda=0$; every local function is a finite combination of $\cos(M\cdot\theta)$ and $\sin(M\cdot\theta)$, so
the limit exists for all local $f$. It is a positive normalised linear functional whose values on cylinder events are consistent, hence a
probability measure (Kolmogorov's extension theorem). Translation invariance holds because translated boxes interlace with the boxes
$\Lambda_n$ and the limit does not depend on the sequence. The Gibbs property follows from the finite-volume DLR equation
$\langle f\rangle^0_{\Lambda_n}=\langle\langle f\rangle^\theta_B\rangle^0_{\Lambda_n}$ ($B\subset\Lambda_n$ finite) by letting $n\to\infty$,
since $\langle f\rangle^\theta_B$ is local.

(e) The first inequality is (c). For the weight $W_{K,\boldsymbol a}$ the $0$-boundary measure is the free measure on $\Lambda$ with the
added single-site terms $k_x\bigl(K\cos\theta_x+\sum_ja_j\cos(j\theta_x)\bigr)$ ($k_x\ge0$ the number of neighbours of $x$ outside
$\Lambda$; there is no term if $k_x=0$); since $K,a_j\ge0$ these are Ginibre terms, the free measure is their coupling $0$, and (b) applies.

(f) In the continuous model with weight $\prod e^{\beta\cos(\theta_x-\theta_y)}\prod_xe^{h\cos(q\theta_x)}$, of Ginibre type for $h\ge0$, the
derivative in $h$ of the expectation of $f:=\cos(\theta_a-\theta_b)\in C_+$ is $\sum_x(\langle f\cos(q\theta_x)\rangle-\langle f\rangle\langle\cos(q\theta_x)\rangle)\ge0$
by Lemma~\ref{cp:lem-gin}(b). At $h=0$ it is the XY value; as $h\to\infty$ it tends to the $\Z_q$ value (Lemma~\ref{cp:lem-weak}).

(g) XY with couplings $J_e\ge0$ is of Ginibre type; the first two claims are Lemma~\ref{cp:lem-gin}(a) and (b) (the derivative in $J_e$
is a covariance), and the third follows as in (c) with couplings $tJ_e$, $t\in[0,1]$.
\steps{T.CONS, T.CONS.a, T.CONS.b, T.CONS.c, T.CONS.d, T.CONS.e, T.CONS.f, T.CONS.g, T.ZN, T.GIN, T.WEAK, P.STD}
\end{proof}

\subsection{The phase lemma}\label{cp:sec-A}

The phase lemma (Lemma~\ref{lem:A}) compares a Ginibre-type measure with a measure that has the same frequency vectors, phases on its terms and couplings that are
at most as large in absolute value. It is the single inequality behind the shift, twist and boundary comparisons of
Section~\ref{sec:comparison}. An inequality of this type for plane rotators, a refinement of Ginibre's, is Proposition~1 of Messager,
Miracle-Sole and Pfister~\cite{MMSP78} (see also~\cite[Lemma~3.1]{Pfi82}); the phase lemma (Lemma~\ref{lem:A}) is the form that we need, and we give a proof. We use the Haar probability measure on $\mathbb T:=\R/2\pi\Z$.

\begin{lemma}[Phase lemma: phases cannot raise Ginibre correlations]\label{lem:A}
Let $n\ge1$; for $i=1,\dots,m$ (these index terms, not frequency vectors) let $M_i\in\Z^n$, let $J_i,J'_i$ be real with $J_i\ge|J'_i|$,
and let $\psi_i$ be real; let $M_0\in\Z^n$ and $\psi_0$ be real. Put $A(\theta):=\sum_iJ_i\cos(M_i\cdot\theta)$,
$B(\theta):=\sum_iJ'_i\cos(M_i\cdot\theta-\psi_i)$, $\langle f\rangle_J:=\int fe^A/\int e^A$ and $\langle f\rangle_{J'}:=\int fe^B/\int e^B$ on
$\mathbb T^n$. Then
\[
\langle\cos(M_0\cdot\theta)\rangle_J\ \ge\ \langle\cos(M_0\cdot\theta-\psi_0)\rangle_{J'} .
\]
\steps{T.A}
\end{lemma}

The proof is the argument of Ginibre's second inequality applied to the difference $NZ'-N'Z$ of the cross products of numerators and
normalisations. After the change of variables to sums and differences of two copies of the angles, the integral of the expansion is
a series whose every term, after a reflection of one variable, is a non-negative constant times the square of one integral; the constants are non-negative because
$J_i\ge|J'_i|$.

\begin{proof}
First, the substitution $(u,v)\mapsto(u+v,u-v)$ preserves Haar measure on $\mathbb T^n\times\mathbb T^n$: it is a continuous surjective
endomorphism (its integer matrix has determinant $(-2)^n\ne0$), and the character $e^{i(k\cdot\theta+k'\cdot\theta')}$ composed with it is
$e^{i((k+k')\cdot u+(k-k')\cdot v)}$, whose integral is $1$ iff $(k,k')=0$; so the image of Haar measure has the Fourier coefficients of
Haar measure, and a finite measure on a torus is determined by its Fourier coefficients.

With $N:=\int\cos(M_0\cdot\theta)e^A$, $Z:=\int e^A$, $N':=\int\cos(M_0\cdot\theta-\psi_0)e^B$, $Z':=\int e^B$, the claim is
$NZ'-N'Z\ge0$. Now $NZ'-N'Z=\iint[\cos(M_0\cdot\theta)-\cos(M_0\cdot\theta'-\psi_0)]e^{A(\theta)+B(\theta')}$. Substitute $\theta=u+v$,
$\theta'=u-v$ and put $x_i:=M_i\cdot u-\psi_i/2$, $y_i:=M_i\cdot v+\psi_i/2$ ($i=0,\dots,m$). Then $M_i\cdot\theta=x_i+y_i$ and
$M_i\cdot\theta'-\psi_i=x_i-y_i$, and $J_i\cos(x_i+y_i)+J'_i\cos(x_i-y_i)=a_i\cos x_i\cos y_i-b_i\sin x_i\sin y_i$ with $a_i:=J_i+J'_i\ge0$,
$b_i:=J_i-J'_i\ge0$. Since $\cos(x_0+y_0)-\cos(x_0-y_0)=-2\sin x_0\sin y_0$,
\[
NZ'-N'Z=\iint(-2\sin x_0\sin y_0)\exp\Bigl(\sum_{i=1}^m[a_i\cos x_i\cos y_i-b_i\sin x_i\sin y_i]\Bigr)\,du\,dv .
\]
Expand the exponential (absolutely and uniformly): the integral is a convergent sum of terms $-2cI_uI_v$ with
$c=\prod_ia_i^{n_i}(-b_i)^{m_i}/(n_i!m_i!)$, of sign $(-1)^{\sum m_i}$ (or $c=0$), $I_u:=\int\sin x_0\prod_i\cos^{n_i}x_i\sin^{m_i}x_i\,du$ and
$I_v$ the same with $y_i$. The substitution $v\mapsto-v$ turns $y_i$ into minus the function $x_i$ evaluated at $v$; cosine is even and
sine odd, so $I_v=(-1)^{1+\sum m_i}I_u$. Each term is therefore $-2c(-1)^{1+\sum m_i}I_u^2=2|c|I_u^2\ge0$. Since $Z,Z'>0$ the lemma follows.
\steps{T.A, T.A1, T.A2, T.HAAR, P.STD}
\end{proof}

\begin{lemma}[Lemma $A_q$]\label{cp:lem-Aq}
Let $S$ be finite, $\mathcal Z\subset S$, and $A,B,M_0,\psi_0$ as in Lemma~\ref{lem:A} on $\mathbb T^S$ ($J_i\ge|J'_i|$). Then
$\langle\cos(M_0\cdot\theta)\rangle_J\ge\langle\cos(M_0\cdot\theta-\psi_0)\rangle_{J'}$ also when both expectations are taken with respect
to the product of the uniform measure on $(2\pi/q)\Z_q$ for the coordinates in $\mathcal Z$ and Haar measure for the others (for
$\mathcal Z=S$: the uniform measure on $((2\pi/q)\Z_q)^S$).
\steps{T.Aq}
\end{lemma}

\begin{proof}
Add to both $A$ and $B$ the terms $h\cos(q\theta_v)$, $v\in\mathcal Z$ (equal couplings $h$, phase $0$); Lemma~\ref{lem:A} applies for
every $h$. As $h\to\infty$ the normalised single-site weights of the coordinates in $\mathcal Z$ converge weakly to the uniform measure on
$(2\pi/q)\Z_q$ (Lemma~\ref{cp:lem-weak}); the integrands are continuous and the denominators converge to positive limits, so the
inequality passes to the limit.
\steps{T.Aq, T.A, T.WEAK}
\end{proof}

\subsection{The cable and the Poisson kernel}\label{cp:sec-cable}

A Villain factor is realised by a \emph{cable}, $N$ XY bonds of coupling $N\beta$ in series through $N-1$ free circle vertices, in the
sense that the normalised effective weight of the cable converges to the Villain factor as $N\to\infty$ (Lemma~\ref{cp:lem-cable}).
That the Villain interaction is the scaling limit of a chain of XY bonds is known: see Newman and Wu~\cite[Section~4, Proposition~15]{NW19} and
\cite[Appendix~A]{AHPS}; we prove, by Fourier coefficients, the uniform convergence of the weights, which is the form that we need. Let
$\kappa_N(\phi):=\sum_k\rho_k(N\beta)^Ne^{ik\phi}$.

\begin{lemma}[Cable]\label{cp:lem-cable}
For $\beta>0$, $\kappa_N$ is, up to a positive constant, the effective weight of the cable, and $\sup_\phi|\kappa_N(\phi)-v_\beta(\phi)|\to0$
and $\sup_\phi|\log\kappa_N-\log v_\beta|\to0$ as $N\to\infty$.
\steps{C.N1}
\end{lemma}

The proof is a computation with Fourier coefficients. The coefficient $\rho_k(x)$ is the mean of $\cos(k\Theta)$ for an angle $\Theta$
with density proportional to $e^{x\cos\theta}$, which for large $x$ is nearly Gaussian with variance $1/x$, so that
$\rho_k(N\beta)^N$ tends to the Gaussian coefficient $e^{-k^2/(2\beta)}$; the bound $\rho_k\le\rho_1^{|k|}$ makes the convergence
uniform.

\begin{proof}
Series composition through a free circle vertex is circle convolution, which multiplies Fourier coefficients; $e^{x\cos}$ has coefficients
$I_k(x)$, and normalising by $I_0(N\beta)^N$ gives the coefficients $\rho_k(N\beta)^N$.

\emph{Pointwise limit.} Fix $k\in\Z$. Since $I_k(x)=(2\pi)^{-1}\int_{-\pi}^{\pi}e^{x\cos\theta}\cos(k\theta)\,d\theta$, we have
$\rho_k(x)=E_x\cos(k\Theta)$, where $\Theta$ has density proportional to $e^{x\cos\theta}$ on $(-\pi,\pi]$. For real $u$,
$u^2/2-u^4/24\le1-\cos u\le u^2/2$: the function $g(u):=1-\cos u-u^2/2+u^4/24$ is even, $g(0)=g'(0)=g''(0)=g'''(0)=0$ and
$g''''=1-\cos u\ge0$, so $g\ge0$; and $1-\cos u-u^2/2$ vanishes with its derivative at $0$ and has second derivative $\cos u-1\le0$.
Hence
\[
\frac{k^2}2E_x\Theta^2-\frac{k^4}{24}E_x\Theta^4\ \le\ 1-\rho_k(x)\ \le\ \frac{k^2}2E_x\Theta^2 .
\]
With $\theta=t/\sqrt x$, $E_x\Theta^{2j}=x^{-j}\int t^{2j}F_x(t)\,dt\big/\int F_x(t)\,dt$, where
$F_x(t):=e^{-x(1-\cos(t/\sqrt x))}\mathbf 1[|t|\le\pi\sqrt x]\to e^{-t^2/2}$ pointwise and $F_x(t)\le e^{-2t^2/\pi^2}$ (because
$1-\cos\theta\ge2\theta^2/\pi^2$ on $[-\pi,\pi]$, from $\sin(\theta/2)\ge\theta/\pi$ for $0\le\theta\le\pi$). By dominated convergence
$xE_x\Theta^2\to1$ and $x^2E_x\Theta^4\to3$, so $x(1-\rho_k(x))\to k^2/2$ as $x\to\infty$. Put $y_N:=1-\rho_k(N\beta)$; then $Ny_N\to
k^2/(2\beta)$, $y_N\to0$ and $\rho_k(N\beta)>0$, so $N\log(1-y_N)=-Ny_N(1+O(y_N))\to-k^2/(2\beta)$, i.e.\
$\rho_k(N\beta)^N\to e^{-k^2/(2\beta)}=\mathrm{DG}_\beta(k)$.

\emph{Domination.} By Lemma~\ref{cp:lem-N5}, $I_{j+1}(x)/I_j(x)$ is non-increasing in $j\ge0$, so
$\rho_k(x)=\prod_{0\le j<|k|}I_{j+1}(x)/I_j(x)\le\rho_1(x)^{|k|}$ (recall $\rho_{-k}=\rho_k$). Each $\rho_1(N\beta)^N$ is $<1$ (as
$I_1(x)<I_0(x)$), and the sequence converges to $e^{-1/(2\beta)}<1$; hence $c_\beta:=\sup_N\rho_1(N\beta)^N<1$ and
$|\rho_k(N\beta)^N-\mathrm{DG}_\beta(k)|\le c_\beta^{|k|}+\mathrm{DG}_\beta(k)$, which is summable in $k$. By dominated convergence
$\sum_k|\rho_k(N\beta)^N-\mathrm{DG}_\beta(k)|\to0$. Since $\kappa_N$ and $v_\beta$ are the Fourier series with these coefficients,
$\sup_\phi|\kappa_N-v_\beta|$ is at most this sum. Finally $\min v_\beta>0$ (Lemma~\ref{cp:lem-PI}), so for $N$ large
$\kappa_N\ge\min v_\beta/2$ and $|\log\kappa_N-\log v_\beta|\le2|\kappa_N-v_\beta|/\min v_\beta\to0$ uniformly.
\steps{C.N1, R.1.1, R.1.2, C.N5, C.PS}
\end{proof}

\begin{lemma}[The Poisson kernel]\label{cp:lem-poisson}
Let $0<r<1$ and $\lambda:=\log(1/r)$.
\begin{itemize}
\item[(a)] $P_r(\phi)=\sum_kr^{|k|}e^{ik\phi}$ (absolutely convergent), and $(1-r)/(1+r)\le P_r(\phi)\le(1+r)/(1-r)$.
\item[(b)] $\log P_r(\phi)=\log(1-r^2)+\sum_{m\ge1}J_m(r)\cos(m\phi)$ with $J_m(r)=2r^m/m>0$. For $M\ge1$ the truncation
$P^{(M)}_r(\phi):=(1-r^2)\exp(\sum_{m\le M}J_m(r)\cos(m\phi))$ satisfies $\sup_\phi|\log P_r^{(M)}-\log P_r|\le\varepsilon_M(r):=2r^{M+1}/((M+1)(1-r))$,
and $P_r(\phi+\alpha)$ carries the phase $m\alpha$ on harmonic $m$, with the same bound.
\item[(c)] For $q\ge2$: $U_{g,r}(d):=\sum_{m\equiv d}r^{|m|}=(r^d+r^{q-d})/(1-r^q)=2r^{q/2}\cosh(\lambda(q/2-d))/(1-r^q)$ ($0\le d\le q-1$), and
there are $J^q_j>0$ ($1\le j\le\lfloor q/2\rfloor$) and a constant $c_0$ with $\log U_{g,r}(d)=c_0+\sum_jJ^q_j\cos(2\pi jd/q)$ for all $d\in\Z_q$.
\item[(d)] $g_r$ is positive, summable and log-concave on $\Z$, and $V_g(k):=\lambda|k|$ is a symmetric super-Gaussian potential
function in the sense of~\cite[Def.~2.3]{LO21}: convex, $e^{-\beta V_g}$ a non-trivial finite measure for every $\beta>0$, and
$V^{(2)}(k):=V(k+1)-2V(k)+V(k-1)$ non-increasing on $k\ge0$.
\end{itemize}
\steps{C.N8A, C.N8B, C.N8C, C.N8D}
\end{lemma}

The proof is a computation with geometric series and the series of the logarithm. The one point that needs an argument is the positivity of the couplings $J^q_j$ in
(c), which makes the periodised Poisson factor a Ginibre-type bond: two integrations by parts express the Fourier coefficients of the
periodically extended function $\log\cosh(\lambda(q/2-t))$ through the jump of its first derivative at $t\equiv0$ and an integral of
its second derivative against a cosine, and the jump term is the larger because the cosine is less than $1$ almost everywhere.

\begin{proof}
(a) Summing the geometric series, $\sum_kr^{|k|}e^{ik\phi}=2\mathrm{Re}[1/(1-re^{i\phi})]-1=(1-r^2)/|1-re^{i\phi}|^2$, and
$|1-re^{i\phi}|^2=1-2r\cos\phi+r^2$ lies between $(1-r)^2$ and $(1+r)^2$.

(b) By (a), $\log P_r=\log(1-r^2)-2\mathrm{Re}\log(1-re^{i\phi})=\log(1-r^2)+2\mathrm{Re}\sum_{m\ge1}r^me^{im\phi}/m$; the tail beyond $M$ is
at most $\sum_{m>M}2r^m/m\le(2/(M+1))r^{M+1}/(1-r)$. At $\phi+\alpha$ the same identity holds with $\cos(m\phi+m\alpha)$.

(c) Splitting $m=d+qj$ gives $r^d/(1-r^q)$ from $j\ge0$ and $r^{q-d}/(1-r^q)$ from $j\le-1$, and
$r^d+r^{q-d}=r^{q/2}(e^{\lambda(q/2-d)}+e^{-\lambda(q/2-d)})$. Let $f(t):=\log\cosh(\lambda(q/2-t))$ on $[0,q]$, extended $q$-periodically;
it is continuous, $C^2$ on $(0,q)$ with $f''=\lambda^2\mathrm{sech}^2(\lambda(q/2-t))>0$, and $f'$ jumps at $t\equiv0$ from
$\lambda\tanh(\lambda q/2)$ to $-\lambda\tanh(\lambda q/2)$. Two integrations by parts give, for $k\ge1$,
\[
A_k:=\frac2q\int_0^qf(t)\cos\frac{2\pi kt}{q}\,dt=\frac{q}{2\pi^2k^2}\Bigl[2\lambda\tanh\frac{\lambda q}2-\int_0^q\lambda^2\mathrm{sech}^2(\lambda(q/2-t))\cos\frac{2\pi kt}q\,dt\Bigr].
\]
Since $\int_0^q\lambda^2\mathrm{sech}^2(\lambda(q/2-t))\,dt=2\lambda\tanh(\lambda q/2)$ and the cosine is $<1$ except at finitely many points,
$A_k>0$; and $|A_k|\le(q/(2\pi^2k^2))\,4\lambda\tanh(\lambda q/2)$ is summable, so the Fourier series converges absolutely and uniformly to
$f$. At integer $t=d$ the cosine depends on $k$ mod $q$ and is even in $k$; collecting $k\equiv\pm j$ gives $J^q_j:=\sum_{k\ge1,k\equiv\pm j}A_k>0$
($1\le j<q/2$), and $J^q_{q/2}:=\sum_{k\equiv q/2}A_k>0$ for even $q$; the terms with $k\equiv0$, the constant term and
$\log(2r^{q/2}/(1-r^q))$ go into $c_0$.

(d) $g_r(k)^2=g_r(k-1)g_r(k+1)$ for $k\ne0$ and $g_r(0)^2=1\ge r^2$. $V_g$ is finite, convex and symmetric,
$\sum_ke^{-\beta\lambda|k|}<\infty$, and $V_g^{(2)}(0)=2\lambda$, $V_g^{(2)}(k)=0$ for $k\ge1$.
\steps{C.N8A, C.N8B, C.N8C, C.N8D}
\end{proof}

The lattice condition of Lammers and Ott needs super-Gaussian sub-edge potentials. For the Bessel factor this holds once the parameter
is at most $1$, which is why a Bessel factor $e^{x\cos}$ is subdivided into $\lceil x\rceil$ factors in the proof of Lemma~\ref{cp:lem-N6}.

\begin{lemma}[Bessel sub-edge potentials]\label{cp:lem-SGB}
For $0<y\le1$, $V(k):=-\log I_k(y)$ is a symmetric super-Gaussian potential function: finite, convex, symmetric, $e^{-\beta V}$ a
non-trivial finite measure for every $\beta>0$, and $V^{(2)}$ non-increasing on $k\ge0$.
\steps{C.SGB}
\end{lemma}

The proof is the computation of the last part of the proof of Lemma~\ref{lb:lem:22}, the case $J\le1$, written for the parameter $y$.

\begin{proof}
$V$ is finite, symmetric and convex (Lemma~\ref{cp:lem-N5}), and $\sum_kI_k(y)^\beta<\infty$ for $\beta>0$ since
$I_k(y)\le(y/2)^{|k|}e^y/|k|!$. Put $r_k:=I_k/(yI_{k-1})$ and $\varepsilon_k:=y^2r_k=yI_k/I_{k-1}$. The recurrence
$I_{k-1}=(2k/y)I_k+I_{k+1}$ gives $r_k=1/(2k+\varepsilon_{k+1})$. Now $V^{(2)}(k+1)\le V^{(2)}(k)$ iff
$I_{k+2}I_k/I_{k+1}^2\ge I_{k+1}I_{k-1}/I_k^2$ iff $r_{k+1}^2\le r_kr_{k+2}$ iff
$(2k+\varepsilon_{k+1})(2k+4+\varepsilon_{k+3})\le(2k+2+\varepsilon_{k+2})^2$. For $k\ge0$, $\varepsilon_{k+3}\le\varepsilon_{k+1}$
(Lemma~\ref{cp:lem-N5}) and the right side is at least $(2k+2)^2$; so it suffices that
$R_k:=(2k+\varepsilon_{k+1})(2k+4+\varepsilon_{k+1})-(2k+2)^2=4(k+1)\varepsilon_{k+1}+\varepsilon_{k+1}^2-4\le0$. Term by term in the power
series, $I_{k+1}(y)/I_k(y)\le(y/2)/(k+1)$, so $\varepsilon_{k+1}\le y^2/(2(k+1))\le1/(2(k+1))$ and $R_k\le2+1/(4(k+1)^2)-4<0$.
\steps{C.SGB, C.N5.2}
\end{proof}

For $q\ge3$, a Bessel factor of the $\Z_q$ weight $U_R$ is realised by a chain of $\Z_q$-valued clock bonds of large coupling, in the
sense that the normalised effective weight of the chain converges to the normalised factor (Lemma~\ref{cp:lem-O2A}).

\begin{lemma}[Bessel chain]\label{cp:lem-O2A}
Let $q\ge3$, $t>0$, $N>t$, $\beta_N:=\log(N/t)/(1-\cos(2\pi/q))$ and $p_N(d):=\exp(-\beta_N(1-\cos(2\pi d/q)))$, a positive multiple of
$u_{\beta_N}$. Then the $N$-fold cyclic convolution of $p_N$, normalised to total mass $1$, converges pointwise on $\Z_q$ to
$U_{2t}/\sum_dU_{2t}(d)$, where $U_x(d):=\sum_{m\equiv d}I_m(x)$, so that $\widehat U_x=u_x$.
\steps{C.O2A}
\end{lemma}

\begin{proof}
With $\varepsilon:=t/N$: $p_N(0)=1$, $p_N(\pm1)=\varepsilon$, and $p_N(d)=\varepsilon^{c_d}$ for $2\le|d|\le q/2$ with
$c_d:=(1-\cos(2\pi d/q))/(1-\cos(2\pi/q))>1$. So $\widehat p_N(k)=1+2\varepsilon\cos(2\pi k/q)+O(\varepsilon^c)$, $c:=\min c_d>1$ (for $q=3$ there is no $d$ with $2\le|d|\le q/2$,
and $\widehat p_N(k)=1+2\varepsilon\cos(2\pi k/q)$ exactly), and
$\widehat p_N(k)^N\to e^{2t\cos(2\pi k/q)}=u_{2t}(k)$. Inverting the Fourier transform, the $N$-fold convolution tends to
$q^{-1}\sum_ku_{2t}(k)\omega^{kd}=U_{2t}(d)$, because $\widehat U_x(k)=\sum_mI_m(x)\omega^{-km}=e^{x\cos(2\pi k/q)}$; the total masses converge to
$u_{2t}(0)=\sum_dU_{2t}(d)>0$.
\steps{C.O2A}
\end{proof}

\subsection{Realisability and limits}\label{cp:sec-real}

Ginibre's inequalities and the phase lemma are proved for finite sums of cosines, while the weights of a reference are finite
products of factors given by infinite series. Every piece, every reference and $U_R$ are, up to positive constants, limits of effective weights of finite networks of Ginibre-type bonds
(Lemma~\ref{cp:lem-N2}), and the inequalities survive these limits (Lemma~\ref{cp:lem-N3}); the comparisons of
Section~\ref{sec:comparison} rest on these two lemmas.

Two Villain parameters occur below and are different objects: a Villain factor $v_b$ of a piece on the circle is realised, in the limit $N\to\infty$, by a cable of
coupling $Nb$ (Lemma~\ref{cp:lem-cable}), while the $\Z_q$-sampled factor $U_{\mathrm{DG},b}(d):=\sum_{m\equiv d}\mathrm{DG}_b(m)$ has the parameter
$\beta'(b):=q^2/(4\pi^2b)$.

\begin{lemma}[Realisation of pieces and references]\label{cp:lem-N2}
(a) (Circle.) Every piece $P$ is, up to a positive constant, the uniform limit ($N\to\infty$, then $M\to\infty$) of the effective weight
of the two-terminal circle network consisting of a cable of $N$ XY bonds of coupling $Nb$ (if the Villain factor is present), in parallel
with one XY bond of coupling $x$ (if $x>0$) and, for each $i$, one bond $\exp(\sum_{m\le M}J_m(r_i)\cos(m(\theta_x-\theta_y)))$; the
logarithmic error is at most the cable error plus $\sum_i\varepsilon_M(r_i)$. $R=P_AP_C$ is the parallel composition of the two networks.

(b) ($\Z_q$, $q\ge3$.) For a reference $R$, $U_{\mathrm{DG},b}(d)=(2\pi\beta'(b))^{-1/2}v_{\beta'(b)}(2\pi d/q)$, and $U_R$ is the cyclic convolution of
$U_{\mathrm{DG},b_A}$, $U_{x_A}$, $U_{g,r_{A,i}}$ (all $i$), $U_{\mathrm{DG},b_C}$, $U_{x_C}$, $U_{g,r_{C,i}}$ (absent factors omitted). Hence $U_R$
is, up to a positive constant, the limit of the effective $\Z_q$ weight of a series network whose elements are: for each Villain factor a cable of $N$ XY bonds of
coupling $N\beta'(b)$ between two $\Z_q$ vertices (internal vertices circle-valued); for each Bessel factor $U_x$ the chain of
Lemma~\ref{cp:lem-O2A} with $t=x/2$ (all vertices $\Z_q$-valued); for each Poisson factor one $\Z_q$ bond
$\exp(\sum_jJ^q_j\cos(j(\theta_u-\theta_v)))$ (no limit); junctions $\Z_q$-valued.
\steps{C.N2A, C.N2B}
\end{lemma}

\begin{proof}
(a) Parallel composition multiplies weights. The cable converges to $v_b$ with uniform logarithmic error tending to $0$
(Lemma~\ref{cp:lem-cable}), the truncated Poisson bond, multiplied by the constant $1-r_i^2$, differs from $P_{r_i}$ by a factor in $[e^{-\varepsilon_M},e^{\varepsilon_M}]$
(Lemma~\ref{cp:lem-poisson}(b)), and $e^{x\cos}$ is exact; add the logarithmic errors.

(b) $\sum_m\exp(-(d+qm)^2/(2b))=\sum_m\exp(-(\beta'/2)(2\pi d/q+2\pi m)^2)$ with $\beta'=q^2/(4\pi^2b)$, which is
$(2\pi\beta')^{-1/2}v_{\beta'}(2\pi d/q)$ by Lemma~\ref{cp:lem-PI}. The coefficient sequence $r=p_A\ast p_C$ is a convolution of positive
summable sequences, each a convolution of factor sequences, and the periodisation of a convolution is the cyclic convolution of the
periodisations; series composition through a $\Z_q$ junction is cyclic convolution. A cable with $\Z_q$ endpoints has effective weight
$\kappa_N$ at $\Z_q$ angles, which converges to the sampled $v_{\beta'}$ (Lemma~\ref{cp:lem-cable}); $U_x$ is the limit of
Lemma~\ref{cp:lem-O2A}; and $U_{g,r}$ is, up to a constant, the $\Z_q$ restriction of the finite Ginibre bond of
Lemma~\ref{cp:lem-poisson}(c). The constants are positive: the normalisation of the cable, the factors $(2\pi\beta'(b))^{-1/2}$, the
total masses of Lemma~\ref{cp:lem-O2A}, and $e^{-c_0}$ of Lemma~\ref{cp:lem-poisson}(c).
\steps{C.N2A, C.N2B, C.N1, C.N8B, C.PS, C.O2A, C.N8C}
\end{proof}

The next lemma states that the phase lemma (Lemma~\ref{lem:A}) holds in the mixed networks and that the inequalities survive the limits that turn a network into the
weight it realises. In (ii) we use the von Mises limit: if $v$ is joined to $z$ by a bond $e^{J\cos(\theta_z-\theta_v)}$, normalised to
$k_J(\theta_z-\theta_v)$ with $k_J(\phi):=e^{J\cos\phi}/\int_{-\pi}^{\pi}e^{J\cos\psi}\,d\psi$, then $\int k_J(\theta_z-\theta_v)g(\theta_v,\theta_w)\,d\theta_v\to g(\theta_z,\theta_w)$ uniformly for continuous $g$, so expectations of
continuous functions of the other angles converge to those of the model with $\theta_v$ identified with $\theta_z$ (the denominators
converge to positive limits). Indeed $k_J\ge0$, $\int k_J=1$, and the mass of $k_J$ outside $[-\delta,\delta]$ tends to $0$ for every
$\delta>0$ (Lemma~\ref{cp:lem-weak} with $N=1$); splitting the integral at $|\theta_z-\theta_v|=\delta$, the difference to
$g(\theta_z,\theta_w)$ is at most $\sup_{|\phi|\le\delta}|g(\theta_z-\phi,\theta_w)-g(\theta_z,\theta_w)|+2\max|g|\int_{|\phi|>\delta}k_J$,
uniformly small by the uniform continuity of $g$ on the compact torus.

\begin{lemma}[Limits preserve the comparison inequalities]\label{cp:lem-N3}
Let $H$ be a finite graph of circle- and $\Z_q$-valued vertices with a Ginibre-type Hamiltonian (finitely many terms
$J_A\cos(M_A\cdot\theta)$, $J_A\ge0$), some vertices carrying $h\cos(q\theta_v)$, and let $E'$ arise by changing some terms to
$J_A\cos(M_A\cdot\theta-\psi_A)$. Then for all $M_0,\psi_0$: $\langle\cos M_0\cdot\theta\rangle_E\ge\langle\cos(M_0\cdot\theta-\psi_0)\rangle_{E'}$.
Every non-strict inequality between expectations of continuous functions of a fixed set of ``old'' vertices that holds at finite parameters
survives the limits
\begin{itemize}
\item[(i)] $h\to\infty$ on a set of vertices;
\item[(ii)] a bond of coupling $J\to\infty$, which identifies $\theta_v=\theta_z-\psi$ ($\psi$ the phase of the bond); this is an exact
indicator limit if both endpoints are $\Z_q$-valued and $\psi$ is a multiple of $2\pi/q$. Covered are: the identified vertex $v$ is
circle-valued, or both endpoints are $\Z_q$-valued and $\psi\in(2\pi/q)\Z$; a $\Z_q$-valued $v$ joined to a circle-valued $z$, and two
$\Z_q$-valued endpoints with $\psi\notin(2\pi/q)\Z$, are not covered and are not used;
\item[(iii)] cables and chains refined, $N\to\infty$, the total phase along each cable or chain being kept fixed (as in
Section~\ref{sec:comparison}, where a shift is placed on one link), so that the normalised effective weights converge;
\item[(iv)] truncated Poisson bonds, $M\to\infty$, for fixed radii $r_i$ and a fixed number of truncated bonds, uniformly in the
couplings of all other terms.
\end{itemize}
\steps{C.N3}
\end{lemma}

\begin{proof}
The first claim is Lemma~\ref{lem:A} with $J'_A=J_A$ for every term, and Lemma~\ref{cp:lem-Aq} for the $\Z_q$-valued vertices. Each
expectation is a ratio of finite sums or integrals over the old vertices of products of effective weights (internal vertices summed or
integrated out). If the effective weights converge uniformly (to positive continuous limits, or, for a hard bond between two
$\Z_q$-valued endpoints, to the indicator of equality, the sums then being finite), numerators and denominators converge, the
denominators to positive limits, and a non-strict inequality between the ratios survives. The convergence is: (i) weak convergence of the normalised single-site
measures (Lemma~\ref{cp:lem-weak}), which suffices because the integrands are continuous and the expectations are integrals against
finite products of these measures; in (ii)--(iv) the effective weights converge uniformly: (ii) the von Mises limit after the substitution $\theta_v\mapsto\theta_v+\psi$, and for $\Z_q$ endpoints
$e^{J\cos(\theta_x-\theta_y-\psi)}/e^J\to\mathbf 1[\theta_y=\theta_x-\psi]$ when $\psi\in(2\pi/q)\Z$; (iii) Lemmas~\ref{cp:lem-cable}
and~\ref{cp:lem-O2A}; (iv) Lemma~\ref{cp:lem-poisson}(b): a network with $n_P$ truncated bonds changes every product of bond weights by a
factor in $[e^{-n_P\varepsilon^*},e^{n_P\varepsilon^*}]$, $\varepsilon^*:=\max_i\varepsilon_M(r_i)$, independently of the other parameters.
\steps{C.N3, T.A, T.Aq, T.WEAK, P.VMK, C.N1, C.O2A, C.N8B}
\end{proof}

\subsection{Planar duality for general weights}\label{cp:sec-N4}

The dual height representation of the XY model (Proposition~\ref{prop:dual}) holds for every bond weight with positive, symmetric,
summable Fourier coefficients, and it carries twists to circulations: a ratio of twisted to untwisted partition functions becomes the
expectation of a function of the heights. When the bond weights are moreover positive functions, that ratio is a spin expectation.

\begin{lemma}[Planar duality]\label{cp:lem-N4}
Let $G$ be a finite planar graph with bond weights $R_e(\phi)=\sum_kr_e(k)e^{ik\phi}$, $r_e(k)=r_e(-k)>0$, $\sum_kr_e(k)<\infty$. Then
$Z:=\int\prod_eR_e(\phi_e)\,d\theta/(2\pi)^{|V|}=\sum_N\prod_er_e(N_e)$, the sum over sourceless integer flows $N$, which are exactly the
gradients of integer face heights $h$ with $h(\mathrm{outer})=0$. In particular $Z>0$. For every integer cochain $s$ and real $\gamma$,
\[
\frac{\int\prod_eR_e(\phi_e+\gamma s_e)\,d\theta}{\int\prod_eR_e(\phi_e)\,d\theta}=E_h\Bigl[\cos\Bigl(\gamma\sum_fc_fh(f)\Bigr)\Bigr],
\]
where $c_f$ is the circulation of $s$ around the face $f$ and $E_h$ is the dual height law, proportional to $\prod_er_e(h(u)-h(u'))$ ($u,u'$
the two faces of $e$). If moreover $R_e>0$ for every $e$, the left side is the expectation
$\bigl\langle\prod_eR_e(\phi_e+\gamma s_e)/R_e(\phi_e)\bigr\rangle$ under the probability measure proportional to $\prod_eR_e(\phi_e)\,d\theta$.
\steps{C.N4}
\end{lemma}

\begin{proof}
Expand each $R_e(\phi_e+\gamma s_e)=\sum_kr_e(k)e^{ik\phi_e}e^{ik\gamma s_e}$ (absolutely convergent; Fubini). Integrating $\theta_v$ forces zero
divergence of $N$ at $v$, so the twisted partition function is the sum over sourceless $N$ of $\prod_er_e(N_e)e^{i\gamma N_es_e}$. On a
planar graph sourceless integer flows are exactly the gradients of integer face heights with $h(\mathrm{outer})=0$: given $N$, let $h(u)$
be the signed sum of $N$ across a dual path from the outer face to $u$; around a closed dual path the signed sum is the total divergence of
the enclosed vertices (Jordan curve theorem), hence $0$, so $h$ is well defined; conversely the gradient of $h$ has zero divergence at
every vertex, since the edges at $v$ cross a closed dual cycle around $v$. Summation by parts gives $\sum_eN_es_e=\sum_fc_fh(f)$. The untwisted sum
contains the zero flow and has positive terms, so it is positive; divide by it. The imaginary part vanishes by $h\mapsto-h$ ($r_e$
symmetric).
\steps{C.N4}
\end{proof}

\subsection{Gradient moments}\label{cp:sec-N7}

The gradient bound below says that the flow across one edge, which is the difference of the heights of the two faces of that edge, has
tails no heavier, up to a constant factor, than the Fourier coefficients of the edge weight. It is used to move delocalisation from one face to another in
Propositions~\ref{prop:delocGprime} and~\ref{prop:delocRef}, and in the moment bound of Lemma~\ref{lb:lem:mom}.

\begin{lemma}[Gradient moments]\label{cp:lem-N7}
In the setting of Lemma~\ref{cp:lem-N4}, if moreover $\min_\phi R_e(\phi)>0$ for every edge $e$ (as holds for every piece and every
reference, Lemma~\ref{cp:lem-PI}), then $\PP(N_e=l)\le r_e(l)/\min_\phi R_e(\phi)$ for every edge $e$ and $l\in\Z$; hence, for every real $s>0$,
$E|N_e|^s\le\sum_l|l|^sr_e(l)/\min R_e$ (possibly $+\infty$ unless the moments of $r_e$ are finite), uniformly over all finite planar graphs
whose bond weights come from a finite list.
\steps{C.N7}
\end{lemma}

\begin{proof}
Expanding only $R_e$ ($e=xy$), $Z_G=\sum_lr_e(l)Z_{G\setminus e}\langle e^{il(\theta_x-\theta_y)}\rangle_{G\setminus e}$, and the $l$-th
summand is $Z_G\,\PP(N_e=l)$ (Lemma~\ref{cp:lem-N4}: the flow across $e$ is the summation index $l$). Since
$|\langle e^{il(\theta_x-\theta_y)}\rangle_{G\setminus e}|\le1$, $\PP(N_e=l)\le r_e(l)Z_{G\setminus e}/Z_G$, and
$Z_G=Z_{G\setminus e}\langle R_e(\theta_x-\theta_y)\rangle_{G\setminus e}\ge Z_{G\setminus e}\min R_e$.
\steps{C.N7, C.N4, C.PI}
\end{proof}

\end{document}